\documentclass[11pt]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[shortlabels]{enumitem}

\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{computation}[theorem]{Computation}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\cz}{c_0}
\newcommand{\cs}{c^{*}}
\newcommand{\Rbar}{\overline{R}}
\newcommand{\Rt}{\widetilde{R}}
\newcommand{\xh}{\hat{x}}
\newcommand{\rh}{\hat{r}}
\newcommand{\sinc}{\operatorname{sinc}}
\newcommand{\repo}[1]{\texttt{#1}}

\hypersetup{pdftitle={The largest order of a zero at 1 of a polynomial with constant term 1 and coefficients bounded by 1 is (pi/2)sqrt(N) + O(1)},pdfauthor={Timothy Werby}}

\title{The largest order of a zero at $1$ of a polynomial with constant term $1$ and coefficients bounded by $1$ is $\frac{\pi}{2}\sqrt N+O(1)$}
\author{Timothy Werby\\ {\small Independent Researcher, San Francisco}\\ {\small ORCID 0009-0007-6424-8303}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
For $N\ge1$ let $\kappa(N)$ be the largest $m$ such that some polynomial $p(x)=\sum_{j=0}^{N}a_jx^j$ with $a_0=1$ and $|a_j|\le1$ (real or complex) vanishes to order $m$ at $x=1$. Borwein, Erd\'elyi and K\'os proved $\sqrt N-O(1)\le\kappa(N)\le\frac{16}{7}\sqrt N+4$, and the best upper constant in the reviewed literature is $\frac{21}{13}$ for large $N$. We prove that for every $N\ge1$, $\kappa(N)$ is one of the two integers $c^*(N+1)-1$ and $c^*(N+1)$, where $c^*(n)$ is the largest integer $c\ge0$ with $n\sin^2\frac{\pi}{2(c+1)}\ge1$. Hence $\frac{\pi}{2}\sqrt N-3<\kappa(N)<\frac{\pi}{2}\sqrt{N+1}-1$ for every $N\ge1$, and $\kappa(N)/\sqrt N\to\pi/2$. The upper bound has a two-lemma proof by cell averaging and Chebyshev polynomials. The lower bound is a Brouwer fixed-point argument around an explicit sign function; its finite part rests on exact rational certificates for $N<200$ and on interval-arithmetic certificates at $1\,979$ threshold sizes, which a monotonicity lemma extends to every $200\le N\le1\,621\,138$; the certificates are in a public repository.
\end{abstract}

\section{Introduction}

For an integer $N\ge1$ let
\[
\kappa(N)=\max\Bigl\{m:\ (x-1)^m \text{ divides } p(x)=\sum_{j=0}^{N}a_jx^j \text{ for some } a_0=1,\ |a_j|\le1\ (1\le j\le N)\Bigr\}.
\]
This is one of the extremal problems of Littlewood type for polynomials with constrained coefficients studied by Borwein, Erd\'elyi and K\'os \cite{BEK99}; the note determines its constant. Complex coefficients give the same value as real ones: if $p$ vanishes to order $m$ at $1$, the polynomial with coefficients $\operatorname{Re}a_j$ vanishes to order at least $m$ there, and it still has constant term $1$ and coefficients of modulus at most $1$. Borwein, Erd\'elyi and K\'os proved that every such $p$ has at most $\lfloor\frac{16}{7}\sqrt N\rfloor+4$ zeros at $1$ \cite[Thm.~2.4]{BEK99}, and that for every $N$ some real polynomial with leading coefficient $1$ and coefficients of modulus at most $1$ has a zero of multiplicity at least $\lfloor\sqrt N-1\rfloor$ at $1$ \cite[Cor.~2.6]{BEK99}; reversing the coefficients turns it into one with constant term $1$. Foster and Krasikov lowered the upper bound to $2\lfloor\sqrt{(N-1)\ln2}\rfloor+2$ \cite[Thm.~1.4]{FK00}, and Dubickas proved $\kappa(N)<\frac{31}{15}\sqrt N+\frac52$ for every $N$ and $\kappa(N)<\frac{21}{13}\sqrt N$ for every sufficiently large $N$ \cite[Theorem, (8)--(9)]{Dub99}. So $\liminf\kappa(N)/\sqrt N\ge1$ and $\limsup\kappa(N)/\sqrt N\le\frac{21}{13}$. For the more general constraint $|a_0|\ge L\max_{j\ge1}|a_j|$ Borwein, Erd\'elyi and K\'os proved that the largest multiplicity lies between $c_1\sqrt{N/L}-1$ and $c_2\sqrt{N/L}$ for every $N$ and every $L\ge1/2$, with absolute constants $c_1,c_2>0$ \cite[Thm.~2.1]{BEK13}, and Erd\'elyi \cite{Erd14} studies the dual problem: for a ratio $L$ and an exponent $q$, the least degree of a polynomial $Q$ with $|Q(0)|>\frac1L\|(Q(j))_{j=1}^{N}\|_q$ (the $\ell_q$ norm of the values at $1,\dots,N$); Remark~\ref{rem:dual} below gives such a $Q$ for $q=1$, $L=1$.

It is convenient to count coefficients rather than the degree. For $n\ge1$ let $\cz(n)$ be the largest integer $c\ge0$ for which there is a function $\gamma:\{0,1,\dots,n-1\}\to[-1,1]$ with $\gamma(0)=1$ and
\begin{equation}\label{eq:orth}
\sum_{i=0}^{n-1}\gamma(i)\,q(i)=0\qquad\text{for every real polynomial } q \text{ of degree} <c .
\end{equation}
The order of the zero of $\sum_i\gamma(i)x^i$ at $x=1$ is at least $c$ exactly when \eqref{eq:orth} holds: the $k$-th derivative at $1$ is $\sum_i\gamma(i)\,i(i-1)\cdots(i-k+1)$, and the polynomials $i(i-1)\cdots(i-k+1)$, $k<c$, span the polynomials of degree $<c$. A polynomial of degree at most $N$ has the $n=N+1$ coefficients $a_0,\dots,a_N$; with $\gamma(i)=a_i$ this gives $\kappa(N)=\cz(N+1)$. Define
\[
\cs(n)=\max\Bigl\{c\in\Z_{\ge0}:\ n\sin^2\frac{\pi}{2(c+1)}\ge1\Bigr\}=\Bigl\lfloor\frac{\pi}{2\arcsin(1/\sqrt n)}\Bigr\rfloor-1 .
\]

\begin{theorem}\label{thm:main}
For every integer $n\ge2$,
\[
\cs(n)-1\ \le\ \cz(n)\ \le\ \cs(n).
\]
Equivalently, $\kappa(N)\in\{\cs(N+1)-1,\ \cs(N+1)\}$ for every $N\ge1$.
\end{theorem}

\begin{corollary}\label{cor:limit}
For every $n\ge2$, $\frac{\pi}{2}\sqrt{n-1}-3<\cz(n)<\frac{\pi}{2}\sqrt n-1$. Hence $\lim_{n\to\infty}\cz(n)/\sqrt n=\pi/2$, that is, $\kappa(N)=\frac{\pi}{2}\sqrt N+O(1)$.
\end{corollary}

\begin{proof}
For $0<x<1$ we have $x<\arcsin x\le x/\sqrt{1-x^2}$. With $x=1/\sqrt n$ ($x<1$ as $n\ge2$) this gives $\frac{\pi}{2}\sqrt{n-1}\le\frac{\pi}{2\arcsin(1/\sqrt n)}<\frac{\pi}{2}\sqrt n$. Theorem~\ref{thm:main} and $z-1<\lfloor z\rfloor\le z$ give $\cz(n)\le\cs(n)<\frac{\pi}{2}\sqrt n-1$ and $\cz(n)\ge\cs(n)-1>\frac{\pi}{2}\sqrt{n-1}-3$.
\end{proof}

\paragraph{Scope.} The two-sided bound holds for every $n\ge2$ with no unstated constant, for $n\le200$ an extremal $\gamma$ is given explicitly by exact rational certificates, and for larger $n$ the lower bound is an existence proof (by Brouwer's fixed-point theorem). The theorem does not determine $\cz(n)$: both values occur (for $2\le n\le 200$, $\cz(n)=\cs(n)-1$ exactly at $n=15,41,59,69,80,132,147,163,197$ and $\cz(n)=\cs(n)$ at the other $n$), and which value occurs for a given larger $n$ is left open. It concerns the zero at the point $1$ under the sup-norm constraint $|a_j|\le|a_0|=1$; it does not give the constants for other points or for the constraints $|a_j|\le L$ with $L\neq1$.

\paragraph{Idea of the proof.} A cell is a unit interval $[a,a+1]$ with $a$ an integer. Averaging a polynomial over unit cells gives a polynomial of the same degree, so \eqref{eq:orth} is a continuous moment problem on $[0,n]$ restricted to functions that are constant on unit cells (Lemma~\ref{lem:cellavg}). The upper bound then follows from Chebyshev's $U_c$: a function bounded by $1$ and orthogonal to all polynomials of degree $<c$ cannot equal $1$ on an end interval that reaches past the first zero of $U_c$. For the lower bound we write down an explicit $\pm1$ function with $c+2$ sign changes that is orthogonal to all polynomials of degree $<c$ (Lemma~\ref{lem:pinfamily}), whose first two sign changes sit at the integers $1$ and $3$, and move its other sign changes by a Brouwer fixed-point argument (Theorem~\ref{thm:box}) until its cell averages satisfy \eqref{eq:orth}. The fixed-point condition is a finite system of inequalities. For $c\le1997$ the lower bound is checked by computer: for $n\le200$ by an exact rational table that decides \eqref{eq:orth} directly, and by interval-arithmetic box certificates of the fixed-point condition at the threshold sizes for $19\le c\le1997$; for $c\ge1998$ it is proved uniformly from bounds on the cell integrals of the Lagrange basis on the sign changes (Section~\ref{sec:uniform} and the appendices).

\paragraph{Credit and novelty.} The problem and the bounds $\sqrt N-O(1)\le\kappa(N)\le\frac{16}{7}\sqrt N+4$ are due to Borwein, Erd\'elyi and K\'os \cite{BEK99}, whose proof of the upper bound, like Dubickas's \cite{Dub99}, exhibits a polynomial $f$ of low degree with $f(0)>\sum_{j\ge1}|f(j)|$; our upper bound is such an $f$ (Remark~\ref{rem:dual}). To our knowledge, the constant $\pi/2$ and every lower constant above $1$ are new for this problem.

The computations are reproducible from the code and certificate files in the repository \url{https://github.com/DeliziaCode/zero-multiplicity-pi-half}; Section~\ref{sec:finite} and Appendix~\ref{E:sec} say what each program verifies. The main theorem of this note and a first version of these programs were public in that repository on 10 December 2026; a later deposit (J. McBee, Hexagon 2612.01732, 13 December 2026, primarily AI-generated) states the limit $\kappa(N)/\sqrt N\to\pi/2$ for this problem, with no explicit error term or starting length.

\section{Reduction to threshold sizes}\label{sec:reduction}

\begin{lemma}\label{lem:mono}
$\cz$ is nondecreasing: $\cz(n+1)\ge\cz(n)$ for every $n\ge1$.
\end{lemma}

\begin{proof}
If $\gamma$ satisfies \eqref{eq:orth} on $\{0,\dots,n-1\}$, extend it by $\gamma(n)=0$.
\end{proof}

For $C\ge1$ put $n_C=\lceil 1/\sin^2\frac{\pi}{2(C+1)}\rceil$. For an integer $n$, the inequality $n\sin^2\frac{\pi}{2(C+1)}\ge1$ holds exactly when $n\ge n_C$, and $n\sin^2\frac{\pi}{2(C+2)}<1$ exactly when $n<n_{C+1}$. Hence $\cs(n)=C$ exactly for $n_C\le n<n_{C+1}$, and by Lemma~\ref{lem:mono} the lower bound of Theorem~\ref{thm:main} follows from
\begin{equation}\label{eq:threshold}
\cz(n_{c+1})\ge c\qquad\text{for every integer } c\ge0 ,
\end{equation}
since then, for $n_C\le n<n_{C+1}$, Lemma~\ref{lem:mono} and \eqref{eq:threshold} with $c=C-1$ give $\cz(n)\ge\cz(n_C)\ge C-1=\cs(n)-1$. We prove \eqref{eq:threshold} for $c\le18$ by an exact table ($n_{19}=163\le200$; Section~\ref{sec:finite}(i)), for $19\le c\le1997$ by box certificates (Section~\ref{sec:finite}(ii)), and for $c\ge1998$ by a uniform argument (Proposition~\ref{prop:uniform}).

\section{The upper bound}\label{sec:upper}

\begin{lemma}[cell averaging]\label{lem:cellavg}
For a real polynomial $R$ of degree $d$, the function $s\mapsto\int_{s-1/2}^{s+1/2}R(t)\,dt$ is a polynomial of degree $d$ with the same leading coefficient. Hence $R\mapsto\bigl(a\mapsto\int_a^{a+1}R\bigr)$ is a bijection of the space of polynomials of degree $<c$ onto itself, for every $c\ge1$.
\end{lemma}

\begin{proof}
$\int_{s-1/2}^{s+1/2}t^d\,dt=\bigl((s+\frac12)^{d+1}-(s-\frac12)^{d+1}\bigr)/(d+1)=s^d+(\text{lower terms})$, so the map is triangular with unit diagonal in the monomial basis.
\end{proof}

Let $U_c$ be the Chebyshev polynomial of the second kind, $U_c(\cos\varphi)=\sin((c+1)\varphi)/\sin\varphi$, with zeros $\xi_l=\cos\frac{l\pi}{c+1}$, $l=1,\dots,c$.

\begin{lemma}\label{lem:usign}
For every $c\ge1$ and every polynomial $p$ of degree $\le c-1$, $\int_{-1}^{1}\operatorname{sign}(U_c(y))\,p(y)\,dy=0$.
\end{lemma}

\begin{proof}
With $y=\cos\varphi$, and since $\sin\varphi>0$ on $(0,\pi)$ gives $\operatorname{sign}U_c(\cos\varphi)=\operatorname{sign}\sin((c+1)\varphi)$, the integral is $\int_0^\pi\operatorname{sign}(\sin((c+1)\varphi))\,p(\cos\varphi)\sin\varphi\,d\varphi$, and $p(\cos\varphi)\sin\varphi=\sum_{k=1}^{c}b_k\sin k\varphi$. The square wave $\operatorname{sign}(\sin x)=\frac4\pi\sum_{l\ge0}\frac{\sin((2l+1)x)}{2l+1}$ at $x=(c+1)\varphi$ contains only the frequencies $(c+1)(2l+1)\ge c+1$, which are orthogonal on $(0,\pi)$ to $\sin k\varphi$ for $k\le c$.
\end{proof}

\begin{theorem}\label{thm:upper}
If $n\ge1$, $c\ge1$ and $n\sin^2\frac{\pi}{2(c+1)}<1$, then no $\gamma$ satisfies \eqref{eq:orth}. Consequently $\cz(n)\le\cs(n)$ for every $n\ge1$.
\end{theorem}

\begin{proof}
Suppose $\gamma$ satisfies \eqref{eq:orth}. Let $g(t)=\gamma(i)$ for $t\in[i-\frac12,i+\frac12)$, $0\le i\le n-1$. For every polynomial $R$ of degree $<c$, Lemma~\ref{lem:cellavg} gives $\int_{-1/2}^{n-1/2}g(t)R(t)\,dt=\sum_i\gamma(i)\int_{i-1/2}^{i+1/2}R=0$. Substitute $y=1-(2t+1)/n$ and put $G(y)=g(t)$. Then $|G|\le1$, $G=1$ on $(a,1]$ with $a=1-2/n$ (the cell $i=0$), and $\int_{-1}^1G\,p\,dy=0$ for every polynomial $p$ of degree $<c$, the substitution being affine. The hypothesis says $a<1-2\sin^2\frac{\pi}{2(c+1)}=\xi_1$.

Let $R(y)=U_c(y)/(y-\xi_1)$, a polynomial of degree $c-1$ that is positive on $(\xi_2,1]$ (with $\xi_2=-1$ if $c=1$). Then $\operatorname{sign}(U_c)R=R$ on $(\xi_1,1]$ and $=-|R|$ on $[-1,\xi_1)$, so Lemma~\ref{lem:usign} gives $\int_{\xi_1}^1R=\int_{-1}^{\xi_1}|R|$. Hence
\begin{align*}
0=\int_{-1}^1GR&\ge\int_a^1R-\int_{-1}^a|R| &&\text{($G=1$ on $(a,1]$, $|G|\le1$)}\\
&=\Bigl[\int_{\xi_1}^1R-\int_{-1}^{\xi_1}|R|\Bigr]+\int_a^{\xi_1}(R+|R|) &&\text{(split at $\xi_1>a$)}\\
&=2\int_a^{\xi_1}\max(R,0)>0 &&\text{(the bracket is $0$)},
\end{align*}
because $R>0$ on the nonempty interval $(\max(a,\xi_2),\xi_1)$. This contradiction proves the first claim. If $c>\cs(n)$ then $n\sin^2\frac{\pi}{2(c+1)}<1$, so $\cz(n)\le\cs(n)$.
\end{proof}

\begin{remark}\label{rem:dual}
The proof yields an explicit dual certificate: $f(i)=\frac n2\int_{1-2(i+1)/n}^{1-2i/n}R(y)\,dy$ is a polynomial in $i$ of degree $c-1$ (Lemma~\ref{lem:cellavg}) with $f(0)-\sum_{i=1}^{n-1}|f(i)|\ge n\int_a^{\xi_1}\max(R,0)>0$. Since $\frac{\pi}{2\arcsin(1/\sqrt n)}<\frac\pi2\sqrt n$, this gives $\kappa(N)\le\lfloor\frac\pi2\sqrt{N+1}\rfloor-1$ for every $N\ge1$. Such an $f$ excludes order $c$ directly: if $p=\sum_{i<n}a_ix^i$ with $a_0=1$, $|a_i|\le1$ vanished to order $c$ at $1$, then $\sum_ia_if(i)=0$ by \eqref{eq:orth}, since $\deg f<c$, so $f(0)=|\sum_{i\ge1}a_if(i)|\le\sum_{i\ge1}|f(i)|$, contradicting the inequality above.
\end{remark}

\section{The lower bound: an orthogonal sign function and a box criterion}\label{sec:criterion}

\begin{lemma}\label{lem:pinfamily}
Let $c\ge1$, $s\ge0$, $d=c+s+1$, and let $P(w)=1+a_1w+\dots+a_sw^s$ have real coefficients and no zero in $|w|\le1$. Put $\Phi(\varphi)=d\varphi/2+\arg P(e^{-i\varphi})$ on $[0,\pi]$ (continuous branch, $\arg P(1)=0$). Then $\Phi'\ge(c+1)/2$, $\Phi(0)=0$ and $\Phi(\pi)=d\pi/2$, so there are unique $0<\varphi_1<\dots<\varphi_{c+s}<\pi$ with $\Phi(\varphi_l)=l\pi/2$. The function $S$ on $[-1,1]$ that equals $+1$ on $(\cos\varphi_1,1]$ and changes sign at each $\cos\varphi_l$ satisfies $\int_{-1}^1S\,p=0$ for every polynomial $p$ of degree $<c$.
\end{lemma}

For $s=0$ ($P=1$, $d=c+1$) the breakpoints are $\varphi_l=l\pi/(c+1)$ and $S=\operatorname{sign}U_c$, so the lemma reduces to Lemma~\ref{lem:usign}. The proof in general: the derivative of $S$ is a sum of point masses at the sign changes, so testing against $T_k'$ turns orthogonality into the equality of the power sums of orders $1,\dots,c$ of two sets $A$, $B$ of $d$ points on the unit circle; these are the zeros of $F+P$ and $F-P$ with $F(z)=z^dP(1/z)$, whose difference $2P$ has degree $s$, which forces the equality.

\begin{proof}
Write $P(w)=\prod_j(1-w/z_j)$ with $|z_j|>1$. For $|w|=1$, $\operatorname{Re}\frac{w}{w-z}=\operatorname{Re}\frac{1}{1-z/w}<\frac12$ when $|z|>1$, so $\Phi'(\varphi)=\frac d2-\operatorname{Re}\frac{wP'(w)}{P(w)}\big|_{w=e^{-i\varphi}}\ge\frac{d-s}2=\frac{c+1}{2}$, strictly if $s\ge1$ (for $s=0$, $P=1$ and $\Phi'=\frac{c+1}2$). Since $P$ has real coefficients and no zero in the closed disc, $\arg P(e^{-i\varphi})$ is odd in $\varphi$ and $2\pi$-periodic, so it vanishes at $\varphi=\pi$ and $\Phi(\pi)=d\pi/2$.

Let $y_l=\cos\varphi_l$, $m=c+s$, $y_0=1$, $y_{m+1}=-1$; then $S=(-1)^l$ on $(y_{l+1},y_l)$. For a polynomial $Q$, $\int_{-1}^1SQ'=Q(1)-2\sum_{l=1}^m(-1)^{l-1}Q(y_l)-(-1)^mQ(-1)$. Take $Q=T_k$, $T_k(\cos\varphi)=\cos k\varphi$; the derivatives $T_1',\dots,T_c'$ span the polynomials of degree $<c$. Let $A$ be the set of the $e^{\pm i\varphi_l}$ with $l$ odd, together with $-1$ if $m$ is even, and $B$ the set of the $e^{\pm i\varphi_l}$ with $l$ even, together with $1$, and $-1$ if $m$ is odd; $|A|=|B|=d$. Then $\int SQ'$ with $Q=T_k$ equals $\sum_{\beta\in B}\beta^k-\sum_{\alpha\in A}\alpha^k$, so the claim is that $A$ and $B$ have the same power sums of orders $1,\dots,c$, equivalently (Newton's identities) the same elementary symmetric functions $e_1,\dots,e_c$, equivalently that $\prod_{\alpha\in A}(z-\alpha)$ and $\prod_{\beta\in B}(z-\beta)$ differ only in the coefficients of $z^0,\dots,z^{s}$ (the coefficient of $z^{d-i}$ is $(-1)^ie_i$, and $d-c=s+1$, so $e_1,\dots,e_c$ are the coefficients of $z^{d-1},\dots,z^{s+1}$).

Let $F(z)=z^dP(1/z)$ and $p_\pm=F\pm P$, monic of degree $d$, with $p_+-p_-=2P$ of degree at most $s$. On $|z|=1$, $z=e^{i\varphi}$, real coefficients give $z^{-d/2}F(z)=e^{id\varphi/2}P(e^{-i\varphi})=|P|e^{i\Phi(\varphi)}$ and $z^{-d/2}P(z)=|P|e^{-i\Phi(\varphi)}$, so $z^{-d/2}p_+=2|P|\cos\Phi$ and $z^{-d/2}p_-=2i|P|\sin\Phi$. As $\Phi$ is odd and strictly increasing on $[-\pi,\pi]$ from $-d\pi/2$ to $d\pi/2$, the zeros of $p_+$ on the circle are the $e^{\pm i\varphi_l}$ with $l$ odd and, if $d$ is odd, $-1$; those of $p_-$ are $1$, the $e^{\pm i\varphi_l}$ with $l$ even and, if $d$ is even, $-1$. These are $d$ zeros each, hence all of them: $p_+=\prod_A(z-\alpha)$ and $p_-=\prod_B(z-\beta)$, which differ by $2P$.
\end{proof}

We use the case $s=2$ in the cell variable $t=n\sin^2(\varphi/2)\in[0,n]$, so that $\cos\varphi=1-2t/n$.

\begin{definition}[the pinned member]\label{def:member}
Let $c\ge1$, $n\ge4$, $r>1$, $\eta\in(0,\pi)$, $P(w)=(1-\rho w)(1-\bar\rho w)$ with $\rho=e^{i\eta}/r$, so $\Phi(\varphi)=\frac{c+3}2\varphi+A(\varphi-\eta)+A(\varphi+\eta)$ with $A(\psi)=\arctan\frac{\sin\psi}{r-\cos\psi}$, the branch continuous in $\psi$ with $A(0)=0$. The breakpoints $t_l=n\sin^2(\varphi_l/2)$, $l=1,\dots,c+2$, are \emph{pinned} if $t_1=1$ and $t_2=3$; the nodes are $y_k=t_{k+2}$, $k=1,\dots,c$, and $S(t)$ is $+1$ on $[0,1)$ and changes sign at $1,3,y_1,\dots,y_c$. By Lemma~\ref{lem:pinfamily}, $\int_0^nS(t)q(t)\,dt=0$ for every polynomial $q$ of degree $<c$.
\end{definition}

The choice $s=2$ gives the two free parameters $r$ and $\eta$. They are spent on the two pin equations $t_1=1$, $t_2=3$, which put the first two sign changes at integers, so that the cells $[0,1]$, $[1,2]$, $[2,3]$ have averages exactly $\pm1$; the remaining $c$ sign changes are the nodes $y_1,\dots,y_c$, and for $c\ge1998$ the first of them lies in the cell $[3,4]$ (Lemma~\ref{A:lem:cell}); $y_1$ is then called the sliver node.

The two pins are integers, so the cell averages of $S$ are $\pm1$ except on the cells that contain a node. The box criterion below moves the nodes so that the cell averages satisfy \eqref{eq:orth} exactly. It holds for arbitrary nodes; the member is used only to choose them. Fix $n$, $c$, reals $3<y_1<\dots<y_c<n$, and let $R_j$ be the Lagrange basis of the polynomials of degree $<c$ on $y_1,\dots,y_c$. Put $\Rbar_j(a)=\int_a^{a+1}R_j$ for integers $a$ and $\Rt_j(t)=\Rbar_j(\lfloor t\rfloor)$. For $x$ with $3\le x_1<\dots<x_c\le n$ let $S_x$ be $+1$ on $[0,1)$ with sign changes at $1,3,x_1,\dots,x_c$, $\sigma_k=(-1)^{k+1}$ its value just left of $x_k$, and
\[
F_j(x)=\int_0^nS_x(t)\Rt_j(t)\,dt=\sum_{a=0}^{n-1}\Rbar_j(a)\int_a^{a+1}S_x .
\]

The unknowns of the criterion are the sign changes $x_1<\dots<x_c$, and $F(x)=0$ is exactly \eqref{eq:orth} for the cell averages $\gamma(a)=\int_a^{a+1}S_x$ (proof below). We look for a zero near an approximate one $\xh$, by Brouwer's theorem for a Newton-type map on the box of half-widths $b_k$ around $\xh$. Since $R_j(y_k)=\delta_{jk}$ (Kronecker's delta), the cell averages $\Rt_j$ near $x_k$ are close to $\delta_{jk}$ for most $j,k$; the entries $m_{jk}$ below measure the difference. For the first $K$ nodes the difference is not small; these rows are treated by the inverse $M$ of the $K\times K$ block.

\begin{theorem}[box criterion]\label{thm:box}
Let $\xh$ satisfy $3\le\xh_1<\dots<\xh_c\le n$ and let $b\in(0,\infty)^c$. Suppose the windows $W_k=[\xh_k-b_k,\xh_k+b_k]$ are pairwise disjoint, $\xh_1-b_1\ge3$ and $\xh_c+b_c\le n$. Let $\rh=F(\xh)$ and $m_{jk}=\max\{|\Rbar_j(a)-\delta_{jk}|:\ a\in\Z,\ [a,a+1]\cap W_k\ne\emptyset\}$. Let $0\le K\le c$, suppose that each $W_k$ with $k\le K$ lies in one cell $[f_k,f_k+1]$, $f_k\in\Z$, and that $E=(\Rbar_j(f_k)-\delta_{jk})_{j,k\le K}$ has $I+E$ invertible, and put $M=(I+E)^{-1}$. If
\begin{align*}
\textstyle\sum_{j\le K}|M_{ij}|\Bigl(\frac{|\rh_j|}2+\sum_{k>K}m_{jk}b_k\Bigr)&\le b_i\qquad(i\le K),\\
\textstyle\frac{|\rh_i|}2+\sum_{k}m_{ik}b_k&\le b_i\qquad(i>K),
\end{align*}
then $\cz(n)\ge c$.
\end{theorem}

\begin{proof}
For $x\in\prod_kW_k$ the ordering is kept, so $\sigma_k$ is the same for $x$ and $\xh$, and $S_x-S_{\xh}=2\sigma_k$ times the signed indicator of the interval from $\xh_k$ to $x_k$, summed over $k$. Hence, exactly,
\[
F_j(x)=\rh_j+\sum_k2\sigma_k\int_{\xh_k}^{x_k}\Rt_j .
\]
For $k\le K$ the window lies in one cell, so $\int_{\xh_k}^{x_k}\Rt_j=\Rbar_j(f_k)(x_k-\xh_k)$, which is $(I+E)_{jk}(x_k-\xh_k)$ for $j\le K$. Let $\Sigma=\operatorname{diag}(\sigma_1,\dots,\sigma_K)$ and define $T$ on $\prod_kW_k$ by $T_{\le K}(x)=x_{\le K}-\frac12\Sigma MF_{\le K}(x)$ and $T_i(x)=x_i-\frac12\sigma_iF_i(x)$ for $i>K$. The exact formula above reads
\begin{gather*}
F_{\le K}(x)=\rh_{\le K}+2(I+E)\Sigma(x-\xh)_{\le K}+2\Bigl(\sum_{k>K}\sigma_k\int_{\xh_k}^{x_k}\Rt_j\Bigr)_{j\le K},\\
F_i(x)=\rh_i+2\sigma_i(x_i-\xh_i)+2\sum_k\sigma_k\int_{\xh_k}^{x_k}(\Rt_i-\delta_{ik})\quad(i>K),
\end{gather*}
the second by writing $\Rt_i=(\Rt_i-\delta_{ik})+\delta_{ik}$. Inserting these into $T$ and using $M(I+E)=I$, $\Sigma^2=I$, $\sigma_i^2=1$, the terms $x_{\le K}-\xh_{\le K}$ and $x_i-\xh_i$ cancel, and
\begin{gather*}
T_{\le K}(x)-\xh_{\le K}=-\tfrac12\Sigma M\rh_{\le K}-\Sigma M\Bigl(\sum_{k>K}\sigma_k\int_{\xh_k}^{x_k}\Rt_j\Bigr)_{j\le K},\\
T_i(x)-\xh_i=-\tfrac12\sigma_i\rh_i-\sum_k\sigma_i\sigma_k\int_{\xh_k}^{x_k}(\Rt_i-\delta_{ik}).
\end{gather*}
On the interval from $\xh_k$ to $x_k$, $|\Rt_j-\delta_{jk}|\le m_{jk}$, so the hypotheses give $|T_i(x)-\xh_i|\le b_i$ for every $i$. By Brouwer's theorem $T$ has a fixed point $x$, and then $F(x)=0$. Let $\gamma(a)=\int_a^{a+1}S_x\in[-1,1]$; $\gamma(0)=1$ because $S_x=1$ on $[0,1)$. Now $0=F_j(x)=\sum_a\gamma(a)\Rbar_j(a)$ for every $j$, and the functions $a\mapsto\Rbar_j(a)$ span the polynomials of degree $<c$ by Lemma~\ref{lem:cellavg}. So $\gamma$ satisfies \eqref{eq:orth}.
\end{proof}

With $K=0$ the first family of conditions is empty. We use $K=4$ except at six values of $c$ (Section~\ref{sec:finite}). The first four nodes lie close to the left edges of their cells, so the entries of $E$ are not small (for $c\ge1998$ the bound on the largest entry of $|(I+E)^{-1}|$ is $2.01248$, Computation~\ref{B:comp:ninv}), and the block treats these four rows exactly.

\section{Threshold sizes up to \texorpdfstring{$c=1997$}{c = 1997}}\label{sec:finite}

\begin{proposition}\label{prop:finite}
$\cs(n)-1\le\cz(n)$ for every $2\le n\le n_{1999}-1=1\,621\,139$.
\end{proposition}

The proof combines three computations. Each is reproducible with the repository named in the introduction; Appendix~\ref{E:sec} lists the programs.

\begin{enumerate}[(i)]
\item \emph{Exact table, $2\le n\le200$.} For each such $n$ the program \repo{exact-table} decides \eqref{eq:orth} for $c=\cs(n)+1,\cs(n),\cs(n)-1,\dots$ until it finds a feasible $c$. A feasible verdict carries a rational $\gamma$ (a vertex of the linear program re-solved in exact rational arithmetic, with the bounds and all $c$ equations checked exactly); an infeasible verdict carries a rational polynomial $f$ of degree $<c$ with $f(0)>\sum_{i\ge1}|f(i)|$, checked exactly. It gives $\cz(n)\ge\cs(n)-1$ at every $n\le200$, with the values listed in the Scope paragraph.
\item \emph{Box certificates, $19\le c\le1997$.} For each such $c$, at $n=n_{c+1}$, the program \repo{certify-box} establishes the hypotheses of Theorem~\ref{thm:box} in ball arithmetic (interval arithmetic with a midpoint and a radius; python-flint, 128-bit precision, outward rounding), with $K=4$, except $K=0$ for $c\in\{23,\dots,27,32\}$. It computes the pinned member of Definition~\ref{def:member} (the two pin equations are solved by a Krawczyk test on $(r-1,\eta)$), encloses its nodes, and rounds them to the grid $2^{-50}$; these dyadic numbers are the nodes $y_k$ of the theorem. It then encloses every needed integral of the Lagrange basis by Gauss--Legendre quadrature, bounding the remainder by the classical error term with Cauchy's estimate for the derivative on discs around the interval, and from these the cell integrals $\Rbar_j(a)$ and the residual $\rh=F(\xh)$. The center $\xh$ is $y$ with the first four nodes moved inside their cells so that rows $1$ to $4$ of $F$ vanish (within a cell $F$ is affine in each node), up to rounding to the same grid; the residual is then enclosed at the rounded center. The radii $b$ are found by solving in floating point the linear system that makes the inequalities of Theorem~\ref{thm:box} equalities (its matrix $M'\ge0$ collects the coefficients $|M_{ij}|m_{jk}$ and $m_{ik}$ of $b$), with a small slack, and rounded up to the grid $2^{-40}$; they are only candidates. The final inequalities, the disjointness of the windows, the two end conditions and, for $k\le K$, the inclusion of $W_k$ in the cell $[a_k,a_k+1]$ of $y_k$ (so $f_k=a_k$) are checked in exact integer arithmetic on outward-rounded values; $I+E$ is inverted as a ball matrix, which fails unless its invertibility is proved, and $|M|$ is bounded by the upper ends of the moduli of the entries of the ball inverse. Over all $1979$ values of $c$, every $|\rh_j|\le0.309$, every $b_k\le0.236$, consecutive windows are separated by gaps of at least $0.968$, $\xh_1-b_1-3\ge0.0075$ and $n-\xh_c-b_c\ge1.0009$.
\item \emph{Assembly.} By Lemma~\ref{lem:mono} and \eqref{eq:threshold}, (ii) gives $\cz(n)\ge\cs(n)-1$ for $n_{20}=180\le n<n_{1999}$, and (i) covers $2\le n\le200$.
\end{enumerate}

The certificate files in the repository record, for each $c$, the size $n$, the member's parameters $r-1$ and $\eta$ to $20$ digits, the verdict, the block size $K$ and the margins; the nodes, the center and the radii are recomputed deterministically by \repo{certify-box}. For $100\le c\le1997$ they were produced by a first program and certified again by \repo{certify-box}, a second implementation written from the statement of Theorem~\ref{thm:box} alone. Both certify at every such $c$; for $998\le c\le1997$ their first window radii $b_1$ differ by a relative $3.5\cdot10^{-4}$ at most. For $19\le c\le99$ the certificates come from \repo{certify-box} alone.

\section{The range \texorpdfstring{$c\ge1998$}{c >= 1998}}\label{sec:uniform}

\begin{proposition}\label{prop:uniform}
$\cz(n_{c+1})\ge c$ for every integer $c\ge1998$.
\end{proposition}

Throughout this section $c\ge1998$, $n=n_{c+1}$ and $u=1/(c+2)\in(0,1/2000]$; write $n=1/\sin^2(\pi u/2)+\tau$ with $\tau\in[0,1)$ (as $n_{c+1}$ is the ceiling of $1/\sin^2(\pi u/2)$). The strategy: the nodes of the pinned member are explicit enough, uniformly in $c$, that every quantity in Theorem~\ref{thm:box} is bounded by a function of $j$, $k$ and $c$ alone, and radii $c\,b_k=X\min(p_k,L)^{5/4}$ with a fixed shape in the middle zone and one free scale for each of the first and last twenty columns (so $b_k$ is of order $1/c$ at a fixed distance $p_k$ from a wall, and of order $c^{-3/8}$ on the middle plateau $p_k\ge L$) then satisfy its inequalities. The threshold $1998$ is the range for which these uniform bounds are proved (every constant holds for $u=1/(c+2)\le1/2000$); the smaller $c$ are covered by the certificates of Section~\ref{sec:finite}. The statements in the appendices are proved for every integer $c\ge1998$, with $u=1/(c+2)$, $n=n_{c+1}$ and $\tau=n-1/\sin^2(\pi u/2)\in[0,1)$ (``for every $u\in(0,1/2000]$ and every $\tau\in[0,1]$'' in a statement there means every such pair), which is all that is used. The computations are carried out over the whole real box $u\in(0,1/2000]$, $\tau\in[0,1]$, on analytic expressions defined there, so their enclosures hold at these pairs in particular. We apply Theorem~\ref{thm:box} with $K=4$ to the nodes of the pinned member (Definition~\ref{def:member}). The hypotheses of the theorem are a residual vector $\rh$, a matrix of window entries $m_{jk}$, and radii $b_k$; Appendices~A--C bound the first two by explicit functions of $j$, $k$ and $c$, and Appendix~D chooses the radii. In one sentence each: Appendix~A locates the nodes; Appendix~B bounds the window entries $m_{jk}$; Appendix~C bounds the residuals $\rh_j$ and constructs the center $\xh$; Appendix~D chooses the radii $b_k$ and checks the inequalities of Theorem~\ref{thm:box}. The layer rows and columns are the indices $j\le20$ and $j\ge c-19$, the middle ones $21\le j\le c-20$; the walls are the pin $3$ and the end $n$, between which the windows must stay ($\xh_1-b_1\ge3$, $\xh_c+b_c\le n$); a dipole is the integral of $R_j$ against $\widetilde S-S$ over a cell holding a node, where $\widetilde S$ is the cell average of $S$ (it vanishes if $S$ is constant on the cell); the sliver is the cell $[3,4]$ of $y_1$. The paragraphs below give the main constants. Three symbols change meaning in the appendices: $N=c+1$ there (the degree of the introduction is $n-1$), $s=c+2$ in Appendix~\ref{A:sec} (not the degree of $P$ in Lemma~\ref{lem:pinfamily}), and $T_k$ is the tent function of the cell $I_k$ (not a Chebyshev polynomial).

\emph{The member and its nodes (Appendix~\ref{A:sec}).} In an explicit box around their value at $u=0$, the two pin equations have exactly one solution, with $r-1$ of order $u^2$ and $\eta$ of order $u$, enclosed in an explicit box for every $u\le1/2000$ (Lemma~\ref{A:lem:box}). The node $y_k$ lies in $[k^2,k^2+1]$ and its mirror $n-y_{c+1-k}$ in $[k^2,k^2+1]$ for $2\le k\le20$, with $3<y_1<4$, so the first and last twenty nodes sit in distinct cells near the ends (Lemma~\ref{A:lem:cell}); the middle nodes sit within an explicit distance of $n\sin^2(k\pi/(2(c+1)))$ (Lemma~\ref{A:lem:nodepos}). The Lagrange basis has a closed form in terms of the member's phase (Lemma~\ref{A:lem:cf}).

\emph{The window entries (Appendix~\ref{B:sec}).} The residual is a sum of ``dipoles'' $D_{jk}$, the integrals of $R_j$ against $\widetilde S-S$ over the cells holding the nodes $y_k$ (Lemma~\ref{B:lem:dipole}); the cell identity (Lemma~\ref{B:lem:cellid}) writes each through cell integrals of $R_j$, and the size of $D_{jk}$ (Corollary~\ref{B:cor:middip}) is governed by $\theta_k(1-\theta_k)$ and by $1/(t_k|t_k-t_j|)$ in the nominal positions $t_k$. The entries are bounded in three regimes: near the two ends by enclosures of the $20\times20$ corner sections, certified for every $u\le5\cdot10^{-4}$ (Computation~\ref{B:comp:sections}), together with the block matrix $|N(c)^{-1}|$ (Computation~\ref{B:comp:ninv}); in the far columns of the layer rows by an explicit cell envelope (Proposition~\ref{B:prop:env}) and a window factor $\Lambda_f=1.0287\cdot1.3$ (Lemma~\ref{B:lem:lambdaf}); and in the middle rows by the dipole, sliver and diagonal lemmas, which give a Schur row sum at most $0.33$ for columns $1$--$4$ (Lemma~\ref{B:lem:schur}) and zone-weighted row sums at most $0.1757$ (Lemma~\ref{B:lem:lambdau}).

\emph{The residual (Appendix~\ref{C:sec}).} For the middle rows $21\le j\le c-20$, $|\rh_j|$ is bounded by an explicit function $R(j,c+1)$ (Theorem~\ref{C:thm:renvmid}); in the units used by the closure this is $q_{\mathrm{mid}}\le3.026638$ for every $c\ge1998$, by an interval enumeration in floating point for $c<30000$ (which assumes that the library logarithm and sine are correct to eight units in the last place; every value near the maximum was also enclosed in ball arithmetic) and a closed-form majorant beyond (Computation~\ref{C:comp:qmid}, Proposition~\ref{C:prop:qmidlarge}). Rows $1$--$4$ need signs: their residuals at the nodes are enclosed with signs, and moving the first four nodes inside their cells by $\delta$ with $c|\delta_k|\le7.52$ makes these rows vanish at the center $\xh=y+\delta$ (Theorem~\ref{C:thm:cent}). The other layer rows are bounded by tables (Theorems~\ref{C:thm:renvl} and~\ref{C:thm:renvr}).

\emph{The radii (Appendix~\ref{D:sec}).} With $L=\lceil\sqrt c/2\rceil\ge23$ and $p_k=\min(k,c+1-k)$, the radii are $c\,b_k=X\min(p_k,L)^{5/4}$ in the middle zone and one free scale for each of the first and last twenty columns (Definition~\ref{D:def:design}). The weight $p_k^{5/4}$ lets the radii grow towards the middle, where the window entries are small, while the wall condition $\xh_1-b_1\ge3$ involves only $b_1$. The row inequalities of Theorem~\ref{thm:box} become a monotone system in these $41$ scales whose coefficients do not increase with $c$ (Lemmas~\ref{D:lem:rowwise} and~\ref{D:lem:cdep}). A vector $\bar x$ with $\mathcal F(\bar x)\le\bar x$ is verified in exact rational arithmetic (Computation~\ref{D:comp:lfp}): $X\le4.379$, and $c\,b_1\le2.004$ against the room $c(\xh_1-3)\ge7.007$. The remaining hypotheses (disjoint windows, the right end, the first four windows inside their cells) follow from these numbers (Lemma~\ref{D:lem:hyp}), and Proposition~\ref{prop:uniform} is proved at the end of Appendix~\ref{D:sec}.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The upper bound is Theorem~\ref{thm:upper}. For the lower bound, Proposition~\ref{prop:finite} covers $2\le n\le1\,621\,139$, and Proposition~\ref{prop:uniform} with \eqref{eq:threshold} covers $n\ge n_{1999}=1\,621\,140$.
\end{proof}

\section*{AI use statement}

\begin{center}
\begin{tabular}{ll}
Asking the research question & Yes\\
Coming up with the approach & Yes\\
Proof development & Yes\\
Writing and exposition & Yes\\
Checking for bugs & Yes\\
Other supporting tasks (literature search, computation) & Yes
\end{tabular}
\end{center}

AI systems are not authors. The author directed the project and is responsible for this note. The results, proofs, programs and text were produced by Anthropic's Claude models through Claude Code. Claude Opus 5.5 and Claude Sonnet 5.5 found the cell reformulation, the pinned sign function, the box criterion and the argument for $c\ge1998$, and wrote the programs; Claude Opus 5.5 drafted this text. Separate runs of Claude Opus 5.5 and Sonnet 5.5 re-derived the proofs from their statements and re-ran the computations with programs written from the statements alone; their repairs are built in. An OpenAI model (Codex) checked a pre-publication draft; the confirmed items were repaired. These checks are not peer review.

\appendix
\section{The pinned member and the positions of its nodes}\label{A:sec}

\paragraph{Overview.} This appendix locates the nodes of the pinned member for every $c\ge1998$. The unknowns $r$, $\eta$ and the breakpoints tend to their limits at rates $u^2$ and $u$; after these rates are scaled out (\eqref{A:eq:scaled}, Lemma~\ref{A:lem:system}) the new unknowns lie in one bounded box for every $u\le1/2000$, so that one computation serves every $c$. The member exists and its scaled unknowns lie in the box of Lemma~\ref{A:lem:box}. Lemma~\ref{A:lem:cf} gives a closed form of the Lagrange basis, Lemmas~\ref{A:lem:cell} and~\ref{A:lem:nodepos} show that the nodes lie in distinct cells and locate them, the last two subsections bound the node shifts, the dipole weights $2\theta_k(1-\theta_k)$ and the fractional parts $\theta_k$, and Computations~\ref{A:comp:kballs} and~\ref{A:comp:ctheta} list the computed inputs of the layer rows.

Throughout this appendix $c\ge1998$ is an integer, $N=c+1$, $s=c+2$, $u=1/s$, $q=\pi u/2$, $\sigma=\sin q$, and $n=n_{c+1}=1/\sigma^2+\tau$ with $\tau\in[0,1)$. Every statement is proved for every integer $c\ge1998$, at $u=1/(c+2)$ and $n=n_{c+1}$ (Section~\ref{sec:uniform}); the computations run over the whole real box $u\in(0,1/2000]$, $\tau\in[0,1]$. We write $\sinc x=\sin x/x$ ($\sinc0=1$), $V(w)=\arcsin(\sqrt w)/\sqrt w=\sum_{k\ge0}\binom{2k}{k}\frac{w^k}{4^k(2k+1)}$ and $U(z)=\arctan(z)/z$ ($U(0)=1$). The member is that of Definition~\ref{def:member}, with angle $\varphi\in[0,\pi]$, $t=n\sin^2(\varphi/2)$, $r=1+\varepsilon$ and phase
\[
\Phi(\varphi)=\tfrac{c+3}{2}\varphi+A(\varphi-\eta)+A(\varphi+\eta),\qquad A(\psi)=\arctan\frac{\sin\psi}{r-\cos\psi}.
\]
Since $r>1$, the denominator $r-\cos\psi$ is positive, so the principal value of the arctangent gives the continuous branch of Definition~\ref{def:member}; $A$ is odd and $2\pi$-periodic, and $A(\pi+x)=-A(\pi-x)$. We write $\varphi_1<\varphi_2<\dots<\varphi_{c+2}$ for the breakpoints, $\Phi(\varphi_l)=l\pi/2$, so that the pins are $n\sin^2(\varphi_1/2)=1$, $n\sin^2(\varphi_2/2)=3$ and the nodes are $y_k=n\sin^2(\varphi_{k+2}/2)$, $k=1,\dots,c$. The mirror variable is $v=n-t$ and the mirror nodes are $v_m=n-y_{c+1-m}$.

\subsection{The scaled pin and node system}

\paragraph{The phase near its breakpoints.}
For $\psi\in(0,\pi)$ put $h(\psi)=\frac{r-\cos\psi}{\sin\psi}=\frac{\varepsilon}{\sin\psi}+\tan\frac\psi2>0$. Then
\begin{equation}\label{A:eq:Aform}
A(\psi)=\frac\pi2-\arctan h(\psi)\quad(0<\psi<\pi),\qquad A(\psi)=\arctan\frac{\sin\psi}{\varepsilon+2\sin^2(\psi/2)}\quad(\psi\in\R),
\end{equation}
the first because $\arctan x+\arctan(1/x)=\pi/2$ for $x>0$, the second because $r-\cos\psi=\varepsilon+2\sin^2(\psi/2)$. For $\psi\in(\pi,2\pi)$ the first form does not apply; there $A(\psi)=-A(2\pi-\psi)=-\frac\pi2+\arctan h(2\pi-\psi)$. Moreover
\begin{equation}\label{A:eq:Aprime}
A'(\psi)=\frac{r\cos\psi-1}{r^2-2r\cos\psi+1}\ \ge\ -\frac1{r+1},
\end{equation}
because the right-hand side is increasing in $\cos\psi$ (its derivative in $x=\cos\psi$ is $r(r^2-1)/(r^2-2rx+1)^2>0$) and equals $-1/(r+1)$ at $\cos\psi=-1$. Hence $\Phi'\ge\frac{c+3}2-\frac2{r+1}>\frac{c+1}2>0$ on $\R$, so $\Phi$ is strictly increasing and each breakpoint $\varphi_l$ is the unique solution of $\Phi(\varphi)=l\pi/2$.

\paragraph{Scaled variables.}
Put $\lambda=(1+\tau\sigma^2)^{-1/2}$. The pin angles are $\varphi_1=2\arcsin(1/\sqrt n)=2\arcsin(\sigma\lambda)$ and $\varphi_2=2\arcsin(\sqrt{3/n})=2\arcsin(\sqrt3\,\sigma\lambda)$; since $\pi/s=2q=2\sigma V(\sigma^2)$, their scaled values are
\[
a:=\frac{s\varphi_1}{\pi}=\frac{\lambda V(\sigma^2\lambda^2)}{V(\sigma^2)},\qquad b:=\frac{s\varphi_2}{\pi}=\frac{\sqrt3\,\lambda V(3\sigma^2\lambda^2)}{V(\sigma^2)} .
\]
At $\tau=0$, $a=1$. In general $a-1=-\tau\sigma^2M/V(\sigma^2)$, where $M$ is the mean over $\tau'\in[0,\tau]$ of $\frac{\lambda'^3}{2}\bigl(V+2zV'\bigr)(z')$ with $\lambda'=(1+\tau'\sigma^2)^{-1/2}$ and $z'=\sigma^2\lambda'^2$ (the fundamental theorem of calculus applied to $\tau'\mapsto\lambda'V(\sigma^2\lambda'^2)$), so $(a-1)/u$ is an analytic function of $(u,\tau)$. The unknowns are scaled by
\begin{equation}\label{A:eq:scaled}
\varepsilon=Xu^2,\quad \eta=\varphi_2+Yu^2,\quad \varphi_3=\eta+Zu^2,\quad \varphi_{k+2}=\pi u\,\vartheta_k,\ \ \vartheta_k=k+\xi_ku\ \ (k\ge2),
\end{equation}
and we write $e=s\eta/\pi=b+Yu/\pi$ and $\vartheta_1=s\varphi_3/\pi=b+(Y+Z)u/\pi$. With
\[
H(p)=\frac{X}{\pi p\,\sinc(\pi pu)}+\frac{\pi p}{2}\,\frac{\sinc(\pi pu/2)}{\cos(\pi pu/2)},\qquad K(W)=\frac{W\sinc(Wu^2)}{X+\frac{W^2u^2}{2}\sinc^2(Wu^2/2)},
\]
one has $s\,h(\pi pu)=H(p)$ for $0<\pi pu<\pi$ (since $su=1$ and $\tan x=x\sinc x/\cos x$), hence $s\arctan h(\pi pu)=H(p)\,U(uH(p))$; and $A(Wu^2)=\arctan K(W)$ for every real $W$, by the second form in \eqref{A:eq:Aform}.

\begin{lemma}[the scaled system]\label{A:lem:system}
Let $u\in(0,1/2000]$, $\tau\in[0,1]$, $X>0$ and $Y,Z,\xi_k$ real, and define $\varepsilon,\eta,\varphi_3,\varphi_{k+2}$ by \eqref{A:eq:scaled}. Assume $0<a<e$, $e+\vartheta_1>0$ and $e+\max(a,b,\vartheta_1)<s$, and, for the index $k\ge2$ considered, $e<\vartheta_k$ and $\vartheta_k+e<s$. Then:
\begin{enumerate}[(i)]
\item $\Phi(\varphi_1)=\pi/2$ if and only if
\[
G_1:=\frac\pi2\,\frac{a-1}{u}+\frac\pi2a+H(e-a)\,U\bigl(uH(e-a)\bigr)-H(e+a)\,U\bigl(uH(e+a)\bigr)=0 ;
\]
\item $\Phi(\varphi_2)=\pi$ if and only if
\[
G_2:=\frac\pi2b(1+u)-\arctan K(Y)-\frac\pi2-uH(b+e)\,U\bigl(uH(b+e)\bigr)=0 ;
\]
\item $\Phi(\varphi_3)=3\pi/2$ if and only if
\[
E_{\rm sl}:=\frac\pi2(1+u)\vartheta_1+\arctan K(Z)-\pi-uH(\vartheta_1+e)\,U\bigl(uH(\vartheta_1+e)\bigr)=0 ;
\]
\item $\Phi(\varphi_{k+2})=(k+2)\pi/2$ if and only if
\[
E_k:=\frac\pi2\bigl(\xi_k(1+u)+k\bigr)-H(\vartheta_k-e)\,U\bigl(uH(\vartheta_k-e)\bigr)-H(\vartheta_k+e)\,U\bigl(uH(\vartheta_k+e)\bigr)=0 .
\]
\end{enumerate}
Precisely, $G_1=s(\Phi(\varphi_1)-\pi/2)$, $G_2=\Phi(\varphi_2)-\pi$, $E_{\rm sl}=\Phi(\varphi_3)-3\pi/2$ and $E_k=s(\Phi(\varphi_{k+2})-(k+2)\pi/2)$. In particular the member of Definition~\ref{def:member} is pinned if and only if $G_1=G_2=0$; given $(X,Y)$, its sliver node $y_1=n\sin^2(\varphi_3/2)$ is given by the unique real $Z$ with $\Phi(\eta+Zu^2)=3\pi/2$, and its node $y_k$ ($k\ge2$) by the unique real $\xi_k$ with $\Phi(\pi u(k+\xi_ku))=(k+2)\pi/2$; where the assumptions hold, these are the zeros of $E_{\rm sl}$ and $E_k$. When $\varphi_{k+2}+\eta>\pi$ the term $-H(\vartheta_k+e)U(\cdot)$ of $E_k$ is replaced according to the second sentence after \eqref{A:eq:Aform}.

The derived quantities are, with $\nu=nu^2=\frac{4}{\pi^2\sinc^2q}+\tau u^2$ and $cu=1-2u$:
\begin{align*}
\varepsilon c^2&=X(1-2u)^2,\qquad \eta c=(\pi b+Yu)(1-2u),\\
c\,(y_1-3)&=(1-2u)\,\nu\Bigl(\pi b+\frac{(Y+Z)u}2\Bigr)\frac{Y+Z}2\,\sinc\Bigl(u\bigl(\pi b+\tfrac{(Y+Z)u}2\bigr)\Bigr)\sinc\Bigl(\frac{(Y+Z)u^2}2\Bigr),\\
y_k&=\frac{\nu\pi^2\vartheta_k^2}{4}\sinc^2\Bigl(\frac{\pi\vartheta_ku}2\Bigr)\qquad(k\ge2).
\end{align*}
\end{lemma}

\begin{proof}
(i) Since $0<a<e$, the arguments $\varphi_1-\eta=-\pi u(e-a)$ and $\varphi_1+\eta=\pi u(e+a)$ have absolute values in $(0,\pi)$. By \eqref{A:eq:Aform} and oddness, $A(\varphi_1-\eta)+A(\varphi_1+\eta)=\arctan h(\pi u(e-a))-\arctan h(\pi u(e+a))$, and $\frac{c+3}2\varphi_1=\frac{s+1}{2}\pi ua=\frac\pi2a(1+u)$. Thus $\Phi(\varphi_1)-\frac\pi2=\frac\pi2(a(1+u)-1)+\arctan h(\pi u(e-a))-\arctan h(\pi u(e+a))$; multiplying by $s=1/u$ and using $s\arctan h(\pi pu)=H(p)U(uH(p))$ gives $G_1$.
(ii) $\varphi_2-\eta=-Yu^2$, so $A(\varphi_2-\eta)=-\arctan K(Y)$; $\varphi_2+\eta=\pi u(b+e)\in(0,\pi)$, so $A(\varphi_2+\eta)=\frac\pi2-\arctan h(\pi u(b+e))=\frac\pi2-uH(b+e)U(uH(b+e))$; and $\frac{c+3}2\varphi_2=\frac\pi2b(1+u)$.
(iii) is the same computation with $\varphi_3-\eta=Zu^2$ and $\varphi_3+\eta=\pi u(\vartheta_1+e)$.
(iv) Both $\varphi_{k+2}\mp\eta=\pi u(\vartheta_k\mp e)$ lie in $(0,\pi)$, so $A(\varphi_{k+2}-\eta)+A(\varphi_{k+2}+\eta)=\pi-\arctan h(\pi u(\vartheta_k-e))-\arctan h(\pi u(\vartheta_k+e))$, while $\frac{c+3}2\varphi_{k+2}-\frac{k\pi}2=\frac\pi2(\vartheta_k(1+u)-k)=\frac{\pi u}2(\xi_k(1+u)+k)$. Hence $\Phi(\varphi_{k+2})-\frac{(k+2)\pi}2=u\,E_k$.
Uniqueness of the breakpoints is the monotonicity of $\Phi$ shown above.
For the derived quantities: $\varepsilon c^2=Xu^2c^2$ and $\eta c=(\pi bu+Yu^2)c$ with $cu=1-2u$. Next $y_1-3=n\bigl(\sin^2\frac{\varphi_3}2-\sin^2\frac{\varphi_2}2\bigr)=n\sin\frac{\varphi_3+\varphi_2}2\sin\frac{\varphi_3-\varphi_2}2$ with $\frac{\varphi_3+\varphi_2}2=u\bigl(\pi b+\frac{(Y+Z)u}2\bigr)$ and $\frac{\varphi_3-\varphi_2}2=\frac{(Y+Z)u^2}2$; writing $\sin x=x\sinc x$ and $n=\nu/u^2$ gives $y_1-3=u\cdot(\dots)$ and the stated formula after multiplication by $c=(1-2u)/u$. Finally $\nu=nu^2=u^2/\sigma^2+\tau u^2$, and $\sigma=q\sinc q$ with $u/q=2/\pi$ gives the formula for $\nu$; and $y_k=n\sin^2(\pi\vartheta_ku/2)$ gives the last formula.
\end{proof}

At $u=0$ the system reads $G_1=-\frac\pi2+\frac X\pi$, $G_2=\frac{\pi\sqrt3}2-\frac\pi2-\arctan\frac YX$, $E_{\rm sl}=\frac{\pi\sqrt3}2-\pi+\arctan\frac ZX$ and $E_k=\frac\pi2(\xi_k+k)-\frac X\pi\frac{2k}{k^2-3}-\pi k$, with the zero
\[
X_0=\frac{\pi^2}2,\quad Y_0=X_0\tan\frac{\pi(\sqrt3-1)}2,\quad Z_0=X_0\tan\Bigl(\pi\bigl(1-\tfrac{\sqrt3}2\bigr)\Bigr),\quad \xi_{0,k}=\frac{k(k^2-1)}{k^2-3}.
\]
Numerically $X_0=4.9348022005\ldots$, $Y_0=11.0239240982\ldots$, $Z_0=2.2090\ldots$. The Jacobian of $(G_1,G_2,E_{\rm sl},E_k)$ at this point is triangular with nonzero diagonal.

\subsection{Existence of the member and the box of its unknowns}

Write $V=(X,Y,Z,\xi_2,\dots,\xi_{20})$ for the scaled unknowns of the pins, of the sliver node and of the nodes $y_2,\dots,y_{20}$, $V_0=(X_0,Y_0,Z_0,\xi_{0,2},\dots,\xi_{0,20})$ for the zero at $u=0$, and $\mathcal G=(G_1,G_2,E_{\rm sl},E_2,\dots,E_{20})$. By Lemma~\ref{A:lem:system}, $\mathcal G(V_0;0,\tau)=0$ for every $\tau$, and $\mathcal G$ is analytic in $(V,u)$ near $(V_0,0)$ (the only quotient by $u$, in $G_1$, is the term $(a-1)/u$, which is analytic as shown there). We use the rescaled unknown $\mathbf v=(V-V_0)/u$.

\begin{computation}[the member box]\label{A:comp:tailbox}
Let $B\subset\R^{22}$ be the box of Table~\ref{A:tab:tailbox} (left column). In ball arithmetic with outward rounding (200 bits; forward-mode automatic differentiation in $(V,u)$; $\sinc$, $\cos$, $\arctan$ and powers from the ball library, and $V$, $V'$, $V''$, $U$, $U'(z)/z$ and $\sinc'(x)/x$ by their power series with explicit tail bounds), the program \repo{member-tail-box} evaluates the interval Krawczyk operator of $\tilde{\mathcal G}(\mathbf v)=\mathcal G(V_0+u\mathbf v;u,\tau)/u$ over all $u\in[0,1/2000]$ and $\tau\in[0,1]$ at once. It encloses $\tilde{\mathcal G}$ at the center $\mathbf v_c$ of a box $B'$ by the mean value theorem, $\tilde{\mathcal G}(\mathbf v_c)\in J(B')\mathbf v_c+\partial_u\mathcal G(B')$, where $J$ is the Jacobian in $V$ and both are taken over $V\in V_0+[0,1/2000]\,B'$, $u\in[0,1/2000]$, $\tau\in[0,1]$, and it verifies $\mathbf v_c-C\tilde{\mathcal G}(\mathbf v_c)+(I-CJ(B'))(B'-\mathbf v_c)\subset\operatorname{int}B'$ with $C$ the inverse of the midpoint of $J$ at $u=0$. The box $B'$ on which this holds is contained in $B$; $B$ is its outward rounding to three decimals. The later programs take $B'$ from \repo{member-tail-box}, whose recorded output lists its endpoints to five decimals.
\end{computation}

\begin{computation}[the pin box by the Poincar\'e--Miranda theorem]\label{A:comp:pm}
Put $H_a=2G_1/u$ and $H_b=2G_2/u$, functions of $(v_X,v_Y)=((X-X_0)/u,(Y-Y_0)/u)$, $u$ and $\tau$; they are analytic at $u=0$ because the coefficients of $u^0$ and $u^1$ of $2uG_1$ and of $u^0$ of $2G_2$ vanish (for the first, the coefficient of $u^1$ is $\pi+2X_0/\pi-2\pi=0$). The program \repo{member-pin-pm} encloses $H_a$ and $H_b$ as Taylor models of order one in $u$ on $13$ domains covering $u\in(0,10^{-3}]$ (domain $0$ is $[0,1/2000]$, expanded at $u=0$; domain $i=1,\dots,12$ is $[u_{i-1},u_i]$ with $u_i=(17/16)^i/2000$, so $u_{12}>1.03\cdot10^{-3}$) with a Lagrange remainder whose second derivatives are enclosed on the hull (ball arithmetic, outward rounding), splits $\tau\in[0,1]$ into $32$ intervals of length $1/32$ and, for each domain and each such interval, finds a rectangle $Q_i=[\alpha_i,\beta_i]\times[\gamma_i,\delta_i]$ with $H_a<0$ on $v_X=\alpha_i$, $H_a>0$ on $v_X=\beta_i$, $H_b>0$ on $v_Y=\gamma_i$ and $H_b<0$ on $v_Y=\delta_i$, for all $u$ in the domain, all $\tau$ in the interval and all values of the other coordinate in $Q_i$. Every $Q_i$ lies in
\[
B_{\mathrm{pin}}=[29.777,\,36.426]\times[-27.401,\,-12.394].
\]
In the same arithmetic, the determinant of the Jacobian of $(H_a,H_b)$ with respect to $(v_X,v_Y)$ is enclosed in $[-0.0431,\,-0.0427]$ for every $(v_X,v_Y)$ in $[29.85,36.43]\times[-27.41,-12.39]$, every $u\in(0,10^{-3}]$ and every $\tau\in[0,1]$. The program is a second implementation, independent of \repo{member-tail-box}.
\end{computation}

\begin{computation}[the Jacobian of the pin equations]\label{A:comp:pinuniq}
Put $B_{\mathrm{u}}=[29,37]\times[-30,-10]$. The program \repo{member-pin-unique} encloses the four partial derivatives $\partial G_i/\partial X$, $\partial G_i/\partial Y$ ($i=1,2$) of the functions $G_1,G_2$ of Lemma~\ref{A:lem:system} in ball arithmetic with outward rounding (200 bits; forward-mode automatic differentiation in $(X,Y)$), over all $X\in X_0+u[29,37]$, $Y\in Y_0+u[-30,-10]$, $\tau\in[0,1]$ and $u$ in each of the $50$ intervals $[i/10^5,(i+1)/10^5]$, $i=0,\dots,49$, which cover $[0,1/2000]$. The terms $H(p)U(uH(p))=u^{-1}\arctan(uH(p))$ enter through their gradients $\nabla H(p)/(1+u^2H(p)^2)$, and $a$, $b$ through $a=\lambda\sinc(q)\,\frac{\arcsin(\sigma\lambda)}{\sigma\lambda}$, $b=\sqrt3\lambda\sinc(q)\,\frac{\arcsin(\sqrt3\sigma\lambda)}{\sqrt3\sigma\lambda}$, with $\sinc'$ and $\arcsin(y)/y$ evaluated by their power series with explicit tail bounds; so no expression divides by $u$, and every piece, including the one containing $u=0$, is evaluated directly. On every piece it confirms $X>0$, $e-a>0$, $\pi u(e+a)<1$ and $\pi u(b+e)<1$, and
\begin{gather*}
\frac{\partial G_1}{\partial X}\in[0.31734,\,0.31832],\quad \frac{\partial G_1}{\partial Y}\in[-0.00044,\,0.0000057],\\
\frac{\partial G_2}{\partial X}\in[0.07527,\,0.07570],\quad \frac{\partial G_2}{\partial Y}\in[-0.03402,\,-0.03382],
\end{gather*}
and on every piece the interval determinant $\frac{\partial G_1}{\partial X}\frac{\partial G_2}{\partial Y}-\frac{\partial G_1}{\partial Y}\frac{\partial G_2}{\partial X}$ (entries taken independently) lies in $[-0.010771,\,-0.010720]$.
A second, independent implementation (that of Computation~\ref{A:comp:pm}, whose Jacobian is that of $(H_a,H_b)$ in $(v_X,v_Y)$, i.e.\ twice the Jacobian of $(G_1,G_2)$ in $(X,Y)$), run on the same domain, encloses its determinant in $[-0.04308,\,-0.04288]$, and its entries overlap twice the enclosures above on every piece.
\end{computation}

\begin{lemma}[uniqueness of the pin pair]\label{A:lem:pinuniq}
For every $u\in(0,1/2000]$ and every $\tau\in[0,1]$, the equations $G_1=G_2=0$ have at most one solution $(X,Y)$ with $((X-X_0)/u,(Y-Y_0)/u)\in B_{\mathrm{u}}$.
\end{lemma}

\begin{proof}
Fix $u$ and $\tau$. The set $C=\{(X_0+uv_X,\,Y_0+uv_Y):(v_X,v_Y)\in B_{\mathrm{u}}\}$ is convex, and on it $X>0$, $e-a>0$, $\pi u(e+a)<1$ and $\pi u(b+e)<1$ (Computation~\ref{A:comp:pinuniq}), so $G_1$ and $G_2$ are continuously differentiable on $C$. Let $P,P'\in C$ be two solutions. For $i=1,2$ the mean value theorem on the segment $[P,P']$ gives a point $\xi_i$ on it with $0=G_i(P)-G_i(P')=\nabla G_i(\xi_i)\cdot(P-P')$. The matrix $M$ with rows $\nabla G_1(\xi_1)$ and $\nabla G_2(\xi_2)$ has its entries in the four intervals of Computation~\ref{A:comp:pinuniq}, so $M_{11}M_{22}\le-0.31734\cdot0.03382<-0.01073$ and $|M_{12}M_{21}|\le0.00044\cdot0.0757<0.000034$; hence $\det M<-0.0106$, $M$ is invertible and $M(P-P')=0$ gives $P=P'$.
\end{proof}

\begin{table}[ht]
\centering\small
\begin{tabular}{lcc@{\qquad}lcc}
\toprule
unknown & box $B$ for $(V-V_0)/u$ & $V_0$ & unknown & box $B$ for $(V-V_0)/u$ & $V_0$\\
\midrule
$X$ & $[29.404,\ 36.685]$ & $\pi^2/2$ & $\xi_{10}$ & $[8.448,\ 14.324]$ & $\xi_{0,10}$\\
$Y$ & $[-29.515,\ -10.559]$ & $11.02392\ldots$ & $\xi_{11}$ & $[8.478,\ 16.025]$ & $\xi_{0,11}$\\
$Z$ & $[-7.507,\ -3.678]$ & $2.20903\ldots$ & $\xi_{12}$ & $[8.366,\ 17.916]$ & $\xi_{0,12}$\\
$\xi_2$ & $[-6.832,\ 1.621]$ & $6$ & $\xi_{13}$ & $[8.091,\ 20.007]$ & $\xi_{0,13}$\\
$\xi_3$ & $[9.108,\ 10.992]$ & $4$ & $\xi_{14}$ & $[7.634,\ 22.306]$ & $\xi_{0,14}$\\
$\xi_4$ & $[7.512,\ 9.030]$ & $60/13$ & $\xi_{15}$ & $[6.978,\ 24.827]$ & $\xi_{0,15}$\\
$\xi_5$ & $[7.302,\ 8.930]$ & $60/11$ & $\xi_{16}$ & $[6.107,\ 27.582]$ & $\xi_{0,16}$\\
$\xi_6$ & $[7.476,\ 9.473]$ & $70/11$ & $\xi_{17}$ & $[5.003,\ 30.583]$ & $\xi_{0,17}$\\
$\xi_7$ & $[7.764,\ 10.358]$ & $\xi_{0,7}$ & $\xi_{18}$ & $[3.650,\ 33.844]$ & $\xi_{0,18}$\\
$\xi_8$ & $[8.058,\ 11.483]$ & $\xi_{0,8}$ & $\xi_{19}$ & $[2.033,\ 37.380]$ & $\xi_{0,19}$\\
$\xi_9$ & $[8.298,\ 12.810]$ & $\xi_{0,9}$ & $\xi_{20}$ & $[0.136,\ 41.204]$ & $\xi_{0,20}$\\
\bottomrule
\end{tabular}
\caption{The box $B$ of Computation~\ref{A:comp:tailbox}; $\xi_{0,k}=k(k^2-1)/(k^2-3)$.}\label{A:tab:tailbox}
\end{table}

\begin{lemma}[the member box]\label{A:lem:box}
For every $u\in(0,1/2000]$ and every $\tau\in[0,1]$:
\begin{enumerate}[(i)]
\item the system $\mathcal G=0$ has a solution $V$ with $(V-V_0)/u\in B$, and exactly one with $(V-V_0)/u\in B'$; with $\varepsilon=Xu^2$, $\eta=\varphi_2+Yu^2$ it defines a pinned member in the sense of Definition~\ref{def:member}, and its sliver node and its nodes $y_2,\dots,y_{20}$ are given by $Z$ and $\xi_2,\dots,\xi_{20}$ through Lemma~\ref{A:lem:system};
\item the pin equations $G_1=G_2=0$ also have a solution with $((X-X_0)/u,(Y-Y_0)/u)\in B_{\mathrm{pin}}$ (Computation~\ref{A:comp:pm});
\item the pin pair $(X,Y)$ of (i) is the only solution of $G_1=G_2=0$ with $((X-X_0)/u,(Y-Y_0)/u)\in B_{\mathrm{u}}$; in particular the solution of (ii) is the pin pair of (i).
\end{enumerate}
We call the member of (i) \emph{the member}; all later statements refer to it, and every computation below is carried out over all $V\in V_0+[0,1/2000]\,B'$, $u\in[0,1/2000]$ and $\tau\in[0,1]$, hence holds for it; the computations that also use the pin equations (the sliver integral, Computation~\ref{B:comp:zi}, and the sections, Computation~\ref{B:comp:sections}) are stated for the member itself. For it, $X_0+29.404u\le X\le X_0+36.685u$, $Y_0-29.515u\le Y\le Y_0-10.559u$, $Z_0-7.507u\le Z\le Z_0-3.678u$, and
\[
\varepsilon c^2\in[4.92309,\,4.95315],\qquad \eta c\in[5.43594,\,5.44692],\qquad c(y_1-3)\in[14.55636,\,14.60664].
\]
\end{lemma}

\begin{proof}
(i) By Computation~\ref{A:comp:tailbox} and the Krawczyk theorem, $\tilde{\mathcal G}$ has exactly one zero in $B'\subset B$ for each $(u,\tau)$. The assumptions of Lemma~\ref{A:lem:system} hold on this box: $a\in[1-10^{-6},1]$, $b,e\in[1.732,1.7357]$, $\vartheta_1=b+(Y+Z)u/\pi\in[1.732,1.74]$ and $\vartheta_k\in[k,k+0.021k]$ for $2\le k\le20$ by Table~\ref{A:tab:tailbox}, while $s\ge2000$; so the zero gives $\Phi(\varphi_1)=\pi/2$, $\Phi(\varphi_2)=\pi$, $\Phi(\varphi_3)=3\pi/2$ and $\Phi(\varphi_{k+2})=(k+2)\pi/2$. Since $\Phi$ is strictly increasing these are the breakpoints with indices $1,2,3,k+2$. (ii) is the Poincar\'e--Miranda theorem applied on each $Q_i$; for $u>0$ the zeros of $(H_a,H_b)$ are those of $(G_1,G_2)$. (iii) The $(v_X,v_Y)$-projection of $B$ and the box $B_{\mathrm{pin}}$ lie in $B_{\mathrm{u}}$, so (iii) is Lemma~\ref{A:lem:pinuniq}. The bounds on $X,Y,Z$ are Table~\ref{A:tab:tailbox}. The three enclosures are the formulas for the derived quantities in Lemma~\ref{A:lem:system}, evaluated in ball arithmetic by \repo{member-tail-box} over $V\in V_0+[0,1/2000]\,B'$, $u\in[0,1/2000]$, $\tau\in[0,1]$.
\end{proof}

Over $u\in(0,10^{-3}]$ the program \repo{member-pin-pm} gives the hulls $X\in[4.93480219,4.97123221]$, $Y\in[10.99651409,11.02392411]$, $e\in[1.73205080,1.73555747]$, $b\in[1.73204998,1.73205229]$ and $\nu\in[0.405284733,0.405286074]$ for the solution of (ii), which by (iii) is the pin pair of the member for $u\le1/2000$.

\subsection{The closed form of the Lagrange basis}

Put $Q(w)=r^2-2r\cos\eta\,w+w^2$, so that $P(w)=Q(w)/r^2$, and
\[
D(\varphi)=|Q(e^{-i\varphi})|^2=\bigl(\varepsilon^2+4r\sin^2\tfrac{\varphi-\eta}2\bigr)\bigl(\varepsilon^2+4r\sin^2\tfrac{\varphi+\eta}2\bigr)>0,
\]
the second form because $|1-e^{-i\psi}/r|^2r^2=r^2-2r\cos\psi+1=\varepsilon^2+4r\sin^2(\psi/2)$. Write $\Phi_\varphi=d\Phi/d\varphi$ and $\Phi_t=d\Phi/dt=2\Phi_\varphi/(n\sin\varphi)$ (since $dt/d\varphi=\frac n2\sin\varphi$). For $j=1,\dots,c$ the node $y_j$ has angle $\varphi_{j+2}$.

\begin{lemma}[closed form]\label{A:lem:cf}
For $j=1,\dots,c$ and $t=n\sin^2(\varphi/2)\in(0,n)$, $t\notin\{1,3,y_j\}$,
\begin{equation}\label{A:eq:cf}
R_j(t)=K_j\,\frac{D(\varphi)\,\sin\bigl(2\Phi(\varphi)-(j+2)\pi\bigr)}{u^3\sin\varphi\,(t-1)(t-3)(t-y_j)},\qquad K_j=\frac{u^3\,n\sin^2\varphi_{j+2}\,(y_j-1)(y_j-3)}{4\,\Phi_\varphi(\varphi_{j+2})\,D(\varphi_{j+2})}>0 .
\end{equation}
Consequently $|R_j(t)|=G_j(t)\,|\sin2\Phi(\varphi)|$ with $G_j(t)=K_jD(\varphi)/(u^3\sin\varphi\,|(t-1)(t-3)(t-y_j)|)$. In the mirror variable $v=n-t$, with $\Psi(\varphi)=2\Phi(\pi)-2\Phi(\varphi)$, $\Phi(\pi)=(c+3)\pi/2$, and the right prefactor $K_{R,m}:=K_{c+1-m}$ ($m=1,\dots,c$),
\[
R_{c+1-m}(n-v)=K_{R,m}\,\frac{D(\varphi)\,\sin\bigl(m\pi-\Psi(\varphi)\bigr)}{u^3\sin\varphi\,(t-1)(t-3)(v_m-v)} ,
\]
and the mirror node $v_m$ is the unique point with $\Psi=m\pi$.
\end{lemma}

\begin{proof}
Since $P$ has real coefficients and $\Phi(\varphi)=\frac{c+3}2\varphi+\arg P(e^{-i\varphi})$, we have $|P(e^{-i\varphi})|^2e^{2i\Phi}=e^{i(c+3)\varphi}P(e^{-i\varphi})^2$; that is,
\[D(\varphi)e^{2i\Phi(\varphi)}=e^{i(c+3)\varphi}Q(e^{-i\varphi})^2.\] Write $Q(w)^2=\sum_{m=0}^4q_mw^m$ with real $q_m$, $q_0=r^4$. Taking imaginary parts,
\[
\frac{D(\varphi)\sin2\Phi(\varphi)}{\sin\varphi}=\sum_{m=0}^4q_m\frac{\sin((c+3-m)\varphi)}{\sin\varphi}=\sum_{m=0}^4q_mU_{c+2-m}(\cos\varphi),
\]
with $U_l$ the Chebyshev polynomials of the second kind. As $\cos\varphi=1-2t/n$, this is a polynomial $p(t)$ of degree exactly $c+2$ (leading coefficient $r^4(-4/n)^{c+2}\neq0$). On $(0,\pi)$, $D>0$ and $\sin\varphi>0$, and $2\Phi$ increases strictly from $0$ to $(c+3)\pi$, so $p$ vanishes exactly where $2\Phi=l\pi$, $l=1,\dots,c+2$, i.e.\ at the $c+2$ distinct points $1,3,y_1,\dots,y_c$. Hence $p(t)=C(t-1)(t-3)\prod_i(t-y_i)$ with $C\ne0$, and
\[
R_j(t)=\prod_{i\ne j}\frac{t-y_i}{y_j-y_i}=\frac{p(t)}{(t-1)(t-3)(t-y_j)}\cdot\frac{(y_j-1)(y_j-3)}{p'(y_j)} .
\]
At $t=y_j$, $\sin2\Phi=0$ and $\cos2\Phi(\varphi_{j+2})=(-1)^{j}$, so
\[p'(y_j)=\frac{D(\varphi_{j+2})\,2\Phi_\varphi(\varphi_{j+2})(-1)^j}{\sin\varphi_{j+2}}\cdot\frac{d\varphi}{dt}=(-1)^j\frac{4\Phi_\varphi(\varphi_{j+2})D(\varphi_{j+2})}{n\sin^2\varphi_{j+2}}.\] Since $(-1)^j\sin2\Phi=\sin(2\Phi-(j+2)\pi)$, this is \eqref{A:eq:cf}. $K_j>0$ because $y_j>3$, $\Phi_\varphi>0$ and $D>0$.
For the mirror form: $A(\pi-\eta)+A(\pi+\eta)=0$ by $A(\pi+x)=-A(\pi-x)$, so $\Phi(\pi)=(c+3)\pi/2$; then $2\Phi-(c+3-m)\pi=m\pi-\Psi$, $t-y_{c+1-m}=v_m-v$, and $\Psi$ is strictly decreasing in $\varphi$ with $\Psi(\varphi_{c+3-m})=m\pi$.
\end{proof}

\subsection{The nodes of the two layers lie in distinct cells}

For the right end we use the mirror angle $\alpha=\pi-\varphi$, so that $v=n-t=n\sin^2(\alpha/2)$, and the scaled mirror node angle $\alpha_m=\pi u\vartheta'_m$, $\vartheta'_m=m+\zeta_mu$, of the mirror node $v_m$. Since $A(\pi-x)=\arctan\frac{\sin x}{r+\cos x}$ for every real $x$, the mirror phase of Lemma~\ref{A:lem:cf} is
\[
\Psi=(c+3)\alpha-2A(\pi-\alpha-\eta)-2A(\pi-\alpha+\eta)=\pi(1+u)\vartheta'-2\pi u\bigl[(\vartheta'+e)K_++(\vartheta'-e)K_-\bigr],
\]
where $\alpha=\pi u\vartheta'$, $w_\pm=\pi u(\vartheta'\pm e)$, $q_\pm=w_\pm\sinc(w_\pm)/(r+\cos w_\pm)$ and $K_\pm=\sinc(w_\pm)U(q_\pm)/(r+\cos w_\pm)$ (because $\arctan q=qU(q)$). This form uses the $2\pi$-periodic $A$ directly and has no pole near $\alpha=0$. The mirror node equation $\Psi(\alpha_m)=m\pi$ reads
\[
E'_m:=\pi\bigl(m+\zeta_m(1+u)\bigr)-2\pi\bigl[(\vartheta'_m+e)K_++(\vartheta'_m-e)K_-\bigr]=0,\qquad v_m=\frac{\nu\pi^2\vartheta_m'^2}4\sinc^2\Bigl(\frac{\pi u\vartheta'_m}2\Bigr),
\]
with $E'_m=(\Psi(\alpha_m)-m\pi)/u$; at $u=0$ its zero is $\zeta_m=m$.

\begin{computation}[the mirror box]\label{A:comp:mirrorbox}
The program \repo{member-tail-box}, applied in the same way as in Computation~\ref{A:comp:tailbox} to the $22$ unknowns $X$, $Y$, $\zeta_1,\dots,\zeta_{20}$ and the equations $G_1$, $G_2$, $E'_1,\dots,E'_{20}$, passes the Krawczyk test for all $u\in[0,1/2000]$ and $\tau\in[0,1]$ on a box $B'_R$ of $\mathbf v=(V-V_0)/u$, $V_0=(X_0,Y_0,1,2,\dots,20)$. Its $(v_X,v_Y)$-components are the boxes of $X$ and $Y$ in Table~\ref{A:tab:tailbox}, and its components $(\zeta_m-m)/u$ lie in the following intervals (outward rounded), $m$: 1: $[0.92,\,1.08]$; 2: $[1.84,\,2.16]$; 3: $[2.69,\,3.30]$; 4: $[3.46,\,4.53]$; 5: $[4.10,\,5.88]$; 6: $[4.60,\,7.38]$; 7: $[4.92,\,9.05]$; 8: $[5.03,\,10.94]$; 9: $[4.90,\,13.06]$; 10: $[4.50,\,15.46]$; 11: $[3.81,\,18.15]$; 12: $[2.79,\,21.17]$; 13: $[1.41,\,24.54]$; 14: $[-0.36,\,28.31]$; 15: $[-2.55,\,32.49]$; 16: $[-5.19,\,37.12]$; 17: $[-8.30,\,42.23]$; 18: $[-11.92,\,47.85]$; 19: $[-16.08,\,54.00]$; 20: $[-20.80,\,60.73]$. So for every $u\in(0,1/2000]$ and $\tau\in[0,1]$ the system has exactly one zero with $\mathbf v\in B'_R$.
\end{computation}

\begin{lemma}[the mirror box holds the member]\label{A:lem:mirrorsame}
For every $u\in(0,1/2000]$ and every $\tau\in[0,1]$, the zero of Computation~\ref{A:comp:mirrorbox} has the pin pair $(X,Y)$ of the member, and its $\zeta_1,\dots,\zeta_{20}$ are the scaled angles of the member's mirror nodes $v_1,\dots,v_{20}$. Hence every enclosure computed over $V\in V_0+[0,1/2000]\,B'_R$, $u\in[0,1/2000]$, $\tau\in[0,1]$ holds for the member's mirror nodes.
\end{lemma}

\begin{proof}
The pin equations $G_1,G_2$ are the same in the two systems. The $(v_X,v_Y)$-components of the zero of Computation~\ref{A:comp:mirrorbox} lie in the boxes of $X$ and $Y$ in Table~\ref{A:tab:tailbox}, hence in $B_{\mathrm{u}}$, so by Lemma~\ref{A:lem:box}\,(iii) its $(X,Y)$ is the member's. Then $\varepsilon$, $\eta$ and the mirror phase $\Psi$ are the member's. $\Psi(\alpha)=2\Phi(\pi)-2\Phi(\pi-\alpha)$ is strictly increasing in $\alpha$, and $E'_m=(\Psi(\alpha_m)-m\pi)/u$, so $E'_m=0$ determines $\alpha_m$, and by Lemma~\ref{A:lem:cf} $n\sin^2(\alpha_m/2)$ is the mirror node $v_m$ of the member.
\end{proof}

\begin{lemma}[the layer nodes lie in distinct cells]\label{A:lem:cell}
For every $u\in(0,1/2000]$ and every $\tau\in[0,1]$, the member satisfies
\[
3<y_1<4,\qquad k^2<y_k<k^2+1\ \ (2\le k\le20),\qquad m^2<v_m<m^2+1\ \ (1\le m\le20).
\]
Hence $n$ being an integer, the cells $I_1=[3,4]$, $I_k=[k^2,k^2+1]$ $(2\le k\le 20)$ and $I_{c+1-m}=[n-m^2-1,n-m^2]$ $(1\le m\le20)$ are the cells of these $40$ nodes; they are pairwise distinct, $a_1=3$, $a_k=k^2$, $\theta_1=y_1-3$, $\theta_k=y_k-k^2$, and $1-\theta_{c+1-m}=v_m-m^2$. Moreover $y_k-k^2\le0.4034$ for $2\le k\le20$ and $v_m-m^2\le0.4027$ for $1\le m\le20$.
\end{lemma}

\begin{proof}
$y_1>3$ because $y_1$ is the breakpoint following the pin $3$. Since $\Phi$ is strictly increasing, $y_k\in(k^2,k^2+1)$ if and only if the node equation changes sign on this interval, $2\Phi(\varphi(k^2))<(k+2)\pi<2\Phi(\varphi(k^2+1))$ with $\varphi(t)=2\arcsin\sqrt{t/n}$, and likewise for $y_1$ on $(3,4)$ and, with $\Psi$, for $v_m$ on $(m^2,m^2+1)$. By Computation~\ref{A:comp:ctheta} below, $c(y_1-3)\in[14.527,14.622]$, and $c(y_k-k^2)$ and $c(v_m-m^2)$ lie in intervals $[L,U]$ with $L>0$ and $U\le805.8<1998\le c$ (Table~\ref{A:tab:ctheta}). This gives the three chains of inequalities, and the bounds $y_k-k^2\le805.79/1998\le0.4034$, $v_m-m^2\le804.41/1998\le0.4027$. The cells are distinct: $k^2+1<(k+1)^2$, and $n-401\ge4(c+2)^2/\pi^2-401>401$. The nodes $y_1<\dots<y_{20}$ are the $20$ smallest and $y_{c-19}<\dots<y_c$ the $20$ largest, and $20<c-19$.
\end{proof}

\begin{computation}[signs at the cell ends]\label{A:comp:cells}
The program \repo{member-cells}, a second implementation independent of the programs above, encloses the node equations at the cell ends directly, in ball arithmetic with outward rounding, for every $u\in(0,10^{-3}]$ (in $50$ intervals of $u$; the left ends in a scaled form so that $u=0$ is included), every $\tau\in[0,1]$ and every $(X,Y)$ with $((X-X_0)/u,(Y-Y_0)/u)\in[29.85,36.43]\times[-27.41,-12.39]$: for $2\le k\le20$, $\bigl(2\Phi(\varphi(k^2))-(k+2)\pi\bigr)/u\le-12.55$ and $2\Phi(\varphi(k^2+1))-(k+2)\pi\ge0.02385$; $2\Phi(\varphi(4))-3\pi\ge3.122$; and $\bigl(\Psi(\alpha(m^2))-m\pi\bigr)/u\le-3.14$, $\Psi(\alpha(m^2+1))-m\pi\ge0.02417$ for $1\le m\le20$, with $\alpha(v)=2\arcsin\sqrt{v/n}$. (The smallest margins are at $k=20$ and $m=20$.) This proves the conclusion of Lemma~\ref{A:lem:cell} for every member in that parameter box, with $y_k-k^2\le0.67876$ and $v_m-m^2\le0.6747$.
\end{computation}

\subsection{The middle nodes}

For $1\le k\le c$ put $\varphi^0_k=k\pi/N$ and $t^0_k=n\sin^2(\varphi^0_k/2)$, the nominal position of $y_k$.

\begin{lemma}[node positions]\label{A:lem:nodepos}
For every $c\ge1998$ and every $21\le k\le c-20$, $|y_k-t^0_k|\le4.2219/N\le0.0043$. Consequently $t^0_{21}>441$, $y_k\ge440.8$ and $n-y_k\ge440.8$ for $21\le k\le c-20$, the cell $I_k$ lies in $[t^0_k-1.0043,\,t^0_k+1.0043]$, and $t^0_{k+1}-t^0_k=n\sin\frac{(2k+1)\pi}{2N}\sin\frac{\pi}{2N}>41$ for $20\le k\le N-21$.
\end{lemma}

\begin{proof}
For $\psi\in(0,2\pi)$, $r-e^{-i\psi}=e^{-i\psi/2}\bigl((r-1)\cos\frac\psi2+i(r+1)\sin\frac\psi2\bigr)$ and the second factor has positive imaginary part; since $A(\psi)=\arg(r-e^{-i\psi})$ (the real part $r-\cos\psi$ is positive), continuity in $\psi$ and the value $A(\pi)=0$ give
\[
A(\psi)=\frac{\pi-\psi}2-\arctan\Bigl(\frac{\varepsilon}{r+1}\cot\frac\psi2\Bigr)\qquad(0<\psi<2\pi).
\]
Hence for $\eta<\varphi\le\pi$, $2\Phi(\varphi)=N\varphi+2\pi+2\,\mathrm{rem}(\varphi)$ with $\mathrm{rem}(\varphi)=-\arctan\bigl(\frac{\varepsilon}{r+1}\cot\frac{\varphi-\eta}2\bigr)-\arctan\bigl(\frac{\varepsilon}{r+1}\cot\frac{\varphi+\eta}2\bigr)$. The node equation $2\Phi(\varphi_{k+2})=(k+2)\pi$ becomes $g(\varphi_{k+2})=0$ with $g(\varphi)=N\varphi-k\pi+2\,\mathrm{rem}(\varphi)$, and $g'=2\Phi_\varphi>0$, so $\varphi_{k+2}$ is the unique zero of $g$, and
\begin{equation}\label{A:eq:nodeshift}
N(\varphi_{k+2}-\varphi^0_k)=-2\,\mathrm{rem}(\varphi_{k+2}).
\end{equation}
We use $|\arctan z|\le|z|$, $0<\cot z\le1/z$ for $0<z<\pi/2$, and $|\cot\frac{\varphi+\eta}2|\le\max\bigl(\frac2{\varphi+\eta},\tan\frac\eta2\bigr)$ for $0<\varphi\le\pi$. By Lemma~\ref{A:lem:box} and the formula for $\nu$ in Lemma~\ref{A:lem:system}, $X\le4.95315$, $\varepsilon=Xu^2\le4.9532/N^2$, $\nu\le0.4052851$, so $n\varepsilon=\nu X\le2.01514$, and $r+1\ge2$; also $\eta N=\pi e(1-u)\le\pi\cdot1.73381$. Put $\xi_{\min}=0.99999\cdot21\pi/N$, so $\eta/\xi_{\min}\le0.08257$. For $\varphi\in[\xi_{\min},\pi]$ the bounds give $|\mathrm{rem}(\varphi)|\le\frac{\varepsilon}2\bigl(\frac{2}{\xi_{\min}-\eta}+\frac{2}{\xi_{\min}}\bigr)\le\frac{2.09\,\varepsilon}{\xi_{\min}}$, so $2|\mathrm{rem}|/N\le0.0634\,\varepsilon<\delta:=0.32/N^2$, and $\delta\le2.5\cdot10^{-6}\xi_{\min}$ for $N\ge1999$. Hence $g(\varphi^0_k-\delta)<0<g(\varphi^0_k+\delta)$ (the window lies in $[\xi_{\min},\pi]$ for $21\le k\le c-20$), so $|\varphi_{k+2}-\varphi^0_k|<\delta$ and $\varphi_{k+2}\ge\xi_{\min}$. By the mean value theorem, \eqref{A:eq:nodeshift} and $dt/d\varphi=\frac n2\sin\varphi$, for some $\xi$ between $\varphi^0_k$ and $\varphi_{k+2}$,
\[
|y_k-t^0_k|=\frac n2\sin\xi\,|\varphi_{k+2}-\varphi^0_k|\le\frac{n\varepsilon}{N(r+1)}\,\sin\xi\Bigl(\Bigl|\cot\frac{\varphi_{k+2}-\eta}2\Bigr|+\Bigl|\cot\frac{\varphi_{k+2}+\eta}2\Bigr|\Bigr).
\]
With $\sin\xi\le\xi\le\varphi_{k+2}(1+\delta/\xi_{\min})$, the first term is at most $(1+2.5\cdot10^{-6})\frac{2}{1-\eta/\xi_{\min}}\le2.18001$; with $\sin\xi\le\sin\varphi_{k+2}+\delta$, $2\sin\varphi/(\varphi+\eta)\le2$ and $\sin\varphi\tan\frac\eta2\le2$, the second is at most $2+0.01$. So $|y_k-t^0_k|\le\frac{2.01514}{2N}\cdot4.19001\le4.2219/N$, and $4.2219/1999<0.0043$.

For the consequences: $n\ge1/\sin^2\frac{\pi}{2(N+1)}$, $\sin x\ge x(1-x^2/6)$ and $\sin y\le y$ give $t^0_{21}\ge441\bigl(\frac{N+1}{N}\bigr)^2\bigl(1-\frac{441\pi^2}{24N^2}\bigr)^2>441$ for $N\ge1999$, so $y_k\ge t^0_{21}-0.0043\ge440.8$ for $k\ge21$, and by the symmetry $t^0_{N-k}=n-t^0_k$ also $n-y_k\ge440.8$ for $k\le c-20$. The cell $I_k=[a_k,a_k+1]$ contains $y_k$, so $I_k\subset[y_k-1,y_k+1]\subset[t^0_k-1.0043,t^0_k+1.0043]$. The gap formula is $\sin^2A-\sin^2B=\sin(A+B)\sin(A-B)$; for $20\le k\le N-21$, $\sin\frac{(2k+1)\pi}{2N}\ge\sin\frac{41\pi}{2N}$, and the same two inequalities give $t^0_{k+1}-t^0_k\ge41\bigl(\frac{N+1}N\bigr)^2\bigl(1-\frac{1681\pi^2}{24N^2}\bigr)\bigl(1-\frac{\pi^2}{24N^2}\bigr)>41$ for $N\ge1999$.
\end{proof}

\subsection{Node shift, the dipole weight and the fractional parts}

The following lemmas are stated for every $c\ge1998$. Their inputs are $X\le4.97214$, $e\le1.73557$ and $n\varepsilon=\nu X\le2.01514$ (Lemma~\ref{A:lem:box}), $\eta=\pi eu$, and the identity $2\Phi(\varphi)=N\varphi+2\pi+2\,\mathrm{rem}(\varphi)$ for $\eta<\varphi\le\pi$ from the proof of Lemma~\ref{A:lem:nodepos}. Put
\[
E(k)=\frac{4.0386}{1-3.01232/k^2}\quad(k\ge2),\qquad E(1)=0.05,\qquad \lambda_k=\frac{t^0_k}{k^2}.
\]

\begin{lemma}[node shift]\label{A:lem:shift}
\begin{enumerate}[(a)]
\item For every $k\ge2$ with $\varphi^0_k+\eta\le\pi$: $\varphi^0_k<\varphi_{k+2}\le\varphi^0_k+\bar\Delta_k$ with $\bar\Delta_k=\frac{2\varepsilon}{N(r+1)}\bigl[\cot\frac{\varphi^0_k-\eta}2+\cot\frac{\varphi^0_k+\eta}2\bigr]$, and
\[
0<y_k-t^0_k\le\tfrac n2(\varphi^0_k+\bar\Delta_k)\bar\Delta_k\le E(k)/N .
\]
\item For every $k$ with $\varphi_{k+2}\ge\pi/2$, with $\psi^0=\pi-\varphi^0_k=(N-k)\pi/N$: $|y_k-t^0_k|\le0.6379\,\nu X(\psi^0+\Delta')\max(\psi^0+\Delta',\eta)/N$, where $\Delta'\le2.6\cdot10^{-6}$ bounds $|\varphi_{k+2}-\varphi^0_k|$; in particular $|y_k-t^0_k|\le3.2/N$, and $|y_k-t^0_k|\le1.29\cdot\frac{m\pi}N\max\bigl(\frac{m\pi}N,\eta\bigr)\frac{1.001}N$ for $m=N-k$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\eta<\varphi^0_2\le\varphi^0_k$ because $\eta=\pi e/(N+1)$ and $eN/(N+1)<2$. Since $A(0)=0$ and $A(2\eta)<\pi/2$ (as $r-\cos2\eta>0$), $2\Phi(\eta)=(c+3)\eta+2A(2\eta)<(N+2)\eta+\pi\le2.74\pi<(k+2)\pi$; as $\Phi$ is increasing, $\varphi_{k+2}>\eta$. If $\varphi_{k+2}\le\varphi^0_k$, then $\varphi_{k+2}+\eta\le\pi$, both cotangents in $\mathrm{rem}(\varphi_{k+2})$ are positive, $\mathrm{rem}(\varphi_{k+2})<0$ and \eqref{A:eq:nodeshift} gives $\varphi_{k+2}>\varphi^0_k$, a contradiction. Hence $\varphi_{k+2}>\varphi^0_k$; as $\cot$ is decreasing on $(0,\pi)$ and $\arctan z\le z$ for $z\ge0$, $-\mathrm{rem}(\varphi_{k+2})\le\frac{\varepsilon}{r+1}\bigl[\cot\frac{\varphi^0_k-\eta}2+\cot\frac{\varphi^0_k+\eta}2\bigr]$ (if $\varphi_{k+2}+\eta>\pi$ the second term of $-\mathrm{rem}$ is negative and is dropped), so $\varphi_{k+2}-\varphi^0_k=-2\,\mathrm{rem}(\varphi_{k+2})/N\le\bar\Delta_k$. Then $y_k-t^0_k=n\sin\frac{\varphi_{k+2}+\varphi^0_k}2\sin\frac{\varphi_{k+2}-\varphi^0_k}2\le\frac n2(\varphi^0_k+\bar\Delta_k)\bar\Delta_k$. With $\cot z\le1/z$ and $r+1\ge2$, $\bar\Delta_k\le4\varepsilon\varphi^0_k/(N((\varphi^0_k)^2-\eta^2))$, so $\frac n2(\varphi^0_k+\bar\Delta_k)\bar\Delta_k\le\frac{2n\varepsilon(1+\bar\Delta_k/\varphi^0_k)}{N(1-\eta^2/(\varphi^0_k)^2)}$. Here $\eta/\varphi^0_k\le e/k\le1.73557/k$, so $\eta^2/(\varphi^0_k)^2\le3.01232/k^2$; $\bar\Delta_k/\varphi^0_k\le4Xu^2N/(\pi^2(k^2-e^2))\le0.00205$; and $2\cdot2.01514\cdot1.00205\le4.0386$.

(b) For $\varphi\in[\pi/2,\pi]$ and $\psi=\pi-\varphi$, $\cot\frac{\varphi-\eta}2=\tan\frac{\psi+\eta}2$ and $\cot\frac{\varphi+\eta}2=\tan\frac{\psi-\eta}2$, with arguments of absolute value at most $(\pi/2+\eta)/2\le0.78812$ (as $\eta\le0.0028$), where $|\tan z|\le1.2758|z|$ ($\tan z/z$ is increasing and $\tan(0.78812)/0.78812<1.2758$). So $|\mathrm{rem}(\varphi)|\le\frac\varepsilon2\cdot1.2758\cdot\frac{(\psi+\eta)+|\psi-\eta|}2=0.6379\,\varepsilon\max(\psi,\eta)$, and by \eqref{A:eq:nodeshift} $|\varphi_{k+2}-\varphi^0_k|\le1.2758\,\varepsilon\max(\pi-\varphi_{k+2},\eta)/N=:\Delta'$. By the mean value theorem $|y_k-t^0_k|\le\frac n2\sin\xi\,|\varphi_{k+2}-\varphi^0_k|$ with $\sin\xi\le\pi-\xi\le\psi^0+\Delta'$, which gives the first bound. Here $\Delta'\le1.2758\cdot4.97214\,(\pi/2+\eta)/N^3<10/N^3$, which is below $10^{-8}$ and below $\pi/(2N)$ (as $\varepsilon=Xu^2\le4.97214/N^2$ and $N\ge1999$), so $\varphi^0_k=k\pi/N\ge\varphi_{k+2}-\Delta'>\pi/2-\pi/(2N)$ gives $k>(N-1)/2$, hence $k\ge N/2$ for the integer $k$ and $\psi^0\le\pi/2$. With $\psi^0+\Delta'\le\pi/2+2.6\cdot10^{-6}$, $0.6379\cdot2.01514\cdot(\pi/2+2.6\cdot10^{-6})^2\le3.172\le3.2$; and $0.6379\cdot2.01514\le1.2855\le1.29$, $\Delta'\le0.001\,\psi^0$.
\end{proof}

\begin{lemma}[dipole weight]\label{A:lem:omega}
For every $c\ge1998$ and every column $2\le k\le c$, with $p=\min(k,N-k)$,
\[
\omega^\theta_k:=2\theta_k(1-\theta_k)\le\Omega(p):=\min\Bigl(\frac12,\ \frac{4.0087p^2+2E(p)}{N}\Bigr).
\]
\end{lemma}

\begin{proof}
$2\theta(1-\theta)\le\frac12$ and $2\theta(1-\theta)\le2\min(\theta,1-\theta)=2\operatorname{dist}(y_k,\Z)$. By the formula of Lemma~\ref{A:lem:thetaT} below, $\lambda_p\le(1+\frac1N)^2/\sinc^2\frac{\pi}{2(N+1)}+(\frac{\pi}{2N})^2$, so $\lambda_p-1\le\frac2N+\frac{4.3}{N^2}$, and $\lambda_p\ge(1+\frac1N)^2\sinc^2\frac{p\pi}{2N}\ge(1+\frac1N)^2\bigl(1-\frac{\pi^2p^2}{12N^2}\bigr)$, so $1-\lambda_p\le\frac{\pi^2p^2}{12N^2}(1+\frac1N)^2-\frac2N$. If $p^2\le N/8.0174$, the last bound is negative, so $|\lambda_p-1|\le\frac2N+\frac{4.3}{N^2}$ and $2p^2|\lambda_p-1|\le(4+\frac{8.6}N)\frac{p^2}N\le\frac{4.0087p^2}N$. If $p^2>N/8.0174$, then $4.0087p^2/N>\frac12$ and $\Omega(p)=\frac12$, so there is nothing to prove.
Left half ($k\le N/2$, $p=k$): $\varphi^0_k+\eta\le\pi$, so by Lemma~\ref{A:lem:shift}(a) $\operatorname{dist}(y_k,\Z)\le|y_k-k^2|\le k^2|\lambda_k-1|+E(k)/N$. Right half ($k>N/2$, $p=N-k$): $n$ is an integer and $n-t^0_k=t^0_p=p^2\lambda_p$, so $\operatorname{dist}(y_k,\Z)=\operatorname{dist}(n-y_k,\Z)\le p^2|\lambda_p-1|+|y_k-t^0_k|$. For $p\ge2$, $\varphi^0_k+\eta\le\pi$ (as $\eta<2\pi/N$), so Lemma~\ref{A:lem:shift}(a) gives $\varphi_{k+2}>\varphi^0_k\ge\pi/2$ and (b) gives $|y_k-t^0_k|\le3.2/N\le E(p)/N$. For $p=1$ ($k=c$; $\varphi_{c+2}\ge\pi/2$ by Lemma~\ref{A:lem:cell}) part (b) gives $|y_c-t^0_c|\le1.29\cdot\frac\pi N\cdot\frac{5.46}{N}\cdot\frac{1.001}N<0.025/N\le E(1)/N$. In all cases $2\operatorname{dist}(y_k,\Z)\le(4.0087p^2+2E(p))/N$.
\end{proof}

\begin{lemma}[the sliver width]\label{A:lem:theta1}
For every real $u\in(0,10^{-3}]$ and $\tau\in[0,1]$, $(y_1-3)/u\in[14.5172,\,14.6553]$; hence $c\,\theta_1=c(y_1-3)\le14.6553$ for every $c\ge998$, in particular for every $c\ge1998$. For every $u\in(0,1/2000]$ and $\tau\in[0,1]$, $c\,\theta_1\in[14.527,\,14.622]$.
\end{lemma}

\begin{proof}
By Lemma~\ref{A:lem:system}, $(y_1-3)/u=c(y_1-3)/(1-2u)$ is an analytic function of $(V,u,\tau)$. The program \repo{member-tail-box}, run as in Computation~\ref{A:comp:tailbox} with the unknowns $(X,Y,Z,\xi_2,\dots,\xi_4)$ and $u\in[0,10^{-3}]$, encloses it in $[14.5172,14.6553]$ (value $14.5914\ldots=-2\pi\sqrt3/\sin(\pi\sqrt3)$ at $u=0$). The second statement is Computation~\ref{A:comp:ctheta}, $k=1$; for the member it alone already gives $c\,\theta_1\le14.622<14.6553$ at every $c\ge1998$.
\end{proof}

\begin{lemma}[fractional parts in the transition columns]\label{A:lem:thetaT}
Let $c\ge1998$. Then, exactly,
\[
\lambda_k=\Bigl(\frac{N+1}N\Bigr)^2\frac{\sinc^2(k\pi/(2N))}{\sinc^2(\pi/(2(N+1)))}+\tau\Bigl(\frac\pi{2N}\Bigr)^2\sinc^2\frac{k\pi}{2N},\qquad n-t^0_{N-m}=m^2\lambda_m .
\]
For $21\le k\le c-20$, Lemma~\ref{A:lem:nodepos} gives $y_k-k^2\in k^2(\lambda_k-1)+[-0.0043,0.0043]$ and, for $21\le m\le c-20$, $n-y_{N-m}\in m^2\lambda_m+[-0.0043,0.0043]$, so $\theta_k$ is the fractional part of a number in $k^2(\lambda_k-1)+[-0.0043,0.0043]$. Moreover, for $21\le k$ with $k^2\le N/2$: $y_k>t^0_k\ge k^2$, and $\theta_k=y_k-k^2\le2k^2/N+k^2/N^2+E(k)/N$ whenever the right-hand side is $<1$.
\end{lemma}

\begin{proof}
Substitute $n=1/\sin^2(\pi/(2(N+1)))+\tau$ into $t^0_k=n\sin^2(k\pi/(2N))$ and write $\sin x=x\sinc x$; $n-t^0_{N-m}=n\cos^2((N-m)\pi/(2N))=n\sin^2(m\pi/(2N))=t^0_m$. The two inclusions are Lemma~\ref{A:lem:nodepos}. For the last statement: $\lambda_k\ge(1+\frac1N)^2(1-\frac{\pi^2k^2}{12N^2})\ge1$ when $k^2\le24N/(\pi^2(1+1/N)^2)$, in particular when $k^2\le N/2$; and $\varphi^0_k+\eta\le\pi$, so Lemma~\ref{A:lem:shift}(a) gives $y_k-t^0_k\in(0,E(k)/N]$. Further, $\sinc^2\frac{k\pi}{2N}\le1-\frac{359}{N^2}$ for $k\ge21$ and $k^2\le N/2$, while $1/\sinc^2\frac{\pi}{2(N+1)}-1+\tau(\frac{\pi}{2N})^2\le\frac{3.3}{N^2}$; hence $\lambda_k\le(1+\frac1N)^2$ and $k^2(\lambda_k-1)\le\frac{2k^2}N+\frac{k^2}{N^2}$. If $\frac{2k^2}N+\frac{k^2}{N^2}+\frac{E(k)}N<1$ then $y_k\in[k^2,k^2+1)$, so $a_k=k^2$ and $\theta_k=y_k-k^2$.
\end{proof}

\subsection{Computed inputs of the layer rows}

The quantities below are inputs of the cell and residual bounds of the later appendices. Each is computed by a program in ball arithmetic (200 bits, outward rounding) as an enclosure valid simultaneously for every $u\in[0,1/2000]$, every $\tau\in[0,1]$ and every $V$ in $V_0+[0,1/2000]\,B'$ (left rows, Computation~\ref{A:comp:tailbox}) or in $V_0+[0,1/2000]\,B'_R$ (right rows, Computation~\ref{A:comp:mirrorbox}), so by Lemma~\ref{A:lem:box} it holds for the member at every $c\ge1998$. The closed form \eqref{A:eq:cf} and its mirror form are evaluated in the scaled variables of Lemma~\ref{A:lem:system}, in which the powers of $u$ cancel analytically (near $t=O(1)$, $\varphi=O(u)$ and $D=O(u^4)$; near the right end the mirror form is used). A supremum over an interval is bounded by splitting the interval into $16$ equal sub-intervals, evaluating the quantity on each sub-interval as a ball, and taking the largest upper end. The printed values are rounded outward.

\begin{computation}[prefactors and second-order suprema]\label{A:comp:kballs}
The programs \repo{layer-left-rows} and \repo{layer-right-rows} give, for every $u\in(0,1/2000]$ and $\tau\in[0,1]$:
\begin{enumerate}[(i)]
\item the prefactors $K_j$, $j=1,\dots,20$, and $K_{R,m}=K_{c+1-m}$, $m=1,\dots,20$, of Lemma~\ref{A:lem:cf} lie in the intervals of Table~\ref{A:tab:kballs};
\item $|R_j(3.5)|$ is at most the value in Table~\ref{A:tab:kballs}, $j=2,\dots,20$ (computed from \eqref{A:eq:cf}, including the factor $|\sin2\Phi|$ at $t=3.5$);
\item for $j=1,\dots,20$ and $2\le k\le20$, $k\ne j$: $s_2(j,k):=2\sup_{t\in I_k}G_j(t)\cdot\sup_{t\in I_k}\Phi_t(t)$, $I_k=[k^2,k^2+1]$, is at most the value in Table~\ref{A:tab:s2L};
\item for $m=1,\dots,20$ and $1\le p\le20$, $p\ne m$: $s'_2(m,p):=2\sup_{v\in J_p}G_{c+1-m}(n-v)\cdot\sup_{v\in J_p}\Phi_t(n-v)$, $J_p=[p^2,\,p^2+T'_p/1998]$ with $T'_p$ the upper end $\rho^+$ of the enclosure of $c(v_p-p^2)$ in Computation~\ref{A:comp:ctheta} (Table~\ref{A:tab:ctheta} prints it rounded up), is at most the value in Table~\ref{A:tab:s2R};
\item (diagonal) for $j=1,\dots,20$, $s_{jj}\le e^{\bar\theta_j\Delta_j}\Delta_j$, where $\bar\theta_1=14.6553/1000$ and $\bar\theta_j=\mathrm{Th}_j/998$ ($j\ge2$, $\mathrm{Th}_j=2.0043j^2+E(j)$) bound $\theta_j$, and $\Delta_j\ge\sup|\sum_{i\ne j}1/(t-y_i)|$ over $t\in[a_j,a_j+\bar\theta_j]$ is computed from the node ranges $y_i\in[a_i,a_i+\bar\theta_i]$ ($i\le20$), $y_i\ge y_i^{\rm lo}=(i-0.01)^2\sinc^2(\pi u_0(i-0.01)/2)$ with $u_0=1/2000$ ($21\le i\le1000$, Lemma~\ref{B:lem:lambdaf}), $y_i\le1.002005i^2+0.0041$ ($21\le i\le499$, Lemmas~\ref{A:lem:nodepos} and~\ref{A:lem:shift}), $y_i\ge0.8105i^2$ ($1000<i\le N/2$) and the bound $0.0025$ for the sum over the nodes beyond $n/2$; for $m=1,\dots,20$, $s'_{mm}\le e^{\bar\theta'_mS_m}S_m$ with $\bar\theta'_m=T'_m/1998$ and $S_m\ge\sup|\sum_{i\ne m}1/(v-v_i)|$ over $v\in[m^2,m^2+\bar\theta'_m]$, computed in the same way from the mirror node ranges $v_i\in[i^2,i^2+\bar\theta'_i]$ ($i\le20$), $v_i\ge x'^{\rm lo}_i$ ($21\le i\le1000$, Section~\ref{C:sec:right}), $v_i\le1.0010017i^2+3.2/1999$ ($21\le i\le499$; $t^0_i\le\nu\frac{\pi^2}4\frac{(N+1)^2}{N^2}i^2$ and Lemma~\ref{A:lem:shift}(b)), $v_i\ge0.8105i^2-0.0034$ ($1000<i\le N/2$) and the bound $0.5/(0.2\cdot1999-402/1999)$ for the sum over the nodes beyond $n/2$. The values are in Table~\ref{A:tab:diag}. The programs compute the values they use in floating point with relative margins $10^{-9}$ (on $\Delta_j$, $S_m$) and $10^{-6}$ (after the exponential), enclose the same bounds in ball arithmetic, and check that every value used is at least the upper end of its ball; the table prints these upper ends.
\end{enumerate}
A second, independent implementation, written from these definitions alone with its own member solver, encloses every one of the $20+20+19+361+380$ quantities of (i)--(iv) over the same parameter set inside the printed value.
\end{computation}

\begin{computation}[node offsets]\label{A:comp:ctheta}
The same programs give, for every $u\in(0,1/2000]$ and $\tau\in[0,1]$, the two-sided enclosures of Table~\ref{A:tab:ctheta}: of $c\,\theta_1=c(y_1-3)$ and $c\,\theta_k=c(y_k-k^2)$, $2\le k\le20$ (left), and of $c(1-\theta_{c+1-m})=c(v_m-m^2)$, $1\le m\le20$ (right). Let $Q$ be one of $y_1-3$, $y_k-k^2$, $v_m-m^2$. By Lemma~\ref{A:lem:system} (and the mirror formula for $v_m$), $Q$ is an analytic function of $(V,u,\tau)$ that vanishes at $(V_0,0)$ (there $\nu=4/\pi^2$, $\vartheta_k=k$ and $\vartheta'_m=m$). For $y_1-3$ the programs evaluate $Q/u=c(y_1-3)/(1-2u)$ directly from the formula of Lemma~\ref{A:lem:system} over the box; for the other offsets they enclose $Q/u$ by the mean value theorem in $(V,u)$ about $(V_0,0)$, $Q/u\in\partial_VQ\cdot\mathbf v+\partial_uQ$ evaluated over the box. Call the enclosure $[\rho^-,\rho^+]$; in every case $\rho^->0$. Since $cQ=\frac{c}{c+2}\cdot\frac Qu$ and $\frac c{c+2}\in[\frac{998}{1000},1)$, $cQ\in[0.998\rho^-,\rho^+]$ on the left and, using $c\ge1998$, $cQ\in[\frac{1998}{2000}\rho^-,\rho^+]$ on the right; these are the printed intervals, except that for $3\le k\le20$ the printed upper end of $c\,\theta_k$ is the smaller bound $2.0043k^2+E(k)$. That bound holds because, by Lemma~\ref{A:lem:shift}(a) and the bound $\lambda_k-1\le\frac2N+\frac{4.3}{N^2}$ from the proof of Lemma~\ref{A:lem:omega}, $c\,\theta_k\le ck^2(\lambda_k-1)+\frac cNE(k)\le k^2\bigl(2+\frac{4.3}N\bigr)+E(k)$. A second, independent implementation encloses each of these $40$ intervals over the same parameter set inside the printed one.
\end{computation}

\begin{table}[ht]\centering\small
\begin{tabular}{rccc@{\qquad}rc}\toprule
$j$ & $K_j$ & $|R_j(3.5)|\le$ & & $m$ & $K_{R,m}$\\\midrule
1 & $[0.14734,\ 0.15208]$ & -- & & 1 & $[0.020521,\ 0.020574]$\\
2 & $[0.23862,\ 0.25455]$ & 0.6900 & & 2 & $[0.082084,\ 0.082295]$\\
3 & $[0.24507,\ 0.24845]$ & 0.06122 & & 3 & $[0.18468,\ 0.18517]$\\
4 & $[0.37752,\ 0.38145]$ & 0.04136 & & 4 & $[0.32832,\ 0.32920]$\\
5 & $[0.55795,\ 0.56309]$ & 0.03550 & & 5 & $[0.51300,\ 0.51438]$\\
6 & $[0.78129,\ 0.78804]$ & 0.03286 & & 6 & $[0.73869,\ 0.74073]$\\
7 & $[1.0463,\ 1.0551]$ & 0.03143 & & 7 & $[1.0054,\ 1.0083]$\\
8 & $[1.3527,\ 1.3638]$ & 0.03055 & & 8 & $[1.3131,\ 1.3170]$\\
9 & $[1.7002,\ 1.7140]$ & 0.02998 & & 9 & $[1.6618,\ 1.6669]$\\
10 & $[2.0888,\ 2.1056]$ & 0.02957 & & 10 & $[2.0515,\ 2.0580]$\\
11 & $[2.5183,\ 2.5385]$ & 0.02928 & & 11 & $[2.4822,\ 2.4903]$\\
12 & $[2.9888,\ 3.0129]$ & 0.02907 & & 12 & $[2.9539,\ 2.9639]$\\
13 & $[3.5002,\ 3.5285]$ & 0.02890 & & 13 & $[3.4665,\ 3.4787]$\\
14 & $[4.0524,\ 4.0856]$ & 0.02877 & & 14 & $[4.0200,\ 4.0347]$\\
15 & $[4.6455,\ 4.6839]$ & 0.02866 & & 15 & $[4.6145,\ 4.6321]$\\
16 & $[5.2795,\ 5.3237]$ & 0.02858 & & 16 & $[5.2498,\ 5.2707]$\\
17 & $[5.9542,\ 6.0048]$ & 0.02851 & & 17 & $[5.9260,\ 5.9507]$\\
18 & $[6.6697,\ 6.7274]$ & 0.02845 & & 18 & $[6.6431,\ 6.6721]$\\
19 & $[7.4259,\ 7.4913]$ & 0.02841 & & 19 & $[7.4010,\ 7.4348]$\\
20 & $[8.2229,\ 8.2967]$ & 0.02837 & & 20 & $[8.1997,\ 8.2389]$\\
\bottomrule\end{tabular}
\caption{Computation~\ref{A:comp:kballs}: the prefactor balls $K_j$ (left rows $j$), $K_{R,m}=K_{c+1-m}$ (right rows) and the upper bounds of $|R_j(3.5)|$, for every $u\in(0,1/2000]$ and $\tau\in[0,1]$ (outward rounded).}\label{A:tab:kballs}
\end{table}
\begin{table}[ht]\centering\small
\begin{tabular}{rcc}\toprule
$k$ & $c\,\theta_k$ (left; $k=1$: $c(y_1-3)$) & $c\,(1-\theta_{c+1-k})=c\,(v_k-k^2)$ (right)\\\midrule
1 & $[14.527,\ 14.622]$ & $[1.995,\ 2.007]$\\
2 & $[23.906,\ 24.067]$ & $[7.973,\ 8.026]$\\
3 & $[23.868,\ 24.110]$ & $[17.902,\ 18.059]$\\
4 & $[36.612,\ 37.045]$ & $[31.732,\ 32.106]$\\
5 & $[53.882,\ 54.700]$ & $[49.394,\ 50.168]$\\
6 & $[75.086,\ 76.563]$ & $[70.798,\ 72.246]$\\
7 & $[99.999,\ 102.514]$ & $[95.833,\ 98.341]$\\
8 & $[128.452,\ 132.514]$ & $[124.368,\ 128.457]$\\
9 & $[160.276,\ 166.543]$ & $[156.255,\ 162.594]$\\
10 & $[195.296,\ 204.595]$ & $[191.322,\ 200.755]$\\
11 & $[233.317,\ 246.663]$ & $[229.380,\ 242.943]$\\
12 & $[274.129,\ 292.745]$ & $[270.217,\ 289.160]$\\
13 & $[317.500,\ 342.839]$ & $[313.605,\ 339.410]$\\
14 & $[363.181,\ 396.945]$ & $[359.292,\ 393.696]$\\
15 & $[410.903,\ 455.061]$ & $[407.008,\ 452.022]$\\
16 & $[460.377,\ 517.188]$ & $[456.463,\ 514.392]$\\
17 & $[511.295,\ 583.324]$ & $[507.347,\ 580.811]$\\
18 & $[563.327,\ 653.470]$ & $[559.328,\ 651.282]$\\
19 & $[616.126,\ 727.625]$ & $[612.057,\ 725.811]$\\
20 & $[669.324,\ 805.790]$ & $[665.162,\ 804.404]$\\
\bottomrule\end{tabular}
\caption{Computation~\ref{A:comp:ctheta}: two-sided enclosures of the node offsets in units of $1/c$, for every $u\in(0,1/2000]$ and $\tau\in[0,1]$ (outward rounded).}\label{A:tab:ctheta}
\end{table}
\begin{table}[ht]\centering\scriptsize\setlength{\tabcolsep}{2pt}
\begin{tabular}{rcccccccccc}\toprule
$j\backslash k$ & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11\\\midrule
1 & $0.711$ & $0.106$ & $3.12_{-2}$ & $1.25_{-2}$ & $5.91_{-3}$ & $3.16_{-3}$ & $1.85_{-3}$ & $1.15_{-3}$ & $7.50_{-4}$ & $5.11_{-4}$\\
2 & -- & $0.212$ & $5.66_{-2}$ & $2.18_{-2}$ & $1.02_{-2}$ & $5.41_{-3}$ & $3.14_{-3}$ & $1.95_{-3}$ & $1.27_{-3}$ & $8.63_{-4}$\\
3 & $0.360$ & -- & $9.48_{-2}$ & $2.80_{-2}$ & $1.18_{-2}$ & $5.94_{-3}$ & $3.34_{-3}$ & $2.03_{-3}$ & $1.31_{-3}$ & $8.80_{-4}$\\
4 & $0.201$ & $0.259$ & -- & $7.64_{-2}$ & $2.45_{-2}$ & $1.11_{-2}$ & $5.88_{-3}$ & $3.45_{-3}$ & $2.18_{-3}$ & $1.45_{-3}$\\
5 & $0.164$ & $0.153$ & $0.184$ & -- & $6.58_{-2}$ & $2.25_{-2}$ & $1.07_{-2}$ & $5.92_{-3}$ & $3.60_{-3}$ & $2.33_{-3}$\\
6 & $0.148$ & $0.124$ & $0.109$ & $0.140$ & -- & $5.82_{-2}$ & $2.09_{-2}$ & $1.03_{-2}$ & $5.89_{-3}$ & $3.68_{-3}$\\
7 & $0.139$ & $0.111$ & $8.62_{-2}$ & $8.12_{-2}$ & $0.112$ & -- & $5.22_{-2}$ & $1.95_{-2}$ & $9.91_{-3}$ & $5.82_{-3}$\\
8 & $0.134$ & $0.103$ & $7.59_{-2}$ & $6.36_{-2}$ & $6.40_{-2}$ & $9.23_{-2}$ & -- & $4.74_{-2}$ & $1.82_{-2}$ & $9.50_{-3}$\\
9 & $0.131$ & $9.89_{-2}$ & $7.04_{-2}$ & $5.52_{-2}$ & $4.94_{-2}$ & $5.24_{-2}$ & $7.87_{-2}$ & -- & $4.34_{-2}$ & $1.71_{-2}$\\
10 & $0.129$ & $9.61_{-2}$ & $6.69_{-2}$ & $5.05_{-2}$ & $4.24_{-2}$ & $3.99_{-2}$ & $4.42_{-2}$ & $6.84_{-2}$ & -- & $4.00_{-2}$\\
11 & $0.127$ & $9.41_{-2}$ & $6.45_{-2}$ & $4.76_{-2}$ & $3.83_{-2}$ & $3.39_{-2}$ & $3.33_{-2}$ & $3.81_{-2}$ & $6.05_{-2}$ & --\\
12 & $0.126$ & $9.27_{-2}$ & $6.28_{-2}$ & $4.56_{-2}$ & $3.58_{-2}$ & $3.04_{-2}$ & $2.80_{-2}$ & $2.84_{-2}$ & $3.34_{-2}$ & $5.42_{-2}$\\
13 & $0.125$ & $9.16_{-2}$ & $6.15_{-2}$ & $4.41_{-2}$ & $3.41_{-2}$ & $2.82_{-2}$ & $2.49_{-2}$ & $2.37_{-2}$ & $2.47_{-2}$ & $2.97_{-2}$\\
14 & $0.124$ & $9.07_{-2}$ & $6.06_{-2}$ & $4.30_{-2}$ & $3.28_{-2}$ & $2.66_{-2}$ & $2.29_{-2}$ & $2.10_{-2}$ & $2.05_{-2}$ & $2.19_{-2}$\\
15 & $0.124$ & $9.00_{-2}$ & $5.98_{-2}$ & $4.22_{-2}$ & $3.18_{-2}$ & $2.55_{-2}$ & $2.16_{-2}$ & $1.92_{-2}$ & $1.80_{-2}$ & $1.80_{-2}$\\
16 & $0.123$ & $8.95_{-2}$ & $5.92_{-2}$ & $4.15_{-2}$ & $3.11_{-2}$ & $2.46_{-2}$ & $2.05_{-2}$ & $1.79_{-2}$ & $1.64_{-2}$ & $1.57_{-2}$\\
17 & $0.123$ & $8.90_{-2}$ & $5.87_{-2}$ & $4.09_{-2}$ & $3.05_{-2}$ & $2.40_{-2}$ & $1.98_{-2}$ & $1.70_{-2}$ & $1.53_{-2}$ & $1.43_{-2}$\\
18 & $0.123$ & $8.87_{-2}$ & $5.83_{-2}$ & $4.05_{-2}$ & $3.00_{-2}$ & $2.34_{-2}$ & $1.92_{-2}$ & $1.63_{-2}$ & $1.44_{-2}$ & $1.32_{-2}$\\
19 & $0.122$ & $8.83_{-2}$ & $5.79_{-2}$ & $4.01_{-2}$ & $2.96_{-2}$ & $2.30_{-2}$ & $1.87_{-2}$ & $1.58_{-2}$ & $1.38_{-2}$ & $1.24_{-2}$\\
20 & $0.122$ & $8.81_{-2}$ & $5.77_{-2}$ & $3.98_{-2}$ & $2.93_{-2}$ & $2.26_{-2}$ & $1.83_{-2}$ & $1.53_{-2}$ & $1.33_{-2}$ & $1.18_{-2}$\\
\bottomrule\end{tabular}
\par\medskip
\begin{tabular}{rccccccccc}\toprule
$j\backslash k$ & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20\\\midrule
1 & $3.61_{-4}$ & $2.62_{-4}$ & $1.95_{-4}$ & $1.48_{-4}$ & $1.14_{-4}$ & $8.91_{-5}$ & $7.09_{-5}$ & $5.71_{-5}$ & $4.65_{-5}$\\
2 & $6.08_{-4}$ & $4.40_{-4}$ & $3.27_{-4}$ & $2.48_{-4}$ & $1.91_{-4}$ & $1.50_{-4}$ & $1.19_{-4}$ & $9.58_{-5}$ & $7.80_{-5}$\\
3 & $6.15_{-4}$ & $4.43_{-4}$ & $3.28_{-4}$ & $2.48_{-4}$ & $1.91_{-4}$ & $1.49_{-4}$ & $1.18_{-4}$ & $9.49_{-5}$ & $7.71_{-5}$\\
4 & $9.96_{-4}$ & $7.11_{-4}$ & $5.22_{-4}$ & $3.93_{-4}$ & $3.01_{-4}$ & $2.35_{-4}$ & $1.86_{-4}$ & $1.49_{-4}$ & $1.21_{-4}$\\
5 & $1.59_{-3}$ & $1.12_{-3}$ & $8.12_{-4}$ & $6.05_{-4}$ & $4.61_{-4}$ & $3.58_{-4}$ & $2.82_{-4}$ & $2.26_{-4}$ & $1.83_{-4}$\\
6 & $2.44_{-3}$ & $1.69_{-3}$ & $1.22_{-3}$ & $8.96_{-4}$ & $6.78_{-4}$ & $5.22_{-4}$ & $4.10_{-4}$ & $3.26_{-4}$ & $2.63_{-4}$\\
7 & $3.72_{-3}$ & $2.51_{-3}$ & $1.77_{-3}$ & $1.29_{-3}$ & $9.64_{-4}$ & $7.37_{-4}$ & $5.74_{-4}$ & $4.55_{-4}$ & $3.65_{-4}$\\
8 & $5.70_{-3}$ & $3.71_{-3}$ & $2.55_{-3}$ & $1.83_{-3}$ & $1.35_{-3}$ & $1.02_{-3}$ & $7.85_{-4}$ & $6.17_{-4}$ & $4.93_{-4}$\\
9 & $9.10_{-3}$ & $5.56_{-3}$ & $3.68_{-3}$ & $2.56_{-3}$ & $1.86_{-3}$ & $1.39_{-3}$ & $1.06_{-3}$ & $8.23_{-4}$ & $6.52_{-4}$\\
10 & $1.61_{-2}$ & $8.72_{-3}$ & $5.41_{-3}$ & $3.63_{-3}$ & $2.56_{-3}$ & $1.87_{-3}$ & $1.41_{-3}$ & $1.09_{-3}$ & $8.52_{-4}$\\
11 & $3.71_{-2}$ & $1.52_{-2}$ & $8.35_{-3}$ & $5.25_{-3}$ & $3.56_{-3}$ & $2.54_{-3}$ & $1.88_{-3}$ & $1.43_{-3}$ & $1.11_{-3}$\\
12 & -- & $3.46_{-2}$ & $1.44_{-2}$ & $8.01_{-3}$ & $5.10_{-3}$ & $3.49_{-3}$ & $2.51_{-3}$ & $1.87_{-3}$ & $1.43_{-3}$\\
13 & $4.90_{-2}$ & -- & $3.24_{-2}$ & $1.36_{-2}$ & $7.69_{-3}$ & $4.94_{-3}$ & $3.41_{-3}$ & $2.48_{-3}$ & $1.86_{-3}$\\
14 & $2.67_{-2}$ & $4.48_{-2}$ & -- & $3.05_{-2}$ & $1.30_{-2}$ & $7.38_{-3}$ & $4.79_{-3}$ & $3.34_{-3}$ & $2.44_{-3}$\\
15 & $1.95_{-2}$ & $2.43_{-2}$ & $4.12_{-2}$ & -- & $2.88_{-2}$ & $1.24_{-2}$ & $7.10_{-3}$ & $4.64_{-3}$ & $3.26_{-3}$\\
16 & $1.60_{-2}$ & $1.77_{-2}$ & $2.22_{-2}$ & $3.81_{-2}$ & -- & $2.73_{-2}$ & $1.18_{-2}$ & $6.83_{-3}$ & $4.50_{-3}$\\
17 & $1.39_{-2}$ & $1.44_{-2}$ & $1.61_{-2}$ & $2.05_{-2}$ & $3.55_{-2}$ & -- & $2.59_{-2}$ & $1.13_{-2}$ & $6.59_{-3}$\\
18 & $1.26_{-2}$ & $1.25_{-2}$ & $1.31_{-2}$ & $1.48_{-2}$ & $1.90_{-2}$ & $3.32_{-2}$ & -- & $2.47_{-2}$ & $1.08_{-2}$\\
19 & $1.16_{-2}$ & $1.12_{-2}$ & $1.13_{-2}$ & $1.19_{-2}$ & $1.36_{-2}$ & $1.77_{-2}$ & $3.12_{-2}$ & -- & $2.36_{-2}$\\
20 & $1.09_{-2}$ & $1.03_{-2}$ & $1.01_{-2}$ & $1.03_{-2}$ & $1.10_{-2}$ & $1.27_{-2}$ & $1.66_{-2}$ & $2.94_{-2}$ & --\\
\bottomrule\end{tabular}
\caption{Computation~\ref{A:comp:kballs}: upper bounds of $s_2(j,k)=2\sup_{I_k}G_j\cdot\sup_{I_k}\Phi_t$, $I_k=[k^2,k^2+1]$, left rows $j$ and columns $k\ne j$, for every $u\in(0,1/2000]$ and $\tau\in[0,1]$. Entries rounded up; $a_{e}$ means $a\cdot10^{e}$.}\label{A:tab:s2L}
\end{table}
\begin{table}[ht]\centering\scriptsize\setlength{\tabcolsep}{2pt}
\begin{tabular}{rcccccccccc}\toprule
$m\backslash p$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10\\\midrule
1 & -- & $8.36_{-2}$ & $1.40_{-2}$ & $4.18_{-3}$ & $1.68_{-3}$ & $7.96_{-4}$ & $4.27_{-4}$ & $2.49_{-4}$ & $1.55_{-4}$ & $1.02_{-4}$\\
2 & $1.34$ & -- & $8.92_{-2}$ & $2.09_{-2}$ & $7.65_{-3}$ & $3.49_{-3}$ & $1.82_{-3}$ & $1.05_{-3}$ & $6.44_{-4}$ & $4.18_{-4}$\\
3 & $1.13$ & $0.452$ & -- & $8.07_{-2}$ & $2.26_{-2}$ & $9.29_{-3}$ & $4.61_{-3}$ & $2.57_{-3}$ & $1.55_{-3}$ & $9.92_{-4}$\\
4 & $1.07$ & $0.335$ & $0.255$ & -- & $7.15_{-2}$ & $2.23_{-2}$ & $9.93_{-3}$ & $5.23_{-3}$ & $3.05_{-3}$ & $1.92_{-3}$\\
5 & $1.05$ & $0.299$ & $0.175$ & $0.175$ & -- & $6.35_{-2}$ & $2.14_{-2}$ & $1.01_{-2}$ & $5.53_{-3}$ & $3.35_{-3}$\\
6 & $1.04$ & $0.282$ & $0.149$ & $0.113$ & $0.132$ & -- & $5.69_{-2}$ & $2.02_{-2}$ & $9.92_{-3}$ & $5.65_{-3}$\\
7 & $1.03$ & $0.273$ & $0.137$ & $9.31_{-2}$ & $8.20_{-2}$ & $0.106$ & -- & $5.14_{-2}$ & $1.90_{-2}$ & $9.65_{-3}$\\
8 & $1.02$ & $0.268$ & $0.130$ & $8.36_{-2}$ & $6.59_{-2}$ & $6.38_{-2}$ & $8.76_{-2}$ & -- & $4.68_{-2}$ & $1.79_{-2}$\\
9 & $1.02$ & $0.264$ & $0.126$ & $7.82_{-2}$ & $5.81_{-2}$ & $5.02_{-2}$ & $5.19_{-2}$ & $7.50_{-2}$ & -- & $4.30_{-2}$\\
10 & $1.02$ & $0.262$ & $0.123$ & $7.47_{-2}$ & $5.35_{-2}$ & $4.36_{-2}$ & $4.02_{-2}$ & $4.36_{-2}$ & $6.55_{-2}$ & --\\
11 & $1.02$ & $0.260$ & $0.121$ & $7.23_{-2}$ & $5.06_{-2}$ & $3.97_{-2}$ & $3.45_{-2}$ & $3.33_{-2}$ & $3.76_{-2}$ & $5.81_{-2}$\\
12 & $1.02$ & $0.258$ & $0.119$ & $7.06_{-2}$ & $4.86_{-2}$ & $3.72_{-2}$ & $3.11_{-2}$ & $2.83_{-2}$ & $2.84_{-2}$ & $3.29_{-2}$\\
13 & $1.01$ & $0.257$ & $0.118$ & $6.93_{-2}$ & $4.71_{-2}$ & $3.55_{-2}$ & $2.89_{-2}$ & $2.53_{-2}$ & $2.38_{-2}$ & $2.46_{-2}$\\
14 & $1.01$ & $0.257$ & $0.117$ & $6.83_{-2}$ & $4.60_{-2}$ & $3.42_{-2}$ & $2.73_{-2}$ & $2.33_{-2}$ & $2.12_{-2}$ & $2.05_{-2}$\\
15 & $1.01$ & $0.256$ & $0.117$ & $6.76_{-2}$ & $4.52_{-2}$ & $3.32_{-2}$ & $2.62_{-2}$ & $2.20_{-2}$ & $1.94_{-2}$ & $1.81_{-2}$\\
16 & $1.01$ & $0.255$ & $0.116$ & $6.69_{-2}$ & $4.45_{-2}$ & $3.25_{-2}$ & $2.54_{-2}$ & $2.10_{-2}$ & $1.82_{-2}$ & $1.65_{-2}$\\
17 & $1.01$ & $0.255$ & $0.116$ & $6.64_{-2}$ & $4.40_{-2}$ & $3.19_{-2}$ & $2.47_{-2}$ & $2.02_{-2}$ & $1.73_{-2}$ & $1.54_{-2}$\\
18 & $1.01$ & $0.255$ & $0.115$ & $6.60_{-2}$ & $4.36_{-2}$ & $3.14_{-2}$ & $2.42_{-2}$ & $1.96_{-2}$ & $1.66_{-2}$ & $1.46_{-2}$\\
19 & $1.01$ & $0.254$ & $0.115$ & $6.57_{-2}$ & $4.32_{-2}$ & $3.10_{-2}$ & $2.38_{-2}$ & $1.91_{-2}$ & $1.60_{-2}$ & $1.39_{-2}$\\
20 & $1.01$ & $0.254$ & $0.115$ & $6.54_{-2}$ & $4.29_{-2}$ & $3.07_{-2}$ & $2.34_{-2}$ & $1.87_{-2}$ & $1.56_{-2}$ & $1.34_{-2}$\\
\bottomrule\end{tabular}
\par\medskip
\begin{tabular}{rcccccccccc}\toprule
$m\backslash p$ & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20\\\midrule
1 & $6.91_{-5}$ & $4.88_{-5}$ & $3.54_{-5}$ & $2.63_{-5}$ & $2.00_{-5}$ & $1.54_{-5}$ & $1.21_{-5}$ & $9.59_{-6}$ & $7.73_{-6}$ & $6.29_{-6}$\\
2 & $2.84_{-4}$ & $1.99_{-4}$ & $1.44_{-4}$ & $1.07_{-4}$ & $8.07_{-5}$ & $6.22_{-5}$ & $4.88_{-5}$ & $3.88_{-5}$ & $3.12_{-5}$ & $2.54_{-5}$\\
3 & $6.67_{-4}$ & $4.65_{-4}$ & $3.34_{-4}$ & $2.47_{-4}$ & $1.86_{-4}$ & $1.43_{-4}$ & $1.12_{-4}$ & $8.85_{-5}$ & $7.11_{-5}$ & $5.78_{-5}$\\
4 & $1.27_{-3}$ & $8.71_{-4}$ & $6.21_{-4}$ & $4.55_{-4}$ & $3.42_{-4}$ & $2.62_{-4}$ & $2.04_{-4}$ & $1.61_{-4}$ & $1.29_{-4}$ & $1.05_{-4}$\\
5 & $2.16_{-3}$ & $1.47_{-3}$ & $1.04_{-3}$ & $7.49_{-4}$ & $5.58_{-4}$ & $4.25_{-4}$ & $3.29_{-4}$ & $2.59_{-4}$ & $2.07_{-4}$ & $1.68_{-4}$\\
6 & $3.52_{-3}$ & $2.33_{-3}$ & $1.61_{-3}$ & $1.16_{-3}$ & $8.50_{-4}$ & $6.42_{-4}$ & $4.95_{-4}$ & $3.88_{-4}$ & $3.08_{-4}$ & $2.49_{-4}$\\
7 & $5.65_{-3}$ & $3.60_{-3}$ & $2.43_{-3}$ & $1.71_{-3}$ & $1.25_{-3}$ & $9.28_{-4}$ & $7.09_{-4}$ & $5.52_{-4}$ & $4.37_{-4}$ & $3.51_{-4}$\\
8 & $9.32_{-3}$ & $5.58_{-3}$ & $3.62_{-3}$ & $2.49_{-3}$ & $1.78_{-3}$ & $1.31_{-3}$ & $9.88_{-4}$ & $7.63_{-4}$ & $6.00_{-4}$ & $4.78_{-4}$\\
9 & $1.69_{-2}$ & $8.97_{-3}$ & $5.47_{-3}$ & $3.61_{-3}$ & $2.51_{-3}$ & $1.82_{-3}$ & $1.36_{-3}$ & $1.04_{-3}$ & $8.05_{-4}$ & $6.38_{-4}$\\
10 & $3.97_{-2}$ & $1.59_{-2}$ & $8.62_{-3}$ & $5.34_{-3}$ & $3.57_{-3}$ & $2.52_{-3}$ & $1.84_{-3}$ & $1.39_{-3}$ & $1.07_{-3}$ & $8.37_{-4}$\\
11 & -- & $3.69_{-2}$ & $1.51_{-2}$ & $8.28_{-3}$ & $5.20_{-3}$ & $3.52_{-3}$ & $2.51_{-3}$ & $1.85_{-3}$ & $1.41_{-3}$ & $1.09_{-3}$\\
12 & $5.22_{-2}$ & -- & $3.44_{-2}$ & $1.43_{-2}$ & $7.95_{-3}$ & $5.05_{-3}$ & $3.46_{-3}$ & $2.48_{-3}$ & $1.85_{-3}$ & $1.42_{-3}$\\
13 & $2.93_{-2}$ & $4.74_{-2}$ & -- & $3.23_{-2}$ & $1.35_{-2}$ & $7.63_{-3}$ & $4.90_{-3}$ & $3.39_{-3}$ & $2.45_{-3}$ & $1.84_{-3}$\\
14 & $2.17_{-2}$ & $2.64_{-2}$ & $4.34_{-2}$ & -- & $3.04_{-2}$ & $1.29_{-2}$ & $7.34_{-3}$ & $4.76_{-3}$ & $3.31_{-3}$ & $2.42_{-3}$\\
15 & $1.80_{-2}$ & $1.94_{-2}$ & $2.40_{-2}$ & $4.00_{-2}$ & -- & $2.87_{-2}$ & $1.23_{-2}$ & $7.06_{-3}$ & $4.61_{-3}$ & $3.24_{-3}$\\
16 & $1.58_{-2}$ & $1.60_{-2}$ & $1.76_{-2}$ & $2.20_{-2}$ & $3.72_{-2}$ & -- & $2.72_{-2}$ & $1.18_{-2}$ & $6.80_{-3}$ & $4.47_{-3}$\\
17 & $1.43_{-2}$ & $1.39_{-2}$ & $1.44_{-2}$ & $1.60_{-2}$ & $2.03_{-2}$ & $3.47_{-2}$ & -- & $2.59_{-2}$ & $1.13_{-2}$ & $6.56_{-3}$\\
18 & $1.33_{-2}$ & $1.26_{-2}$ & $1.25_{-2}$ & $1.30_{-2}$ & $1.47_{-2}$ & $1.88_{-2}$ & $3.25_{-2}$ & -- & $2.46_{-2}$ & $1.08_{-2}$\\
19 & $1.25_{-2}$ & $1.16_{-2}$ & $1.12_{-2}$ & $1.13_{-2}$ & $1.19_{-2}$ & $1.36_{-2}$ & $1.75_{-2}$ & $3.06_{-2}$ & -- & $2.35_{-2}$\\
20 & $1.19_{-2}$ & $1.09_{-2}$ & $1.03_{-2}$ & $1.01_{-2}$ & $1.03_{-2}$ & $1.10_{-2}$ & $1.26_{-2}$ & $1.64_{-2}$ & $2.89_{-2}$ & --\\
\bottomrule\end{tabular}
\caption{Computation~\ref{A:comp:kballs}: upper bounds of $s'_2(m,p)=2\sup G_{c+1-m}\cdot\sup\Phi_t$, both suprema over $v\in[p^2,\,p^2+T'_p/1998]$ with $T'_p$ the upper end $\rho^+$ of the enclosure of $c(v_p-p^2)$ in Computation~\ref{A:comp:ctheta} (Table~\ref{A:tab:ctheta}, right, prints it rounded up), right rows $m$ and columns $p\ne m$, for every $u\in(0,1/2000]$ and $\tau\in[0,1]$. Entries rounded up; $a_{e}$ means $a\cdot10^{e}$.}\label{A:tab:s2R}
\end{table}
\begin{table}[ht]\centering\small
\begin{tabular}{rcc@{\qquad}rcc}\toprule
$j$ & $\Delta_j$ & $s_{jj}$ & $m$ & $S_m$ & $s'_{mm}$\\\midrule
1 & 1.495050 & 1.528169 & 1 & 0.751855 & 0.752423\\
2 & 0.497790 & 0.503879 & 2 & 0.189873 & 0.190018\\
3 & 0.046927 & 0.046980 & 3 & 0.085802 & 0.085869\\
4 & 0.041448 & 0.041512 & 4 & 0.049378 & 0.049417\\
5 & 0.030941 & 0.030993 & 5 & 0.032520 & 0.032546\\
6 & 0.023790 & 0.023834 & 6 & 0.023362 & 0.023382\\
7 & 0.019069 & 0.019106 & 7 & 0.017841 & 0.017857\\
8 & 0.015856 & 0.015890 & 8 & 0.014259 & 0.014272\\
9 & 0.013591 & 0.013621 & 9 & 0.011804 & 0.011815\\
10 & 0.011940 & 0.011970 & 10 & 0.010048 & 0.010058\\
11 & 0.010705 & 0.010733 & 11 & 0.008751 & 0.008760\\
12 & 0.009757 & 0.009785 & 12 & 0.007765 & 0.007774\\
13 & 0.009017 & 0.009045 & 13 & 0.007000 & 0.007008\\
14 & 0.008428 & 0.008456 & 14 & 0.006395 & 0.006403\\
15 & 0.007954 & 0.007983 & 15 & 0.005910 & 0.005918\\
16 & 0.007570 & 0.007600 & 16 & 0.005519 & 0.005527\\
17 & 0.007259 & 0.007290 & 17 & 0.005202 & 0.005210\\
18 & 0.007014 & 0.007046 & 18 & 0.004953 & 0.004961\\
19 & 0.006850 & 0.006884 & 19 & 0.004785 & 0.004794\\
20 & 0.006931 & 0.006970 & 20 & 0.004859 & 0.004869\\
\bottomrule\end{tabular}
\caption{Computation~\ref{A:comp:kballs}(v): the diagonal second-order bounds, left rows $j$ and right rows $m$, for every $u\in(0,1/2000]$ and $\tau\in[0,1]$ (upper ends of the ball enclosures, rounded up).}\label{A:tab:diag}
\end{table}

\section{Entries of the cell matrix}\label{B:sec}

\paragraph{Overview.} This appendix bounds the window entries $m_{jk}$ of Theorem~\ref{thm:box}. The residual is a sum of dipoles $D_{jk}=\int_{I_k}(\widetilde S-S)R_j$ over the cells of the nodes (Lemma~\ref{B:lem:dipole}), and the cell identity (Lemma~\ref{B:lem:cellid}) writes each dipole through cell integrals of $R_j$. The entries are bounded in three regimes: in the far columns of the layer rows by the cell envelope (Proposition~\ref{B:prop:env}, Theorems~\ref{B:thm:farl} and~\ref{B:thm:farr}) and the far window factor (Lemma~\ref{B:lem:lambdaf}); in the middle rows by the cell identity and the dipole, sliver and diagonal lemmas, which give the Schur row sums (Lemma~\ref{B:lem:schur}), the zone-weighted sums (Lemma~\ref{B:lem:lambdau}) and the neighbor-cell extra (Lemma~\ref{B:lem:nbrextra}); and near the two ends by enclosures of the $20\times20$ sections and the $4\times4$ block (Computations~\ref{B:comp:sections} and~\ref{B:comp:ninv}).

Throughout this appendix $c\ge1998$, $N=c+1$, $u=1/(c+2)$ and $n=n_{c+1}$; the statements are proved for every integer $c\ge1998$ at $u=1/(c+2)$, $n=n_{c+1}$ (Section~\ref{sec:uniform}), and the computations run over every $u\in(0,1/2000]$ and every $\tau\in[0,1]$. The nodes $y_1<\dots<y_c$ are those of the pinned member (Definition~\ref{def:member}) with the parameters of Lemma~\ref{A:lem:box}; $a_k=\lfloor y_k\rfloor$, $I_k=[a_k,a_k+1]$, $\theta_k=y_k-a_k$, and $\sigma_k$ is the value of $S$ just left of $y_k$. By Lemma~\ref{A:lem:cell} and Lemma~\ref{A:lem:nodepos} the nodes lie in distinct cells, $3\le a_1$ and $a_c\le n-1$, and $\theta_k\in[0,1)$. The value $\theta_k=0$ (a node at an integer) is not excluded for the middle nodes (nothing in the proofs rules it out); the layer nodes have $\theta_k\in(0,1)$ (Lemma~\ref{A:lem:cell}). When $\theta_k=0$, $S$ is constant on the interiors of $I_k$ and of $I_k-1$, so $D_{jk}=0$ for every $j$ (Lemma~\ref{B:lem:dipole}), and every bound below on $D_{jk}$ that carries a factor $\theta_k$ holds trivially. We write $\widetilde S(t)=\int_{\lfloor t\rfloor}^{\lfloor t\rfloor+1}S$ for the cell average of $S$, and
\[
\rh_j(y)=\int_0^n\widetilde S\,R_j=F_j(y),\qquad D_{jk}=\int_{I_k}(\widetilde S-S)\,R_j .
\]
By Lemma~\ref{A:lem:cf}, for $t\in(0,n)$ off the nodes,
\begin{equation}\label{B:eq:cf}
|R_j(t)|=G_j(t)\,|\sin2\Phi(t)|,
\end{equation}
where $\Phi$ is the phase of Definition~\ref{def:member} read as a function of $t=n\sin^2(\varphi/2)$, increasing in $t$, with $2\Phi(y_k)=(k+2)\pi$, and $G_j>0$ is the amplitude of Lemma~\ref{A:lem:cf}, finite and continuous on $(0,n)\setminus\{1,3,y_j\}$. We write $\Phi_t=d\Phi/dt=2\Phi_\varphi/(n\sin\varphi)$ and, for a set $W\subset(0,n)$, $G^*_j(W)=\sup_WG_j$ and $\Phi^*_t(W)=\sup_W\Phi_t$.

\subsection{Dipoles}

\begin{lemma}[dipole]\label{B:lem:dipole}
Let $y_1<\dots<y_c$ lie in distinct unit cells $I_k=[a_k,a_k+1]$ with $a_k\in\Z$, $3\le a_1$, $y_1>3$, $a_c\le n-1$, $\theta_k=y_k-a_k\in[0,1)$, let $S$ be the $\pm1$ function on $[0,n]$ that is $+1$ on $[0,1)$ and changes sign at $1,3,y_1,\dots,y_c$, and assume $\int_0^nS\,p=0$ for every polynomial $p$ of degree $<c$. Then for every $j$
\[
\rh_j(y)=\sum_{k=1}^cD_{jk},\qquad D_{jk}=\sigma_k\,\theta_k(1-\theta_k)\int_{I_k}T_k\,R_j',
\]
where $T_k$ is the tent function on $I_k$ with peak at $y_k$ and $\int T_k=1$. Consequently $|D_{jk}|\le\theta_k(1-\theta_k)\max_{I_k}|R_j'|$; in particular $D_{jk}=0$ if $\theta_k=0$.
\end{lemma}

\begin{proof}
Since $R_j$ has degree $c-1<c$, $\int_0^nS R_j=0$, so $\rh_j(y)=\int_0^n(\widetilde S-S)R_j$. The pins $1$ and $3$ are integers and $a_1\ge3$, so on every cell other than $I_1,\dots,I_c$ no node lies in the interior (a node with $\theta_k=0$ is an end point of $I_k-1$), $S$ is constant on the interior, and $\widetilde S-S=0$ almost everywhere; hence $\rh_j(y)=\sum_kD_{jk}$. On $I_k$, $S=\sigma_k$ on $[a_k,y_k)$ (empty if $\theta_k=0$) and $-\sigma_k$ on $(y_k,a_k+1]$, so $\widetilde S=\sigma_k(2\theta_k-1)$ and
\[
\widetilde S-S=\sigma_k(2\theta_k-2)\ \text{on }[a_k,y_k),\qquad \widetilde S-S=2\sigma_k\theta_k\ \text{on }(y_k,a_k+1],
\]
with integral $\theta_k(2\theta_k-2)+(1-\theta_k)2\theta_k=0$. Let $E(t)=\int_{a_k}^t(\widetilde S-S)$. Then $E(a_k)=E(a_k+1)=0$, $E$ is linear on both sides of $y_k$, and $E(y_k)=-2\sigma_k\theta_k(1-\theta_k)$. A tent of height $h$ on a base of length $1$ has area $h/2$, so $T_k$ has height $2$ and $E=-\sigma_k\theta_k(1-\theta_k)T_k$. Integration by parts gives $D_{jk}=-\int_{I_k}E\,R_j'=\sigma_k\theta_k(1-\theta_k)\int_{I_k}T_kR_j'$, and $\int T_k=1$, $T_k\ge0$ give the bound. If $\theta_k=0$, then $E\equiv0$ and $D_{jk}=0$ (the tent $T_k$ then has its peak at $a_k$).
\end{proof}

The hypotheses of Lemma~\ref{B:lem:dipole} hold for the nodes of the pinned member: the orthogonality is Definition~\ref{def:member}, the cell structure is Lemmas~\ref{A:lem:cell} and~\ref{A:lem:nodepos}.

\begin{lemma}[dipole, absolute form]\label{B:lem:dipoleabs}
In the setting of Lemma~\ref{B:lem:dipole}, for every $k\ne j$,
\[
|D_{jk}|=2(1-\theta_k)\int_{a_k}^{y_k}|R_j|+2\theta_k\int_{y_k}^{a_k+1}|R_j| .
\]
\end{lemma}

\begin{proof}
The zeros of $R_j$ are the nodes $y_i$, $i\ne j$; they are simple and lie one in each cell $I_i$, at a point of $[a_i,a_i+1)$. If $\theta_k=0$, both sides of the identity vanish ($D_{jk}=0$ by Lemma~\ref{B:lem:dipole}, and $[a_k,y_k]$ is a point). If $\theta_k>0$, then for $k\ne j$ the only zero of $R_j$ in the interior of $I_k$ is $y_k$, and $R_j$ changes sign there and nowhere else in the interior of $I_k$. By the proof of Lemma~\ref{B:lem:dipole}, $\widetilde S-S$ equals $-2\sigma_k(1-\theta_k)$ on $[a_k,y_k)$ and $2\sigma_k\theta_k$ on $(y_k,a_k+1]$, so it also changes sign exactly at $y_k$. Hence $(\widetilde S-S)R_j$ has one sign on $I_k$, $|D_{jk}|=\int_{I_k}|\widetilde S-S|\,|R_j|$, and $|\widetilde S-S|$ equals $2(1-\theta_k)$ and $2\theta_k$ on the two parts.
\end{proof}

\begin{lemma}[dipole envelope]\label{B:lem:dipoleenv}
For the nodes of the pinned member, every $k\ge2$ and every $j\ne k$,
\[
|D_{jk}|\le2\theta_k(1-\theta_k)\,G^*_j(I_k)\,\Phi^*_t(I_k),
\]
and both suprema are finite.
\end{lemma}

\begin{proof}
For $k\ge2$, $I_k\subset[4,n-1]$ by Lemma~\ref{A:lem:cell} ($y_2\in[4,5]$, $y_c\in[n-2,n-1]$), so $t-1$, $t-3$ and $\sin\varphi$ stay away from $0$ on $I_k$, and $y_j\notin I_k$; hence $G^*_j(I_k)<\infty$, and $\Phi_t$ is continuous on $I_k$. For $t\in I_k$, since $2\Phi(y_k)=(k+2)\pi$ and $|\sin x|\le|x|$,
\[
|\sin2\Phi(t)|=|\sin(2\Phi(t)-2\Phi(y_k))|\le2|\Phi(t)-\Phi(y_k)|\le2\Phi^*_t(I_k)\,|t-y_k|,
\]
so by \eqref{B:eq:cf} $|R_j(t)|\le2G^*\Phi^*|t-y_k|$ on $I_k$ (with $G^*=G^*_j(I_k)$, $\Phi^*=\Phi^*_t(I_k)$). Lemma~\ref{B:lem:dipoleabs} then gives
\[
|D_{jk}|\le4G^*\Phi^*\Bigl[(1-\theta_k)\frac{\theta_k^2}2+\theta_k\frac{(1-\theta_k)^2}2\Bigr]=2G^*\Phi^*\theta_k(1-\theta_k).\qedhere
\]
\end{proof}

The bound uses $\sin2\Phi(y_k)=0$, so it holds at the member's own nodes $y$; this is the only place where it is used.

\begin{lemma}[sliver dipole]\label{B:lem:dipsliver}
Let $\theta_1=y_1-3$ (so $I_1=[3,4]$ by Lemma~\ref{A:lem:cell}). For every $j=1,\dots,c$,
\[
|D_{j1}|\le2\theta_1\Bigl(\sup_{[3,y_1]}|R_j|+\int_3^4|R_j|\Bigr).
\]
\end{lemma}

\begin{proof}
By the formula for $\widetilde S-S$ on $I_1$ in the proof of Lemma~\ref{B:lem:dipole} and the triangle inequality,
\[
|D_{j1}|\le\int_{I_1}|\widetilde S-S|\,|R_j|=2(1-\theta_1)\int_3^{y_1}|R_j|+2\theta_1\int_{y_1}^4|R_j|\le2\theta_1\sup_{[3,y_1]}|R_j|+2\theta_1\int_3^4|R_j|,
\]
using $\int_3^{y_1}|R_j|\le\theta_1\sup_{[3,y_1]}|R_j|$ and $1-\theta_1\le1$.
\end{proof}

\subsection{The cell envelope}

We use the scaled unknowns of Lemma~\ref{A:lem:box}: $\varepsilon=Xu^2$ with $X\le4.973$, $r=1+\varepsilon$, $\eta=\pi eu$ with $e\in[1.7320,1.7356]$, and $\nu:=nu^2\in[4/\pi^2,0.4052864]$, so $n\ge4/(\pi^2u^2)$. Write $w(\varphi)=\varphi/(\pi u)$ and $w'(\varphi)=(\pi-\varphi)/(\pi u)$, $w_k=w(\varphi_{k+2})$ (the node $y_k$) and, in the mirror index, $w'_m=w'(\varphi_{c+3-m})$ (the node $y_{c+1-m}$, mirror position $v_m=n-y_{c+1-m}$), and $\sigma_\eta=\sin^2(\eta/2)$. By Lemma~\ref{A:lem:cf} and Computation~\ref{A:comp:kballs}, with
\[
D(\varphi)=\prod_\pm\bigl(\varepsilon^2+4r\sin^2\tfrac{\varphi\pm\eta}2\bigr),
\]
the amplitude in \eqref{B:eq:cf} is $G_j(t)=K_jD(\varphi)/(u^3\sin\varphi\,(t-1)(t-3)|t-y_j|)$, where $K_j>0$ is the prefactor of row $j$, enclosed for the left rows $j\le20$ and the right rows $j=c+1-m$, $m\le20$ (there written $K_R$) in Computation~\ref{A:comp:kballs}.

\begin{proposition}[cell envelope]\label{B:prop:env}
For every $u\in(0,1/2000]$ and every $\tau\in[0,1]$:
\begin{enumerate}[(a)]
\item $\Phi_\varphi>(c+1)/2$ on $[0,\pi]$, and $\Phi_\varphi\le(c+1)/2+0.0077\le1/(2u)$ for $\varphi\in[19\pi u,\pi]$.
\item For $20\le k\le c-1$: $w_{k+1}-w_k\ge1$ and $w_k\ge k-0.00006$; on the right, for $20\le m\le c-20$, $w'_{m+1}-w'_m\ge1$ and $w'_m\ge m-0.0001$. Distinct nodes $y_k$, $21\le k\le c-20$, are more than $1$ apart.
\item For $\varphi\ge19\pi u$ (in particular for every $t\in[362,n)$),
\[\Phi_t\le1/(2u\sqrt{t(n-t)})\le\pi/(4\sqrt{t(1-t/n)}).\]
\item $D=16r^2(t/n-\sigma_\eta)^2+8r\varepsilon^2[(t/n)(1-\sigma_\eta)+(1-t/n)\sigma_\eta]+\varepsilon^4$; hence $D\le16r^2(t/n)^2(1+\delta)$ for $t/n\ge\sigma_\eta/2$ and $D\le16r^2(1+\delta)$ for every $t$, with $\delta=1.01\cdot10^{-5}$.
\item (Cell bound.) If $y_k\in I_k$ and $j\ne k$ (for $k=1$, $I_1=[3,4]$, $G^*_j(I_1)$ is infinite because of the factor $1/(t-3)$, so the bound is empty there; the sliver cell is treated by Lemma~\ref{B:lem:sliver}), then $|\sin2\Phi(t)|\le\min(1,2\Phi^*_t(I_k)|t-y_k|)$ on $I_k$, and
\[
\int_{I_k}|R_j|\le\bigl(\theta_k^2+(1-\theta_k)^2\bigr)G^*_j(I_k)\Phi^*_t(I_k)\le G^*_j(I_k)\Phi^*_t(I_k).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(a) With $A$ as in Definition~\ref{def:member}, $A'(\psi)=(r\cos\psi-1)/(\varepsilon^2+4r\sin^2(\psi/2))=-\frac12+\varepsilon(1+\varepsilon/2)/(\varepsilon^2+4r\sin^2(\psi/2))$, because $r\cos\psi-1=\varepsilon-2r\sin^2(\psi/2)$. So $\Phi_\varphi=(c+3)/2+A'(\varphi-\eta)+A'(\varphi+\eta)>(c+1)/2$, and $\Phi_\varphi\le(c+1)/2+\frac{\varepsilon(1+\varepsilon/2)}{4r}(1/S_-+1/S_+)$ with $S_\mp=\sin^2((\varphi\mp\eta)/2)$. For $\varphi\ge19\pi u$, $\sin x\ge2x/\pi$ on $[0,\pi/2]$ and concavity of $\sin$ give $S_-\ge(17.2u)^2$, $S_+\ge(19u)^2$, so $\frac{\varepsilon(1+\varepsilon/2)}{4r}\le1.2434u^2$ and $1/S_-+1/S_+\le0.006151u^{-2}$; the excess is at most $1.2434\cdot0.006151\le0.0077<\frac12=\frac1{2u}-\frac{c+1}2$.

(b) $\Phi(\varphi_{k+3})-\Phi(\varphi_{k+2})=\pi/2$. For $k\ge20$ the interval lies in $\varphi\ge19\pi u$ (by $w_{20}\ge19.99994$, Computation~\ref{A:comp:kballs}), so by (a) $\pi/2\le(\varphi_{k+3}-\varphi_{k+2})/(2u)$, i.e.\ $w_{k+1}-w_k\ge1$, and $w_k\ge w_{20}+(k-20)\ge k-0.00006$. The mirror statement is the same argument with $w'_{20}\ge19.9999$ (\repo{far-rows} encloses $w'_{20}\ge19.999907$). In $t$, the distance of consecutive nodes is at least $(\pi/2)/\max\Phi_t>1$ by (c).

(c) $dt/d\varphi=\frac n2\sin\varphi=\sqrt{t(n-t)}$, so $\Phi_t=\Phi_\varphi/\sqrt{t(n-t)}\le1/(2u\sqrt{t(n-t)})$ by (a); and $u\sqrt n=\sqrt\nu\ge2/\pi$. For $t\ge362$: $n\sin^2(19q)=\sin^2(19q)/\sigma^2+\tau\sin^2(19q)\le361+(19q)^2<362$ with $q=\pi u/2$, so $t\ge362$ implies $\varphi\ge19\pi u$.

(d) The identity follows from $\sin(\alpha-\beta)\sin(\alpha+\beta)=\sin^2\alpha-\sin^2\beta$ with $\sin^2(\varphi/2)=t/n$. For $t/n\ge\sigma_\eta/2$ the two $\varepsilon$-terms are at most $1.01\cdot10^{-5}\cdot16r^2(t/n)^2$, because $\varepsilon^2n\le1.0023\cdot10^{-5}$; the second bound is the same with $t/n\le1$.

(e) $2\Phi(y_k)=(k+2)\pi$, so the mean value theorem gives the first claim, as in the proof of Lemma~\ref{B:lem:dipoleenv}. Then $\int_{I_k}|R_j|\le2G^*\Phi^*\int_{I_k}|t-y_k|\,dt=G^*\Phi^*(\theta_k^2+(1-\theta_k)^2)$.
\end{proof}

The constant $\delta=1.01\cdot10^{-5}$ in (d) is attained near $t/n=\sigma_\eta/2$ at $u=10^{-3}$; for $t\ge1.51$ it may be replaced by $10^{-6}$, and every use below has $t\ge4$.

\begin{corollary}[amplitude bounds]\label{B:cor:amp}
Let $u\le1/2000$, $\tau\in[0,1]$, and put $\kappa=r^2(1+\delta)$.
\begin{enumerate}[(i)]
\item (Left rows, $t\le n/2$.) For $t\ge\max(362,n\sigma_\eta/2)$, $t\le n/2$ and $t>y_j$:
\[G_j(t)\le\pi^3K_j\kappa\sqrt2\,\frac{t^{3/2}}{(t-1)(t-3)(t-y_j)},\qquad\Phi_t\le\frac\pi4\sqrt{\frac2t},\]
both decreasing in $t$. Hence for $j\le20$, $k\ge21$ and $y_k+1\le n/2$,
\[
\int_{I_k}|R_j|\le\widehat H_j(y_k-1),\qquad \widehat H_j(t)=\frac{\pi^4}2K_j\kappa\,\frac{t}{(t-1)(t-3)(t-y_j)}.
\]
\item (End region, $t\ge n/2-3$.) $G_j(t)\le1.0021\,\pi^3K_j\kappa\,(n/2-1)^{-3/2}\sqrt n\,(n-t)^{-1/2}$ for $j\le20$.
\item (Mirror form, $t>3$.) $G_j(t)\le8K_j\kappa\,n/(u^3\sqrt{t(n-t)}\,(t-1)(t-3)|(n-t)-(n-y_j)|)$.
\end{enumerate}
\end{corollary}

\begin{proof}
$\sin\varphi=2\sqrt{(t/n)(1-t/n)}$ and $u^3n^{3/2}=\nu^{3/2}\ge(2/\pi)^3$. (i) By (d), $D\le16r^2(1+\delta)t^2/n^2$; with $1-t/n\ge\frac12$ this gives the bound on $G_j$, and (c) gives the bound on $\Phi_t$. Each is decreasing because $\frac{3}{2t}<\frac1{t-1}+\frac1{t-3}+\frac1{t-y_j}$. By (b) and (e), $\int_{I_k}|R_j|\le G^*_j(I_k)\Phi^*_t(I_k)$ is at most the product of the two bounds at the left end $a_k\ge y_k-1$ of $I_k$, which is $\widehat H_j(y_k-1)$ ($\pi^3\sqrt2\cdot\frac\pi4\sqrt2=\pi^4/2$). (ii) By (d) $D\le16r^2(1+\delta)(t/n)^2$, which gives $G_j(t)\le\pi^3K_j\kappa\sqrt n\,(n-t)^{-1/2}t^{3/2}/((t-1)(t-3)(t-y_j))$, and, with $T=n/2-3$, the supremum over $t\ge T$ of $t^{3/2}/((t-1)(t-3)(t-y_j))=t^{-3/2}/((1-1/t)(1-3/t)(1-y_j/t))$ divided by $(n/2-1)^{-3/2}$ is at most $((n/2-1)/T)^{3/2}/((1-1/T)(1-3/T)(1-401/T))$ for $y_j\le401$; this decreases in $n$, and at $n=1/\sin^2(\pi u/2)$, $u=10^{-3}$, it is at most $1.002018\le1.0021$ (Computation~\ref{B:comp:lambdaf}). (iii) is the same computation in the mirror variable with $D\le16r^2(1+\delta)$.
\end{proof}

\begin{lemma}[window envelope]\label{B:lem:winenv}
Let $k\ge2$, $j\ne k$, $0<b<1$, and let $J=[a,a+1]$, $a\in\Z$, be a unit cell that meets the window $[y_k-b,y_k+b]$, with $y_j\notin J$ and $J\subset[4,n-1]$. Then
\[
\int_J|R_j|\le(1+2b)\,G^*_j(J)\,\Phi^*_t(I_k\cup J).
\]
\end{lemma}

\begin{proof}
Since $b<1$, $J$ is $I_k-1$, $I_k$ or $I_k+1$. For $J=I_k$ this is Proposition~\ref{B:prop:env}(e). If $J=I_k+1$, meeting the window forces $1-\theta_k\le b$. On $J$, $|\sin2\Phi(t)|=|\sin(2\Phi(t)-2\Phi(y_k))|\le2\Phi^*_t(I_k\cup J)|t-y_k|$, and $\int_J|t-y_k|\,dt=(1-\theta_k)+\frac12\le b+\frac12$; with \eqref{B:eq:cf} this gives the claim. $J=I_k-1$ is symmetric, with $\theta_k\le b$.
\end{proof}

Lemma~\ref{B:lem:winenv} bounds $\int_J|R_j|$ for $j\ne k$ only; it is not used for diagonal entries or for the cell $[n-1,n]$. For a column $k$ whose window meets two cells, the window entry is the larger of the two cell entries:

\begin{remark}\label{B:rem:twocells}
In Theorem~\ref{thm:box}, $\int_{\xh_k}^{x_k}(\Rt_j-\delta_{jk})=\operatorname{sign}(x_k-\xh_k)\sum_a(\Rbar_j(a)-\delta_{jk})\ell_a$ with $\ell_a=|[\xh_k,x_k]\cap[a,a+1]|$ and $\sum_a\ell_a=|x_k-\xh_k|\le b_k$. So the quantity the criterion needs is at most $\max_a|\Rbar_j(a)-\delta_{jk}|\,b_k=m_{jk}b_k$, the maximum over the cells $a$ that meet $W_k$, with $\delta_{jk}$ included in each cell.
\end{remark}

\subsection{Far columns of the layer rows}

\begin{theorem}[far columns, left rows]\label{B:thm:farl}
For every $u\in(0,1/2000]$, every $\tau\in[0,1]$ and every $j=1,\dots,20$,
\[
\sum_{k\ge21}\int_{I_k}|R_j|\le B_j,
\]
with $B_1=0.00242$, $B_{19}=0.14195$ and $\max_jB_j=B_{20}=0.17658$ (Computation~\ref{B:comp:far}).
\end{theorem}

\begin{proof}
Let $u_0=10^{-3}$, $y_k^{\rm lo}=(k-0.01)^2\sinc^2(\pi u_0(k-0.01)/2)$, $\mathrm{coef}_j=\frac{\pi^4}2K_j\kappa$, so that $\widehat H_j(t)=\mathrm{coef}_j\,t/((t-1)(t-3)(t-y_j))$. By Proposition~\ref{B:prop:env}(b), $w_k\ge k-0.01$ for $k\ge20$, and $y_k=n\sin^2(\pi uw_k/2)=\frac{\nu\pi^2}4w_k^2\sinc^2(\pi uw_k/2)\ge w_k^2\sinc^2(\pi u_0w_k/2)\ge y_k^{\rm lo}$ for $21\le k\le400$ ($w\mapsto w^2\sinc^2(\pi u_0w/2)$ increases for $w\le1/u_0$, and $\sinc$ decreases on $[0,\pi]$). Also $w_{k+1}-w_k\le1+1.002u_0$ (by Proposition~\ref{B:prop:env}(a), consecutive angles differ by less than $\pi/(c+1)$), so $w_{400}\le w_{20}+380(1+1.002u_0)$ and $y_{400}/n\le\sin^2(\pi u_0w_{400}/2)\le0.346091$; with $1/n\le\sin^2(\pi u/2)$ this gives $y_k+1\le n/2$ for every $k\le400$. Split the columns $k\ge21$ into three groups. (1) $21\le k\le400$: by Corollary~\ref{B:cor:amp}(i) and since $\widehat H_j$ is decreasing for $t>\max(3,y_j)$, $\int_{I_k}|R_j|\le\widehat H_j(y_k^{\rm lo}-1)$. (2) $k>400$ with $y_k+1\le n/2$: for two such consecutive nodes, $\pi/2=\Phi(y_{k})-\Phi(y_{k-1})\le(y_k-y_{k-1})\max\Phi_t$ and $\Phi_t\le\pi/(4\sqrt{t/2})$ on $[y_{k-1},y_k]$ (Proposition~\ref{B:prop:env}(c)), so $y_k-y_{k-1}\ge\sqrt{2y_{k-1}}\ge\gamma:=\sqrt{2y_{400}^{\rm lo}}$; since $\widehat H_j$ decreases, $\widehat H_j(y_k-1)\le\gamma^{-1}\int_{y_{k-1}-1}^{y_k-1}\widehat H_j$, and the group contributes at most
\[
\gamma^{-1}\int_T^\infty\widehat H_j\le\frac{\mathrm{coef}_j}{\gamma\,T(1-1/T)(1-3/T)(1-y_j/T)},\qquad T=y_{400}^{\rm lo}-1,
\]
because $t^2\cdot t/((t-1)(t-3)(t-y_j))$ decreases in $t$. (3) Cells with $y_k+1>n/2$: they lie in $t\ge n/2-2$, where $|\sin2\Phi|\le1$ and, as in Corollary~\ref{B:cor:amp}(ii), $G_j(t)\le\pi^3K_j\kappa\sqrt n\,(n-t)^{-1/2}f_j(t)$ with $f_j(t)=t^{3/2}/((t-1)(t-3)(t-y_j))\le T_0^{-3/2}/((1-1/T_0)(1-3/T_0)(1-y_j/T_0))$ for $t\ge T_0=n/2-2$. The cells are disjoint and at most $c<N$ in number, so $\int(n-t)^{-1/2}\le2\sqrt N$ over their union, and the group contributes at most
\[
\pi^3K_j\kappa\sqrt n\cdot2\sqrt N\cdot T_0^{-3/2}/\bigl((1-1/T_0)(1-3/T_0)(1-y_j/T_0)\bigr).
\]
With $n\in[1/s^2,1/s^2+1]$, $s=\sin(\pi u/2)$, $N<1/u$, this is at most its value with $\sqrt n\to\sqrt{1+s^2}/s$, $T_0\to1/(2s^2)-2$, $\sqrt N\to u^{-1/2}$; that expression increases in $u$ (the factor $s^2u^{-1/2}$ has logarithmic derivative $\pi\cot(\pi u/2)-1/(2u)>0$, and the other factors are increasing), so its value at $u=u_0$ bounds every $u\le u_0$. Groups (1) and (2) are also largest at $u=u_0$ ($\kappa$ increases in $u$; $y_k^{\rm lo}$ is taken at $u_0$, and $K_j$, $y_j$ are taken from their balls for $u\le1/2000$). Since $1/2000<u_0$, the bounds hold for every $u\le1/2000$. The three groups sum to $B_j$.
\end{proof}

\begin{theorem}[far columns, right rows]\label{B:thm:farr}
For every $u\in(0,1/2000]$, every $\tau\in[0,1]$ and every $m=1,\dots,20$, with $j=c+1-m$,
\[
\sum_{k\le c-20}\int_{I_k}|R_j|\le B^R_m,
\]
with $B^R_m$ increasing in $m$ from $B^R_1=0.00004$ to $B^R_{19}=0.02483$ and $B^R_{20}=0.03692$ (Computation~\ref{B:comp:far}).
\end{theorem}

\begin{proof}
Write $y'_m=n-y_{c+1-m}$ (so $y'_m\le401$ for $m\le20$ by Lemma~\ref{A:lem:cell}), $t'=n-t$, $u_0=10^{-3}$, $K=K_{c+1-m}$, and recall $n\ge1/\sin^2(\pi u/2)\ge4/(\pi^2u^2)$, $u^4n^2=\nu^2\ge16/\pi^4$. Every column $k\le c-20$ lies in one of five groups; for each group we give a bound that is uniform in $u\le1/2000$ (each is a function of $u$ that increases in $u$, with the scaled quantities replaced by the ends of their boxes for $u\le1/2000$, and is evaluated at $u_0>1/2000$).
(P1) Columns $k=2,\dots,20$, cells $[k^2,k^2+1]$: $|\sin2\Phi|\le1$, $D\le16r^2(1+\delta)(t/n)^2$ and $\sin\varphi=2\sqrt{(t/n)(1-t/n)}$ give $G_j\le\pi^3K\kappa\,t^{3/2}/(\sqrt{1-t/n}\,(t-1)(t-3)(y_j-t))$, with $t/n\le401/n$ and $y_j-t\ge n-y'_m-401$. The group contributes at most $\pi^3K\kappa\,(1-401/n)^{-1/2}(n-y'_m-401)^{-1}\sum_{k=2}^{20}\int_{k^2}^{k^2+1}t^{3/2}/((t-1)(t-3))\,dt$; the integrand decreases for $t>3$, and the integrals are bounded by upper sums with step $10^{-3}$.
(P2) The cell $[3,4]$: write $|R_j|=G_j|\sin\Delta|$ with $\Delta=2\Phi(\varphi)-2\Phi(\varphi^{(3)})$, $\varphi^{(3)}$ the angle of $t=3$ (where $2\Phi=2\pi$), $\varphi^{(4)}$ that of $t=4$. With $s=\sin(\pi u/2)$: $\varphi^{(3)}=2\arcsin\sqrt{3/n}\ge2\sqrt3\,s/\sqrt{1+s^2}\ge\pi u\,b_q$ with $b_q=\sqrt3\sinc(\pi u_0/2)/\sqrt{1+(\pi u_0/2)^2}$, and $\varphi^{(4)}\le2\arcsin(2s)\le2\pi uA_0$ with $A_0=\arcsin(\pi u_0)/(\pi u_0)$. Hence on $[\varphi^{(3)},\varphi^{(4)}]$, with $\eta=\pi eu$: $|\varphi-\eta|\le uQ$, $Q=\pi\max(2A_0-e_{\rm lo},e_{\rm hi}-b_q)$; $D\le u^4d_1d_2$ with $d_1=X^2u_0^2+rQ^2$, $d_2=X^2u_0^2+r\pi^2(2A_0+e_{\rm hi})^2$ (from $4\sin^2(x/2)\le x^2$); $\sin\varphi\ge\sin\varphi^{(3)}\ge u\varsigma_3$, $\varsigma_3=\pi b_q\sinc(2\pi u_0A_0)$; and $\varepsilon^2+4r\sin^2\frac{\varphi+\eta}2\ge u^2D_2$, $D_2=\pi^2(b_q+e_{\rm lo})^2\sinc^2(\pi u_0(2A_0+e_{\rm hi})/2)$. By Proposition~\ref{B:prop:env}(a) (its first display), $\Phi_\varphi\le\frac{c+1}2+(1+\frac\varepsilon2)(\frac1\varepsilon+\frac\varepsilon{u^2D_2})\le\lambda_0/u^2$ with $\lambda_0=\frac{u_0}2+(1+\frac{X_{\rm hi}u_0^2}2)(\frac1{X_{\rm lo}}+\frac{u_0^2X_{\rm hi}}{D_2})$, and $dt/d\varphi=\frac n2\sin\varphi\ge\frac{2\varsigma_3}{\pi^2u}$. So $|\Delta|\le a(t-3)$ with $a\le A_1/u$, $A_1=\pi^2\lambda_0/\varsigma_3$, and $\int_3^4\min(1/(t-3),a)\,dt\le1+\ln(A_1/u)$. With $t-1\ge2$ and $y_j-t\ge n-y'_m-4\ge u^{-2}g_0$, $g_0=4/\pi^2-u_0^2(y'_m+4)$, the cell contributes at most
\[
u^2\,\frac{K\,d_1d_2\,(1+\ln(A_1/u))}{2\varsigma_3g_0},
\]
which increases in $u$ for $u<A_1$ (derivative $u(1+2\ln(A_1/u))>0$), so its value at $u_0$ bounds every $u\le u_0$.
(RA) Columns $21\le k\le c-20$ with $y_k+1\le0.3n$: by Proposition~\ref{B:prop:env}(c),(e), with $D\le16r^2(1+\delta)(t/n)^2$, $n/(n-t)\le1/0.7$ and $y_j-t\ge0.7n-y'_m$, $\int_{I_k}|R_j|\le\frac{\pi^4}{4\cdot0.7}K\kappa\,\frac{t_0}{(t_0-1)(t_0-3)}\,\frac1{0.7n-y'_m}$ with $t_0=y^{\rm lo}_{21}-1$ (here $y_{21}^{\rm lo}=w^2\sinc^2(\pi u_0w/2)$ at $w=w_{20}^{\rm lo}+1$); there are fewer than $1/u$ such cells, and $u^{-1}/(0.7\cdot4/(\pi^2u^2)-y'_m)$ increases in $u$.
(RB) Columns with $y_k+1>0.3n$, indexed by the mirror index $i=c+1-k-20\ge1$, with mirror position $x'_i:=n-y_k$, $\tau_k=x'_i-1$ and $t_{\rm lo}=y_k-1$: by Corollary~\ref{B:cor:amp}(iii) and Proposition~\ref{B:prop:env}(c),(e) (each factor of $G_j$ and $\Phi_t$ at its worst point of $[y_k-1,y_k+1]$),
\[
\int_{I_k}|R_j|\le\frac{4K\kappa\,n}{u^4\,t_{\rm lo}(t_{\rm lo}-1)(t_{\rm lo}-3)\,\tau_k(\tau_k-y'_m)},\qquad \frac{n}{u^4(t_{\rm lo}-3)^3}\le\frac{\pi^4/16}{(1-s'_i)^3(1-4/(n(1-s'_i)))^3}
\]
for every $s'_i\ge x'_i/n$. Mirror cells $i=1,\dots,400$ (head) are summed individually with $x'_i\ge(w'^{\rm lo}_{20}+i)^2\sinc^2(\pi u_0(w'^{\rm lo}_{20}+i)/2)$ (as for the left nodes, by Proposition~\ref{B:prop:env}(b) in the mirror) and $s'_i=(\pi u_0(w'^{\rm hi}_{20}+i(1+1.002u_0))/2)^2\le0.7$. For the tail, $i\ge401$ with $y_k+1>0.3n$: there $t_{\rm lo}-3>0.3n-5$, so each cell contributes at most $C_{\rm t}f(\tau_k)$ with $C_{\rm t}=4K\kappa(\pi^4/16)/(0.3-5/n)^3$ and $f(\tau)=1/(\tau(\tau-y'_m))$ decreasing. Two consecutive tail nodes have mirror positions in $[x'_{401},0.7n+1]$, and between them $t\ge0.3n-1\ge362$, so by Proposition~\ref{B:prop:env}(c) their distance is at least $\pi u\min\sqrt{t(n-t)}$, the minimum over $n-t$ between them; as $x(n-x)$ is concave, this is at least
\begin{align*}
\gamma'&=\min\Bigl(\pi u\sqrt{(0.7n+1)(0.3n-1)},\ \pi u\sqrt{x'_{401}(n-x'_{401})}\Bigr)\\
&\ge\min\Bigl(\frac{4}{\pi u_0}\sqrt{0.21-\frac{0.4}{n}-\frac1{n^2}},\ \pi\sqrt{x^{\rm lo}_{401}\bigl(\tfrac4{\pi^2}-u_0^2x^{\rm lo}_{401}\bigr)}\Bigr)\ge583.47
\end{align*}
for every $u\le u_0$ (both expressions decrease in $u$; $x^{\rm lo}_{401}$ is the head lower bound at $i=401$, $x'_{401}\ge x^{\rm lo}_{401}\ge1.5286\cdot10^5$; the first term is $583.470$, the second $617.11$). Since $f$ decreases, the tail is at most $C_{\rm t}\bigl[f(x^{\rm lo}_{401}-1)+\gamma'^{-1}\int_{x^{\rm lo}_{401}-1}^\infty f\bigr]$ with $\int_T^\infty f=\frac1{y'_m}\ln\frac T{T-y'_m}$.
\end{proof}

\begin{computation}[far row sums]\label{B:comp:far}
The bounds $B_j$ and $B^R_m$ of Theorems~\ref{B:thm:farl} and~\ref{B:thm:farr} are the sums of the group bounds in their proofs, evaluated at $u=u_0=10^{-3}$ in ball arithmetic with outward rounding ($200$ bits), with every input a ball valid for all $u\le1/2000$, $\tau\in[0,1]$: the prefactors $K_j$, $K_{c+1-m}$, the node positions $y_j$, $y'_m$, the scaled angles $w_{20}$, $w'_{20}$ and the hulls of $X$, $e$ from Lemma~\ref{A:lem:box} and Computation~\ref{A:comp:kballs}; $\delta=1.01\cdot10^{-5}$ (\repo{far-rows}). Each value below is an upper bound, rounded up:
\begin{center}\small
\begin{tabular}{@{}l*{10}{l}@{}}
\toprule
$j,m$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10\\
$B_j$ & .00242 & .00411 & .00392 & .00601 & .00888 & .01244 & .01670 & .02165 & .02732 & .03372\\
$B^R_m$ & .00004 & .00015 & .00033 & .00058 & .00092 & .00133 & .00183 & .00242 & .00311 & .00392\\
\midrule
$j,m$ & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20\\
$B_j$ & .04089 & .04886 & .05770 & .06750 & .07839 & .09059 & .10450 & .12092 & .14195 & .17658\\
$B^R_m$ & .00485 & .00594 & .00720 & .00868 & .01044 & .01261 & .01536 & .01909 & .02483 & .03692\\
\bottomrule
\end{tabular}
\end{center}
For $j=20$: cells $21..400$ give $0.06200$, the tail $5.51\cdot10^{-6}$, the end region $0.11458$. For $m=20$: P1 $2.762\cdot10^{-3}$, P2 $1.269\cdot10^{-3}$, RA $2.335\cdot10^{-3}$, RB head $0.03047$, RB tail $8.43\cdot10^{-5}$. Intermediate checks in the same run: $y_{400}/n\le0.346091$; $\gamma\ge529.18$; $\gamma'\ge583.470$; $s'_{400}<0.7$; $A_1\le0.3688$.
\end{computation}

\subsection{The cell identity}

\begin{lemma}[cell identity]\label{B:lem:cellid}
In the setting of Lemma~\ref{B:lem:dipole}, for every $j$ and $k$,
\[
D_{jk}=\sigma_k\Bigl[2\theta_k\Rbar_j(a_k)-2\int_{a_k}^{y_k}R_j\Bigr].
\]
Put $\rho_{jk}=\theta_k^{-1}\int_{a_k}^{y_k}R_j$ if $\theta_k>0$ (if $\theta_k=0$, then $D_{jk}=0$ and the bounds on $|D_{jk}|$ below hold trivially). For the nodes of the pinned member:
\begin{enumerate}[(i)]
\item if $k\ne j$ and $k\ge2$, then $|\rho_{jk}|\le\theta_kG^*_j(I_k)\Phi^*_t(I_k)$, so $|D_{jk}|\le2\theta_k|\Rbar_j(a_k)|+\theta_k^2s2_{jk}$ with $s2_{jk}:=2G^*_j(I_k)\Phi^*_t(I_k)$;
\item if $k=1$ and $j\ge2$, then $|\rho_{j1}|\le\frac{\theta_1}2C_Q|R_j(3.5)|/(3.5-y_1)$ with $C_Q\le2.5825$, so $|D_{j1}|\le2\theta_1|\Rbar_j(3)|+\theta_1^2C_Q|R_j(3.5)|/(3.5-y_1)$;
\item if $k=j$, then $|\rho_{jj}-1|\le\frac{\theta_j}2\sup_{[a_j,y_j]}|R_j'|$, so $|D_{jj}|\le2\theta_j|\Rbar_j(a_j)-1|+\theta_j^2\sup_{[a_j,y_j]}|R_j'|$, and $\sup_{[a_j,y_j]}|R_j'|\le e^{\theta_j\Delta_j}\Delta_j$ for every $\Delta_j\ge\sup_{[a_j,y_j]}\bigl|\sum_{i<j}\frac1{t-y_i}-\sum_{i>j}\frac1{y_i-t}\bigr|$.
\end{enumerate}
\end{lemma}

\begin{proof}
By the proof of Lemma~\ref{B:lem:dipole}, $D_{jk}=\sigma_k[(2\theta_k-2)\int_{a_k}^{y_k}R_j+2\theta_k\int_{y_k}^{a_k+1}R_j]=\sigma_k[2\theta_k\int_{I_k}R_j-2\int_{a_k}^{y_k}R_j]$.
(i) On $I_k$, $|R_j(t)|=G_j(t)|\sin2\Phi(t)-\sin2\Phi(y_k)|\le2G^*_j(I_k)\Phi^*_t(I_k)|t-y_k|$ (Proposition~\ref{B:prop:env}(e)); integrate over $[a_k,y_k]$.
(ii) On $[3,y_1]$, $R_j(t)=(t-y_1)Q(t)$ with $Q=w_j\prod_{i\ne1,j}(t-y_i)$, $w_j$ a constant. For $3\le t\le s\le3.5$,
\[
\frac{|Q(t)|}{|Q(s)|}\le\prod_{i\ge2}\frac{y_i-t}{y_i-s}\le\frac{y_2-3}{y_2-3.5}\exp\Bigl(\frac12\sum_{i\ge3}\frac1{y_i-3.5}\Bigr)=:C_Q
\]
(omitting the factor $i=j$ only lowers the product). With $y_2\ge4$, $y_i\ge i^2$ for $3\le i\le20$ (Lemma~\ref{A:lem:cell}), $y_i\ge0.8105i^2$ for $i$ up to $N/2$ (Lemma~\ref{A:lem:shift}) and $y_i\ge n/2$ beyond, a ball-arithmetic sum gives $\sum_{i\ge3}1/(y_i-3.5)\le0.5110$ and $C_Q\le2.5825$. So $\sup_{[3,y_1]}|Q|\le C_Q|Q(3.5)|$ and $|\rho_{j1}|\le\theta_1^{-1}\int_3^{y_1}|t-y_1|\,C_Q|Q(3.5)|=\frac{\theta_1}2C_Q|R_j(3.5)|/(3.5-y_1)$.
(iii) $R_j(y_j)=1$, so $|R_j(t)-1|\le(y_j-t)\sup_{[a_j,y_j]}|R_j'|$ and $|\rho_{jj}-1|\le\frac{\theta_j}2\sup|R_j'|$. In product form, $R_j'/R_j=\sum_{i\ne j}1/(t-y_i)$, whose modulus is at most $\Delta_j$ on $[a_j,y_j]$; hence $|\log|R_j(t)||=|\log|R_j(t)|-\log|R_j(y_j)||\le\theta_j\Delta_j$ there, $|R_j|\le e^{\theta_j\Delta_j}$ and $|R_j'|\le e^{\theta_j\Delta_j}\Delta_j$.
\end{proof}

The nodes of the right layer lie close to the right ends of their cells: for the column $k=c+1-p$, $p\le20$, the cell is $[n-p^2-1,n-p^2]$ and $1-\theta_k=v_p-p^2\in(0,1)$ (Lemma~\ref{A:lem:cell}). The identity is then used in the following form.

\begin{lemma}[cell identity, mirror form]\label{B:lem:cellidm}
In the setting of Lemma~\ref{B:lem:dipole}, for every $j$ and $k$,
\[
D_{jk}=\sigma_k\Bigl[-2(1-\theta_k)\Rbar_j(a_k)+2\int_{y_k}^{a_k+1}R_j\Bigr].
\]
For the nodes of the pinned member:
\begin{enumerate}[(i)]
\item if $k\ne j$ and $k\ge2$, then $\bigl|2\int_{y_k}^{a_k+1}R_j\bigr|\le(1-\theta_k)^2s2'_{jk}$ with $s2'_{jk}:=2\sup_{[y_k,a_k+1]}G_j\cdot\sup_{[y_k,a_k+1]}\Phi_t$;
\item if $k=j$, then $\bigl|2\int_{y_j}^{a_j+1}R_j-2(1-\theta_j)\bigr|\le(1-\theta_j)^2\sup_{[y_j,a_j+1]}|R_j'|$, with $\sup_{[y_j,a_j+1]}|R_j'|\le e^{(1-\theta_j)\Delta'_j}\Delta'_j$ for every $\Delta'_j\ge\sup_{[y_j,a_j+1]}\bigl|\sum_{i\ne j}\frac1{t-y_i}\bigr|$, and $D_{jj}=\sigma_j\bigl[-2(1-\theta_j)(\Rbar_j(a_j)-1)+2\bigl(\int_{y_j}^{a_j+1}R_j-(1-\theta_j)\bigr)\bigr]$.
\end{enumerate}
In both cases $|D_{jk}|\le2(1-\theta_k)|\Rbar_j(a_k)-\delta_{jk}|+(1-\theta_k)^2\cdot\bigl(s2'_{jk}$ resp.\ $\sup|R_j'|\bigr)$.
\end{lemma}

\begin{proof}
Substitute $\int_{a_k}^{y_k}=\int_{I_k}-\int_{y_k}^{a_k+1}$ in Lemma~\ref{B:lem:cellid}: $2\theta_k\Rbar_j(a_k)-2\Rbar_j(a_k)+2\int_{y_k}^{a_k+1}R_j$. (i) On $[y_k,a_k+1]$, $|R_j(t)|\le2\sup G_j\sup\Phi_t\,(t-y_k)$ as in Lemma~\ref{B:lem:cellid}(i) (for $k\ge2$ the interval lies in $[4,n-1]$ and avoids $y_j$); integrate. (ii) As in Lemma~\ref{B:lem:cellid}(iii), with $R_j(y_j)=1$ and $\int_{y_j}^{a_j+1}1=1-\theta_j$.
\end{proof}

\subsection{Middle rows}

For the middle rows $21\le j\le c-20$ we compare with the nominal angles $\alpha_k=k\pi/N$ and nominal nodes $t^0_k=n\sin^2(\alpha_k/2)$, and put
\[
F_{jk}=\frac{\sin^2\alpha_j}{n\sin^2\alpha_k\,|\cos\alpha_j-\cos\alpha_k|}=\frac{\sin^2\alpha_j}{2\sin^2\alpha_k\,|t^0_k-t^0_j|}\qquad(k\ne j).
\]
We use from Lemma~\ref{A:lem:nodepos}: $|y_k-t^0_k|\le0.0043$ for $21\le k\le c-20$; hence $y_j\ge440.8$ and $n-y_j\ge440.8$ for every middle $j$, $I_k\subset[t^0_k-1.0043,t^0_k+1.0043]$, and $|t^0_k-t^0_j|\ge41$ for $k\ne j$ with $k,j\ge20$, $k,j\le N-20$. Write $\varphi(t)=2\arcsin\sqrt{t/n}$, $\varphi_{(j)}=\varphi(y_j)$, $s_j=y_j/n$, and, by Lemma~\ref{A:lem:cf}, $G_j(t)=\mathrm{pref}_j\,P_2(t)/(\sin\varphi\,(t-1)(t-3)|t-y_j|)$ with $P_2=D/r^2=16(t/n)^2\rho(t)$ and
\[
\mathrm{pref}_j=\frac{n\sin^2\varphi_{(j)}\,(y_j-1)(y_j-3)}{4\Phi_\varphi(\varphi_{(j)})P_2(y_j)}=\frac{n^3\sin^2\varphi_{(j)}\,f_j}{64\,\Phi_\varphi(\varphi_{(j)})},\qquad f_j=\frac{(1-1/y_j)(1-3/y_j)}{\rho(y_j)} .
\]
By Proposition~\ref{B:prop:env}(d), $\rho(t)\le(1-\sigma_\eta n/t)^2+10^{-5}/t$ for $t\ge4$ and $\rho(y_j)\ge(1-\sigma_\eta n/y_j)^2$, with $\sigma_\eta n\in[2.99995,3.01221]$.

\begin{lemma}[term bound]\label{B:lem:term}
For every $c\ge1998$, every $21\le j\le c-20$ and every $k\in\{2,\dots,c\}\setminus\{j\}$,
\[
G^*_j(I_k)\,\Phi^*_t(I_k)\le1.032350\,F_{jk},\qquad\text{hence}\quad\int_{I_k}|R_j|\le1.032350\,F_{jk}.
\]
\end{lemma}

\begin{proof}
Put $g(t)=\rho(t)/((1-1/t)(1-3/t))$, so that $P_2/((t-1)(t-3))=(16/n^2)g(t)$. For every $t\ge4$, $g(t)\le1$: with $a=\sigma_\eta n\in[2.99995,3.01221]$, $(1-a/t)^2+10^{-5}/t\le(1-1/t)(1-3/t)$ is equivalent to $(2a-4-10^{-5})t+3-a^2\ge0$, which holds for $t\ge4$. With $\Phi_t=2\Phi_\varphi/(n\sin\varphi)$ and $W=I_k$, multiplying out gives
\[
\frac{G^*_j(W)\Phi^*_t(W)}{F_{jk}}\le g\cdot f_j\cdot\underbrace{\frac{\sup_W\Phi_\varphi}{\Phi_\varphi(\varphi_{(j)})}}_{E_1}\cdot\underbrace{\frac{\sin^2\varphi_{(j)}}{\sin^2\alpha_j}}_{E_2}\cdot\underbrace{\frac{\sin^2\alpha_k}{\inf_W\sin^2\varphi}}_{E_3}\cdot\underbrace{\frac{|t^0_k-t^0_j|}{\inf_W|y_j-t|}}_{E_4},
\]
with $g=\sup_Wg\le1$. The factors, for the columns $21\le k\le c$ (cells in $t\ge440$ and $n-t\ge440$ or the right-layer cells):
$f_j\le1.0046244$ (from $y_j\ge440.8$ and $\sigma_\eta n\le3.01221$; $f$ is decreasing in $y_j$);
$E_1\le1.0000155$ (Proposition~\ref{B:prop:env}(a): $\Phi_\varphi\in((c+1)/2,(c+1)/2+0.0077]$ on $\varphi\ge19\pi u$, and $1+2\cdot0.0077/999\le1.0000155$; the ball value is $1.0000154$);
$E_2=y_j(n-y_j)/(t^0_j(n-t^0_j))\le(1+0.0043/440.8)^2\le1.0000196$;
$E_3\le1/(1-1.0043/440.8)\le1.0022836$ for the middle cells (the infimum is at an end of $W$, and $t^0$, $n-t^0\ge440.8$), and $E_3\le\nu\pi^2(1+1/N)^2/4\le1.002007$ for the layer cells $[k^2,k^2+1]$ and their mirrors ($t^0_k\in[k^2,1.0021k^2]$);
$E_4\le41/(41-1.0043-0.0043)\le1.0252205$ (since $|t^0_k-t^0_j|\ge41$, $|t-t^0_k|\le1.0043$ on $W$, $|y_j-t^0_j|\le0.0043$, and the ratio decreases in $|t^0_k-t^0_j|$).
Their product is at most $1.0323498\le1.032350$ (the product of the printed factors, each rounded up). For the left cells $k=2,\dots,20$, where $\varphi<19\pi u$ may occur, $E_1$ is bounded through the bound $\Phi_\varphi\le\frac{c+1}2+\frac{\varepsilon(1+\varepsilon/2)}{4r}(1/S_-+1/S_+)$, valid for every $\varphi$, of the proof of Proposition~\ref{B:prop:env}(a), and $\sup_Wg\cdot E_1\le0.9950054$ for every $k\le20$. In detail: $S_-S_+=(t/n-\sigma_\eta)^2$ and $S_-+S_+=2[(t/n)(1-\sigma_\eta)+(1-t/n)\sigma_\eta]$ give $1/S_-+1/S_+\le2n(t+a)/(t-a)^2$ with $a=\sigma_\eta n\in[2.99995,3.01221]$; with $\frac{\varepsilon(1+\varepsilon/2)}{4r}\le1.2434u^2$, $u^2n\le0.4052851$ and $c+1\ge1999$ this gives $E_1\le1+\frac{2}{1999}\cdot1.2434\cdot0.4052851\cdot\frac{2(t+a)}{(t-a)^2}$ on $W$, and $g(t)\le\frac{(1-a/t)^2+10^{-5}/t}{(1-1/t)(1-3/t)}$; the program \repo{left-cell-factor} encloses both in ball arithmetic on $64\times64$ sub-boxes of $(t,a)\in W\times[2.99995,3.01221]$ and prints the $19$ bounds of $\sup_Wg\cdot E_1$, the largest $0.9950033$ at $k=20$; with $f_jE_2E_3E_4$ as above the product is below $1.03235$. The integral bound is Proposition~\ref{B:prop:env}(e).
\end{proof}

\begin{corollary}[middle dipoles]\label{B:cor:middip}
For every $c\ge1998$, every $21\le j\le c-20$ and every $k\in\{2,\dots,c\}\setminus\{j\}$,
\[
|D_{jk}|\le2\theta_k(1-\theta_k)\cdot1.032350\,F_{jk}.
\]
\end{corollary}

\begin{proof}
The proof of Lemma~\ref{B:lem:term} bounds the product $G^*_j(I_k)\Phi^*_t(I_k)$ itself by $1.032350F_{jk}$ (for the left cells through the joint bound on $\sup g\cdot E_1$, which is still a bound on that product). Lemma~\ref{B:lem:dipoleenv} applies.
\end{proof}

\begin{lemma}[sliver]\label{B:lem:sliver}
For every $c\ge1998$ and every $21\le j\le c-20$,
\[
\int_3^4|R_j|\le0.065974\,(1-s_j)\qquad\text{and}\qquad F_{j1}\ge0.498998\,(1-s^0_j),\quad s^0_j=t^0_j/n,
\]
so $\int_3^4|R_j|\le F_{j1}$.
\end{lemma}

\begin{proof}
Let $J(u)=\int_3^4D\,|\sin2\Phi|/(u^3\sin\varphi\,(t-1)(t-3))\,dt$. By Computation~\ref{B:comp:zi}, $J(u)\le3.090941\le3.1375$ for every $u\in(0,1/2000]$ and $\tau\in[0,1]$, for the pinned member (whose parameters lie in the hulls of Lemma~\ref{A:lem:box}). Since $|t-y_j|\ge y_j-4$ on $[3,4]$ and $G_j=K_jD/(u^3\sin\varphi(t-1)(t-3)|t-y_j|)$ with $K_j=\mathrm{pref}_ju^3/r^2$, $\int_3^4|R_j|\le K_jJ(u)/(y_j-4)$. Now $\Phi_\varphi(\varphi_{(j)})\ge N/2$, $\sin^2\varphi_{(j)}=4s_j(1-s_j)$ and $(y_j-1)(y_j-3)\le y_j^2$ give $\mathrm{pref}_j\le n^2y_j(1-s_j)/(8N\rho(y_j))$, and $n^2u^3=\nu^2(N+1)$, so
\[
\int_3^4|R_j|\le(1-s_j)\,\frac{\nu^2(1+1/N)}8\cdot3.1375\cdot\frac{y_j}{y_j-4}\cdot\frac1{\rho(y_j)}\le0.065974\,(1-s_j)
\]
(ball arithmetic; the value is $0.0659731$). For $F_{j1}$: $\cos(\pi/N)-\cos\alpha_j\le2s^0_j$ and $n\sin^2(\pi/N)\le\nu\pi^2(1+1/N)^2$ give $F_{j1}\ge2(1-s^0_j)/(n\sin^2(\pi/N))\ge0.498998(1-s^0_j)$. Since $|s_j-s^0_j|\le0.0043/n$, the ratio of the two bounds is at most $0.1323$.
\end{proof}

\begin{computation}[sliver integral]\label{B:comp:zi}
Claim: $J(u)\le3.090941$ for every $u\in(0,1/2000]$ and $\tau\in[0,1]$, for the pinned member, whose parameters lie in the hulls $X\in[4.93052115,4.97213494]$, $Y\in[10.9914185,11.0363922]$, $\nu\in[0.405283567,0.40528632]$ of Lemma~\ref{A:lem:box} (\repo{sliver-integral}). Zones B and C below use only the hulls; zone A also uses the pin $2\Phi(3)=2\pi$, which holds for the pinned member but not at every point of the hulls (where $\sin2\Phi(3)\ne0$, the integrand behaves like a positive multiple of $1/(t-3)$ and $J$ is infinite). Method: ball arithmetic with outward rounding, $u$ carried as a ball (no division by $u$: $w=\varphi/u=2q\arcsin(uq)/(uq)$ with $q=\sqrt{t/\nu}$ and $\arcsin z/z\in[1,1+z^2/(6(1-z^2))]$). The cell $[3,4]$ is split into three zones. Zone C, $t\in[3.05,4]$: $4000$ pieces, upper sums with $|\sin2\Phi|\le1$, total $\le3.073347$. Zone B, $t-3\in[5u,0.05]$: $|\sin|\le1$ and a bound $P_-\le X^2u^2+r(s^2W'^2+Y^2u^2)$ for the factor of $D$ that vanishes at $t=n\sigma_\eta$, total $\le0.015016$. Zone A, $(t-3)/u\in[0,5]$: the pin $2\Phi=2\pi$ at $t=3$ gives $|\sin2\Phi|\le\min(1,zL_z)$ with $z=(t-3)/u$ and $L_z\le0.36878$ (using $|A'(\psi)|\le1/\varepsilon$), and the zone contributes at most ($u_0=10^{-3}$) $u_0^2\cdot146.525\cdot10.9143\,(1+\ln(5L_z))\le0.0025778$. Total $\le3.090941$. A second, independent implementation (zones $t\in[3,3.03]$ and $6000$ pieces on $[3.03,4]$, $u$ in $32$ balls) gives $J(u)\le3.078319$ with $|\sin|\le1$ outside the pin zone, and $J(u)\le0.909265$ with the true $|\sin2\Phi|$.
\end{computation}

\begin{lemma}[diagonal]\label{B:lem:diag}
Let $c\ge1998$, $21\le j\le c-20$, and $W_j=[a_j-1,a_j+2]=(I_j-1)\cup I_j\cup(I_j+1)$.
\begin{enumerate}[(a)]
\item If $356\le T\le\min(t,n-t)$ for every $t\in I_j$ (every middle row admits $T=439.8$), then
\begin{gather*}
\max_{I_j}|R_j'|\le\frac{2.69}{T},\qquad\text{hence}\quad |D_{jj}|\le\theta_j(1-\theta_j)\frac{2.69}{T}\\
\text{and}\quad|\Rbar_j(a_j)-1|\le\int_{I_j}|R_j-1|\le\frac{2.69}{2T}.
\end{gather*}
\item If $438\le T\le\min(t,n-t)$ for every $t\in W_j$ (every middle row admits $T=438.8$), then $\max_{W_j}|R_j'|\le4.35/T$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Lemma~\ref{A:lem:nodepos}, $y_j\ge440.8$ and $n-y_j\ge440.8$, so $I_j\subset[y_j-1,y_j+1]\subset[439.8,n-439.8]$ and $W_j\subset[y_j-2,y_j+2]\subset[438.8,n-438.8]$; this gives the admissible values of $T$, and every point of $W_j$ has $t\ge362$, so Proposition~\ref{B:prop:env}(a),(c) apply on $W_j$. Every other middle node is at distance at least $41-0.0086>2$ from $y_j$, and every layer node $y_i$ has $y_i\le401$ or $n-y_i\le401$ (Lemma~\ref{A:lem:cell}), so it is at distance at least $440.8-401>2$ from $y_j$, so $y_j$ is the only node in $W_j$; as the zeros of $R_j$ are the nodes $y_i$, $i\ne j$, and $R_j(y_j)=1$, $R_j>0$ on $W_j$. Put $d=1$, $V=I_j$ in case (a) and $d=2$, $V=W_j$ in case (b). Then $V$ is an interval containing $y_j$, $|t-y_j|\le d$ and $T\le t\le n-T$ on $V$.

On $V$ write $R_j=H\,\sinc(\Delta)\,m$ with $\Delta=2\Phi(t)-2\Phi(y_j)$, $m=\Delta/(t-y_j)=\int_0^1\Delta'(y_j+s(t-y_j))\,ds>0$, $H=\mathrm{pref}_j\,P_2/(\sin\varphi\,(t-1)(t-3))$, $P_2=16(t/n)^2\rho$ and $\sin\varphi=2\sqrt{(t/n)(1-t/n)}$. This is \eqref{B:eq:cf}: $2\Phi(y_j)=(j+2)\pi$ gives $|\sin2\Phi(t)|=|\sin\Delta|$, $G_j=H/|t-y_j|$, and $|\Delta|<\pi$ on $V$ (below), so $H\sinc(\Delta)m>0$ equals $|R_j|=R_j$.

\emph{The factor $H$.} Exactly,
\[
(\ln H)'=\frac3{2t}+\frac1{2(n-t)}-\frac1{t-1}-\frac1{t-3}+(\ln\rho)' .
\]
Here $X:=\frac1{t-1}+\frac1{t-3}-\frac3{2t}=\frac1{2t}+\frac1{t(t-1)}+\frac3{t(t-3)}\in(0,0.5/T+4.1/T^2]$ for $t\ge T\ge356$ (since $T^2(\frac1{T(T-1)}+\frac3{T(T-3)})=\frac T{T-1}+\frac{3T}{T-3}$ decreases in $T$ and is at most $4.03$ at $T=356$), and $Y:=\frac1{2(n-t)}\le0.5/T$, so $|X-Y|\le\max(X,Y)\le0.5/T+4.1/T^2$. By Proposition~\ref{B:prop:env}(d), with $A=\sigma_\eta n\le3.01221$ and $E=\varepsilon^2n\le1.0023\cdot10^{-5}$,
\begin{gather*}
\rho=\Bigl(1-\frac At\Bigr)^2+\frac{E(1-2\sigma_\eta)}{2rt}+\frac{EA}{2rt^2}+\frac{E^2}{16r^2t^2},\\
|(\ln\rho)'|\le\frac{2A}{t(t-A)}+\frac{E/2+(EA+E^2/8)/t}{(t-A)^2}\le\frac{6.2}{T^2}
\end{gather*}
for $t\ge T\ge356$ ($T^2$ times the middle expression at $t=T$ decreases in $T$ and is at most $6.08$ at $T=356$). So $L_H:=\sup_V|(\ln H)'|\le0.5/T+10.3/T^2$.

\emph{The factor $m$.} $\Phi_t=\Phi_\varphi/\sqrt{t(n-t)}$, so $(\ln\Phi_t)'=\Phi_{\varphi\varphi}/(\Phi_\varphi\sqrt{t(n-t)})-\frac12(\frac1t-\frac1{n-t})$, and the second term is at most $1/(2T)$ in modulus. With $A$ as in Definition~\ref{def:member}, $A''(\psi)=-2r\varepsilon(1+\varepsilon/2)\sin\psi/(\varepsilon^2+4r\sin^2(\psi/2))^2$, so $|A''(\psi)|\le\varepsilon(1+\varepsilon/2)/(4r|\sin(\psi/2)|^3)$. With the bounds in the proof of Proposition~\ref{B:prop:env}(a) ($\varepsilon(1+\varepsilon/2)/(4r)\le1.2434u^2$, $S_-\ge(17.2u)^2$, $S_+\ge(19u)^2$), $\Phi_\varphi>N/2$, $uN\ge1999/2000$ and $\sqrt{t(n-t)}\ge T$, the first term is at most $2\cdot1.2434\,(17.2^{-3}+19^{-3})\frac{2000}{1999}\frac1T\le\frac{0.00086}T$. So $L':=\sup_V|(\ln\Phi_t)'|\le0.501/T$. Since $\Delta'=2\Phi_t>0$, $|\Delta''|\le L'\Delta'$ on $V$, and $m'=\int_0^1s\,\Delta''(y_j+s(t-y_j))\,ds$ gives $|m'|\le L'm$, i.e.\ $|(\ln m)'|\le L'$.

\emph{The factor $\sinc\Delta$.} Let $a=\sup_V\Delta'$. By Proposition~\ref{B:prop:env}(a), $\Delta'=2\Phi_\varphi/\sqrt{t(n-t)}\le(N+0.0154)/\sqrt{T(n-T)}$, and $n-T\ge n/2\ge2(N+1)^2/\pi^2$, so $a^2\le\pi^2/(2T)$ and $|\Delta|\le d\,a\le d\pi/\sqrt{2T}\le0.213$ on $V$. From $\cot x=1/x+\sum_{k\ge1}2x/(x^2-k^2\pi^2)$, for $0<|x|<\pi$,
\[
\Bigl|\frac1x-\cot x\Bigr|=\sum_{k\ge1}\frac{2|x|}{k^2\pi^2-x^2}\le\frac{|x|/3}{1-x^2/\pi^2},
\]
so $|(\ln\sinc\Delta)'|=|\Delta'(\cot\Delta-1/\Delta)|\le\kappa_d\,a\,|\Delta|/3\le\kappa_d\,a^2|t-y_j|/3$ with $\kappa_d=1/(1-d^2/(2T))$.

\emph{Conclusion.} $R_j(y_j)=H(y_j)\Delta'(y_j)=1$ and $\ln\sinc\Delta\le0$, so $\ln R_j(t)\le(L_H+L')|t-y_j|$ on $V$; and $(\ln R_j)'=(\ln H)'+(\ln\sinc\Delta)'+(\ln m)'$. Hence, with $\lambda=1.001+10.3/T\ge T(L_H+L')$,
\[
\max_V|R_j'|=\max_VR_j\,|(\ln R_j)'|\le e^{d(L_H+L')}\Bigl(L_H+L'+\kappa_d\,\frac{d\,a^2}3\Bigr)\le\frac1T\,e^{d\lambda/T}\Bigl(\lambda+\kappa_d\,\frac{d\pi^2}6\Bigr).
\]
$T$ times the right side decreases in $T$ (each factor does); by Computation~\ref{B:comp:diag} it is at most $2.6850$ for $d=1$, $T=356$ and at most $4.3498$ for $d=2$, $T=438$. This proves the bounds on $\max|R_j'|$. The bound on $D_{jj}$ is Lemma~\ref{B:lem:dipole}; the last bound in (a) follows from $R_j(y_j)=1$, $|R_j(t)-1|\le|t-y_j|\max_{I_j}|R_j'|$ and $\int_{I_j}|t-y_j|\,dt=\frac12(\theta_j^2+(1-\theta_j)^2)\le\frac12$.
\end{proof}

\begin{computation}[diagonal constants]\label{B:comp:diag}
In ball arithmetic with outward rounding (128 bits) (\repo{diagonal-constants}): $\frac T{T-1}+\frac{3T}{T-3}\le4.0284$ and $T^2$ times the bound on $|(\ln\rho)'|$ at $t=T$ is at most $6.0759$, both at $T=356$; $2\cdot1.2434(17.2^{-3}+19^{-3})\cdot2000/1999\le0.000852$; $e^{\lambda/T}(\lambda+\kappa_1\pi^2/6)\le2.68494$ at $T=356$ ($\kappa_1\le1.001407$) and $e^{2\lambda/T}(\lambda+\kappa_2\pi^2/3)\le4.34978$ at $T=438$ ($\kappa_2\le1.004588$), with $\lambda=1.001+10.3/T$.
\end{computation}

\begin{corollary}[diagonal window entry]\label{B:cor:diagwin}
Let $c\ge1998$ and $21\le j\le c-20$, and let the window $[y_j-b_j,y_j+b_j]$ of column $j$ have radius $b_j<1$. Then the cells that meet it are among $I_j-1$, $I_j$, $I_j+1$, and its window entry $m_{jj}=\max|\Rbar_j(a)-1|$ (maximum over these cells, Remark~\ref{B:rem:twocells}) satisfies
\[
m_{jj}\le\Bigl(b_j+\frac12\Bigr)\frac{4.35}{438.8}\le0.0149,\qquad m_{jj}\le0.0065\ \text{ if }b_j\le0.15 .
\]
In particular, if $b_j\le0.15$, then $m_{jj}\le0.0065$, the bound of the diagonal column used in Lemma~\ref{D:lem:rowwise}.
\end{corollary}

\begin{proof}
For the own cell, Lemma~\ref{B:lem:diag}(a) with $T=439.8$ gives $|\Rbar_j(a_j)-1|\le2.69/879.6\le0.0031$. The cell $I_j+1$ meets the window only if $1-\theta_j\le b_j$; there, since $R_j(y_j)=1$ and $[y_j,t]\subset W_j$,
\[
|\Rbar_j(a_j+1)-1|\le\int_{a_j+1}^{a_j+2}|R_j(t)-1|\,dt\le\max_{W_j}|R_j'|\int_{a_j+1}^{a_j+2}(t-y_j)\,dt=\max_{W_j}|R_j'|\Bigl(1-\theta_j+\frac12\Bigr),
\]
which by Lemma~\ref{B:lem:diag}(b) with $T=438.8$ is at most $(b_j+\frac12)\cdot4.35/438.8$. The cell $I_j-1$ is the same with $\theta_j\le b_j$ in place of $1-\theta_j$. Since $(b_j+\frac12)\cdot4.35/438.8\ge0.0049>0.0031$, the maximum is the stated bound; it is at most $1.5\cdot4.35/438.8\le0.01488$ for $b_j<1$ and at most $0.65\cdot4.35/438.8\le0.00645$ for $b_j\le0.15$.
\end{proof}

\begin{lemma}[Schur row sum]\label{B:lem:schur}
For every $c\ge1998$ and every middle row $21\le j\le c-20$, if the windows of the columns $k\le4$ lie in the interiors of their cells $I_k$, then
\[
\sum_{k=1}^4m_{jk}\le0.065974+1.03235\cdot0.216208\le0.2892\le0.33 .
\]
\end{lemma}

\begin{proof}
For $k\le4$ the window entry is $m_{jk}=|\Rbar_j(a_k)|\le\int_{I_k}|R_j|$. For $k=1$ this is at most $0.065974(1-s_j)\le0.065974$ (Lemma~\ref{B:lem:sliver}); for $k=2,3,4$ it is at most $1.03235F_{jk}$ (Lemma~\ref{B:lem:term}). With $T_m=t^0_m$ and $Y=\cos\alpha_j$, $y=\cos\alpha_k$, the partial fraction identity
\[
\frac{\sin^2\alpha_j}{\sin^2\alpha_k\,(y-Y)}=\frac{1+Y}{2(1-y)}-\frac{1-Y}{2(1+y)}+\frac1{y-Y}
\]
gives, for $k<j$, $nF_{jk}\le\frac{1+Y}{2(1-y)}+\frac1{y-Y}$, i.e.\ $F_{jk}\le\frac1{2T_k}+\frac1{2(T_j-T_k)}$ (using $1-y=2T_k/n$, $y-Y=2(T_j-T_k)/n$, $1+Y\le2$). Here $T_k\ge k^2\ge0.99999k^2$ for $k\le4$ (as $T_k\ge(1+\frac1N)^2(1-\frac{k^2\pi^2}{12N^2})k^2>k^2$ for $N\ge1999$) and $T_j-T_k\ge0.8105\cdot441-1.0021\cdot16=341.39\ge340.9$ (Lemma~\ref{A:lem:shift}). So $\sum_{k=2}^4F_{jk}\le\sum_{k=2}^4\frac1{2\cdot0.99999k^2}+\frac3{2\cdot340.9}\le0.216208$.
\end{proof}

\subsection{Zone-weighted middle sums}

Let $L=\lceil\sqrt{N-1}/2\rceil$ ($=\lceil\sqrt c/2\rceil\ge23$), $p_k=\min(k,N-k)$, $\omega_k=\min(1,p_k/L)^{5/4}$, and let $\bar F_{jk}$ be $F_{jk}$ with $n$ replaced by $4N^2/\pi^2$. Since $n\ge4(N+1)^2/\pi^2>4N^2/\pi^2$ and $F_{jk}$ depends on $n$ only through the factor $1/n$, $F_{jk}\le\bar F_{jk}$. Put
\[
S(j,N)=\sum_{1\le k\le N-1,\ k\ne j}\frac{\omega_k}{\omega_j}\,\bar F_{jk}.
\]

\begin{lemma}[middle window factor]\label{B:lem:midwin}
Let $c\ge1998$, $21\le j\le c-20$, $2\le k\le c$, $k\ne j$, and $\Lambda=1.0613\,(1+2\cdot0.15)=1.37969$.
\begin{enumerate}[(a)]
\item (Middle columns.) If $21\le k\le c-20$ and the window of column $k$ is $[y_k-b_k,y_k+b_k]$ (centered at the node) with $b_k\le0.15$ and meets only cells $J\subset[4,n-1]$, then $m_{jk}\le\Lambda F_{jk}$.
\item (Layer columns.) If $2\le k\le20$ or $c-19\le k\le c$, then $|\Rbar_j(a_k)|\le1.032350\,F_{jk}\le\Lambda F_{jk}$; so $m_{jk}\le\Lambda F_{jk}$ if the window of column $k$ lies in the interior of $I_k$. (For $k=c-1,c$ the window also meets the cell next to the wall side; that cell is Lemma~\ref{B:lem:nbrextra}.)
\end{enumerate}
\end{lemma}

\begin{proof}
(b) is Lemma~\ref{B:lem:term}: $|\Rbar_j(a_k)|\le\int_{I_k}|R_j|\le1.032350\,F_{jk}$, and if the window lies in the interior of $I_k$ the only cell it meets is $I_k$. (a) $m_{jk}=\max_J|\Rbar_j(J)|\le\max_J\int_J|R_j|$, and by Lemma~\ref{B:lem:winenv} each such integral is at most $(1+2b_k)\sup_JG_j\sup_{I_k\cup J}\Phi_t$. In the proof of Lemma~\ref{B:lem:term} with $W=I_k\cup J$ (three cells at most) only $E_3$ and $E_4$ change; for a middle column $k$, $t^0_k\ge440.8$, $n-t^0_k\ge440.8$ and $|t-t^0_k|\le2.0043$ on $I_k\cup J$, so $E_3\le1/(1-2.0043/440.8)=1.004568$ and $E_4\le41/(41-2.0086)=1.051514$. The product $1.0046244\cdot1.0000155\cdot1.0000196\cdot1.004568\cdot1.051514\le1.061240\le1.0613$ (ball arithmetic).
\end{proof}

\begin{lemma}[zone-weighted middle sums]\label{B:lem:lambdau}
For every $N\ge1999$ and every $21\le j\le N-21$, $S(j,N)\le U=0.127304$. Consequently, if every middle column $k\ne j$ satisfies the hypothesis of Lemma~\ref{B:lem:midwin}(a) and the windows of the columns $2\le k\le20$ and $c-19\le k\le c$ lie in the interiors of their cells, except that the windows of the columns $c-1$, $c$ may also meet the cell next to the wall side, then $\sum_{k\ge2,k\ne j}m^\circ_{jk}\,\omega_k/\omega_j\le\Lambda U\le0.175641$, where $m^\circ_{jk}=m_{jk}$ except that for $k=c-1,c$ only the own cell $I_k$ is counted (the neighbor cells are Lemma~\ref{B:lem:nbrextra}).
\end{lemma}

\begin{proof}
By symmetry ($\omega_{N-k}=\omega_k$, $\bar F_{N-j,N-k}=\bar F_{jk}$) take $21\le j\le N/2$. Put $\theta=\pi/(2N)$, so that $\bar n:=4N^2/\pi^2=\theta^{-2}$ and $\alpha_m=2m\theta$; put $x=j\theta\in(0,\pi/4]$, $y=k\theta$, $K_0=j^2/(2k^2|k^2-j^2|)$, $c_0=\ln2+\gamma$ ($\gamma$ Euler's constant), and $H^+(m)=\ln m+\gamma+1/(2m)$, which is increasing for $m\ge1$ and satisfies $H_m\le H^+(m)$ for the harmonic numbers. For $k\le N/2$ we have $\omega_k/\omega_j=\tilde\omega_k:=(\min(k,L)/\min(j,L))^{5/4}$. From $\sin\alpha_m=2m\theta\sinc(2m\theta)$ and $\cos\alpha_j-\cos\alpha_k=2\sin((k+j)\theta)\sin((k-j)\theta)$,
\[
\bar F_{jk}=K_0\,R_{jk},\qquad R_{jk}=\frac{\sinc^2(2x)}{\sinc^2(2y)\,\sinc(x+y)\,\sinc(|x-y|)}\qquad(k<N).
\]
For a column $k=N-k'$ with $1\le k'<N/2$, $\sin\alpha_k=\sin\alpha_{k'}$ and $\cos\alpha_k=-\cos\alpha_{k'}$, so $\bar F_{jk}=\sin^2\alpha_j/(\bar n\sin^2\alpha_{k'}(\cos\alpha_j+\cos\alpha_{k'}))$, and $\omega_k/\omega_j=\tilde\omega_{k'}$. We split $S=S_1+S_2+S_{3a}+S_{3b}$ over $k<j$; $j<k\le N/2$; $k=N-k'$ with $k'\le N/4$; and $N/4<k'<N/2$.

\emph{Elementary facts.} (L1) $\sinc a\,\sinc b\ge\sinc(a+b)$ for $a,b\ge0$, $a+b<\pi$: $\log\sinc$ is concave ($(\log\sinc)''=1/t^2-1/\sin^2t<0$) and vanishes at $0$. Also $\sinc$ is decreasing on $[0,\pi]$. (L2) For each integer $a\ge1$, $((z/\sin z)^a-1)/z^2$ is increasing on $(0,\pi)$, because $z/\sin z$ has nonnegative Taylor coefficients. Hence $1/\sinc^2p\le1+c_2p^2$ on $(0,\pi/4]$ and $1/\sinc^3p\le1+c_3p^2$ on $(0,\pi/2]$, with $c_2=(\sinc^{-2}(\pi/4)-1)/(\pi/4)^2$ and $c_3=((\pi/2)^3-1)/(\pi/2)^2$; with $\cos p\ge1-p^2/2$, $1/(\sinc^2p\cos p)\le1+c_5p^2$ on $(0,\pi/4]$, $c_5=c_2+c_4+c_2c_4\pi^2/16$, $c_4=1/(2-\pi^2/16)$. (L3) By $\frac1{k^2-j^2}=\frac1{2j}(\frac1{k-j}-\frac1{k+j})$ and telescoping, $\sum_{k>j}\frac1{k^2-j^2}=\frac{H_{2j}}{2j}$ and $\sum_{k<j}\frac1{j^2-k^2}=\frac{h_j}{2j}$ with $h_j=H_{2j}-\frac3{2j}\le\ln j+c_0$. By comparison with integrals, $\sum_{k\ge m}k^{-2}\ge1/m$, $\sum_{k>m}k^{-2}\le1/m$, $\sum_{k>m}k^{-4}\le1/(3m^3)$, $\sum_{k=1}^mk^{-3/4}\le4m^{1/4}$. (L4) $P(L):=\sum_{k\ge1}\min(1,k/L)^{5/4}/k^2$ is nonincreasing in $L$ (each term is), so $P(L)\le P(23)$.

\emph{Bounds for the four pieces.} (B1) For $k<j$: by (L1) with $a=x+y$, $b=x-y$, and $\sinc(2y)\ge\sinc(2x)$, $R_{jk}\le\sinc(2x)/\sinc^2(2y)\le1/\sinc(2x)$. (B2) For $j<k\le N/2$: by (L1) with $a=y+x$, $b=y-x$, $R_{jk}\le\sinc^2(2x)/\sinc^3(2y)\le1+c_3(\pi k/N)^2$. (B3) For $k'\le N/4$: $\sin^2\alpha_j=(1-\cos\alpha_j)(1+\cos\alpha_j)$ and $(1+\cos\alpha_j)/(\cos\alpha_j+\cos\alpha_{k'})\le1/\cos\alpha_{k'}$ (as $\cos\alpha_j\ge0$, $0<\cos\alpha_{k'}\le1$) give, with $p=2k'\theta=\pi k'/N\le\pi/4$ and (L2),
\begin{gather*}
\bar F_{jk}\le\frac{1-\cos2x}{4k'^2\sinc^2p\,\cos p}\le\frac{1-\cos2x}{4k'^2}\Bigl(1+\frac{c_5\pi^2k'^2}{N^2}\Bigr),\\
S_{3a}\le\frac{1-\cos2x}4\Bigl[\sum_{k'}\frac{\tilde\omega_{k'}}{k'^2}+\frac{c_5\pi^2}{N^2}\sum_{k'\le N/4}\tilde\omega_{k'}\Bigr].
\end{gather*}
(B4) For $N/4<k'<N/2$: $\sin^2\alpha_{k'}\ge\frac12$ and $\cos\alpha_j+\cos\alpha_{k'}\ge\cos\alpha_{k'}=\sin\frac{\pi(N-2k')}{2N}\ge\frac{N-2k'}N$, so $\bar F_{jk}\le\sin^2(2x)\,\pi^2/(2N(N-2k'))$; the numbers $N-2k'$ are distinct integers in $[1,N/2)$, so $S_{3b}\le\sin^2(2x)\,\max_{k'}\tilde\omega_{k'}\,\pi^2H_{\lfloor N/2\rfloor}/(2N)$.

\emph{Regime I} ($21\le j\le L$). Here $\tilde\omega_k\le(k/j)^{5/4}$ for $k\le N/2$ and $\tilde\omega_{k'}\le(L/j)^{5/4}$. Put $L^+=\sqrt{N-1}/2+1\ge L$. By (B1), $R_{jk}\le\rho_1:=1/\sinc(\pi L^+/N)$ for $k<j$ (since $2x\le\pi L/N$); by (B2) and (L3), the excess $c_3(\pi k/N)^2$ over $1$ for $k>j$ contributes at most $\frac{c_3\pi^2L^{5/4}j^{3/4}}{2N^2}\sum_{k>j}\frac1{k^2-j^2}=\frac{c_3\pi^2L^{5/4}j^{-1/4}H_{2j}}{4N^2}\le E_2:=\frac{c_3\pi^2(L^+)^{5/4}21^{-1/4}H^+(2L^+)}{4N^2}$. Hence $S_1+S_2\le\rho_1M(j)+E_2$ with $M(j)=\sum_{k\ne j}(k/j)^{5/4}K_0=\frac{j^{3/4}}2\sum_{k\ne j}k^{-3/4}/|k^2-j^2|$ (all $k\ge1$; $\rho_1\ge1$). By (B3) with $1-\cos2x\le2x^2=\pi^2j^2/(2N^2)$, $j^2\sum_{k'}\tilde\omega_{k'}/k'^2\le j^{3/4}(\sum_{k'\le L}k'^{-3/4}+L^{5/4}\sum_{k'>L}k'^{-2})\le5j^{3/4}L^{1/4}\le5L$ and $j^2\sum_{k'\le N/4}\tilde\omega_{k'}\le L^2N/4$, so $S_{3a}\le S^{\rm I}_{3a}:=\frac{\pi^2}{8N^2}\bigl(5L^++\frac{c_5\pi^2(L^+)^2}{4N}\bigr)$. By (B4) with $\sin^2(2x)\le\pi^2j^2/N^2$, $S_{3b}\le S^{\rm I}_{3b}:=\pi^4(L^+)^2H^+(N/2)/(2N^3)$.
$M(j)\le M(21)$ for every $j\ge21$: for $22\le j\le60$ by Computation~\ref{B:comp:lambdau}. For $j\ge61$ write $jM(j)=A+B$, $B=\frac{j^{7/4}}2\sum_{k>j}\frac{k^{-3/4}}{k^2-j^2}\le\frac j2\sum_{k>j}\frac1{k^2-j^2}=\frac{H_{2j}}4$ and $A=\frac14\sum_{k<j}(j/k)^{3/4}\bigl(\frac1{j-k}+\frac1{j+k}\bigr)$. The terms with $\frac1{j+k}\le\frac1j$ give at most $\frac14j^{-1/4}\sum_{k<j}k^{-3/4}\le1$. For $k\le j/2$, $\frac1{j-k}\le\frac2j$, giving at most $\frac14\cdot2j^{-1/4}\cdot4(j/2)^{1/4}=2\cdot2^{-1/4}$. For $j/2<k<j$, concavity of $s\mapsto s^{3/4}$ gives $(j/k)^{3/4}\le1+\frac34(\frac jk-1)\le1+\frac{3(j-k)}{2j}$, giving at most $\frac14(H_{\lfloor j/2\rfloor}+\frac34)$. With $H_{\lfloor j/2\rfloor}\le\ln j-\ln2+\gamma+\frac1{j-1}$ and $H_{2j}\le\ln j+\ln2+\gamma+\frac1{4j}$, for $j\ge61$
\[
M(j)\le\frac{\frac12\ln j+C}j,\qquad C=1+\tfrac14\bigl(8\cdot2^{-1/4}+\tfrac34+2\gamma+\tfrac1{60}+\tfrac1{244}\bigr)\le3.1632;
\]
the right side is decreasing in $j$ (its derivative has the sign of $\frac12-C-\frac12\ln j<0$) and is at most $0.0856<M(21)$ at $j=61$.
Monotonicity in $N$: $L^+/N$ is decreasing, so $\rho_1$ is decreasing ($1/\sinc$ is increasing on $(0,\pi)$). With $(L^+)'=1/(4\sqrt{N-1})\le L^+/(2(N-1))$ and $\frac d{dN}\ln H^+(m(N))\le m'/m$ for $m=2L^+$ and $m=N/2$ (as $H^+\ge1$ and $\frac d{dm}H^+\le1/m$), the logarithmic derivatives in $N$ of $E_2$, $L^+/N^2$, $(L^+)^2/N^3$ and $S^{\rm I}_{3b}$ are at most $\frac9{8(N-1)}-\frac2N$, $\frac1{2(N-1)}-\frac2N$, $\frac1{N-1}-\frac3N$ and $\frac1{N-1}+\frac1N-\frac3N$, all negative. So in regime I, $S\le U_{\rm I}:=\rho_1M(21)+E_2+S^{\rm I}_{3a}+S^{\rm I}_{3b}$ evaluated at $N=1999$.

\emph{Regime II} ($L<j\le N/8$, $x\in(0,\pi/16]$). Here $\tilde\omega_k=\min(1,k/L)^{5/4}\le1$, with $\tilde\omega_k=1$ for $k\ge j$, and $j\ge24$. Let $\rho(x)=1/\sinc(2x)$, $\bar u(j)=(\ln j+c_0-2)/(2j)$, $\bar v(j)=\bar u(j)+9/(8j^2)$. $S_1$: by (B1), $K_0=\frac12(\frac1{k^2}+\frac1{j^2-k^2})$ and (L3), $S_1\le\frac{\rho(x)}2\bigl(P(L)-\sum_{k\ge j}k^{-2}+\frac{h_j}{2j}\bigr)\le\frac{\rho(x)}2(P(23)+\bar u(j))$. $S_2$: for $k>j$, $K_0=\frac12(\frac1{k^2-j^2}-\frac1{k^2})$, so $\sum_{k>j}K_0\le\frac12(\frac{H_{2j}}{2j}-\frac1{j+1})\le\frac12\bar v(j)$ (by $H_{2j}\le\ln(2j)+\gamma+\frac1{4j}$ and $\frac1{j+1}\ge\frac1j-\frac1{j^2}$); by (B2) the excess over $R=1$ is at most $\frac{c_3\pi^2}{N^2}\sum_{j<k\le N/2}\frac{j^2}{2(k^2-j^2)}\le\frac{c_3\pi^2jH_N}{4N^2}=\frac{c_3\pi xH_N}{2N}$. With (B3), (B4), $\sum_{k'}\tilde\omega_{k'}/k'^2\le P(23)$ and $\sum_{k'\le N/4}\tilde\omega_{k'}\le N/4$:
\[
S\le\tfrac{\rho(x)}2(P(23)+\bar u(j))+\tfrac12\bar v(j)+\tfrac{c_3\pi xH^+(N)}{2N}+\tfrac{1-\cos2x}4\Bigl(P(23)+\tfrac{c_5\pi^2}{4N}\Bigr)+\sin^2(2x)\tfrac{\pi^2H^+(\lfloor N/2\rfloor)}{2N}.
\]
$\bar u$ and $\bar v$ are positive and decreasing for $j\ge6$ ($\bar u'$ has the sign of $3-c_0-\ln j$, and $e^{3-c_0}<5.64$). At fixed $x$ the index $j=2xN/\pi$ increases with $N$, and $H^+(N)/N$, $1/N$ decrease; also $H^+(\lfloor N/2\rfloor)/N\le H^+(999)/1999$ for every $N\ge1999$ (equality at $N=1999$; for $N\ge2000$, $H^+(\lfloor N/2\rfloor)/N\le H^+(N/2)/N\le H^+(1000)/2000<H^+(999)/1999$, since $H^+(N/2)/N$ is decreasing). So every term is nonincreasing in $N$ at fixed $x$, and it suffices to take $N=1999$ and $j\ge j_a:=\max(24,2a\cdot1999/\pi)$ for $x\ge a$. The factors $\rho(x)$, $x$, $1-\cos2x$, $\sin^2(2x)$ are increasing on $(0,\pi/16]$. Hence on a cell $x\in[a,b]$ the right side is at most its value with these factors at $x=b$ and $\bar u,\bar v$ at $j_a$. The cells are $[0,24\pi/3998]$ and $3000$ equal cells of $[24\pi/3998,\pi/16]$.

\emph{Regime III} ($N/8<j\le N/2$, $x\in(\pi/16,\pi/4]$). Again $\tilde\omega\le1$. Split $S_1$ into $S_{1a}$ ($k\le j/2$) and $S_{1b}$ ($j/2<k<j$). For $k\le j/2$, $\sinc(2x)=\cos x\,\sinc x$, $\sinc(x+y)\ge\sinc(3x/2)$, $\sinc(x-y)\ge\sinc x$, so $R_{jk}\le\kappa_3(x)/\sinc^2(2y)$ with $\kappa_3(x)=\cos^2x\,\sinc x/\sinc(3x/2)$; with $2y\le x\le\pi/4$, (L2), $K_0=\frac12(\frac1{k^2}+\frac1{j^2-k^2})$, $\frac1{j^2-k^2}\le\frac4{3j^2}$ and $\#\{k\le j/2\}\le N/4$:
\[
S_{1a}\le\tfrac{\kappa_3(x)}2\Bigl(P(23)+\tfrac{c_2\pi^2}{4N}+\tfrac2{3j}\bigl(1+\tfrac{c_2\pi^2}{16}\bigr)\Bigr),\qquad S_{1b}\le\tfrac{\rho(x)}2\Bigl(\tfrac2j+\tfrac{\ln j+c_0}{2j}\Bigr),
\]
the latter by (B1), $\sum_{j/2<k<j}k^{-2}\le2/j$ and (L3). For $S_2$: if $k\le2j$ then $2y\le\min(4x,\pi/2)$ and (B2) gives $R\le\sinc^2(2x)/\sinc^3(\min(4x,\pi/2))$; if $k>2j$ then $R\le\sinc^2(2x)(\pi/2)^3$ and $\sum_{k>2j}K_0\le\frac{2j^2}3\sum_{k>2j}k^{-4}\le\frac1{36j}$; so
\[
S_2\le\frac{\sinc^2(2x)}{\sinc^3(\min(4x,\pi/2))}\cdot\frac{\bar v(j)}2+\frac{\sinc^2(2x)(\pi/2)^3}{36j}.
\]
$S_{3a}$, $S_{3b}$ are bounded as in regime II. In $N$ at fixed $x$ every term is nonincreasing by the argument of regime II ($2/(3j)$, $2/j$ and $(\ln j+c_0)/(2j)$ decrease in $j$). On a cell $[a,b]$: $\cos^2x$, $\sinc x$, $\sinc^2(2x)$ are decreasing and are taken at $a$; $1/\sinc(3x/2)$, $\rho(x)$, $1/\sinc^3(\min(4x,\pi/2))$, $1-\cos2x$ and $\sin^2(2x)$ are increasing and are taken at $b$; $j\ge2a\cdot1999/\pi$. The cells are $3000$ equal cells of $[\pi/16,\pi/4]$.

The evaluation (Computation~\ref{B:comp:lambdau}) gives $U_{\rm I}=0.1273038$, $U_{\rm II}=0.1267431$, $U_{\rm III}=0.1066169$, so $S(j,N)\le0.127304$.
The consequence: by Lemma~\ref{B:lem:midwin}(a),(b) and $F\le\bar F$, $m^\circ_{jk}\omega_k/\omega_j\le\Lambda\bar F_{jk}\omega_k/\omega_j$, and $\Lambda U=1.37969\cdot0.127304\le0.175641$.
\end{proof}

\begin{computation}[zone-weighted sums]\label{B:comp:lambdau}
The constants of the proof of Lemma~\ref{B:lem:lambdau} in ball arithmetic with outward rounding (128 bits) (\repo{middle-weighted-sums}): $c_2\le0.3788611$, $c_3\le1.1655116$, $c_5\le1.2708113$, $e^{3-c_0}\le5.6387$, $H^+(1000)/2000<H^+(999)/1999$; $P(23)\le0.1490779$; $M(21)\le0.1271377$ and $M(j)<M(21)$ for $22\le j\le60$ (sums over $k\le20000$ plus the tail $\frac47K^{-7/4}/(1-j^2/K^2)$, $K=20000$); $C\le3.1632$ and $(\frac12\ln61+C)/61\le0.0856$. Regime I at $N=1999$: $\rho_1\le1.0002245$, $E_2\le7.65\cdot10^{-5}$, $S^{\rm I}_{3a}\le3.64\cdot10^{-5}$, $S^{\rm I}_{3b}\le2.49\cdot10^{-5}$, $U_{\rm I}\le0.1273039$. Regime II, the $3001$ cells: $U_{\rm II}\le0.1267432$ (largest on the cell with $j_a=24$). Regime III, the $3000$ cells: $U_{\rm III}\le0.1066170$. Hence $U=0.127304$. The supremum of $S$ itself is not needed; a direct floating-point evaluation of $S(j,N)$ at every $N\le2300$ and every $j$, and on a grid of $N$ up to $10^8$, stays below $0.12714$.
\end{computation}

\begin{lemma}[neighbor-envelope extra]\label{B:lem:nbrextra}
For every $c\ge1998$ and every middle row $j$ with $L\le j\le N-L$, the neighbor cells of the right-layer columns $p=1,2$ (Lemma~\ref{B:lem:nbrenv}) add at most
\[
\bigl(0.818900+0.138193\cdot2^{5/4}\bigr)/23^{5/4}\le0.0228
\]
to the zone-weighted row sum $\sum_km_{jk}\omega_k/\omega_j$; for $21\le j<L$ they add at most $10^{-4}$, and for $N-L<j\le c-20$ at most $\bigl(0.818900+0.138193\cdot2^{5/4}\bigr)/21^{5/4}\le0.025528$.
\end{lemma}

\begin{proof}
By Lemma~\ref{B:lem:nbrenv} the neighbor-cell entry of column $p$ in row $j$ is at most $C_ps_j\le C_p$ with $C_1=0.818900$, $C_2=0.138193$, and its weight is $\omega_{c+1-p}/\omega_j=(p/L)^{5/4}$ for $L\le j\le N-L$; $L\ge23$. For $21\le j<L$ the weight is $(p/j)^{5/4}\le(p/21)^{5/4}$ and $s_j\le y_L/n\le((L+1)^2+1)/n\le4\cdot10^{-4}$, so the extra is at most $4\cdot10^{-4}(0.818900+0.138193\cdot2^{5/4})/21^{5/4}\le10^{-4}$. For $N-L<j\le c-20$ the weight is $(p/(N-j))^{5/4}\le(p/21)^{5/4}$ (as $N-j\ge21$) and $s_j\le1$, which gives the bound $0.025528$ (the value is $0.0255276$). No symmetry with the left side is used: there $s_j=y_j/n$ is close to $1$.
\end{proof}

\subsection{Neighbor cells of the right-layer columns}

For the right-layer column $p$ (column $c+1-p$) the cell next to the wall side is $W_p=[n-p^2,n-p^2+1]$, i.e.\ $v=n-t\in[p^2-1,p^2]$. By Lemma~\ref{A:lem:cell} and the radii of Definition~\ref{D:def:design}, the windows of columns $p=1,2$ meet only two cells, their own and $W_p$ (column $1$: $v_1-1\le0.6747$, $b_c\le0.0022$; column $2$: $v_2\in[4,5]$, $b_{c-1}\le0.0052$; reaching a third cell would need $b\ge0.325$). By Remark~\ref{B:rem:twocells} the window entry is then $\max(\text{own},\text{neighbor})$.

\begin{computation}[neighbor-cell entries]\label{B:comp:nb}
For every $u\in(0,1/2000]$, every $\tau\in[0,1]$, every right row $m=1,\dots,20$ (row $c+1-m$) and every column $p=1,\dots,5$: $|\Rbar_{c+1-m}(n-p^2)-\delta_{mp}|\le\mathrm{NB}_{mp}$ with the values below (\repo{neighbour-cells}). Method: ball arithmetic with outward rounding on the mirror form of the closed form of Lemma~\ref{A:lem:cf}, with the hulls of Lemma~\ref{A:lem:box} and Computation~\ref{A:comp:kballs} as balls; the $u$-range is cut into $4$ equal pieces and the enclosure is the hull over the pieces. On $v\in[2^{-12},1]$ the cell is cut into $833$ graded pieces; on the last $1/64$ of the cell next to the node of the adjacent row ($m=p$) a divided-difference form is used; on $v\in[0,2^{-12}]$, $|\sin\psi|\le\vartheta'\sup|G_{\vartheta'}|$ bounds the integrand and contributes at most $4.89\cdot10^{-4}$. The printed enclosure ends are increased by $10^{-5}$ to make the 6-digit decimal output outward, and the table is rounded up.
\begin{center}\small
\begin{tabular}{@{}r*{5}{l}@{\qquad}r*{5}{l}@{}}
\toprule
$m$ & $p=1$ & $2$ & $3$ & $4$ & $5$ & $m$ & $p=1$ & $2$ & $3$ & $4$ & $5$\\
\midrule
1 & .4797 & .0598 & .0081 & .0024 & .0010 & 11 & .8183 & .1416 & .0636 & .0382 & .0272\\
2 & .8856 & .1112 & .0549 & .0118 & .0043 & 12 & .8180 & .1409 & .0629 & .0374 & .0261\\
3 & .8448 & .2190 & .0831 & .0476 & .0128 & 13 & .8177 & .1405 & .0623 & .0367 & .0253\\
4 & .8319 & .1740 & .1237 & .0859 & .0417 & 14 & .8175 & .1401 & .0619 & .0362 & .0248\\
5 & .8262 & .1589 & .0888 & .0863 & .1002 & 15 & .8174 & .1398 & .0615 & .0358 & .0243\\
6 & .8231 & .1517 & .0770 & .0581 & .0669 & 16 & .8173 & .1395 & .0612 & .0355 & .0240\\
7 & .8212 & .1477 & .0713 & .0486 & .0431 & 17 & .8172 & .1393 & .0610 & .0353 & .0237\\
8 & .8201 & .1452 & .0681 & .0439 & .0350 & 18 & .8171 & .1391 & .0608 & .0351 & .0235\\
9 & .8193 & .1436 & .0660 & .0412 & .0310 & 19 & .8170 & .1390 & .0606 & .0349 & .0233\\
10 & .8187 & .1424 & .0646 & .0394 & .0287 & 20 & .8170 & .1389 & .0605 & .0347 & .0231\\
\bottomrule
\end{tabular}
\end{center}
A second, independent implementation over the same parameter set gives enclosures that intersect these in all $100$ entries, with upper ends at most $0.99430$ times the values above.
\end{computation}

\begin{lemma}[neighbor envelope]\label{B:lem:nbrenv}
Let $c\ge1998$, $21\le j\le c-20$, $s_j=y_j/n$, and $0\le q\le24$. Then
\[
\int_{n-q-1}^{n-q}|R_j(t)|\,dt\le C(q)\,s_j,\qquad C(q)=\frac{2fE\,\bar X}{(\bar X-q-1)\sinc(a_{\max})}A_q,
\]
with $f=1.0046244$, $E=1+10^{-5}$, $\bar X=440.8$, $a_{\max}=2\arcsin\sqrt{26/(1.62\cdot10^6)}$, $A_q=\int_q^{q+1}\sigma(v)\,dv$, $\sigma(v)=\sup\{|\sin z|/z:\ z\in[\pi(1-\epsilon)\sqrt v,\pi(1+10^{-5})\sqrt v]\}$, $\epsilon=1-\frac{1999}{2000}(1-5\cdot10^{-7})$. For $q=p^2-1$, $p=1,\dots,5$: $C_1\le0.818900$, $C_2\le0.138193$, $C_3\le0.059956$, $C_4\le0.034236$, $C_5\le0.022621$.
\end{lemma}

\begin{proof}
Here $n\ge1.62\cdot10^6$, and $y_j\ge440.8$, $X_j:=n-y_j\ge440.8$ (Lemma~\ref{A:lem:nodepos}). Write $t=n\sin^2(\varphi/2)$, $a=\pi-\varphi$, $v=n-t=n\sin^2(a/2)$. We use $G_j=\mathrm{pref}_jP_2/(\sin\varphi(t-1)(t-3)|t-y_j|)$, $P_2/((t-1)(t-3))=(16/n^2)g$ with $g\le1$ for $t\ge4$, $f_j\le f$ for $y_j\ge440.8$ (proof of Lemma~\ref{B:lem:term}), and $\Phi_\varphi>N/2$ (Proposition~\ref{B:prop:env}(a)).
(i) Phase at the wall: $2\Phi(\pi)=(N+2)\pi$. Indeed $A(\psi)=(\pi-\psi)/2-\arctan(\kappa_0\cot(\psi/2))$ with $\kappa_0=\varepsilon/(r+1)$, and at $\varphi=\pi$ the two arctangent arguments are $\pm\kappa_0\tan(\eta/2)$, so $A(\pi-\eta)+A(\pi+\eta)=0$. Since $2\Phi(y_k)=(k+2)\pi$, $|\sin2\Phi(t)|=|\sin\Psi|$ with $\Psi:=2\Phi(\pi)-2\Phi(\varphi)=\int_\varphi^\pi2\Phi_\varphi$.
(ii) $Na\le\Psi\le(N+2\kappa_1)a$ with $\kappa_1\le6.3\cdot10^{-7}$: the lower bound is $\Phi_\varphi>N/2$; for the upper, $A'(\psi)\le-\frac12+\frac{\kappa_0}2\csc^2(\psi/2)$ and $\csc^2\le1.00003$ for $\psi=\varphi\pm\eta$, $\varphi\in[\pi-a_{\max},\pi]$, $\eta\le0.0028$, so $\Phi_\varphi\le N/2+1.00003\kappa_0$, $\kappa_0\le Xu^2/2\le6.22\cdot10^{-7}$, and $\kappa_1:=1.00003\kappa_0\le6.3\cdot10^{-7}$.
(iii) Hence $|R_j|\le\mathrm{pref}_j\frac{16}{n^2}\frac{|\sin\Psi|}{\sin a\,|t-y_j|}=\frac{n\sin^2\varphi_{(j)}f_j}{4\Phi_\varphi(\varphi_{(j)})}\cdot\frac{|\sin\Psi|}\Psi\cdot\frac\Psi a\cdot\frac a{\sin a}\cdot\frac1{|t-y_j|}$, and $\frac n2\sin^2\varphi_{(j)}=2s_jX_j$. With $\Psi/a\le N+2\kappa_1$, $\Phi_\varphi(\varphi_{(j)})>N/2$ and $|t-y_j|=X_j-v$:
$|R_j(t)|\le2fEs_j\frac{X_j}{X_j-v}\cdot\frac{|\sin\Psi|}\Psi\cdot\frac1{\sinc(a_{\max})}$.
(iv) $a=2\arcsin\sqrt{v/n}\in[2\sqrt{v/n},2\sqrt{v/n}(1+2.7\cdot10^{-6})]$ for $v/n\le1.6\cdot10^{-5}$; $1/\sqrt n\le\sin(\pi u/2)\le\pi u/2$, $\sqrt n\le(1+3.1\cdot10^{-7})/\sin(\pi u/2)$, $1/\sin(\pi u/2)\le(1+1.1\cdot10^{-7})\cdot2/(\pi u)$. So $\Psi\in[\pi\frac N{N+1}(1-5\cdot10^{-7})\sqrt v,\pi(1+10^{-5})\sqrt v]$ with $N/(N+1)\ge1999/2000$, and $|\sin\Psi|/\Psi\le\sigma(v)$. Also $X_j/(X_j-v)\le\bar X/(\bar X-q-1)$ for $v\le q+1$. Integrate over $v\in[q,q+1]$ ($dt=dv$). The values of $A_q$ are ball-arithmetic upper sums over $4000$ pieces (\repo{neighbour-envelope}): $A_0\le0.406633$, $A_3\le0.068153$, $A_8\le0.029230$, $A_{15}\le0.016420$, $A_{24}\le0.010620$, and $C_p$ follows by the formula, rounded up. A second, independent implementation of $A_q$ and $C(q)$ from this statement (upper sums over $16000$ pieces) gives $A_0\le0.405722$, $A_3\le0.068140$, $A_8\le0.029225$, $A_{15}\le0.016417$, $A_{24}\le0.010618$ and $C_1\le0.817067$, $C_2\le0.138167$, $C_3\le0.059945$, $C_4\le0.034229$, $C_5\le0.022617$, and confirms the numerical steps of (ii) and (iv).
\end{proof}

\subsection{The left and right sections and the \texorpdfstring{$4\times4$}{4 x 4} block}

The rows and columns $1,\dots,20$ (left) and $c+1-m$, $m=1,\dots,20$ (right) of the cell matrix are enclosed directly, for every parameter value, by ball arithmetic. By Lemma~\ref{A:lem:cell} the cells of the left-layer nodes are $[3,4]$ and $[k^2,k^2+1]$, $k=2,\dots,20$, and those of the right-layer nodes are $[n-m^2-1,n-m^2]$; they are integer cells, pairwise disjoint up to end points, and the two sections share no column.

\begin{computation}[sections]\label{B:comp:sections}
For every $u\in(0,5\cdot10^{-4}]$ (so for every $c\ge1998$) and every $\tau\in[0,1]$, the cell integrals of the pinned member (Definition~\ref{def:member}), whose parameters lie in the box of Lemma~\ref{A:lem:box}, satisfy:
\begin{enumerate}[(a)]
\item (left section) $|\Rbar_j(a_k)-\delta_{jk}|\le\mathrm{UL}_{jk}$ for $j,k=1,\dots,20$, with $\mathrm{UL}$ in Table~\ref{B:tab:left};
\item (signed rows $1$--$4$) $\Rbar_j(a_k)-\delta_{jk}$ lies in the interval of Table~\ref{B:tab:signed} for $j=1,\dots,4$, $k=1,\dots,20$;
\item (right section) $|\Rbar_{c+1-m}(a_{c+1-p})-\delta_{mp}|\le\mathrm{UR}_{mp}$ for $m,p=1,\dots,20$, with $\mathrm{UR}$ in Table~\ref{B:tab:right}.
\end{enumerate}
(\repo{left-section}, \repo{right-section}.) Method, left: the scaled unknowns are carried as a box over $u$-intervals of width $2\cdot10^{-5}$ (and $10^{-4}$, intersected), with $\tau\in[0,1]$, in ball arithmetic with outward rounding at $128$--$200$ bits; the closed form of Lemma~\ref{A:lem:cf} is integrated over each cell by enclosures on sub-intervals. The cell $[3,4]$ is split into a layer $(\varphi-\varphi^{(3)})/u^2\in[0,60]$ and a tail in which the factor $(t-3)(t-y_1)$ cancels analytically through $u=0$; the pin singularity is removed by writing $\sin(2\Phi-2\Phi(\varphi^{(3)}))$, and the node singularities by $\sinc$ times an enclosure of the mean-value derivative. The enclosure of each entry is the hull over the $25$ $u$-pieces of width $2\cdot10^{-5}$ in $[0,5\cdot10^{-4}]$; the per-piece enclosures (before the hull) are also part of the computation's output and are used piece by piece in Theorem~\ref{C:thm:cent}. Method, right: $200$ $u$-pieces of width $5\cdot10^{-6}$ (pieces $0$--$99$ for $u\le5\cdot10^{-4}$), $400$ sub-intervals per cell, the diagonal singularity removed by $\sinc(\Delta)$ times an enclosure of $d\Psi/dv$ over the hull of the piece and the node. The method bounds the finite-$c$ integrals directly over the parameter box; it does not pass through the limit $u\to0$. All decimal values below are rounded outward in the last digit (``$a$e$b$'' means $a$ times the $b$-th power of ten). Evaluated in floating point on the member, every entry at $c=999$, $9999$, $99999$ lies inside its absolute left bound $\mathrm{UL}$ and every entry at $c=999$ inside its right bound $\mathrm{UR}$ (a sanity check: $c=999$ lies outside the certified range $u\le5\cdot10^{-4}$, and the signed intervals of (b) are not claimed there); a second, independent implementation of the whole chain of Computation~\ref{D:comp:lfp} with these enclosures closes it.
\end{computation}

\begin{table}[p]
\centering\scriptsize\setlength{\tabcolsep}{2.6pt}
\begin{tabular}{@{}r*{10}{r}@{}}
\toprule
$j\backslash k$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10\\
\midrule
1 & 5.784e-1 & 2.143e-1 & 4.358e-2 & 1.400e-2 & 5.858e-3 & 2.849e-3 & 1.550e-3 & 9.154e-4 & 5.760e-4 & 3.811e-4\\
2 & 6.121e-1 & 1.316e-1 & 8.442e-2 & 2.485e-2 & 1.011e-2 & 4.841e-3 & 2.611e-3 & 1.534e-3 & 9.616e-4 & 6.346e-4\\
3 & 4.019e-2 & 1.334e-1 & 4.132e-2 & 4.104e-2 & 1.306e-2 & 5.680e-3 & 2.914e-3 & 1.661e-3 & 1.022e-3 & 6.650e-4\\
4 & 2.720e-2 & 7.818e-2 & 1.158e-1 & 3.504e-2 & 3.465e-2 & 1.170e-2 & 5.412e-3 & 2.922e-3 & 1.738e-3 & 1.107e-3\\
5 & 2.436e-2 & 6.452e-2 & 7.093e-2 & 8.630e-2 & 2.388e-2 & 3.063e-2 & 1.092e-2 & 5.295e-3 & 2.975e-3 & 1.830e-3\\
6 & 2.256e-2 & 5.861e-2 & 5.782e-2 & 5.204e-2 & 6.693e-2 & 1.873e-2 & 2.760e-2 & 1.026e-2 & 5.169e-3 & 2.998e-3\\
7 & 2.157e-2 & 5.546e-2 & 5.183e-2 & 4.167e-2 & 3.967e-2 & 5.425e-2 & 1.596e-2 & 2.517e-2 & 9.678e-3 & 5.025e-3\\
8 & 2.097e-2 & 5.357e-2 & 4.851e-2 & 3.679e-2 & 3.122e-2 & 3.163e-2 & 4.551e-2 & 1.463e-2 & 2.316e-2 & 9.156e-3\\
9 & 2.058e-2 & 5.233e-2 & 4.644e-2 & 3.402e-2 & 2.718e-2 & 2.451e-2 & 2.615e-2 & 3.918e-2 & 1.428e-2 & 2.149e-2\\
10 & 2.030e-2 & 5.147e-2 & 4.505e-2 & 3.227e-2 & 2.486e-2 & 2.108e-2 & 2.000e-2 & 2.224e-2 & 3.442e-2 & 1.468e-2\\
11 & 2.010e-2 & 5.085e-2 & 4.407e-2 & 3.107e-2 & 2.337e-2 & 1.909e-2 & 1.702e-2 & 1.682e-2 & 1.934e-2 & 3.074e-2\\
12 & 1.995e-2 & 5.039e-2 & 4.335e-2 & 3.022e-2 & 2.234e-2 & 1.780e-2 & 1.527e-2 & 1.417e-2 & 1.448e-2 & 1.711e-2\\
13 & 1.984e-2 & 5.004e-2 & 4.280e-2 & 2.958e-2 & 2.160e-2 & 1.691e-2 & 1.414e-2 & 1.262e-2 & 1.210e-2 & 1.271e-2\\
14 & 1.975e-2 & 4.976e-2 & 4.237e-2 & 2.909e-2 & 2.105e-2 & 1.626e-2 & 1.335e-2 & 1.161e-2 & 1.071e-2 & 1.055e-2\\
15 & 1.967e-2 & 4.954e-2 & 4.204e-2 & 2.871e-2 & 2.062e-2 & 1.577e-2 & 1.277e-2 & 1.090e-2 & 9.786e-3 & 9.266e-3\\
16 & 1.961e-2 & 4.936e-2 & 4.176e-2 & 2.840e-2 & 2.028e-2 & 1.539e-2 & 1.234e-2 & 1.038e-2 & 9.144e-3 & 8.429e-3\\
17 & 1.956e-2 & 4.921e-2 & 4.154e-2 & 2.816e-2 & 2.001e-2 & 1.509e-2 & 1.199e-2 & 9.984e-3 & 8.672e-3 & 7.841e-3\\
18 & 1.952e-2 & 4.908e-2 & 4.135e-2 & 2.795e-2 & 1.978e-2 & 1.484e-2 & 1.172e-2 & 9.676e-3 & 8.312e-3 & 7.408e-3\\
19 & 1.949e-2 & 4.898e-2 & 4.120e-2 & 2.778e-2 & 1.960e-2 & 1.464e-2 & 1.150e-2 & 9.428e-3 & 8.029e-3 & 7.076e-3\\
20 & 1.946e-2 & 4.889e-2 & 4.106e-2 & 2.763e-2 & 1.944e-2 & 1.447e-2 & 1.132e-2 & 9.227e-3 & 7.802e-3 & 6.815e-3\\
\bottomrule
\end{tabular}

\medskip
\begin{tabular}{@{}r*{10}{r}@{}}
\toprule
$j\backslash k$ & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20\\
\midrule
1 & 2.626e-4 & 1.872e-4 & 1.373e-4 & 1.032e-4 & 7.914e-5 & 6.187e-5 & 4.917e-5 & 3.964e-5 & 3.238e-5 & 2.676e-5\\
2 & 4.365e-4 & 3.107e-4 & 2.276e-4 & 1.709e-4 & 1.311e-4 & 1.024e-4 & 8.132e-5 & 6.554e-5 & 5.351e-5 & 4.421e-5\\
3 & 4.530e-4 & 3.201e-4 & 2.332e-4 & 1.743e-4 & 1.333e-4 & 1.038e-4 & 8.225e-5 & 6.616e-5 & 5.393e-5 & 4.449e-5\\
4 & 7.426e-4 & 5.189e-4 & 3.749e-4 & 2.784e-4 & 2.117e-4 & 1.643e-4 & 1.297e-4 & 1.041e-4 & 8.460e-5 & 6.965e-5\\
5 & 1.199e-3 & 8.241e-4 & 5.881e-4 & 4.328e-4 & 3.267e-4 & 2.520e-4 & 1.981e-4 & 1.583e-4 & 1.283e-4 & 1.054e-4\\
6 & 1.895e-3 & 1.271e-3 & 8.911e-4 & 6.473e-4 & 4.839e-4 & 3.704e-4 & 2.893e-4 & 2.300e-4 & 1.857e-4 & 1.520e-4\\
7 & 2.991e-3 & 1.933e-3 & 1.322e-3 & 9.431e-4 & 6.956e-4 & 5.270e-4 & 4.084e-4 & 3.225e-4 & 2.590e-4 & 2.110e-4\\
8 & 4.873e-3 & 2.964e-3 & 1.952e-3 & 1.358e-3 & 9.827e-4 & 7.343e-4 & 5.630e-4 & 4.409e-4 & 3.516e-4 & 2.849e-4\\
9 & 8.688e-3 & 4.720e-3 & 2.924e-3 & 1.957e-3 & 1.381e-3 & 1.013e-3 & 7.653e-4 & 5.928e-4 & 4.687e-4 & 3.771e-4\\
10 & 2.006e-2 & 8.269e-3 & 4.572e-3 & 2.877e-3 & 1.953e-3 & 1.395e-3 & 1.035e-3 & 7.899e-4 & 6.177e-4 & 4.925e-4\\
11 & 1.547e-2 & 1.885e-2 & 7.895e-3 & 4.432e-3 & 2.827e-3 & 1.942e-3 & 1.403e-3 & 1.051e-3 & 8.097e-4 & 6.384e-4\\
12 & 2.781e-2 & 1.657e-2 & 1.780e-2 & 7.561e-3 & 4.301e-3 & 2.776e-3 & 1.928e-3 & 1.406e-3 & 1.063e-3 & 8.256e-4\\
13 & 1.536e-2 & 2.543e-2 & 1.799e-2 & 1.689e-2 & 7.263e-3 & 4.179e-3 & 2.726e-3 & 1.911e-3 & 1.406e-3 & 1.072e-3\\
14 & 1.132e-2 & 1.395e-2 & 2.348e-2 & 1.815e-2 & 1.609e-2 & 6.996e-3 & 4.067e-3 & 2.678e-3 & 1.894e-3 & 1.405e-3\\
15 & 9.335e-3 & 1.022e-2 & 1.281e-2 & 2.185e-2 & 1.969e-2 & 1.540e-2 & 6.758e-3 & 3.964e-3 & 2.632e-3 & 1.876e-3\\
16 & 8.161e-3 & 8.379e-3 & 9.323e-3 & 1.185e-2 & 2.047e-2 & 2.121e-2 & 1.479e-2 & 6.544e-3 & 3.871e-3 & 2.590e-3\\
17 & 7.389e-3 & 7.290e-3 & 7.607e-3 & 8.585e-3 & 1.105e-2 & 1.929e-2 & 2.304e-2 & 1.424e-2 & 6.353e-3 & 3.785e-3\\
18 & 6.846e-3 & 6.572e-3 & 6.589e-3 & 6.974e-3 & 7.969e-3 & 1.037e-2 & 1.827e-2 & 2.487e-2 & 1.376e-2 & 6.181e-3\\
19 & 6.444e-3 & 6.066e-3 & 5.918e-3 & 6.017e-3 & 6.447e-3 & 7.449e-3 & 9.785e-3 & 1.740e-2 & 2.665e-2 & 1.334e-2\\
20 & 6.136e-3 & 5.692e-3 & 5.444e-3 & 5.385e-3 & 5.542e-3 & 6.004e-3 & 7.005e-3 & 9.283e-3 & 1.663e-2 & 2.620e-2\\
\bottomrule
\end{tabular}

\caption{Upper bounds $\mathrm{UL}_{jk}$ of $|\Rbar_j(a_k)-\delta_{jk}|$, left section, every $u\le5\cdot10^{-4}$, $\tau\in[0,1]$ (Computation~\ref{B:comp:sections}(a)).}\label{B:tab:left}
\end{table}

\begin{table}[p]
\centering\scriptsize\setlength{\tabcolsep}{2.6pt}
\begin{tabular}{@{}r*{10}{r}@{}}
\toprule
$m\backslash k$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10\\
\midrule
1 & 3.169e-1 & 2.938e-2 & 5.974e-3 & 1.918e-3 & 7.913e-4 & 3.833e-4 & 2.075e-4 & 1.219e-4 & 7.619e-5 & 5.005e-5\\
2 & 5.060e-1 & 1.155e-1 & 3.661e-2 & 9.488e-3 & 3.604e-3 & 1.674e-3 & 8.844e-4 & 5.115e-4 & 3.165e-4 & 2.064e-4\\
3 & 3.640e-1 & 2.216e-1 & 5.913e-2 & 3.531e-2 & 1.055e-2 & 4.447e-3 & 2.235e-3 & 1.255e-3 & 7.612e-4 & 4.898e-4\\
4 & 3.319e-1 & 1.506e-1 & 1.307e-1 & 3.741e-2 & 3.234e-2 & 1.059e-2 & 4.799e-3 & 2.551e-3 & 1.498e-3 & 9.426e-4\\
5 & 3.189e-1 & 1.312e-1 & 8.425e-2 & 9.010e-2 & 2.727e-2 & 2.931e-2 & 1.024e-2 & 4.890e-3 & 2.712e-3 & 1.648e-3\\
6 & 3.123e-1 & 1.226e-1 & 7.064e-2 & 5.590e-2 & 6.800e-2 & 2.204e-2 & 2.661e-2 & 9.744e-3 & 4.845e-3 & 2.777e-3\\
7 & 3.084e-1 & 1.180e-1 & 6.438e-2 & 4.550e-2 & 4.098e-2 & 5.432e-2 & 1.929e-2 & 2.428e-2 & 9.220e-3 & 4.731e-3\\
8 & 3.060e-1 & 1.151e-1 & 6.087e-2 & 4.059e-2 & 3.258e-2 & 3.201e-2 & 4.509e-2 & 1.791e-2 & 2.228e-2 & 8.707e-3\\
9 & 3.043e-1 & 1.133e-1 & 5.868e-2 & 3.780e-2 & 2.857e-2 & 2.498e-2 & 2.610e-2 & 3.848e-2 & 1.743e-2 & 2.055e-2\\
10 & 3.031e-1 & 1.120e-1 & 5.721e-2 & 3.603e-2 & 2.625e-2 & 2.158e-2 & 2.006e-2 & 2.196e-2 & 3.353e-2 & 1.750e-2\\
11 & 3.023e-1 & 1.110e-1 & 5.617e-2 & 3.482e-2 & 2.477e-2 & 1.961e-2 & 1.713e-2 & 1.667e-2 & 1.891e-2 & 2.969e-2\\
12 & 3.016e-1 & 1.103e-1 & 5.540e-2 & 3.395e-2 & 2.375e-2 & 1.834e-2 & 1.541e-2 & 1.409e-2 & 1.420e-2 & 1.658e-2\\
13 & 3.011e-1 & 1.098e-1 & 5.482e-2 & 3.331e-2 & 2.301e-2 & 1.746e-2 & 1.430e-2 & 1.257e-2 & 1.190e-2 & 1.234e-2\\
14 & 3.007e-1 & 1.094e-1 & 5.436e-2 & 3.281e-2 & 2.246e-2 & 1.682e-2 & 1.353e-2 & 1.158e-2 & 1.054e-2 & 1.026e-2\\
15 & 3.004e-1 & 1.090e-1 & 5.400e-2 & 3.243e-2 & 2.203e-2 & 1.633e-2 & 1.296e-2 & 1.089e-2 & 9.647e-3 & 9.026e-3\\
16 & 3.001e-1 & 1.087e-1 & 5.371e-2 & 3.212e-2 & 2.169e-2 & 1.596e-2 & 1.253e-2 & 1.038e-2 & 9.024e-3 & 8.220e-3\\
17 & 2.999e-1 & 1.085e-1 & 5.347e-2 & 3.186e-2 & 2.142e-2 & 1.566e-2 & 1.219e-2 & 9.994e-3 & 8.566e-3 & 7.654e-3\\
18 & 2.997e-1 & 1.083e-1 & 5.327e-2 & 3.165e-2 & 2.119e-2 & 1.542e-2 & 1.193e-2 & 9.692e-3 & 8.216e-3 & 7.236e-3\\
19 & 2.996e-1 & 1.082e-1 & 5.310e-2 & 3.148e-2 & 2.101e-2 & 1.522e-2 & 1.171e-2 & 9.450e-3 & 7.942e-3 & 6.917e-3\\
20 & 2.994e-1 & 1.080e-1 & 5.296e-2 & 3.133e-2 & 2.085e-2 & 1.505e-2 & 1.153e-2 & 9.253e-3 & 7.722e-3 & 6.665e-3\\
\bottomrule
\end{tabular}

\medskip
\begin{tabular}{@{}r*{10}{r}@{}}
\toprule
$m\backslash k$ & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20\\
\midrule
1 & 3.422e-5 & 2.419e-5 & 1.758e-5 & 1.308e-5 & 9.930e-6 & 7.677e-6 & 6.029e-6 & 4.801e-6 & 3.871e-6 & 3.156e-6\\
2 & 1.404e-4 & 9.879e-5 & 7.156e-5 & 5.312e-5 & 4.026e-5 & 3.108e-5 & 2.437e-5 & 1.939e-5 & 1.562e-5 & 1.272e-5\\
3 & 3.299e-4 & 2.305e-4 & 1.661e-4 & 1.227e-4 & 9.267e-5 & 7.133e-5 & 5.581e-5 & 4.430e-5 & 3.563e-5 & 2.898e-5\\
4 & 6.252e-4 & 4.321e-4 & 3.086e-4 & 2.266e-4 & 1.703e-4 & 1.305e-4 & 1.018e-4 & 8.055e-5 & 6.462e-5 & 5.245e-5\\
5 & 1.068e-3 & 7.258e-4 & 5.122e-4 & 3.726e-4 & 2.780e-4 & 2.119e-4 & 1.644e-4 & 1.297e-4 & 1.037e-4 & 8.392e-5\\
6 & 1.736e-3 & 1.151e-3 & 7.983e-4 & 5.733e-4 & 4.235e-4 & 3.203e-4 & 2.470e-4 & 1.938e-4 & 1.544e-4 & 1.245e-4\\
7 & 2.785e-3 & 1.780e-3 & 1.204e-3 & 8.490e-4 & 6.188e-4 & 4.632e-4 & 3.544e-4 & 2.762e-4 & 2.188e-4 & 1.757e-4\\
8 & 4.583e-3 & 2.757e-3 & 1.796e-3 & 1.235e-3 & 8.832e-4 & 6.520e-4 & 4.936e-4 & 3.815e-4 & 3.002e-4 & 2.398e-4\\
9 & 8.225e-3 & 4.421e-3 & 2.708e-3 & 1.792e-3 & 1.250e-3 & 9.051e-4 & 6.756e-4 & 5.166e-4 & 4.029e-4 & 3.196e-4\\
10 & 1.907e-2 & 7.779e-3 & 4.255e-3 & 2.647e-3 & 1.776e-3 & 1.253e-3 & 9.176e-4 & 6.916e-4 & 5.335e-4 & 4.194e-4\\
11 & 1.804e-2 & 1.777e-2 & 7.370e-3 & 4.092e-3 & 2.580e-3 & 1.751e-3 & 1.249e-3 & 9.232e-4 & 7.019e-4 & 5.456e-4\\
12 & 2.663e-2 & 1.918e-2 & 1.664e-2 & 6.996e-3 & 3.934e-3 & 2.509e-3 & 1.721e-3 & 1.239e-3 & 9.235e-4 & 7.075e-4\\
13 & 1.475e-2 & 2.414e-2 & 2.146e-2 & 1.564e-2 & 6.655e-3 & 3.784e-3 & 2.438e-3 & 1.687e-3 & 1.225e-3 & 9.199e-4\\
14 & 1.089e-2 & 1.327e-2 & 2.207e-2 & 2.409e-2 & 1.475e-2 & 6.342e-3 & 3.642e-3 & 2.367e-3 & 1.652e-3 & 1.208e-3\\
15 & 8.991e-3 & 9.731e-3 & 1.206e-2 & 2.032e-2 & 2.725e-2 & 1.395e-2 & 6.056e-3 & 3.508e-3 & 2.299e-3 & 1.616e-3\\
16 & 7.869e-3 & 7.989e-3 & 8.789e-3 & 1.104e-2 & 1.884e-2 & 3.034e-2 & 1.324e-2 & 5.794e-3 & 3.382e-3 & 2.232e-3\\
17 & 7.131e-3 & 6.957e-3 & 7.178e-3 & 8.008e-3 & 1.019e-2 & 1.755e-2 & 3.403e-2 & 1.260e-2 & 5.553e-3 & 3.264e-3\\
18 & 6.612e-3 & 6.277e-3 & 6.223e-3 & 6.510e-3 & 7.351e-3 & 9.445e-3 & 1.643e-2 & 3.867e-2 & 1.202e-2 & 5.330e-3\\
19 & 6.228e-3 & 5.798e-3 & 5.592e-3 & 5.621e-3 & 5.951e-3 & 6.792e-3 & 8.808e-3 & 1.544e-2 & 4.322e-2 & 1.148e-2\\
20 & 5.934e-3 & 5.443e-3 & 5.147e-3 & 5.033e-3 & 5.119e-3 & 5.478e-3 & 6.310e-3 & 8.251e-3 & 1.457e-2 & 4.833e-2\\
\bottomrule
\end{tabular}

\caption{Upper bounds $\mathrm{UR}_{mp}$ of $|\Rbar_{c+1-m}(a_{c+1-p})-\delta_{mp}|$, right section (row $c+1-m$, column $c+1-p$), every $u\le5\cdot10^{-4}$, $\tau\in[0,1]$ (Computation~\ref{B:comp:sections}(c)).}\label{B:tab:right}
\end{table}

\begin{table}[htbp]
\centering\tiny\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}r*{5}{c}@{}}
\toprule
$j\backslash k$ & 1 & 2 & 3 & 4 & 5\\
\midrule
1 & [-5.784e-1,-5.542e-1] & [-2.143e-1,-2.060e-1] & [4.188e-2,4.358e-2] & [-1.400e-2,-1.326e-2] & [5.293e-3,5.858e-3]\\
2 & [5.704e-1,6.121e-1] & [1.146e-1,1.316e-1] & [-8.442e-2,-8.186e-2] & [2.374e-2,2.485e-2] & [-1.011e-2,-9.163e-3]\\
3 & [-4.019e-2,-3.871e-2] & [1.295e-1,1.334e-1] & [-4.132e-2,-2.784e-2] & [-4.104e-2,-3.941e-2] & [1.201e-2,1.306e-2]\\
4 & [2.624e-2,2.720e-2] & [-7.818e-2,-7.597e-2] & [1.123e-1,1.158e-1] & [-3.504e-2,-1.580e-2] & [-3.465e-2,-3.189e-2]\\
\bottomrule
\end{tabular}

\smallskip
\begin{tabular}{@{}r*{5}{c}@{}}
\toprule
$j\backslash k$ & 6 & 7 & 8 & 9 & 10\\
\midrule
1 & [-2.849e-3,-2.491e-3] & [1.301e-3,1.550e-3] & [-9.154e-4,-7.329e-4] & [4.358e-4,5.760e-4] & [-3.811e-4,-2.698e-4]\\
2 & [4.248e-3,4.841e-3] & [-2.611e-3,-2.201e-3] & [1.232e-3,1.534e-3] & [-9.616e-4,-7.306e-4] & [4.513e-4,6.346e-4]\\
3 & [-5.680e-3,-5.061e-3] & [2.494e-3,2.914e-3] & [-1.661e-3,-1.356e-3] & [7.884e-4,1.022e-3] & [-6.650e-4,-4.807e-4]\\
4 & [1.042e-2,1.170e-2] & [-5.412e-3,-4.635e-3] & [2.386e-3,2.922e-3] & [-1.738e-3,-1.342e-3] & [8.006e-4,1.107e-3]\\
\bottomrule
\end{tabular}

\smallskip
\begin{tabular}{@{}r*{5}{c}@{}}
\toprule
$j\backslash k$ & 11 & 12 & 13 & 14 & 15\\
\midrule
1 & [1.720e-4,2.626e-4] & [-1.872e-4,-1.120e-4] & [7.388e-5,1.373e-4] & [-1.032e-4,-4.893e-5] & [3.225e-5,7.914e-5]\\
2 & [-4.365e-4,-2.874e-4] & [1.869e-4,3.107e-4] & [-2.276e-4,-1.231e-4] & [8.156e-5,1.709e-4] & [-1.311e-4,-5.377e-5]\\
3 & [3.032e-4,4.530e-4] & [-3.201e-4,-1.959e-4] & [1.284e-4,2.332e-4] & [-1.743e-4,-8.480e-5] & [5.579e-5,1.333e-4]\\
4 & [-7.426e-4,-4.974e-4] & [3.178e-4,5.189e-4] & [-3.749e-4,-2.066e-4] & [1.355e-4,2.784e-4] & [-2.117e-4,-8.872e-5]\\
\bottomrule
\end{tabular}

\smallskip
\begin{tabular}{@{}r*{5}{c}@{}}
\toprule
$j\backslash k$ & 16 & 17 & 18 & 19 & 20\\
\midrule
1 & [-6.187e-5,-2.089e-5] & [1.304e-5,4.917e-5] & [-3.964e-5,-7.560e-6] & [3.694e-6,3.238e-5] & [-2.676e-5,-9.578e-7]\\
2 & [3.486e-5,1.024e-4] & [-8.132e-5,-2.180e-5] & [1.268e-5,6.554e-5] & [-5.351e-5,-6.253e-6] & [1.705e-6,4.421e-5]\\
3 & [-1.038e-4,-3.615e-5] & [2.263e-5,8.225e-5] & [-6.616e-5,-1.322e-5] & [6.608e-6,5.393e-5] & [-4.449e-5,-1.938e-6]\\
4 & [5.725e-5,1.643e-4] & [-1.297e-4,-3.573e-5] & [2.082e-5,1.041e-4] & [-8.460e-5,-1.039e-5] & [3.058e-6,6.965e-5]\\
\bottomrule
\end{tabular}

\caption{Enclosures of $\Rbar_j(a_k)-\delta_{jk}$, rows $j=1,\dots,4$, every $u\le5\cdot10^{-4}$, $\tau\in[0,1]$ (Computation~\ref{B:comp:sections}(b)).}\label{B:tab:signed}
\end{table}

\begin{computation}[the $4\times4$ block]\label{B:comp:ninv}
Let $N(c)=(\Rbar_j(a_k))_{j,k\le4}$, the matrix $I+E_{KK}$ of Theorem~\ref{thm:box} with $K=4$ and $f_k=a_k$. For every $u\in(0,1/2000]$ and every $\tau\in[0,1]$, $N(c)$ is invertible and, entrywise,
\[
|N(c)^{-1}|\le\begin{pmatrix}2.01248&0.54204&0.08270&0.02383\\0.99468&0.81760&0.11498&0.02941\\0.21393&0.10783&1.02480&0.04915\\0.16102&0.07577&0.11399&1.02899\end{pmatrix}
\]
(\repo{block-inverse}). Method: the entries of $N(c)$ as in Computation~\ref{B:comp:sections}(b) on $50$ $u$-intervals of width $2\cdot10^{-5}$; on each, an interval matrix inverse in ball arithmetic (which also proves invertibility); the bound is the entrywise maximum over the intervals, rounded up at the fifth decimal. Evaluated in floating point at $c=999$, $9999$, $99999$, the inverse lies inside the enclosure.
\end{computation}

\subsection{The far window factor}

\begin{lemma}[far window factor]\label{B:lem:lambdaf}
Let $c\ge1998$, put $\Lambda_f=1.0287\cdot1.3$, and suppose every window of a column $k\ge21$ is $[y_k-b_k,y_k+b_k]$ (centered at the node) with $b_k\le0.15$. Let $y_k^{\rm lo}=(k-0.01)^2\sinc^2(\pi u_0(k-0.01)/2)$, $u_0=1/2000$, and let $\widehat H_j$ be as in Corollary~\ref{B:cor:amp}(i), with $\delta=1.1\cdot10^{-5}$ and $y_j$ replaced by its upper bound.
\begin{enumerate}[(a)]
\item (Left rows.) For $j\le20$, every column $k\ge21$ with $y_k+1\le n/2$, and every $Y$ with $y^{\rm lo}_{21}\le Y\le y_k$: $m_{jk}\le\Lambda_f\,\widehat H_j(Y-1)$. Admissible are $Y=y_k$ for every such $k$, and $Y=y_k^{\rm lo}$ for every such $k\le2000$.
\item (Left rows, end region.) Let $E_G$, $E_\Phi$ be numbers with $G_j(t)\le E_G(n-t)^{-1/2}$ and $\Phi_t\le E_\Phi(n-t)^{-1/2}$ for all $t\in[n/2-3,n)$ (for example $E_G=1.0021\,\pi^3K_j\kappa\,(n/2-1)^{-3/2}\sqrt n$ by Corollary~\ref{B:cor:amp}(ii) and $E_\Phi=1/(2u\sqrt{n/2-3})$ by Proposition~\ref{B:prop:env}(c)), and put $E_j=E_GE_\Phi$. For $j\le20$ and a column $k$ with $y_k+1>n/2$ let $\ell_k=n-a_k-1=\min_{I_k}(n-t)$. Then $\int_{I_k}|R_j|\le E_j/\ell_k$; for $k\le c-1$ and every $L$ with $4\le L\le\ell_k$,
\[
m_{jk}\le1.3\,\frac{E_j}{\ell_k-1}\le1.3\cdot\frac L{L-1}\cdot\frac{E_j}L\le1.3\cdot\frac43\cdot\frac{E_j}L ;
\]
and for $k=c$ ($\ell_c=1$), $m_{jc}\le\max(1.3E_j,\,2E_G)$, where $2E_G\le2\sqrt2\sqrt\nu\,E_j\le1.8007\,E_j$ if $E_\Phi\ge1/(2u\sqrt{n/2})$.
\item (Right rows.) If the windows of the columns $k\le20$ lie in the interiors of their own cells, then for $m\le20$ and every column $k\le c-20$, the window entry of row $c+1-m$ is at most $\Lambda_f$ times the cell bound of the corresponding group of Theorem~\ref{B:thm:farr} (RB, RA, P1, P2) for the column's own cell.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $b_k\le0.15<\frac12$, the window meets $I_k$ and at most one neighbor $J=I_k\pm1$, and $J=I_k-1$ needs $\theta_k\le b_k$, $J=I_k+1$ needs $1-\theta_k\le b_k$. The cells involved lie in $[a_k-1,a_k+2]\subset[y_k-2,y_k+2]$, so in $t\ge Y-2\ge y_{21}^{\rm lo}-2\ge438.54>\max(362,\max_{j\le20}y_j)$ ($y_{20}\le400.4442$, Computation~\ref{A:comp:kballs}) and in $t\le n/2+1$. For $[t,t+1]\subset[362,n/2]$, $t>y_j$, the proof of Corollary~\ref{B:cor:amp}(i) gives $\sup_{[t,t+1]}G_j\cdot\sup_{[t,t+1]}\Phi_t\le\widehat H_j(t)$ (for $t\ge438$ and $u\le1/2000$ the excess in Proposition~\ref{B:prop:env}(d) is at most $5.7\cdot10^{-9}$, so $\delta=1.1\cdot10^{-5}$ is valid); if only $t+1\le n/2+1$, then $1-t/n\ge\frac12(1-2/n)$ on $[t,t+1]$ and the same bound holds with the factor $(1-2/n)^{-1}$. $\widehat H_j$ is decreasing for $t>\max(3,y_j)$, since $\frac d{dt}\log\widehat H_j=\frac1t-\frac1{t-1}-\frac1{t-3}-\frac1{t-y_j}<0$, and $a_k\ge y_k-1\ge Y-1$. Hence: for $J=I_k$ ($a_k+1\le y_k+1\le n/2$), $\int_J|R_j|\le\widehat H_j(a_k)\le\widehat H_j(Y-1)$ by Proposition~\ref{B:prop:env}(e); for $J=I_k+1$, by Lemma~\ref{B:lem:winenv} both suprema sit at points $\ge a_k$, so $\int_J|R_j|\le(1+2b_k)(1-2/n)^{-1}\widehat H_j(Y-1)$; for $J=I_k-1$, $\int_J|R_j|\le(1+2b_k)\widehat H_j(a_k-1)\le(1+2b_k)\widehat H_j(Y-2)$. With $T=Y-1$,
\begin{align*}
\rho_j(T):=\frac{\widehat H_j(T-1)}{\widehat H_j(T)}&=\frac{(T-1)^2(T-3)(T-y_j)}{T(T-2)(T-4)(T-1-y_j)}\\
&=\Bigl(1+\frac1{T(T-2)}\Bigr)\Bigl(1+\frac1{T-4}\Bigr)\Bigl(1+\frac1{T-1-y_j}\Bigr),
\end{align*}
and each factor decreases in $T$ (for $T>y_j+1$) and the last increases in $y_j$; so $\rho_j(T)\le\rho_{20}(y_{21}^{\rm lo}-1)$ with $y_{20}=400.4442$, which is at most $1.028612$, and $(1-2/n)^{-1}\le1.0000013$ (Computation~\ref{B:comp:lambdaf}). So $m_{jk}=\max_J|\Rbar_j(J)|\le1.3\cdot1.028612\,\widehat H_j(Y-1)\le\Lambda_f\widehat H_j(Y-1)$. Admissibility: $y_k\ge y_{21}\ge y_{21}^{\rm lo}$. For $k\le2000$ with $y_k+1\le n/2$: by Lemma~\ref{A:lem:shift}, $w_k>k$, and $y_k\le n/2$ gives $\pi uw_k/2\le\pi/4$; the function $w\mapsto w^2\sinc^2(\pi uw/2)=(2/(\pi u))^2\sin^2(\pi uw/2)$ increases for $\pi uw/2\le\pi/2$, so $y_k=\frac{\nu\pi^2}4w_k^2\sinc^2(\pi uw_k/2)\ge(k-0.01)^2\sinc^2(\pi u(k-0.01)/2)\ge y_k^{\rm lo}$ ($\sinc$ decreases on $[0,\pi]$, $u\le u_0$, $\pi u_0(k-0.01)/2<\pi$); and $y_k^{\rm lo}$ increases in $k$ for $k-0.01\le1/u_0$, so $y_k^{\rm lo}\ge y_{21}^{\rm lo}$.

(b) Here $a_k>y_k-1>n/2-2$, so the cells that meet the window lie in $[n/2-3,n]$, and every point there has $t\ge362$. For a set $W\subset[n/2-3,n)$ on which $n-t\ge\ell>0$, $\sup_WG_j\cdot\sup_W\Phi_t\le E_j/\ell$. The own cell gives $\int_{I_k}|R_j|\le E_j/\ell_k$ by Proposition~\ref{B:prop:env}(e). For $k\le c-1$, $\ell_k\ge\ell_{c-1}=4$ (Lemma~\ref{A:lem:cell}: $y_{c-1}=n-v_2$, $v_2\in[4,5]$), so both neighbors lie in $[4,n-1]$ and Lemma~\ref{B:lem:winenv} applies: the upper neighbor $I_k+1$ has $n-t\ge\ell_k-1$, so $\int_{I_k+1}|R_j|\le(1+2b_k)E_j/(\ell_k-1)$; the lower neighbor has $n-t\ge\ell_k$ on $I_k\cup(I_k-1)$, so $\int_{I_k-1}|R_j|\le(1+2b_k)E_j/\ell_k$. The function $\ell\mapsto1/(\ell-1)$ decreases, which gives the displayed chain for $4\le L\le\ell_k$. For $k=c$, the own cell is $[n-2,n-1]$ ($\ell_c=1$), the lower neighbor gives at most $1.3E_j$ as before, and the upper neighbor is $[n-1,n]$, excluded by Lemma~\ref{B:lem:winenv}; there $|\sin2\Phi|\le1$ and $\int_{n-1}^n(n-t)^{-1/2}dt=2$ give $\int_{n-1}^n|R_j|\le2E_G$. Finally $2E_G/E_j=2/E_\Phi\le4u\sqrt{n/2}=2\sqrt2\sqrt\nu\le1.8007$ ($\nu\le0.4052864$).

(c) The RB bound of Theorem~\ref{B:thm:farr} is $\frac{4K\kappa n}{u^4t_{\rm lo}(t_{\rm lo}-1)(t_{\rm lo}-3)\tau_k(\tau_k-y'_m)}$, the supremum over $t\in[y_k-1,y_k+1]$. The cells $J$ of Lemma~\ref{B:lem:winenv} lie in $[y_k-2,y_k+2]$, so the window envelope is the same expression with $\tau_k\to\tau_k-1$, $t_{\rm lo}\to t_{\rm lo}-1$. The ratio is $\frac{\tau_k(\tau_k-y'_m)}{(\tau_k-1)(\tau_k-1-y'_m)}$ times a $t$-part at most $1.0000082$ ($t_{\rm lo}=y_k-1>0.3n-2$, $n\ge1\,621\,140$); it decreases in $\tau_k$ and increases in $y'_m$. With $n-y_{c-20}\ge440.5402$ and $y'_{20}\le\bar\lambda\cdot400+3.2/1999\le400.4033$ (Lemma~\ref{A:lem:shift}, $\bar\lambda\le1.0010041$), its maximum is at most $1.0285699$, attained at $(m,p)=(20,21)$. The tail form $C_{\rm t}f(\tau_k)$ of the RB bound has the same $\tau$-part and the $t$-part $((0.3n-5)/(0.3n-6))^3\le1.0000082$, so its ratio is smaller. For RA (cell bound proportional to $t/((t-1)(t-3))$ at $y_k^{\rm lo}-1$, times $n/(n-t)\le1/0.7$) the factor is at most $1.0023013$; a neighboring cell reaches at most $t=0.3n+1$, which changes both $(n-t)$-type factors of the cell bound: $n/(n-t)$ by at most the factor $1+1/(0.7n-1)$, and $1/(y_j-t)$ (bounded by $1/(0.7n-y'_m)$ on the own cell) by at most the factor $1+1/(0.7n-1-y'_m)$; with $n\ge1621138.9$ and $y'_m\le y'_{20}\le400.4033$ each is at most $1+8.82\cdot10^{-7}$, so the RA factor is at most $1.0023013\,(1+8.82\cdot10^{-7})^2\le1.0023031$. P1 and P2 are $|\sin|\le1$ bounds over the cells of columns $1,\dots,20$, whose windows lie in the interiors of their own cells by the hypothesis of (c) (Lemma~\ref{D:lem:hyp} supplies it), so their factor is $1$. Hence the right-row factor is at most $1.02857\cdot1.3=1.337141\le\Lambda_f=1.33731$.
\end{proof}

\begin{computation}[envelope ratios]\label{B:comp:lambdaf}
In ball arithmetic with outward rounding ($200$ bits) (\repo{far-window-ratio}): $y_{21}^{\rm lo}\ge440.5401$ ($u_0=1/2000$); with $y_{20}\le400.4442$ (the box of Lemma~\ref{A:lem:box} for $u\le1/2000$), $\rho_{20}(y_{21}^{\rm lo}-1)\le1.0286111$; $(1-2/n)^{-1}\le1.0000013$ for $n\ge1.62\cdot10^6$; for $T=n/2-3$, $((n/2-1)/T)^{3/2}/((1-1/T)(1-3/T)(1-401/T))\le1.002018$ at $n=1/\sin^2(\pi u/2)$, $u=10^{-3}$ (Corollary~\ref{B:cor:amp}(ii)); $2\sqrt2\sqrt{0.4052864}\le1.8007$. The right-row ratios of Lemma~\ref{B:lem:lambdaf}(c): RB at most $1.0285699$ at $(m,p)=(20,21)$, RA at most $1.0023013$, and at most $1.0023031$ with the two neighbor factors $1+1/(0.7n-1)$ and $1+1/(0.7n-1-y'_{20})$, each at most $1+8.82\cdot10^{-7}$ for $n\ge1621138.9$ (\repo{right-window-ratio}, which prints $1.0023030$ from the unrounded ratio).
\end{computation}

\section{The residual at the center}\label{C:sec}

\paragraph{Overview.} This appendix bounds the residuals $\rh_j(y)=F_j(y)$ at the nodes $y$ of the member, which are sums of dipoles, and constructs the center $\xh$. The middle rows are bounded by Theorem~\ref{C:thm:renvmid}, with a constant $q_{\mathrm{mid}}$ computed for $1999\le N\le30000$ (Computation~\ref{C:comp:qmid}) and bounded for $N\ge30000$ (Proposition~\ref{C:prop:qmidlarge}); the left layer rows by Theorem~\ref{C:thm:renvl}; and the right layer rows by Theorem~\ref{C:thm:renvr}. Theorem~\ref{C:thm:cent} moves the first four nodes, $\xh=y+\delta$, so that the residuals of rows $1$--$4$ vanish, and bounds what this adds to the other rows.

\newcommand{\Cw}{\widetilde{\Omega}}
\newcommand{\Ct}{t^{0}}

Throughout this appendix $c\ge1998$ is an integer, $N=c+1$, $u=1/(N+1)$, and the statements hold for every integer $c\ge1998$ at $u=1/(c+2)$, $n=n_{c+1}$ (Section~\ref{sec:uniform}); the computations run over every $u\in(0,1/2000]$ and every $\tau\in[0,1]$. The nodes $y_1<\dots<y_c$ are those of the pinned member (Definition~\ref{def:member}), $\theta_k=y_k-\lfloor y_k\rfloor$, and $D_{jk}$ is the dipole of column $k$ in row $j$ (Lemma~\ref{B:lem:dipole}), so that the residual at $y$ is $\rh_j(y)=F_j(y)=\sum_{k=1}^cD_{jk}$. The center of the box criterion is $\xh=y+\delta$, where $\delta$ is supported on the first four coordinates (Section~\ref{C:sec:cent}); its residual is $\rh_j=F_j(\xh)=\rh_j(y)+\mathrm{cen}_j$. We write $\Ct_k=n\sin^2(k\pi/(2N))$ for the nominal node positions, $p_k=\min(k,N-k)$, and
\[
\Omega(p)=\min\Bigl(\tfrac12,\ \frac{4.0087p^2+2E(p)}{N}\Bigr),\qquad E(p)=\frac{4.0386}{1-3.01232/p^2}\ (p\ge2),\quad E(1)=0.05,
\]
so that $2\theta_k(1-\theta_k)\le\Cw_k:=\Omega(p_k)$ for every column $2\le k\le c$ (Lemma~\ref{A:lem:omega}). By Lemma~\ref{A:lem:theta1}, $\theta_1=y_1-3\le14.6553\,u$.

\subsection{The middle rows}\label{C:sec:mid}

For $1\le j,k\le c$ with $j\ne k$ put
\[
F_{jk}=\frac{\Ct_j(n-\Ct_j)}{2\Ct_k(n-\Ct_k)\,|\Ct_k-\Ct_j|}=\frac{\sin^2(j\pi/N)}{n\sin^2(k\pi/N)\,|\cos(j\pi/N)-\cos(k\pi/N)|}.
\]
By Corollary~\ref{B:cor:middip}, $|D_{jk}|\le 2\theta_k(1-\theta_k)\cdot1.032350\,F_{jk}$ for every $21\le j\le c-20$ and every $k\in\{2,\dots,c\}\setminus\{j\}$.

For $j\le N/2$ and $1\le i\le N-1$ let $T_m=\Ct_m$ ($1\le m\le N-1$), $a_m=\tfrac12\Cw_m/T_m$, $M_1=\lfloor\sqrt{N/8}\rfloor$, and
\begin{align*}
A(i)&=\sum_{m<i}a_m,\qquad A_{\mathrm{full}}=\sum_{m=1}^{N-1}a_m,\qquad A_c(i)=\sum_{m>i}a_m,\\
B(i)&=\tfrac12\sum_{m<i}\frac{\Cw_m}{T_i-T_m},\qquad C(i)=\tfrac12\sum_{i<m\le N-1}\frac{\Cw_m\,T_i}{T_m(T_m-T_i)} .
\end{align*}
The explicit bounds $\bar A_{\mathrm{full}},\bar A(j),\bar B(j),\bar C(j)$ on these sums are those of steps (A), (B), (C) of the proof below. Put
\[
F_s(j,N)=\min\Bigl(\bar A_{\mathrm{full}}+\bar B(j)+\bar C(j),\ \ \bar A(j)+\bar B(j)+\bar C(j)+2\sin^2\!\tfrac{j\pi}{2N}\,\bar A_{\mathrm{full}}\Bigr),
\]
where the second entry is used only for $j\le M_1$, and for $21\le j\le c-20$ with $j_0=\min(j,N-j)$
\[
R(j,N)=1.032350\,F_s(j_0,N)+\frac{2.245}{N}+\frac12\,\Omega(j_0)\,\frac{6.465}{0.8105\,j_0^2-1.01}.
\]

\begin{theorem}[middle rows]\label{C:thm:renvmid}
For every $c\ge1998$, every $u\in(0,1/2000]$, $\tau\in[0,1]$ and every row $21\le j\le c-20$,
\[
|\rh_j(y)|\le\sum_{k=1}^c|D_{jk}|\le R(j,N).
\]
\end{theorem}

\begin{proof}
\emph{Reduction.} The map $j\mapsto N-j$ fixes $F$ and $\Omega$: $F_{N-j,N-k}=F_{jk}$ and $\Cw_{N-k}=\Cw_k$; so we may take $j\le N/2$, $j_0=j$. Since $1/(T_k(n-T_k))=\frac1n\bigl(\frac1{T_k}+\frac1{n-T_k}\bigr)$ and $n-T_k=T_{N-k}$, we have the exact split
\[
F_{jk}=\cos^2\!\tfrac{j\pi}{2N}\,K(j,k)+\sin^2\!\tfrac{j\pi}{2N}\,K(N-j,N-k),\qquad K(i,m)=\frac{T_i}{2T_m|T_m-T_i|}.
\]
Put $Q(i)=\sum_{m\in[1,N-1]\setminus\{i\}}\Cw_mK(i,m)$ (adding the column $m=1$ only enlarges the sum; the column $1$ of the matrix is treated separately below). For $m<i$, $K(i,m)=\frac12\bigl(\frac1{T_m}+\frac1{T_i-T_m}\bigr)$, and for $m>i$, $K(i,m)=\frac12\bigl(\frac1{T_m-T_i}-\frac1{T_m}\bigr)$. Hence $Q(i)=A(i)+B(i)+C(i)$. In the mirror coordinate $m'=N-m$ one has $T_{N-j}-T_m=T_{m'}-T_j$, so $B(N-j)=C(j)+A_c(j)$ and $C(N-j)\le B(j)$, and $A(N-j)\le A_{\mathrm{full}}$; thus $Q(N-j)\le A_{\mathrm{full}}+C(j)+A_c(j)+B(j)$. Since $A(j)+A_c(j)\le A_{\mathrm{full}}$ and $\sin^2\frac{j\pi}{2N}\le\cos^2\frac{j\pi}{2N}$ for $j\le N/2$,
\[
\sum_{k\ne j}\Cw_kF_{jk}\le B(j)+C(j)+\cos^2\!\tfrac{j\pi}{2N}A(j)+\sin^2\!\tfrac{j\pi}{2N}\bigl(A_{\mathrm{full}}+A_c(j)\bigr)\le A_{\mathrm{full}}+B(j)+C(j),
\]
and also $\sum_{k\ne j}\Cw_kF_{jk}\le A(j)+B(j)+C(j)+2\sin^2\frac{j\pi}{2N}A_{\mathrm{full}}$. With Corollary~\ref{B:cor:middip} this gives $\sum_{k\ne1,j}|D_{jk}|\le1.032350\,F_s(j,N)$ once (A)--(C) are shown. Below, $T_m=g^2m^2\sinc^2(m\pi/(2N))$ with $g^2=n\pi^2/(4N^2)$, and $1\le g^2\le1.0021$; moreover $dT/d(\kappa^2)=g^2\sinc(\kappa\pi/N)$ for real $\kappa$.

\emph{(A) End mass.} For $m\le M_1$, $\sinc^2(m\pi/(2N))\ge0.9998$, so
\[
a_m\le\frac{4.0087m^2+2E(m)}{1.9996\,Nm^2},
\]
and $\sum_{m\ge1}E(m)/m^2\le6.0659$ (a ball-arithmetic sum). For $M_1<m\le N/2$, $\Cw_m\le\frac12$ and $1/\sinc^2x-1\le0.379x^2$ on $[0,\pi/4]$, so $a_m\le\frac1{4m^2}\bigl(1+0.38(m\pi/(2N))^2\bigr)$. For $m>N/2$, $T_m\ge n/2\ge0.2026N^2$. Summing,
\[
A_{\mathrm{full}}\le\bar A_{\mathrm{full}}:=\frac{2.0048M_1+6.845}{N}+\frac1{4M_1},\qquad A(j)\le\bar A(j):=\frac{2.0048(j-1)+6.111}{N}\quad(j\le M_1).
\]

\emph{(B) Left Hilbert part.} For $m<j$, $T_j-T_m\ge(j^2-m^2)g^2\sinc(j\pi/N)$. With $\sum_{m=1}^{j-1}\frac1{j^2-m^2}=\frac{h_j}{2j}$, $h_j=H_{j-1}+H_{2j-1}-H_j\le\ln j+1.2953$ for $j\ge21$ ($H_\ell$ the harmonic numbers), and $\max_{m<j}(4.0087m^2+2E(m))\le4.0087j^2+32.72$,
\[
B(j)\le\bar B(j):=\min\Bigl(\tfrac12,\ \frac{4.0087j^2+32.72}{N}\Bigr)\frac{\ln j+1.2953}{4j\,\sinc(j\pi/N)} .
\]

\emph{(C) Right Hilbert part.} For $j<m\le N/2$: $T_j\le g^2j^2$, $T_m\ge g^2m^2\sinc^2(m\pi/(2N))$ and $T_m-T_j\ge g^2(m^2-j^2)\sinc(m\pi/N)$; moreover $\sum_{m>j}\frac1{m^2-j^2}=\frac{H_{2j}}{2j}$ and $\sum_{m>j}\frac{j^2}{m^2(m^2-j^2)}=\frac{H_{2j}}{2j}-\sum_{m>j}\frac1{m^2}\le\frac{\ln j-0.627}{2j}$ ($j\ge21$). For $m>N/2$, $T_m-T_j=n\sin\frac{(m+j)\pi}{2N}\sin\frac{(m-j)\pi}{2N}\ge0.7071\,n(m-j)/N$. This gives $C(j)\le\bar C(j):=C_1+C_2$ with
\begin{itemize}
\item for $j\le M_1$: $C_1\le(1.0035jH_{2j}+2.036H_{2j}/j)/N+0.0269j^2/M_1^3$ (weights $(4.0087m^2+8.13)/N$ up to $m=2M_1$, where $\sinc^2(m\pi/(2N))\sinc(m\pi/N)\ge0.9987$; beyond, weight $\frac12$ and factor $\ge0.516$, with $m^2-j^2\ge\frac34m^2$ for $2M_1<m\le3M_1$ and $m^2-j^2\ge\frac89m^2$ for $m>3M_1$; since $\sum_{2M_1<m\le3M_1}m^{-4}\le0.029321M_1^{-3}$ and $\sum_{m>3M_1}m^{-4}\le M_1^{-3}/81$, the coefficient of $j^2/M_1^3$ is at most $0.02568$, which is below $0.0269$);
\item for $M_1<j\le N/8$: $C_1\le0.146203(\ln j-0.627)/j+0.215/N$ (factor $\ge\sinc^2(\pi/8)\sinc(\pi/4)$, which is $0.854977\ldots$, for $m\le N/4$, and $1/(8\cdot0.854977)$ is $0.146203\ldots$, rounded up; the term $0.215/N$ is derived below for the columns $N/4<m\le N/2$);
\item for $N/8<j\le N/2$: $C_1\le0.2423(\ln j-0.627)/j$ (factor $\ge0.516$);
\item $C_2\le4.32j^2(1+\ln N)/N^3$ (the columns $m>N/2$).
\end{itemize}

\emph{The term $0.215/N$.} Let $M_1<j\le N/8$ and $N/4<m\le N/2$. Here $\Cw_m\le\frac12$; the factor $\sinc^2(m\pi/(2N))\sinc(m\pi/N)$ is at least its value at $m=N/2$, namely $\sinc^2(\pi/4)\sinc(\pi/2)=0.516024\ldots\ge0.516$; and $j\le N/8<m/2$ gives $m^2-j^2\ge\frac34m^2$, while $j^2\le N^2/64$. As in the bound for $j\le M_1$, the column $m$ of $C(j)=\sum_{m>j}\Cw_mT_j/(2T_m(T_m-T_j))$ is at most $\frac{j^2}{4\cdot0.516\,m^2(m^2-j^2)}\le\frac{j^2}{4\cdot0.516\cdot0.75\,m^4}$, so these columns contribute at most $\frac{N^2}{64\cdot1.548}\sum_{N/4<m\le N/2}m^{-4}$. Every integer $m>N/4$ has $m-1\ge N/4-1$, so for $N\ge1000$
\[
\sum_{N/4<m\le N/2}m^{-4}\le\int_{N/4-1}^{N/2}\frac{dx}{x^4}=\frac13\Bigl(\frac{64}{(N-4)^3}-\frac8{N^3}\Bigr)\le\frac{18.93}{N^3}
\]
(the middle expression times $N^3$ decreases in $N$ and is $18.9247\ldots$ at $N=1000$). Hence the contribution is at most $\frac{18.93}{64\cdot1.548\,N}=\frac{0.19108\ldots}{N}\le\frac{0.215}N$. The sum is cut at $N/2$ (the columns $m>N/2$ belong to $C_2$); the tail to $\infty$ would give $0.2153\ldots/N$, which exceeds $0.215/N$.

\emph{Column $1$.} On $[3,4]$ write $R_j(t)=(t-y_1)Q(t)$ with $Q=w_j\prod_{i\ne1,j}(t-y_i)$. For $3\le t\le s\le3.5$,
\[
\frac{|Q(t)|}{|Q(s)|}=\prod_{i\ne1,j}\frac{y_i-t}{y_i-s}\le C_Q:=\frac{y_2-3}{y_2-3.5}\exp\Bigl(\frac12\sum_{i\ge3}\frac1{y_i-3.5}\Bigr)\le2.5825,
\]
because $y_2\ge4$, $y_i\ge i^2$ for $3\le i\le20$ (Lemma~\ref{A:lem:cell}), $y_i\ge0.8105\,i^2$ for $21\le i\le N/2$ (Lemma~\ref{A:lem:shift}) and $y_i\ge n/2$ beyond, which give $\sum_{i\ge3}1/(y_i-3.5)\le0.5110$ (a ball-arithmetic sum). Hence $\sup_{[3,y_1]}|Q|\le C_Q\min_{[y_1,3.5]}|Q|$, and $\int_{y_1}^{3.5}|R_j|\ge\min_{[y_1,3.5]}|Q|\,(3.5-y_1)^2/2$ with $(3.5-y_1)^2\ge0.23555$. The integrand of $D_{j1}$ has one sign on each side of $y_1$ (Lemma~\ref{B:lem:dipoleabs}, Lemma~\ref{B:lem:dipsliver}), so
\[
|D_{j1}|\le2\int_3^{y_1}|R_j|+2\theta_1\int_{y_1}^4|R_j|\le C_Q\theta_1^2\min_{[y_1,3.5]}|Q|+2\theta_1\mathrm{Sl}_j\le2\theta_1\mathrm{Sl}_j(1+10.964\,\theta_1),
\]
where $\mathrm{Sl}_j=\int_3^4|R_j|\le0.065974$ (Lemma~\ref{B:lem:sliver}). With $\theta_1\le14.6553/(N+1)$ this gives $|D_{j1}|\le2.245/N$.

\emph{Diagonal.} By Lemma~\ref{B:lem:dipole}, $|D_{jj}|\le\theta_j(1-\theta_j)\max_{I_j}|R_j'|\le\frac12\Omega(j_0)\max_{I_j}|R_j'|$. Let $T=\min_{t\in I_j}\min(t,n-t)$; every middle cell has $T\ge439.99$. On $I_j$ write, as in Lemma~\ref{B:lem:diag}, $R_j=H\cdot\sinc(\Delta)\cdot m$ with $\Delta=2\Phi-2\Phi(y_j)$ in the cell variable, $m=\Delta/(t-y_j)=\int_0^1\Delta'(y_j+s(t-y_j))\,ds$, and $H$ the prefactor of that lemma. Then, exactly,
\[
(\ln H)'=\frac3{2t}+\frac1{2(n-t)}-\frac1{t-1}-\frac1{t-3}+(\ln\rho_H)',
\]
where $\rho_H$ is the factor of $H$ coming from $|P|^2$. The large terms cancel with their signs: $X:=\frac1{t-1}+\frac1{t-3}-\frac3{2t}=\frac1{2t}+\frac1{t(t-1)}+\frac3{t(t-3)}\in(0,\,0.5/T+4.1/T^2]$ for $t\ge T\ge356$, $Y:=\frac1{2(n-t)}\le0.5/T$, $|X-Y|\le\max(X,Y)$, and $|(\ln\rho_H)'|\le6.2/T^2$ (proof of Lemma~\ref{B:lem:diag}). So $L_H:=\sup_{I_j}|(\ln H)'|\le0.5/T+10.3/T^2$. Next $L':=\sup_{I_j}|(\ln\Phi_t)'|\le\frac12|\frac1{n-t}-\frac1t|+|\Phi_{\varphi\varphi}|\varphi'/\Phi_\varphi\le0.5/T+0.001/T$ (the second term is at most $0.000852/T$ by the proof of Lemma~\ref{B:lem:diag}), $|(\ln m)'|\le L'$, and $|\Delta'(\cot\Delta-1/\Delta)|\le1.0015\,a^2/3$ with $a^2\le\pi^2/(2T)$ ($1.0015\ge\kappa_1$ of Computation~\ref{B:comp:diag}); finally $R_j\le e^{L_H+L'}$ on $I_j$. Hence
\[
\max_{I_j}|R_j'|\le e^{L_H+L'}\bigl(L_H+L'+1.0015\,a^2/3\bigr)\le\frac{2.69}{T}\qquad(T\ge356),
\]
the right side being at most $2.6851/T$ at $T=356$ and $T$ times it decreasing in $T$. Since $T\ge\min(y_j,n-y_j)-1.01\ge0.8105j_0^2-1.01$ (Lemma~\ref{A:lem:shift}), $|D_{jj}|\le\frac12\Omega(j_0)\cdot2.69/(0.8105j_0^2-1.01)\le\frac12\Omega(j_0)\cdot6.465/(0.8105j_0^2-1.01)$, which is at most $16.11/N$. The weaker constant $6.465$ is the one used in $R(j,N)$ and in the computations of Section~\ref{C:sec:qmid}; it only enlarges the bound.

Adding the three contributions gives $\sum_k|D_{jk}|\le R(j,N)$.
\end{proof}

\subsection{The middle residual in wall units}\label{C:sec:qmid}

Let $L=\lceil\sqrt c/2\rceil$ and $\omega_k=\min(1,p_k/L)^{5/4}$ (Definition~\ref{D:def:design}). For a middle row $21\le j\le c-20$ the closure (Appendix~D) uses the residual in wall units
\[
q_j:=\frac{c\,|\rh_j|}{2L^{5/4}\omega_j}=\frac{c\,|\rh_j|}{2\min(p_j,L)^{5/4}} ,\qquad q_{\mathrm{mid}}(N):=\max_{21\le j\le c-20}q_j .
\]
Since $\rh_j=\rh_j(y)+\mathrm{cen}_j$ and $c|\mathrm{cen}_j|\le3.600\le4.416697$ for every middle row (Theorem~\ref{C:thm:cent}), Theorem~\ref{C:thm:renvmid} gives $q_j\le Q(j,N)$, where, with $j_0=p_j$,
\[
Q(j,N):=\frac{c\,R(j,N)+4.416697}{2\min(j_0,L)^{5/4}}\le\bar Q(j,N):=\frac{c\,\bar R(j,N)+4.416697}{2\min(j_0,L)^{5/4}},
\]
where $\bar R(j,N)\ge R(j,N)$ is $R(j,N)$ with the weight $2E(j_0)$ in the diagonal term replaced by $\max(8.13,2E(j_0))$. Both depend on $j$ only through $j_0$, so it suffices to take $21\le j_0\le\lfloor N/2\rfloor$.

\begin{computation}[$q_{\mathrm{mid}}$ for $1999\le N\le30000$]\label{C:comp:qmid}
For every integer $N\in[1999,30000]$ and every integer $21\le j_0\le\lfloor N/2\rfloor$ ($223\,441\,959$ pairs), the closed form $\bar Q(j_0,N)$ is enclosed in directed-rounding float64 interval arithmetic: every $+,-,\times,/$ and square root is rounded outward by one unit in the last place (the power $m^{5/4}$ is computed as $m\sqrt{\sqrt m}$), $\log$ and $\sin$ outward by eight units in the last place, every decimal constant outward by one unit in the last place, and harmonic numbers $H_m$ with $m>50$ are replaced by the upper bound $\gamma+\ln m+1/(2m)$. The largest upper end is
\[
\max \bar Q(j_0,N)\le3.026638,\qquad\text{attained at }(N,j_0)=(3527,21).
\]
Hence $q_{\mathrm{mid}}(N)\le3.026638$ for every $1999\le N\le30000$. The only assumption beyond IEEE-754 arithmetic is that the library $\log$ and $\sin$ are correct to eight units in the last place; the same formula evaluated in ball arithmetic (128 bits) at $132\,987$ pairs, namely every pair with interval upper end $\ge2.85$ and $28\,002$ further pairs, gives balls contained in the float intervals (to a relative $10^{-12}$), with the same maximum. A second, independent implementation, written from the statement of Theorem~\ref{C:thm:renvmid} alone, enumerated the same pairs (in float64, with the same coefficient $0.146203$ of $C_1$) and found the same maximum $3.026638$ at $(3527,21)$. Program: \repo{qmid-enclosure}.
\end{computation}

The maximum sits at an integer jump of $M_1$: at $N=3527$, $M_1=20$, so row $21$ uses $\bar A_{\mathrm{full}}$; at $N=3528$, $M_1=21$ and $\bar Q(21,3528)\le2.9322$.

\begin{proposition}[$q_{\mathrm{mid}}$ for $N\ge30000$]\label{C:prop:qmidlarge}
For every integer $N\ge30000$ and every $21\le j_0\le N/2$, $Q(j_0,N)\le2.944907$. Hence $q_{\mathrm{mid}}(N)\le2.9454$ for every $N\ge30000$, and $q_{\mathrm{mid}}(N)\le3.026638$ for every $N\ge1999$.
\end{proposition}

\begin{proof}
Put $y=\sqrt{N/8}\ge\sqrt{3750}$; then $M_1=\lfloor y\rfloor\in[y-1,y]$ and $L\ge\sqrt{N-1}/2\ge y\ge M_1$. We use $(N-1)R\le NR$ throughout, write $\mathrm{TD}=1.032350$, and the three branches of $j=j_0$ are those of steps (A)--(C) above. All numerical values below are ball-arithmetic evaluations (120 bits).

\emph{Branch I: $21\le j\le M_1$.} Here $j\le L$, so the denominator is $2j^{5/4}$. Dropping the caps $\min(\frac12,\cdot)$ and putting $\sinc=1$ gives the $N$-free quantity
\[
Q_a(j)=\frac{\mathrm{TD}\cdot P_a(j)+2.245+\frac{(4.0087j^2+2E(j))\,6.465}{2(0.8105j^2-1.01)}+4.416697}{2j^{5/4}},
\]
\[
P_a(j)=2.0048(j-1)+6.111+\frac{(4.0087j^2+32.72)(\ln j+1.2953)}{4j}+1.0035jH_{2j}+\frac{2.036H_{2j}}{j},
\]
and $Q(j,N)\le Q_a(j)+X(j,N)$, where $X$ is $\mathrm{TD}/(2j^{5/4})$ times the sum of four pieces: $\pi^2j^2\bar A_{\mathrm{full}}/(2N)$ (from $2\sin^2x\le2x^2$), the excess of $N\bar B(j)$ over its value at $\sinc=1$ (from $1/\sinc x-1\le x^2/5$ on $[0,1]$: $(x/\sin x-1)/x^2$ has positive Taylor coefficients and equals $0.1884$ at $x=1$), $0.0269j^2N/M_1^3$, and $NC_2$. Each piece divided by $j^{5/4}$ increases in $j$; bounding it at $j=M_1\le y$ with $M_1\ge y-1$ gives, with $N=8y^2$ and $\bar A(y)=(2.0048y+6.845)/N+1/(4(y-1))$,
\[
\bar X(y)=\mathrm{TD}\Bigl(\frac{\pi^2y^{3/4}\bar A(y)}{4N}+\frac{4.0832\,\pi^2y^{7/4}(\ln y+1.2953)}{40N^2}+\frac{0.01345\,N}{(y-1)^{9/4}}+\frac{2.16\,y^{3/4}(1+\ln N)}{N^2}\Bigr),
\]
which decreases in $y$ term by term, and $\bar X(\sqrt{3750})\le0.0412321$. Next, $Q_a(21)\le2.9036743$; $Q_a(j)<Q_a(21)$ for $22\le j\le400$ (each value enclosed; the largest is $Q_a(22)\le2.876708$); and for $j\ge400$, $Q_a(j)\le(a\ln j+b)/(2j^{1/4})+K/(2j^{5/4})$ with $a\le2.07057$, $b\le4.72583$ and $K$ the value at $j=400$ of the remaining terms, a majorant that decreases for $\ln j>4-b/a$ (here $4-b/a\le1.7177$) and is $\le1.923002$ at $j=400$. So branch I is at most $2.9036743+0.0412321\le2.944907$.

\emph{Branch II: $M_1<j\le N/8$.} Here $j\ge M_1+1>y$, so $\Omega(j)=\frac12$ and the cap $\frac12$ in $\bar B$ is active. Each of $N\bar A_{\mathrm{full}}$, $N\bar B$, $NC_1$, $N\cdot$(diagonal) and the constants, divided by $2\min(j,L)^{5/4}$, is nonincreasing in $j$ on the whole branch, on both sides of $L$ (for $N\bar B$ the derivative condition is $\frac94$, resp.\ $1$, $>1/(\ln j+1.2953)+(1-x\cot x)$ with $x\le\pi/8$, so $1-x\cot x\le0.052$); the piece $NC_2$ is bounded separately by $\mathrm{TD}\cdot0.03375(1+\ln N)/L^{5/4}$. So for each value $m$ of $M_1$ the supremum sits at $j=m+1$; it is evaluated with $N$ a ball over $[\max(30000,8m^2),\,8(m+1)^2-1]$, which covers every integer $N$ with $M_1=m$. For $61\le m<6000$ the largest bound is $2.574659$ (at $m=61$); for $m\ge6000$ the bound at $j=J:=m+1$ is at most
\begin{gather*}
S_{\mathrm{II}}(m)=2.0048m+6.845+\frac{2J^2}m+\frac{\pi(\ln J+1.2953)}{8\sin(\pi/(8J))}+1.169624J(\ln J-0.627)+0.215,\\
g(m)=\frac{\mathrm{TD}\,S_{\mathrm{II}}(m)+2.245+\frac{12.93J^2}{0.8105J^2-1.01}+4.416697}{2J^{5/4}}+\frac{\mathrm{TD}\cdot0.03375\,(1+\ln(8J^2))}{(2m^2-1/2)^{5/8}},
\end{gather*}
which decreases in $m$ because $\ln(m+1)>4.627$, and $g(6000)\le1.375068$. So branch II is at most $2.574659$.

\emph{Branch III: $N/8<j\le N/2$.} Here $\omega_j=1$ and the denominator is $2L^{5/4}$; we use $N\bar B\le\pi(\ln(N/2)+1.2953)/(8\sin(\pi/8))$, $NC_1\le8\cdot0.2423(\ln(N/8)-0.627)$, $NC_2\le1.08(1+\ln N)$, the diagonal at $j=N/8$, and $L\ge L(8m^2)$ per value $m$ of $M_1$. For $61\le m<6000$ the largest bound is $0.582549$ (at $m=61$), and for $N\ge2.88\cdot10^8$ (that is, $M_1\ge6000$), with $y=\sqrt{N/8}$, the bound is at most
\begin{gather*}
\begin{aligned}S_{\mathrm{III}}(N)={}&2.0048y+6.845+\frac N{4(y-1)}\\&+1.0262\bigl(\ln\tfrac N2+1.2953\bigr)+1.9384\bigl(\ln\tfrac N8-0.627\bigr)+1.08(1+\ln N),\end{aligned}\\
g_3(N)=\frac{\mathrm{TD}\,S_{\mathrm{III}}(N)+2.245+\frac{6.465N}{4(0.8105N^2/64-1.01)}+4.416697}{2((N-1)/4)^{5/8}},
\end{gather*}
in which each term of the numerator (each term of $S_{\mathrm{III}}(N)$ and the three other terms), divided by the denominator, decreases in $N$; $g_3(2.88\cdot10^8)\le0.152873$.

The maximum of the three branches is at most $2.944907$. With Computation~\ref{C:comp:qmid} this gives $q_{\mathrm{mid}}\le3.026638$ for every $N\ge1999$.
\end{proof}

The branch bounds of this proof were obtained a second time by an independent implementation, a closed-form majorant of the same three branches evaluated in floating point, which gives $2.9454$, $2.5857$ and $0.9123$; each is above the corresponding ball-arithmetic value. Program for the evaluations in the proof: \repo{qmid-large-balls}.

\subsection{The left layer rows}\label{C:sec:left}

For the layer rows the dipoles are written through the cell identity (Lemma~\ref{B:lem:cellid}): for every column $k$ with node cell $[a_k,a_k+1]\ni y_k$,
\[
D_{jk}=\sigma_k\Bigl[2\theta_k\Rbar_j(a_k)-2\int_{a_k}^{y_k}R_j\Bigr],
\]
so that $|D_{jk}-2\sigma_k\theta_k(\Rbar_j(a_k)-\delta_{jk})|\le\theta_k^2\,s_{jk}$ with the second-order coefficients $s_{jk}$ of that lemma: $s_{jk}=2\sup_{I_k}G_j\sup_{I_k}\Phi_t$ for $k\ne j$, $k\ge2$; $s_{j1}=C_Q|R_j(3.5)|/(3.5-y_1)$ with $C_Q\le2.5825$ for $j\ge2$; and $s_{jj}=\sup_{[a_j,y_j]}|R_j'|\le e^{\theta_j\Delta_j}\Delta_j$. Here $G_j$ is the amplitude and $\Phi_t$ the phase derivative of the closed form (Lemma~\ref{A:lem:cf}); upper bounds for the $s_{jk}$ over the whole parameter box are Computation~\ref{A:comp:kballs}(iii) for $k\ne j$, $2\le k\le20$, (ii) for $k=1$ (through $|R_j(3.5)|$) and (v) for $k=j$ (Table~\ref{A:tab:diag}). The section entries enter through balls $\Rbar_j(a_k)-\delta_{jk}\in\mathcal I_{jk}$, $j,k\le20$, valid for every $u\in(0,1/2000]$ and $\tau\in[0,1]$ (Computation~\ref{B:comp:sections}); put $U_{jk}=\max|\mathcal I_{jk}|$. For the fractional parts we use $c\theta_1\le14.6553$ (Lemma~\ref{A:lem:theta1}), and for $2\le k\le20$
\[
c\,\theta_k\le\mathrm{Th}_k:=2.0043k^2+E(k),
\]
which follows from Lemma~\ref{A:lem:shift}: $\theta_k=y_k-k^2\le k^2(\lambda_k-1)+E(k)/N$ with $\lambda_k=\Ct_k/k^2$, $\lambda_k-1\le2/N+4.3/N^2$ and $c/N<1$; also $y_k\in[k^2,k^2+1)$ (Lemma~\ref{A:lem:cell}).

\begin{theorem}[left layer rows]\label{C:thm:renvl}
For every $c\ge1998$, every $u\in(0,1/2000]$, $\tau\in[0,1]$ and every row $1\le j\le20$, $c\,|\rh_j(y)|\le c\,r_j$, where $c\,r_j$ is the sum of the five parts in Table~\ref{C:tab:left}:
\[
c\,r_j=\underbrace{\sum_{k=1}^{20}2\,\mathrm{Th}_kU_{jk}}_{\text{first order}}+\underbrace{\sum_{k=1}^{20}\frac{\mathrm{Th}_k^2s_{jk}}{998}}_{\text{second order}}+\underbrace{F^{\mathrm{cell}}_j+F^{\mathrm{tail}}_j+F^{\mathrm{end}}_j}_{\text{columns }k\ge21}
\]
($\mathrm{Th}_1:=14.6553$).
\end{theorem}

\begin{proof}
\emph{Section columns $k\le20$.} By the cell identity, $c|D_{jk}|\le2(c\theta_k)U_{jk}+(c\theta_k)^2s_{jk}/c$, and $c\theta_k\le\mathrm{Th}_k$, $c\ge1998$.

\emph{Far columns $k\ge21$ with $y_k+1\le n/2$.} By Lemma~\ref{B:lem:dipoleenv} and Theorem~\ref{B:thm:farl}, $|D_{jk}|\le w_k\,\widehat H_j(y_k-1)$, with $w_k=2\theta_k(1-\theta_k)$ and $\widehat H_j(t)=\frac{\pi^4}2K_jr^2(1+10^{-5}\cdot1.1)\frac{t}{(t-1)(t-3)(t-y_j)}$ decreasing in $t$. By Lemma~\ref{A:lem:omega} in its unclamped form (valid for every $k$: $w_k\le\Omega(k)\le(4.0087k^2+2E(k))/N$, Lemma~\ref{A:lem:omega}) and $c/N<1$, $c|D_{jk}|\le(4.0087k^2+2E(k))\,\widehat H_j(y_k^{\mathrm{lo}}-1)$, where $y_k\ge y_k^{\mathrm{lo}}=(k-0.01)^2\sinc^2(\pi u_0(k-0.01)/2)$, $u_0=1/2000$, for $21\le k\le2000$ with $y_k+1\le n/2$ (Lemma~\ref{B:lem:lambdaf}(a)); it is used only for $k\le450$. The columns $21\le k\le450$ are summed one by one ($F^{\mathrm{cell}}_j$; these cells satisfy $\pi uw_{450}/2<0.7853$, the range of that theorem). For $k>450$: $w_k\le(4.9461y_k+8.13)/N$ (since $k^2\le y_k/0.8105$), $\widehat H_j(y-1)\le1.003\,\mathrm{coef}_j/y^2$ for $y\ge y_{450}^{\mathrm{lo}}\ge1.5\cdot10^5$, consecutive gaps $y_k-y_{k-1}\ge\sqrt{2y_{k-1}}$ and $y_k/y_{k-1}\le1.006$, so the sum is at most $1.003^2\,\mathrm{coef}_j(4.9461+8.13/X_1)\sqrt2/\sqrt{X_1}$ with $X_1=y_{450}^{\mathrm{lo}}$ ($F^{\mathrm{tail}}_j$).

\emph{End region $y_k+1>n/2$.} Here $w_k\le\frac12$, $\sup G_j\le1.0021\pi^3K_jr^2(1+1.1\cdot10^{-5})\sqrt n\,(n/2-1)^{-3/2}(n-t)^{-1/2}$ (Corollary~\ref{B:cor:amp}(ii), valid for $t\ge n/2-3$), $\sup\Phi_t\le(1+10^{-4})/(2u\sqrt{n/2}\sqrt{n-t})$ for $t\ge n/2-2$, $n-t\ge p^2$ for $p=N-k\le20$ (Lemma~\ref{A:lem:cell}) and $n-t\ge0.8105p^2-1.004$ beyond (Lemma~\ref{A:lem:shift}), and $c/(un^{3/2})\le u/\nu_2^{3/2}$ with $\nu_2=nu^2$. Hence
\[
F^{\mathrm{end}}_j=\tfrac12\cdot1.0021\pi^3K_jr^2(1+1.1\cdot10^{-5})\cdot1.0002\cdot\frac{2u_0}{\nu_2^{3/2}}\Bigl(\sum_{p\le20}p^{-2}+\sum_{p>20}(0.8105p^2-1.004)^{-1}\Bigr),
\]
which is at most $1.67$ for every $j\le20$. Adding the three groups gives the theorem.
\end{proof}

\begin{computation}[left residual table]\label{C:comp:lefttab}
The five parts of $c\,r_j$ are evaluated in ball arithmetic (python-flint, outward rounding) over the whole parameter box $u\in(0,1/2000]$, $\tau\in[0,1]$: the first-order part from the section balls of Computation~\ref{B:comp:sections}; the second-order and far parts from the prefactor balls $K_j$ and second-order sups of Computation~\ref{A:comp:kballs} and the closed form of Lemma~\ref{A:lem:cf} on $16$ subintervals of each cell. The results are in Table~\ref{C:tab:left} (upper bounds, rounded up). A second, independent implementation of the prefactor balls, the second-order sups and the node boxes, written from the statements alone, gave bounds no larger than the ones used, at every entry. Program: \repo{left-residuals}.
\end{computation}

\begin{table}[ht]
\centering\footnotesize\setlength{\tabcolsep}{4pt}
\begin{tabular}{rrrrrrrrr}
\toprule
$j$ & 1st order & 2nd order & $F^{\mathrm{cell}}_j$ & $F^{\mathrm{tail}}_j$ & $F^{\mathrm{end}}_j$ & $c\,r_j$ & $c|\mathrm{cen}_j|$ & $c(r_j+|\mathrm{cen}_j|)$\\
\midrule
1 & 33.27 & 1.37 & 1.41 & 0.12 & 0.02 & 36.17 & -- & -- \\
2 & 34.88 & 2.15 & 2.35 & 0.20 & 0.03 & 39.60 & -- & -- \\
3 & 17.93 & 1.35 & 2.31 & 0.20 & 0.03 & 21.79 & -- & -- \\
4 & 23.32 & 1.98 & 3.56 & 0.30 & 0.04 & 29.18 & -- & -- \\
5 & 29.53 & 2.97 & 5.29 & 0.44 & 0.06 & 38.28 & 2.93 & 41.21 \\
6 & 36.46 & 4.31 & 7.48 & 0.62 & 0.08 & 48.93 & 2.27 & 51.20 \\
7 & 43.85 & 6.03 & 10.13 & 0.83 & 0.11 & 60.92 & 2.03 & 62.95 \\
8 & 51.63 & 8.15 & 13.28 & 1.07 & 0.14 & 74.25 & 1.91 & 76.15 \\
9 & 59.80 & 10.72 & 16.97 & 1.34 & 0.18 & 88.98 & 1.83 & 90.81 \\
10 & 68.38 & 13.76 & 21.26 & 1.64 & 0.22 & 105.24 & 1.78 & 107.01 \\
11 & 77.32 & 17.27 & 26.22 & 1.98 & 0.26 & 123.03 & 1.74 & 124.77 \\
12 & 86.61 & 21.28 & 31.95 & 2.35 & 0.31 & 142.48 & 1.72 & 144.19 \\
13 & 96.28 & 25.74 & 38.60 & 2.75 & 0.36 & 163.71 & 1.70 & 165.40 \\
14 & 105.08 & 30.61 & 46.36 & 3.18 & 0.41 & 185.62 & 1.68 & 187.30 \\
15 & 114.83 & 35.78 & 55.52 & 3.65 & 0.47 & 210.24 & 1.67 & 211.91 \\
16 & 124.33 & 41.06 & 66.56 & 4.15 & 0.54 & 236.61 & 1.66 & 238.27 \\
17 & 133.53 & 46.09 & 80.26 & 4.68 & 0.60 & 265.14 & 1.66 & 266.79 \\
18 & 141.28 & 50.12 & 98.23 & 5.24 & 0.68 & 295.52 & 1.65 & 297.17 \\
19 & 145.35 & 51.37 & 124.40 & 5.83 & 0.75 & 327.69 & 1.64 & 329.33 \\
20 & 133.80 & 43.05 & 174.78 & 6.46 & 0.83 & 358.91 & 1.64 & 360.54 \\
\bottomrule
\end{tabular}
\caption{Upper bounds for the left layer rows, valid for every $c\ge1998$ (Theorem~\ref{C:thm:renvl}, Theorem~\ref{C:thm:cent}). Rows $1$--$4$ have zero residual at the center $\xh$; their absolute bounds are listed for completeness, and their signed bounds are in Theorem~\ref{C:thm:cent}.}\label{C:tab:left}
\end{table}

\subsection{Signed residuals of rows 1--4 and the centering}\label{C:sec:cent}

Let $\sigma_k=(-1)^{k+1}$ and $\mathcal N(c)=(\Rbar_j(a_k))_{j,k\le4}$, the matrix $I+E_{KK}$ of Theorem~\ref{thm:box} with $K=4$ and $f_k=a_k$.

\begin{theorem}[centering]\label{C:thm:cent}
For every $c\ge1998$, every $u\in(0,1/2000]$ and $\tau\in[0,1]$:
\begin{enumerate}[(a)]
\item the signed residuals of rows $1$--$4$ at $y$ satisfy
\[
\begin{aligned}
c\,\rh_1(y)&\in[-4.9012,\,2.6640],&\quad c\,\rh_2(y)&\in[-4.6845,\,8.0952],\\
c\,\rh_3(y)&\in[-6.5495,\,3.2880],&\quad c\,\rh_4(y)&\in[-5.2320,\,10.3150];
\end{aligned}
\]
\item $\mathcal N(c)$ is invertible, and with $\delta_{\le4}:=-\frac12\operatorname{diag}(\sigma)\,\mathcal N(c)^{-1}\rh_{\le4}(y)$, $\delta_k:=0$ for $k\ge5$,
\[
c|\delta_1|\le7.5194,\quad c|\delta_2|\le6.2751,\quad c|\delta_3|\le4.5702,\quad c|\delta_4|\le6.3816;
\]
\item $c\theta_k-c|\delta_k|\ge7.0076,\ 17.6309,\ 19.2978,\ 30.2304$ for $k=1,2,3,4$, and $c(1-\theta_k)-c|\delta_k|>0$; so $\xh=y+\delta$ has $\xh_k$ in the cell $[a_k,a_k+1]$ of $y_k$ for every $k$, and $\xh_1-3\ge7.0076/c$;
\item $F_j(\xh)=0$ for $j\le4$, and for every $j\ge5$, $\rh_j=F_j(\xh)=\rh_j(y)+\mathrm{cen}_j$ with
\[
\mathrm{cen}_j=\sum_{k\le4}2\sigma_k\Rbar_j(a_k)\delta_k,\qquad c|\mathrm{cen}_j|\le2\sum_{k\le4}|\Rbar_j(a_k)|\,c|\delta_k| ;
\]
for the left rows $5\le j\le20$ this is at most the column $c|\mathrm{cen}_j|$ of Table~\ref{C:tab:left}, and for every middle row $21\le j\le c-20$ it is at most $3.600$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) By the cell identity, for $k\le20$, $c\,D_{jk}\in2\sigma_k\,[c\theta_k^{\mathrm{lo}},c\theta_k^{\mathrm{hi}}]\cdot\mathcal I_{jk}\pm\mathrm{Th}_k^2s_{jk}/998$, where $[c\theta_k^{\mathrm{lo}},c\theta_k^{\mathrm{hi}}]$ is a two-sided enclosure of $c\theta_k$. For $k\in\{1,\dots,5,10,20\}$ it is the box of Computation~\ref{A:comp:ctheta}; for the other $k\le20$ it is $[\frac{1998}{1999}k^2(2-0.8243k^2/1999),\,\mathrm{Th}_k]$. (Lower end: $y_k\ge\Ct_k$ by Lemma~\ref{A:lem:shift}, and $\sin x\ge x(1-x^2/6)$ with $n\ge1/\sin^2(\pi u/2)$ gives $\lambda_k-1\ge2/N-\pi^2k^2(1+2/N)/(12N^2)$; so $c\theta_k\ge k^2\frac cN(2-\pi^2k^2(1+2/N)/(12N))$, which increases in $N$ and is at least the stated value at $N\ge1999$.) The first-order terms are summed with their signs in ball arithmetic, separately on each of $25$ pieces of width $2\cdot10^{-5}$ covering $u\in(0,5\cdot10^{-4}]$ on which the section balls are given; the per-piece balls are recorded in the repository (\repo{centring}, folder data/pieces), and the program prints the four signed sums to the nearest $10^{-4}$; rounded outward they are $[-2.0035,-0.2338]$, $[0.0368,3.3740]$, $[-2.6884,-0.5731]$, $[0.6295,4.4536]$; the second-order and far parts (columns $k\ge21$, as in the proof of Theorem~\ref{C:thm:renvl}) are added in absolute value: $2.8977$, $4.7212$, $3.8611$, $5.8614$ for $j=1,\dots,4$ (Table~\ref{C:tab:left}).

(b) Invertibility and the entrywise bound on $|\mathcal N(c)^{-1}|$ are Computation~\ref{B:comp:ninv}. Then $c|\delta|\le\frac12|\mathcal N(c)^{-1}|\,c|\rh_{\le4}(y)|$ entrywise, with $c|\rh_{\le4}(y)|\le(4.90113,8.09511,6.54945,10.31495)$, the larger moduli of the interval ends in (a) before their outward rounding to four decimals, rounded up at the fifth decimal (\repo{centring}). With the matrix of Computation~\ref{B:comp:ninv} this gives $c|\delta|\le(7.51938,6.27502,4.57013,6.38155)$, within the bounds of (b).

(c) The lower ends $c\theta_k^{\mathrm{lo}}$ for $k\le4$ minus the bounds of (b). On the other side, $c(1-\theta_k)\ge c-\mathrm{Th}_k\ge1998-37.1>7.52$ for $k\le4$.

(d) By (c), for $k\le4$ the segment from $y_k$ to $\xh_k$ lies in the cell $[a_k,a_k+1]$, the order of the nodes is kept, and $\Rt_j=\Rbar_j(a_k)$ on it. As in the proof of Theorem~\ref{thm:box}, $F_j(\xh)=F_j(y)+\sum_{k\le4}2\sigma_k\int_{y_k}^{\xh_k}\Rt_j=\rh_j(y)+\mathrm{cen}_j$. For $j\le4$ this reads $F_{\le4}(\xh)=\rh_{\le4}(y)+2\mathcal N(c)\operatorname{diag}(\sigma)\delta_{\le4}=0$, because $\operatorname{diag}(\sigma)^2=I$. For $5\le j\le20$, $|\Rbar_j(a_k)|\le U_{jk}$ ($j\ne k$). For a middle row, $|\Rbar_j(3)|\le\int_3^4|R_j|\le0.065974$ (Lemma~\ref{B:lem:sliver}) and, for $k=2,3,4$, $|\Rbar_j(a_k)|\le1.032350\,F_{jk}\le1.032350\bigl(\frac1{2k^2\cdot0.99999}+\frac1{2\cdot340.9}\bigr)$ (Lemma~\ref{B:lem:term}); with (b),
\[
c|\mathrm{cen}_j|\le2\Bigl(0.065974\cdot7.5194+1.032350\sum_{k=2}^4\Bigl(\frac1{2k^2\cdot0.99999}+\frac1{681.8}\Bigr)c|\delta_k|\Bigr)\le3.600 .\qedhere
\]
\end{proof}

\begin{computation}[centering]\label{C:comp:cent}
The signed sums of (a), the products of (b) and the rooms of (c) are evaluated in ball arithmetic (128 bits) from the section balls of Computation~\ref{B:comp:sections}, the matrix bound of Computation~\ref{B:comp:ninv} and the second-order and far parts of Computation~\ref{C:comp:lefttab}. A second, independent implementation of the prefactor balls, second-order sups and node boxes entering this computation, written from the statements alone, re-ran it and obtained a larger room ($c\theta_1-c|\delta_1|\ge7.3874$). Program: \repo{centring}.
\end{computation}

The closure uses: rows $1$--$4$ with residual $0$ at $\xh$; the left rows $5\le j\le20$ with $c|\rh_j|\le c(r_j+|\mathrm{cen}_j|)$ from Table~\ref{C:tab:left}; the middle rows through $q_{\mathrm{mid}}$ (Section~\ref{C:sec:qmid}); the right rows through Theorem~\ref{C:thm:renvr}; and the room $\xh_1-3\ge7.0076/c$ against the wall radius $b_1$.

\subsection{The right layer rows}\label{C:sec:right}

For the right layer we use the mirror index: row $m$ means row $c+1-m$, column $p$ means column $c+1-p$ ($1\le m,p\le20$), with cell $[a,a+1]=[n-p^2-1,n-p^2]$ and node $y=n-v_p$, $v_p-p^2=1-\theta\in(0,1)$ (Lemma~\ref{A:lem:cell}). The mirror form of the cell identity (Lemma~\ref{B:lem:cellidm}) reads
\[
D_{jk}=\sigma_k\Bigl[-2(1-\theta_k)\Rbar_j(a_k)+2\int_{y_k}^{a_k+1}R_j\Bigr],
\]
and gives $c|D|\le2\,c(1-\theta_p)\,U'_{mp}+(c(1-\theta_p))^2s'_{mp}/1998$, where $U'_{mp}\ge|\Rbar_m(a_p)-\delta_{mp}|$ are the right section balls of Computation~\ref{B:comp:sections}; for $p\ne m$, $s'_{mp}=\sup G'_m\sup|\psi'_v|$ over $v\in[p^2,v_p]$ ($G'_m$, $\psi'$ the mirror amplitude and phase, $\psi'(v_p)=0$), and for $p=m$, $s'_{mm}=e^{(1-\theta)S}S$ with $S\ge\sup_{[m^2,v_m]}|\sum_{i\ne m}1/(v-v_i)|$. Upper bounds for $s'_{mp}$ over the parameter box are Computation~\ref{A:comp:kballs}(iv) for $p\ne m$ and (v) for $p=m$ (Table~\ref{A:tab:diag}). For $c(1-\theta_p)$ we use $\mathrm{Th}'_p:=\min\bigl(\text{the upper end of the box of Computation~\ref{A:comp:ctheta}},\ 2.0043p^2+0.0052\bigr)$, the second entry by Lemma~\ref{A:lem:shift}(b).

\begin{theorem}[right layer rows]\label{C:thm:renvr}
For every $c\ge1998$, every $u\in(0,1/2000]$, $\tau\in[0,1]$ and every $1\le m\le20$, $c\,|\rh_{c+1-m}(y)|\le c\,r'_m$ with $c\,r'_m$ the sum of the parts in Table~\ref{C:tab:right}:
\[
c\,r'_m=\sum_{p\le20}2\,\mathrm{Th}'_pU'_{mp}+\sum_{p\le20}\frac{(\mathrm{Th}'_p)^2s'_{mp}}{1998}+F^{\mathrm{RB}}_m+F^{\mathrm{left}}_m+F^{\mathrm{sl}}_m+F^{\mathrm{RA}}_m .
\]
Moreover $c|\mathrm{cen}_{c+1-m}|\le0.034$, so $c|\rh_{c+1-m}|\le c\,r'_m+0.034$.
\end{theorem}

\begin{proof}
Throughout the proof $u_0=1/2000$, the largest $u$ of the theorem; the constants $C_m$ and $A_1$ below are those of the proof of Theorem~\ref{B:thm:farr}, built there for $u\le10^{-3}$ and hence valid on $(0,1/2000]$, and each bound evaluated at $u_0$ below increases in $u$ (as stated where it is used). The section columns $p\le20$ are bounded by the mirror cell identity as above. Every other column lies in exactly one of the following regions of Theorem~\ref{B:thm:farr} (overlaps only overcount).
\begin{itemize}
\item \emph{Left columns $2\le k\le20$ ($F^{\mathrm{left}}_m$) and the sliver cell $[3,4]$ ($F^{\mathrm{sl}}_m$):} $|\tilde s-s|\le2$, so $|D_{jk}|\le2\int_{I_k}|R_j|$. For the columns $2\le k\le20$, with $P_1$ the bound of group (P1) of Theorem~\ref{B:thm:farr}, $c\cdot2P_1(u)\le2P_1(u_0)/u_0$, since $P_1\cdot c$ increases with $u$. For the cell $[3,4]$, group (P2) of Theorem~\ref{B:thm:farr} gives $\int_3^4|R_j|\le u^2C_m(1+\ln(A_1/u))$ for every $u\le10^{-3}$, with $K=K_{c+1-m}$, $C_m=K\,d_1d_2/(2\varsigma_3g_0)$ and $A_1\le0.3688$ the constants of that proof (built for $u\le10^{-3}$); as $c<1/u$ and $u(1+\ln(A_1/u))$ increases for $u<A_1$, $c\cdot2\int_3^4|R_j|\le F^{\mathrm{sl}}_m:=2u_0C_m(1+\ln(A_1/u_0))$.
\item \emph{RA, columns with $y_k+1\le0.3n$ (so $k\le0.37N$), $k\ge21$ ($F^{\mathrm{RA}}_m$):} Lemma~\ref{B:lem:dipoleenv} with $w\le\frac12$ and the cell bound of Theorem~\ref{B:thm:farr} at each cell's lower end, summed column by column: $c\Sigma\le\frac12\cdot\frac{\pi^4}{4}K'_mr^2(1+1.01\cdot10^{-5})/0.7\cdot G_{21}/(0.7\nu_2^{\mathrm{lo}}c_{\min}-402/c_{\min})$, $G_{21}=\sum_{k=21}^{1000}g(y_k^{\mathrm{lo}}-1)+\sum_{k>1000}g(0.8105k^2-1)\le0.0502$, $g(t)=t/((t-1)(t-3))$ (decreasing), $\nu_2=nu^2$, $c_{\min}=1998$; here $y_k\ge y_k^{\mathrm{lo}}$ for $21\le k\le1000$ by Lemma~\ref{B:lem:lambdaf}(a), and $y_k\ge0.8105k^2$ for $1000<k\le N/2$ by Lemma~\ref{A:lem:shift} (the RA columns have $k\le0.37N$).
\item \emph{RB, columns with $y_k+1>0.3n$ and mirror index $p\ge21$ ($F^{\mathrm{RB}}_m$, head $21\le p\le200$ and tail):} Lemma~\ref{B:lem:dipoleenv} with $c\,w\le4.0087p^2+2E(p)$ (Lemma~\ref{A:lem:omega}, $c/N<1$) times the RB cell bound of Theorem~\ref{B:thm:farr}; $p=21,\dots,200$ cell by cell; $200<p\le5000$ by a per-$p$ bound uniform in $u$, as follows. With $a=\arcsin\sqrt s=\pi u\theta'_p/2$ ($s=x'_p/n$, $\theta'_p$ the mirror angle variable), $\bar\theta_p=\bar\theta_{20}+(p-20)(1+1.002u_0)\ge\theta'_p$ ($\bar\theta_{20}$ the upper end of its box, Proposition~\ref{B:prop:env}(b)), $B_p=\pi\bar\theta_p/4$ (so $c/2<1/(2u)\le B_p/a$), $\bar s_p=\min\bigl(0.7+1/n_{\rm lo},\sin^2(\min(\pi u_0\bar\theta_p/2,\pi/2))\bigr)\ge s$ with $n_{\rm lo}=1621138.9\le4/(\pi u_0)^2\le n$ (an RB column has $y_k+1>0.3n$, so $s=x'_p/n<0.7+1/n$) and $s^{\rm c}_p=\sin^2(B_p/W_p)$ (the cap switch $B_p/a=W_p$), the weight factor satisfies $\min(c/2,W_p)(1-s)^{-3}\le M_p$, where $M_p=W_p(1-\bar s_p)^{-3}$ if $s^{\rm c}_p\ge\bar s_p$ and otherwise
\[
M_p=\max\Bigl(\frac{W_p}{(1-s^{\rm c}_p)^3},\ \frac{B_p}{\arcsin\sqrt{\bar s_p}\,(1-\bar s_p)^3}\Bigr):
\]
below the switch $W_p/\cos^6a$ increases in $a$, and above it $B_p/(a\cos^6a)$ has a single interior minimum, so the maximum over $u\in(0,u_0]$ is the value at the switch or at $\bar s_p$, not the limit at $u\to0$ (for $p=201$: $W_p\le161963.5666$, the value at the switch is at most $161964.0286$, the value at $\bar s_p$ at most $1078.05$). The column $p$ then contributes at most $4K\kappa\,\frac{\pi^4}{16}F_n\,M_p/(\tau_p(\tau_p-y'_m))$, with $F_n=(1-4/(0.3n-1))^{-3}$ (as $n(1-s)>0.3n-1$), $\tau_p=x'^{\rm lo}_p-1$ for $p\le1000$, where $x'^{\rm lo}_p=(19.99+(p-20))^2\sinc^2(\pi u_0(19.99+(p-20))/2)$ is the lower bound of $v_p$ given below (the index $i=p-20$ of Theorem~\ref{B:thm:farr}) and $\tau_p=0.8105p^2-1.0034$ for $1000<p\le N/2$ (Lemma~\ref{A:lem:shift}); for $p\ge N/2$ the larger of this and $p(0.3-1/n)^{-3}/(\tau''_p(\tau''_p-y'_m))$, $\tau''_p=0.8105(p/2-1)^2-1.0034$, is used. For $5000<p\le N/2$, $M_p\le4.0088p^2$ (there $s^{\rm c}_p\le0.0385/p^2$, and the second entry is at most $29.4p$) and $\tau_p(\tau_p-y'_m)\ge0.8105^2p^4/1.001$, so with $\sum_{p>5000}p^{-2}<1/4999$ these columns contribute at most the closed form $4K\kappa\,\frac{\pi^4}{16}F_n\cdot\frac{4.0088\cdot1.0001\cdot1.001\cdot1.01}{0.8105^2\cdot4999}$; mirror indices $p>N/2$ separately (weight $\le c/2<N/2$, $(1-s)^{-3}\le(0.3-1/n)^{-3}$, $v_p\ge0.2025N^2-1.0034$, fewer than $N/2$ columns).
\end{itemize}
In the diagonal sum $S$, the nodes $i\le20$ are taken from their boxes (Computation~\ref{A:comp:ctheta}); for $21\le p\le1000$, $v_p\ge(19.99+(p-20))^2\sinc^2(\pi u_0(19.99+(p-20))/2)$ (the argument of Lemma~\ref{B:lem:lambdaf}(a) in the mirror variable, with $w'_p\ge w'_{20}+(p-20)$ from Proposition~\ref{B:prop:env}(b)) and $v_p\le\bar\lambda p^2+3.2/N$ with $\bar\lambda\le1.0020069$ (Lemma~\ref{A:lem:shift}(b)); for $p>1000$, $v_p\ge0.8105p^2-0.0034$ up to $N/2$, and fewer than $N/2$ nodes lie beyond, each at $v\ge0.2N^2$.

\emph{Centering.} By Theorem~\ref{C:thm:cent}(d),
\[
c|\mathrm{cen}_{c+1-m}|\le2\Bigl(|\Rbar_{c+1-m}(3)|\,c|\delta_1|+\sum_{k=2}^4|\Rbar_{c+1-m}(a_k)|\,c|\delta_k|\Bigr)\le2\Bigl(P_2\,c|\delta_1|+P_1\sum_{k=2}^4c|\delta_k|\Bigr),
\]
where $P_2=u_0^2C_m(1+\ln(A_1/u_0))=u_0F^{\mathrm{sl}}_m/2$ and $P_1=u_0F^{\mathrm{left}}_m/2$ are the bounds of the first item at $u_0=1/2000$ (they increase with $u$). With the bounds of Theorem~\ref{C:thm:cent}(b) this is at most $0.0334$ for every $m\le20$ (largest at $m=20$).
\end{proof}

\begin{computation}[right residual table]\label{C:comp:righttab}
The parts of $c\,r'_m$ are evaluated over the whole parameter box (the enclosures in ball arithmetic; the section sums and the far regions in floating point on the upper ends of these enclosures, with relative margins between $10^{-12}$ and $10^{-9}$): the first-order part from the right section balls of Computation~\ref{B:comp:sections} (per-entry balls on $100$ pieces of $u\in(0,5\cdot10^{-4}]$), the second-order and far parts from the balls of Computation~\ref{A:comp:kballs}, the closed form of Lemma~\ref{A:lem:cf} on $16$ subintervals per cell, and the regions above; the sliver part $F^{\mathrm{sl}}_m$ is the closed form of the first item, evaluated in ball arithmetic with the constants of Computation~\ref{B:comp:far} (\repo{right-sliver}). The results are in Table~\ref{C:tab:right}. A second, independent implementation of the prefactor balls, second-order sups and node boxes, written from the statements alone, gave bounds no larger than the ones used, at every entry. Program: \repo{right-residuals}.
\end{computation}

\begin{table}[ht]
\centering\footnotesize\setlength{\tabcolsep}{4pt}
\begin{tabular}{rrrrrrrrrr}
\toprule
$m$ & 1st order & 2nd order & RB head & RB tail & $F^{\mathrm{left}}_m$ & $F^{\mathrm{sl}}_m$ & $F^{\mathrm{RA}}_m$ & $c\,r'_m$ & $c\,r'_m+0.034$\\
\midrule
1 & 2.43 & 0.05 & 0.09 & 0.02 & 0.009 & 0.0035 & 0.0001 & 2.59 & 2.62 \\
2 & 7.29 & 0.17 & 0.36 & 0.05 & 0.033 & 0.0139 & 0.0002 & 7.91 & 7.95 \\
3 & 13.20 & 0.40 & 0.81 & 0.11 & 0.074 & 0.0313 & 0.0003 & 14.62 & 14.65 \\
4 & 19.72 & 0.75 & 1.45 & 0.19 & 0.131 & 0.0556 & 0.0005 & 22.29 & 22.33 \\
5 & 26.66 & 1.24 & 2.29 & 0.30 & 0.204 & 0.0868 & 0.0008 & 30.77 & 30.80 \\
6 & 33.94 & 1.89 & 3.32 & 0.43 & 0.294 & 0.1250 & 0.0012 & 39.99 & 40.02 \\
7 & 41.49 & 2.73 & 4.58 & 0.59 & 0.400 & 0.1701 & 0.0016 & 49.93 & 49.97 \\
8 & 49.29 & 3.76 & 6.07 & 0.76 & 0.522 & 0.2223 & 0.0020 & 60.61 & 60.64 \\
9 & 57.33 & 5.00 & 7.82 & 0.96 & 0.661 & 0.2814 & 0.0026 & 72.04 & 72.08 \\
10 & 65.60 & 6.48 & 9.85 & 1.19 & 0.816 & 0.3474 & 0.0032 & 84.27 & 84.30 \\
11 & 74.12 & 8.19 & 12.20 & 1.44 & 0.988 & 0.4205 & 0.0038 & 97.34 & 97.38 \\
12 & 83.02 & 10.14 & 14.93 & 1.71 & 1.175 & 0.5006 & 0.0045 & 111.47 & 111.50 \\
13 & 92.80 & 12.31 & 18.10 & 2.01 & 1.379 & 0.5877 & 0.0053 & 127.17 & 127.21 \\
14 & 103.10 & 14.68 & 21.81 & 2.33 & 1.600 & 0.6818 & 0.0062 & 144.19 & 144.23 \\
15 & 114.12 & 17.19 & 26.21 & 2.67 & 1.836 & 0.7830 & 0.0071 & 162.81 & 162.84 \\
16 & 125.28 & 19.75 & 31.52 & 3.04 & 2.090 & 0.8913 & 0.0080 & 182.57 & 182.60 \\
17 & 136.99 & 22.18 & 38.14 & 3.43 & 2.359 & 1.0066 & 0.0091 & 204.11 & 204.15 \\
18 & 149.30 & 24.10 & 46.86 & 3.85 & 2.645 & 1.1291 & 0.0102 & 227.88 & 227.92 \\
19 & 159.37 & 24.63 & 59.62 & 4.29 & 2.947 & 1.2587 & 0.0113 & 252.12 & 252.15 \\
20 & 161.23 & 20.39 & 84.31 & 4.76 & 3.266 & 1.3954 & 0.0126 & 275.35 & 275.38 \\
\bottomrule
\end{tabular}
\caption{Upper bounds for the right layer rows (row $c+1-m$), valid for every $c\ge1998$ (Theorem~\ref{C:thm:renvr}). The last column bounds $c|\rh_{c+1-m}|$ at the center $\xh$. Every entry is an upper bound rounded up. The totals $c\,r'_m$ are computed from the unrounded enclosures and rounded up once, so a printed total can be below the sum of the printed parts (for $m=20$ the printed parts sum to $275.3640$, the total is $275.35$); the last column is $c\,r'_m+0.034$ computed from the unrounded value, so it can differ in the last digit from the printed total plus $0.034$ (for $m=1$: $2.62$).}\label{C:tab:right}
\end{table}

\section{Closure of the box for \texorpdfstring{$c\ge1998$}{c >= 1998}}\label{D:sec}

\paragraph{Overview.} This appendix chooses the radii $b_k$ and checks the inequalities of Theorem~\ref{thm:box}. Proposition~\ref{D:prop:wallz} rewrites them on zones of columns with fixed shape vectors; Definition~\ref{D:def:design} fixes the zones and the weights $\omega_k=\min(1,p_k/L)^{5/4}$; Definition~\ref{D:def:map} and Lemma~\ref{D:lem:rowwise} turn the inequalities into a monotone row-wise map, any vector that the map does not increase giving valid radii; Computation~\ref{D:comp:lfp} finds such a vector in exact rational arithmetic; Lemma~\ref{D:lem:hyp} checks the remaining hypotheses (windows in their cells, the walls); Lemma~\ref{D:lem:cdep} shows that one computation serves every $c\ge1998$; and the last subsection proves Proposition~\ref{prop:uniform}.

Throughout this appendix $c\ge1998$ is an integer, $N=c+1$, $u=1/(c+2)\in(0,1/2000]$, $n=n_{c+1}$, and $\tau\in[0,1)$ is as in the notation of the main text. We apply Theorem~\ref{thm:box} with $K=4$. The residual vector, the window entries and the block matrix are those of the main text: $\rh=F(\xh)$, $m_{jk}$ the largest $|\Rbar_j(a)-\delta_{jk}|$ over the cells $a$ that meet the window $W_k$, and $M=(I+E)^{-1}$ with $E=(\Rbar_j(f_k)-\delta_{jk})_{j,k\le4}$.

\subsection{The zone form of the box}

Write the hypotheses of Theorem~\ref{thm:box} with $K=4$ as one system. For $i\le4$ put $m'_{ik}=\sum_{j\le4}|M_{ij}|\,m_{jk}$ for $k>4$, $m'_{ik}=0$ for $k\le4$, and $r'_i=\sum_{j\le4}|M_{ij}|\,|\rh_j|$; for $i>4$ put $m'_{ik}=m_{ik}$ and $r'_i=|\rh_i|$. Then the two families of inequalities of Theorem~\ref{thm:box} read
\begin{equation}\label{D:eq:rows}
\tfrac12 r'_i+\sum_k m'_{ik}b_k\ \le\ b_i\qquad(1\le i\le c).
\end{equation}

\begin{proposition}[zone form of the box]\label{D:prop:wallz}
Let $r'\in[0,\infty)^c$ and let $\overline M\ge0$ be a $c\times c$ matrix. Split $\{1,\dots,c\}$ into a set $Z_0$ and zones $Z_1,\dots,Z_q$. On each zone $Z_a$ fix a shape vector $v>0$ with $\max_{Z_a}v=1$. Suppose the spectral radius of the block $\overline M_{00}=\overline M_{Z_0,Z_0}$ is less than $1$, and put $W=(I-\overline M_{00})^{-1}=\sum_{l\ge0}\overline M_{00}^{\,l}\ge0$. For zones $a,b$ let
\[
\widetilde Z_{ab}=\max_{j\in Z_a}\frac{(\overline M_{j,Z_b}v)+(\overline M_{j,Z_0}W\overline M_{Z_0,Z_b}v)}{v_j},\qquad
q_a=\max_{j\in Z_a}\frac{r'_j+(\overline M_{j,Z_0}W r'_{Z_0})}{2v_j}.
\]
If the spectral radius of $\widetilde Z$ is less than $1$, put $\mu=(I-\widetilde Z)^{-1}q\ge0$, $b_k=\mu_av_k$ for $k\in Z_a$, and $b_{Z_0}=W\bigl(\frac12r'_{Z_0}+\sum_b\mu_b\overline M_{Z_0,Z_b}v\bigr)$. Then
\[
\tfrac12r'_i+\sum_k\overline M_{ik}b_k\ \le\ b_i\qquad\text{for every } i,
\]
with equality for $i\in Z_0$. Consequently, if $m'_{ik}\le\overline M_{ik}$ for all $i,k$ at these radii $b$, then $b$ satisfies \eqref{D:eq:rows}.
\end{proposition}

\begin{proof}
For $i\in Z_0$, $b_{Z_0}=W(\frac12r'_{Z_0}+\sum_b\mu_b\overline M_{Z_0,Z_b}v)$ is the unique solution of $b_{Z_0}=\frac12r'_{Z_0}+\overline M_{00}b_{Z_0}+\sum_b\overline M_{Z_0,Z_b}b_{Z_b}$, which is the row inequality with equality. For $j\in Z_a$ substitute $b_{Z_0}$:
\[
\begin{aligned}\tfrac12r'_j+(\overline Mb)_j&=\tfrac12\bigl[r'_j+(\overline M_{j,Z_0}Wr'_{Z_0})\bigr]+\sum_b\mu_b\bigl[(\overline M_{j,Z_b}v)+(\overline M_{j,Z_0}W\overline M_{Z_0,Z_b}v)\bigr]\\&\le v_j\Bigl(q_a+\sum_b\widetilde Z_{ab}\mu_b\Bigr)=v_j\mu_a=b_j,\end{aligned}
\]
because $\mu=q+\widetilde Z\mu$ and $\mu\ge0$. If $m'\le\overline M$ entrywise, then $\frac12r'_i+\sum_km'_{ik}b_k\le\frac12r'_i+\sum_k\overline M_{ik}b_k\le b_i$.
\end{proof}

\begin{remark}\label{D:rem:wallz}
(i) In the system \eqref{D:eq:rows} the rows $i\le4$ have $m'_{ik}=0$ for $k\le4$, so with $Z_0=\{1,2,3,4\}$ one may take $\overline M_{00}=0$ and $W=I$. (ii) The proposition contains no analysis: the analysis sits in the bounds for $r'$ and $\overline M$. (iii) The closure below does not use the matrix $\widetilde Z$ and its spectral radius. It uses the same reduction row by row: one scale per row family, one monotone map on the vector of scales, and a vector that this map does not increase (Lemma~\ref{D:lem:rowwise}). The proof of Proposition~\ref{D:prop:wallz} applies verbatim, because each row inequality is computed with entrywise upper bounds of $m'_{ik}$ and with upper bounds of every column's radius; the system is monotone and positive.
\end{remark}

\subsection{The zone design}

Recall $p_k=\min(k,N-k)$, $L=\lceil\sqrt c/2\rceil$ and $\omega_k=\min(1,p_k/L)^{5/4}$, so that $L^{5/4}\omega_k=\min(p_k,L)^{5/4}$. Since $\lceil\sqrt{1998}/2\rceil=\lceil22.35\rceil=23$ and $L$ is nondecreasing in $c$, $L\ge23$ for every $c\ge1998$; in particular $\min(p_k,L)=k$ for $k\le20$ and $\min(p_{c+1-m},L)=m$ for $m\le20$. Put $\bar L:=\sqrt{1998}/2+1$; then $L\le\sqrt c/2+1$ for every $c$.

\begin{definition}[zone design]\label{D:def:design}
Let $s_5,\dots,s_{20}$, $w_1,\dots,w_4$, $X$ and $t_1,\dots,t_{20}$ be nonnegative reals (the \emph{scales}). The center is $\xh=y+\delta$ of Theorem~\ref{C:thm:cent}, and the radii are
\[
c\,b_k=\begin{cases}
w_k,&1\le k\le4\quad\text{(rows $1$--$4$)},\\
s_k,&5\le k\le20\quad\text{(left layer)},\\
X\,L^{5/4}\omega_k=X\min(p_k,L)^{5/4},&21\le k\le c-20\quad\text{(middle zone)},\\
t_m,&k=c+1-m,\ 1\le m\le20\quad\text{(right layer)}.
\end{cases}
\]
We write $X_s=\max_{5\le j\le20}s_j/j^{5/4}$, $X_t=\max_{1\le m\le20}t_m/m^{5/4}$, $X_e=\max(X,X_s,X_t)$ and $X_R=\max(X,X_t)$. Then $c\,b_k\le X_e\min(p_k,L)^{5/4}$ for every $k\ge5$, and $c\,b_k\le X_R\min(p_k,L)^{5/4}$ for every $k\ge21$.
\end{definition}

The scale $X$ is the scale of the middle zone; it also bounds, through $X_R$, the right-layer columns as they appear in the left rows. The four radii $w_k/c$ are fixed with equality in the upper bounds of their own rows (the set $Z_0$ of Proposition~\ref{D:prop:wallz}).

\subsection{The row-wise map}

\paragraph{Inputs.} All of the following are upper bounds valid for every $c\ge1998$, every $u\in(0,1/2000]$ and every $\tau\in[0,1]$.
\begin{enumerate}[(I1)]
\item $U_{jk}\ge|\Rbar_j(a_k)-\delta_{jk}|$, $j,k\le20$ (Computation~\ref{B:comp:sections}(a),(b)); $\mathrm{UR}_{mp}\ge|\Rbar_{c+1-m}(a_{c+1-p})-\delta_{mp}|$, $m,p\le20$ (Computation~\ref{B:comp:sections}(c)); $\mathrm{NB}_{mp}\ge|\Rbar_{c+1-m}(n-p^2)-\delta_{mp}|$, $m\le20$, $p=1,2$ (Computation~\ref{B:comp:nb}, enclosure ends increased by $10^{-5}$). Put $E_{mp}=\mathrm{UR}_{mp}$ for $p\ge3$ and $E_{mp}=\max(\mathrm{UR}_{mp},\mathrm{NB}_{mp})$ for $p=1,2$.
\item $\nu_{il}\ge|N(c)^{-1}|_{il}$, $i,l\le4$ (Computation~\ref{B:comp:ninv}).
\item $C_j\ge c(r_j+|\mathrm{cen}_j|)$, $5\le j\le20$ (Theorem~\ref{C:thm:renvl}, Theorem~\ref{C:thm:cent}(d), Table~\ref{C:tab:left}); $C'_m\ge c\,r'_m+0.034$, $m\le20$ (Theorem~\ref{C:thm:renvr}, Table~\ref{C:tab:right}); $q_{\mathrm{mid}}=3.026638$ (Computation~\ref{C:comp:qmid}, Proposition~\ref{C:prop:qmidlarge}).
\item $\Lambda_f=1.0287\cdot1.3$ (Lemma~\ref{B:lem:lambdaf}); $\sigma_0=0.2279+0.0065+0.0228=0.2572$, which is at least $\Lambda U+0.0065+0.025528=0.207669$ with $\Lambda U\le0.175641$ (Lemma~\ref{B:lem:lambdau}), the diagonal bound $m_{jj}\le0.0065$ for $b_j\le0.15$ (Corollary~\ref{B:cor:diagwin}) and the neighbor extra, at most $0.0228$ for $21\le j\le N-L$ and at most $0.025528$ for $N-L<j\le c-20$ (Lemma~\ref{B:lem:nbrextra}); the Schur constant $0.33$ (Lemma~\ref{B:lem:schur}).
\item The weighted far sums of the left rows, $j\le20$, with $\widehat H_j$ and $y_k^{\rm lo}$ as in Lemma~\ref{B:lem:lambdaf}:
\[
F'_{1,j}\ge\sum_{k=21}^{450}k^{5/4}\widehat H_j(y_k^{\rm lo}-1),\qquad F'_{2,j}\ge\sum_{k>450,\ y_k+1\le n/2}k^{5/4}\widehat H_j(y_k-1),
\]
and $F'_{3,j}$, a bound for the end-region sum over the columns with $y_k+1>n/2$: with $E_j$ as in Lemma~\ref{B:lem:lambdaf}(b), $\ell_p=p^2$ for $p\le20$ and $\ell_p=0.8105p^2-1.004$ for $p>20$ (lower bounds of $n-a_k-1$ for $p=p_k$, Lemmas~\ref{A:lem:cell} and~\ref{A:lem:shift}), $\phi_1=1.8007$ and $\phi_p=1.3\cdot\frac43$ for $p\ge2$,
\[
F'_{3,j}\ge\frac{1}{1998}\sum_{p\ge1}\phi_p\,\min(p,23)^{5/4}\,\frac{e_j}{\ell_p},\qquad e_j\ge c\,E_j\ \text{for every }c\ge1998
\]
(Computation~\ref{D:comp:far}).
\item The far groups of the right rows (Theorem~\ref{C:thm:renvr}, Table~\ref{C:tab:right}): $\mathrm{RB}^{\rm h}_m$, $\mathrm{RB}^{\rm t}_m$ (head $21\le p\le200$ with the weight $W_p=4.0087p^2+2E(p)$, tail $p>200$ with the weight $\min(c/2,W_p)$, as in the proof of Theorem~\ref{C:thm:renvr}), $F^{\rm left}_m$, $F^{\rm sl}_m$, $F^{\rm RA}_m$; and $\varpi=21^{5/4}/(4.0087\cdot21^2+2E(21))=0.0253127\ldots$, the maximum over $p\ge21$ of $p^{5/4}/W_p$ (the ratio decreases in $p$).
\end{enumerate}

\begin{computation}[weighted far sums of the left rows]\label{D:comp:far}
For $j=1,\dots,20$ the three sums of (I5) are evaluated in ball arithmetic with outward rounding over the parameter box of $u\le1/2000$, by the routine of Theorem~\ref{B:thm:farl} with the weight $k^{5/4}$ in place of the dipole weight: the columns $21\le k\le450$ one by one; the tail $k>450$ by $k^{5/4}\le(y_k/0.8105)^{5/8}$, $\widehat H_j(y-1)\le1.003\,\mathrm{coef}_j/y^2$ and gaps $y_k-y_{k-1}\ge\sqrt{2y_{k-1}}$; the end region with $e_j=1.0021\pi^3K_jr^2(1+1.1\cdot10^{-5})\cdot1.0002\cdot2u_0/\nu_2^{3/2}$ ($u_0=1/2000$; an upper bound of $c\,E_j$ for every $c\ge1998$, where $E_j=E_GE_\Phi$ as in Lemma~\ref{B:lem:lambdaf}(b) with $E_G$ from Corollary~\ref{B:cor:amp}(ii) and $E_\Phi=(1+10^{-4})/(2u\sqrt{n/2})\ge1/(2u\sqrt{n/2-3})$, as in the proof of Theorem~\ref{C:thm:renvl}), the weight $23^{5/4}\min(1,(p/22.35)^{5/4})\ge\min(p,23)^{5/4}$ and the sum over $p$ taken in floating point up to $p<4\cdot10^5$, plus the tail $\sum_{p\ge4\cdot10^5}1/(0.8105p^2-1.004)\le1/(0.8105\cdot399999)$ (by convexity this sum is at most $\int_{4\cdot10^5-1/2}^\infty dx/(0.8105x^2-1.004)$), which enters with the same factors $\phi_p\,23^{5/4}e_j/1998$ as the other terms, with a relative margin $10^{-6}$ (\repo{weighted-far-sums}); each term is a product of a few correctly rounded operations and one power, so its relative error is below $10^{-14}$ if the library power and logarithm are correct to a few units in the last place, and the float sum of fewer than $4\cdot10^5$ positive terms has relative error at most $4\cdot10^5\cdot2^{-53}<10^{-10}$, both far below the margin. For example $F'_{1,20}\le3.45197$, $F'_{2,20}\le0.00884$, $F'_{3,20}\le1.4315\cdot10^{-4}\cdot23^{5/4}$; $F'_{1,1}\le0.02160$. The column $p=1$ carries $12.53\,\%$ of the weighted end-region sum, so the factors $\phi_p$ act as a single factor at most $1.74178$. The end-region term is at most $0.452\,\%$ of $\Lambda_f(F'_{1,j}+F'_{2,j})+F'_{3,j}$ for every $j\le20$.
\end{computation}

\begin{definition}[the row-wise map]\label{D:def:map}
For a vector $x=(s_5,\dots,s_{20},X,t_1,\dots,t_{20})\in[0,\infty)^{37}$ define, with $X_s,X_t,X_e,X_R$ as in Definition~\ref{D:def:design},
\begin{align*}
\mathcal W_i(x)&=\sum_{l\le4}\nu_{il}\Bigl(\sum_{k=5}^{20}U_{lk}s_k+\Lambda_f(F'_{1,l}+F'_{2,l})X+F'_{3,l}X_R\Bigr)\qquad(i\le4),\\
S_j(x)&=\tfrac12C_j+\sum_{k=5}^{20}U_{jk}s_k+\sum_{l\le4}U_{jl}\mathcal W_l(x)+\Lambda_f(F'_{1,j}+F'_{2,j})X+F'_{3,j}X_R\qquad(5\le j\le20),\\
\mathcal X(x)&=q_{\mathrm{mid}}+\sigma_0X_e+0.33\max_{i\le4}\mathcal W_i(x)/21^{5/4},\\
T_m(x)&=\tfrac12C'_m+\sum_{p\le20}E_{mp}t_p+\Lambda_f\varpi(\mathrm{RB}^{\rm h}_m+2.2\,\mathrm{RB}^{\rm t}_m)X\\
&\quad+\Lambda_f\bigl(\tfrac12F^{\rm left}_m+\tfrac12F^{\rm sl}_m+2F^{\rm RA}_m\bigr)\frac{(\bar L/23)^{5/4}}{1998}\max\bigl(23^{5/4}X,\ \max_js_j,\ \max_i\mathcal W_i(x)\bigr)\\
&\quad+0.002\,m^{5/4}X\qquad(m\le20),
\end{align*}
and $\mathcal F(x)=(S_5,\dots,S_{20},\mathcal X,T_1,\dots,T_{20})(x)$. Every component is a nondecreasing function of every coordinate of $x$.
\end{definition}

The term $0.002\,m^{5/4}X$ is not needed (the columns $k\le4$ are already contained in $F^{\rm left}_m$ and $F^{\rm sl}_m$); it only enlarges $T_m$, and the computation below includes it.

\begin{lemma}[row-wise fixed point]\label{D:lem:rowwise}
Let $\bar x=(\bar s,\bar X,\bar t)\in[0,\infty)^{37}$ satisfy $\mathcal F(\bar x)\le\bar x$ coordinatewise, put $\bar w_i=\mathcal W_i(\bar x)$, and let $b$ be the radii of Definition~\ref{D:def:design} with the scales $\bar s,\bar w,\bar X,\bar t$. Suppose the windows $W_k=[\xh_k-b_k,\xh_k+b_k]$ satisfy:
\begin{enumerate}[(G1)]
\item for $k\le20$ and for $k=c+1-m$ with $3\le m\le20$, $W_k$ lies in the interior $(a_k,a_k+1)$ of $I_k$;
\item for $k=c+1-m$, $m=1,2$, $W_k$ meets only the two cells $I_k$ and $[n-m^2,n-m^2+1]$;
\item $b_k\le0.15$ for every $k$, and for $21\le k\le c-20$, $W_k$ meets only cells contained in $[4,n-1]$.
\end{enumerate}
Then every row inequality of Theorem~\ref{thm:box} with $K=4$, $f_k=a_k$ ($k\le4$) holds.
\end{lemma}

\begin{proof}
By Theorem~\ref{C:thm:cent}(c),(d), $\xh_k\in I_k$ for $k\le4$, $F_j(\xh)=0$ for $j\le4$, and $\rh_j=\rh_j(y)+\mathrm{cen}_j$ for $j\ge5$. By (G1) the window of a column $k\le4$ lies in $I_k=[a_k,a_k+1]$, so $f_k=a_k$, $I+E=N(c)$ and $|M|=|N(c)^{-1}|\le\nu$ entrywise (Computation~\ref{B:comp:ninv}). We go through the rows, multiplying each inequality by $c$.

\emph{Columns of a left row $j\le20$.} For $k\le20$, (G1) gives $m_{jk}=|\Rbar_j(a_k)-\delta_{jk}|\le U_{jk}$. Every column $k\ge21$ has $b_k\le0.15$ by (G3), so Lemma~\ref{B:lem:lambdaf} applies. For $k\ge21$ with $y_k+1\le n/2$, Lemma~\ref{B:lem:lambdaf}(a) gives $m_{jk}\le\Lambda_f\widehat H_j(Y-1)$ with $Y=y_k^{\rm lo}$ for $21\le k\le450$ and $Y=y_k$ for $k>450$, and $c\,b_k\le X\min(p_k,L)^{5/4}\le Xk^{5/4}$; the columns $k>450$ are those of the envelope sum that defines $F'_{2,j}$. So these columns contribute at most $\Lambda_f(F'_{1,j}+F'_{2,j})X$. For a column with $y_k+1>n/2$ let $p=p_k$; then $c\,b_k\le X_R\min(p,L)^{5/4}\le X_R(L/23)^{5/4}\min(p,23)^{5/4}$, and $n-a_k-1\ge\ell_p$, with $\ell_p\ge4$ for $p\ge2$. By Lemma~\ref{B:lem:lambdaf}(b) (with $L=\ell_p$ there for $p\ge2$, and the bound for column $c$ for $p=1$), $m_{jk}\le\phi_pE_j/\ell_p\le\phi_pe_j/(c\,\ell_p)$. Since $(L/23)^{5/4}/c\le1/1998$ for every $c\ge1998$ (Lemma~\ref{D:lem:cdep}(c)), these columns contribute at most $F'_{3,j}X_R$.

\emph{Rows $i\le4$.} The condition of Theorem~\ref{thm:box} is $\sum_{l\le4}|M_{il}|\bigl(\frac12|\rh_l|+\sum_{k>4}m_{lk}b_k\bigr)\le b_i$. Here $\rh_l=0$, and by the previous paragraph $c\sum_{k>4}m_{lk}b_k\le\sum_{k=5}^{20}U_{lk}\bar s_k+\Lambda_f(F'_{1,l}+F'_{2,l})\bar X+F'_{3,l}\bar X_R$. With $|M|\le\nu$ the left side times $c$ is at most $\mathcal W_i(\bar x)=\bar w_i=c\,b_i$.

\emph{Rows $5\le j\le20$.} The condition is $\frac12|\rh_j|+\sum_km_{jk}b_k\le b_j$. Here $c|\rh_j|\le C_j$; the columns $k\le4$ contribute $\sum_lU_{jl}\bar w_l$, the columns $5\le k\le20$ contribute $\sum_kU_{jk}\bar s_k$ (diagonal included), and the far columns as above. So $c$ times the left side is at most $S_j(\bar x)\le\bar s_j=c\,b_j$.

\emph{Middle rows $21\le j\le c-20$.} Here $c\,b_j=\bar X\min(p_j,L)^{5/4}$; dividing the condition by $\min(p_j,L)^{5/4}/c$, it reads $q_j+\sum_km_{jk}\,c\,b_k/\min(p_j,L)^{5/4}\le\bar X$ with $q_j\le q_{\mathrm{mid}}$ (Computation~\ref{C:comp:qmid}, Proposition~\ref{C:prop:qmidlarge}). Columns $k\le4$: by (G1) and Lemma~\ref{B:lem:schur}, $\sum_{k\le4}m_{jk}\le0.33$, and $c\,b_k=\bar w_k$, $\min(p_j,L)\ge21$; they contribute at most $0.33\max_i\bar w_i/21^{5/4}$. Columns $k\ge5$, $k\ne j$: $c\,b_k\le\bar X_e\min(p_k,L)^{5/4}$, so they contribute at most $\bar X_e\sum_{k\ge5,k\ne j}m_{jk}\omega_k/\omega_j$. For every such column except the right columns $p=1,2$, (G3), (G1) and Lemma~\ref{B:lem:midwin}(a),(b) give $m_{jk}\le\Lambda F_{jk}$; for the right columns $p=1,2$, by (G2) and Remark~\ref{B:rem:twocells}, $m_{jk}$ is at most the own-cell entry, which is at most $1.032350F_{jk}\le\Lambda F_{jk}$ (Lemma~\ref{B:lem:term}), plus the neighbor-cell entry. Lemma~\ref{B:lem:lambdau} and Lemma~\ref{B:lem:nbrextra} bound the two parts by $0.175641$ and $0.0228$ (by $0.025528$ for $N-L<j\le c-20$). The diagonal column contributes $m_{jj}\bar X\le0.0065\,\bar X_e$ (Corollary~\ref{B:cor:diagwin}, $b_j\le0.15$). So the left side is at most $q_{\mathrm{mid}}+\sigma_0\bar X_e+0.33\max_i\bar w_i/21^{5/4}=\mathcal X(\bar x)\le\bar X$.

\emph{Right rows $j=c+1-m$, $m\le20$.} Here $c\,b_j=\bar t_m$ and $c|\rh_j|\le C'_m$. Section columns $p\le20$: by (G1), (G2) and Remark~\ref{B:rem:twocells}, $m_{j,c+1-p}\le E_{mp}$. Columns $21\le k\le c-20$: by Lemma~\ref{B:lem:lambdaf}(c) the entry is at most $\Lambda_f$ times the cell bound of its group in Theorem~\ref{B:thm:farr}, and $c\,b_k\le\bar X\min(p_k,L)^{5/4}$. In the group RB (mirror index $p\ge21$) the residual bound of Theorem~\ref{C:thm:renvr} carries the weight $W_p$ (head) and $\min(c/2,W_p)$ (tail); $p^{5/4}\le \varpi W_p$ for $p\ge21$, and, when $c/2<W_p$, $\min(p,L)^{5/4}\le L^{5/4}\le(\sqrt c/2+1)^{5/4}\le2.03\,\varpi\,c/2$ for every $c\ge1998$ (the ratio $2(\sqrt c/2+1)^{5/4}/(\varpi c)$ decreases in $c$ and equals $2.0298$ at $c=1998$). So RB contributes at most $\Lambda_f\varpi(\mathrm{RB}^{\rm h}_m+2.2\,\mathrm{RB}^{\rm t}_m)\bar X$. In the group RA, $\sum\int_{I_k}|R_j|\le2F^{\rm RA}_m/c$ (in the proof of Theorem~\ref{C:thm:renvr}, $F^{\rm RA}_m$ is $c$ times the sum of the RA cell bounds times the weight bound $\frac12$, and each cell bound is at least $\int_{I_k}|R_j|$) and $c\,b_k\le\bar XL^{5/4}$; in the groups P1, P2 (columns $1$--$20$, factor $1$), $\sum\int_{I_k}|R_j|\le(F^{\rm left}_m+F^{\rm sl}_m)/(2c)$ (by the definitions of $F^{\rm left}_m$ and $F^{\rm sl}_m$ in the first item of the proof of Theorem~\ref{C:thm:renvr}) and $c\,b_k\le\max(\max\bar s,\max\bar w)$. Since $L^{5/4}/c\le\bar L^{5/4}/1998$ for every $c\ge1998$ (Lemma~\ref{D:lem:cdep}) and $(\bar L/23)^{5/4}\ge1$, $\Lambda_f\ge1$, these contribute at most the fourth term of $T_m$. Hence $c$ times the left side is at most $T_m(\bar x)\le\bar t_m$.

Every row $1\le j\le c$ is in exactly one of the four families, so all row inequalities hold.
\end{proof}

This is the reduction of Proposition~\ref{D:prop:wallz} with $Z_0=\{1,2,3,4\}$ (where $\overline M_{00}=0$, $W=I$) and with one scale per row instead of one per zone.

\subsection{The least fixed point}

\begin{computation}[upper certificate for the least fixed point, checked in exact rational arithmetic]\label{D:comp:lfp}
Let $\mathcal F$ be the map of Definition~\ref{D:def:map}, with every input read from the certified enclosures at full precision (not from the tables of Appendices~B and~C, which are rounded up to four significant digits): the section entries $U$, $\mathrm{UR}$ of Computation~\ref{B:comp:sections}, $\mathrm{NB}$ of Computation~\ref{B:comp:nb} (enclosure ends plus $10^{-5}$), the matrix bound $\nu$ of Computation~\ref{B:comp:ninv}, the residual bounds $C_j$ and $C'_m=c\,r'_m+0.034$ of Computations~\ref{C:comp:lefttab}, \ref{C:comp:cent} and~\ref{C:comp:righttab}, the far sums $F'_{1,j},F'_{2,j},F'_{3,j}$ of Computation~\ref{D:comp:far} (with the factors $\phi_p$ and the divisor $1998$ in $F'_{3,j}$), the far groups $\mathrm{RB}^{\rm h}_m$, $\mathrm{RB}^{\rm t}_m$, $F^{\rm left}_m$, $F^{\rm RA}_m$ of Theorem~\ref{C:thm:renvr} and the sliver part $F^{\rm sl}_m$ of Table~\ref{C:tab:right}, which equals $2P_2/u_0$ with $P_2$ the cell bound of group (P2) of Theorem~\ref{B:thm:farr} at $u_0=1/2000$ (proof of Theorem~\ref{C:thm:renvr}), and $q_{\mathrm{mid}}=3.026638$, $\Lambda_f=1.0287\cdot1.3=1.33731$, $\sigma_0=0.2572$, the Schur constant $0.33$ and the tail factor $2.2\ge2.0298$. Where an input is available only as a decimal print of an upper (lower) bound, it is increased (decreased) by half a unit of the last printed digit, and a difference of two such prints by one unit. The program \repo{least-fixed-point} does the following.
\begin{enumerate}[(i)]
\item It iterates $x^{(0)}=0$, $x^{(i+1)}=\mathcal F(x^{(i)})$ in floating point until the change is below $10^{-12}$ ($63$ steps).
\item It puts $\bar x=(1+10^{-9})\,x^{(63)}$, converts $\bar x$ to exact rationals, multiplies every input value by $1+10^{-12}$ (and adds $10^{-15}$ to every section entry), and evaluates $\mathcal F(\bar x)$ in exact rational arithmetic; powers $j^{5/4}$ are replaced by floating-point values moved outward by a relative $10^{-14}$ (enough if the library power is correct to $45$ units in the last place, an assumption of the same kind as in Computation~\ref{D:comp:far}; Computation~\ref{C:comp:qmid} computes its powers with square roots). Result: $\mathcal F(\bar x)\le\bar x$ in every coordinate (the smallest relative slack over the $37$ coordinates is $3.2\cdot10^{-10}$).
\end{enumerate}
In this evaluation the two maxima in Definition~\ref{D:def:map} are replaced by $X$: the end-region terms carry $X$ in place of $X_R$, and the fourth term of $T_m$ carries $\bar L^{5/4}X/1998$ in place of\\ $(\bar L/23)^{5/4}\max(23^{5/4}X,\max s,\max\mathcal W)/1998$. The program also checks, at $\bar x$ and in exact rational arithmetic, the two inequalities
\[
\max\bigl(\max_j\bar s_j,\max_i\bar w_i\bigr)=219.036\le23^{5/4}\bar X=220.553,\qquad \bar X_t=4.1920\le\bar X=4.37879,
\]
(margins $0.69\,\%$ and $4.27\,\%$); under these two inequalities the replaced terms equal the terms of Definition~\ref{D:def:map} at $\bar x$, so $\mathcal F(\bar x)\le\bar x$ holds for the map as defined. The values at $\bar x$ (upper bounds, rounded up) are:
\begin{center}\small
\begin{tabular}{@{}l*{8}{r}@{}}
\toprule
$j$ & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12\\
$\bar s_j$ & 24.58 & 31.65 & 39.15 & 47.28 & 56.14 & 65.84 & 76.38 & 87.87\\
\midrule
$j$ & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20\\
$\bar s_j$ & 100.37 & 113.22 & 127.71 & 143.29 & 160.25 & 178.53 & 198.34 & 219.04\\
\bottomrule
\end{tabular}

\smallskip
\begin{tabular}{@{}l*{4}{r}@{}}
\toprule
$k$ & 1 & 2 & 3 & 4\\
$\bar w_k$ (wall) & 2.0032 & 1.7055 & 1.5834 & 2.7472\\
room $c\theta_k-c|\delta_k|\ge$ & 7.0076 & 17.6309 & 19.2978 & 30.2304\\
\bottomrule
\end{tabular}

\smallskip
\begin{tabular}{@{}l*{10}{r}@{}}
\toprule
$m$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10\\
$\bar t_m$ & 4.084 & 9.881 & 15.588 & 21.311 & 26.997 & 32.891 & 39.081 & 45.613 & 52.536 & 59.881\\
$\bar t_m/\text{room}_m$ & -- & -- & 0.8708 & 0.6716 & 0.5466 & 0.4646 & 0.4078 & 0.3668 & 0.3363 & 0.3130\\
\bottomrule
\end{tabular}
\end{center}
and $\bar X=4.37879$, $\bar X_s=5.1788$ (at $j=20$), $\bar X_t=4.1920$ (at $m=20$), $\max_{3\le m\le20}\bar t_m/\text{room}_m=0.8708$ (at $m=3$), where $\text{room}_m$ is the lower end of $c(1-\theta_{c+1-m})=c(v_m-m^2)$ from Computation~\ref{A:comp:ctheta} ($\text{room}_3\ge17.902$). The rooms of rows $1$--$4$ are those of Theorem~\ref{C:thm:cent}(c). So the wall radius satisfies $c\,b_1\le2.0032$ against the room $7.0076$.

A second, independent implementation of the inputs (prefactor balls, second-order sups, node boxes and neighbor-cell enclosures, written from the statements alone) was fed through the same program with the same $q_{\mathrm{mid}}$, $\sigma_0$ and far constants; it closes the same system, with $\mathcal F(\bar x)\le\bar x$ verified exactly, $\bar X\le4.37488$, wall $c\,b_1\le1.9984$ against the room $7.3874$, $\max_{m\ge3}\bar t_m/\text{room}_m=0.8493$, and the two inequalities above with margins $0.89\,\%$ and $4.61\,\%$.
\end{computation}

\subsection{The hypotheses of the box criterion}

\begin{lemma}[hypotheses]\label{D:lem:hyp}
Let $c\ge1998$, let $\bar x$ be the vector of Computation~\ref{D:comp:lfp}, $\bar w=\mathcal W(\bar x)$, and let $\xh$, $b$ be the center and radii of Definition~\ref{D:def:design} with these scales. Then:
\begin{enumerate}[(a)]
\item for $k\le4$, $W_k$ lies in the interior of $I_k$, and $\xh_1-b_1\ge3+5.00/c>3$;
\item for $5\le k\le20$, $W_k$ lies in the interior of $I_k$;
\item for $3\le m\le20$, $W_{c+1-m}$ lies in the interior of $I_{c+1-m}$;
\item for $m=1,2$, $W_{c+1-m}$ meets only the two cells $I_{c+1-m}$ and $[n-m^2,n-m^2+1]$, and $\xh_c+b_c<n$;
\item $b_k\le0.1125$ for every $k$ (in particular $b_k\le0.15$ for every column $k\ge21$, the middle and the right-layer columns, as Lemmas~\ref{B:lem:lambdaf}, \ref{B:lem:midwin} and Corollary~\ref{B:cor:diagwin} require); for $21\le k\le c-20$, $W_k$ meets only $I_k$ and at most one neighboring cell, all contained in $[439,n-439]$;
\item the windows $W_1,\dots,W_c$ are pairwise disjoint, so $3<\xh_1<\dots<\xh_c<n$.
\end{enumerate}
Hence (G1)--(G3) of Lemma~\ref{D:lem:rowwise} hold, and so do the hypotheses of Theorem~\ref{thm:box} with $K=4$ and $f_k=a_k$: disjoint windows, $\xh_1-b_1\ge3$, $\xh_c+b_c\le n$, the windows of columns $1$--$4$ each in one cell, and $I+E=N(c)$ invertible (Computation~\ref{B:comp:ninv}).
\end{lemma}

\begin{proof}
(a) By Theorem~\ref{C:thm:cent}(c), $\xh_k-a_k=\theta_k+\delta_k\ge(c\theta_k-c|\delta_k|)/c$, which is at least $7.0076/c$, $17.6309/c$, $19.2978/c$, $30.2304/c$ for $k=1,\dots,4$, while $c\,b_k=\bar w_k\le2.0032$, $1.7055$, $1.5834$, $2.7472$. So $\xh_k-b_k>a_k$, and $\xh_1-b_1-3\ge(7.0076-2.0032)/c\ge5.00/c$. On the other side, $c(a_k+1-\xh_k)\ge c(1-\theta_k)-c|\delta_k|$ and $c\theta_k\le\mathrm{Th}_k\le\mathrm{Th}_4\le37.05$ (with $\mathrm{Th}_1=14.6553$; Section~\ref{C:sec:left}), $c|\delta_k|\le7.5194$, $\bar w_k\le2.7472$, so $c(a_k+1-\xh_k-b_k)\ge1998-37.05-7.52-2.76>0$.

(b) For $5\le k\le20$, $\xh_k=y_k$. The lower edge: $c\theta_k\ge\frac{1998}{1999}k^2(2-0.8243k^2/1999)$ (proof of Theorem~\ref{C:thm:cent}(a)), which is $\ge49.717$ at $k=5$ and increases in $k$ on $5\le k\le20$, and $\bar s_k/(\text{this bound})\le0.4944$ (largest at $k=5$). The upper edge: $c(1-\theta_k)\ge c(1-0.4034)\ge1192>219.04\ge\bar s_k$ (Lemma~\ref{A:lem:cell}).

(c) For $3\le m\le20$ the node is $y=n-v_m$ in the cell $[n-m^2-1,n-m^2]$. Toward the wall the room is $c(v_m-m^2)\ge\text{room}_m$, and $\bar t_m\le0.8708\,\text{room}_m$ (Computation~\ref{D:comp:lfp}). On the other side the room is $c(1-(v_m-m^2))\ge c(1-0.4027)\ge1193$ (Lemma~\ref{A:lem:cell}), and $\bar t_m\le\bar X_tm^{5/4}\le4.1920\cdot20^{5/4}\le177.301$.

(d) $c\,b_c=\bar t_1\le4.084$ and $c\,b_{c-1}=\bar t_2\le9.881$, so $b_c\le0.00205$, $b_{c-1}\le0.00495$. In the mirror variable $v=n-t$, $v_1\in(1,1.4027]$ and $v_2\in(4,4.4027]$ (Lemma~\ref{A:lem:cell}); the window of column $c$ lies in $v\in(0.99,1.41)$ and meets only the cells $v\in[0,1]$ and $[1,2]$; the window of column $c-1$ lies in $v\in(3.99,4.41)$ and meets only $v\in[3,4]$ and $[4,5]$. Moreover $n-\xh_c-b_c=v_1-b_c>0.99$.

(e) For every $k\ge5$, $\xh_k=y_k$ ($\delta_k=0$, Theorem~\ref{C:thm:cent}), so $W_k=[y_k-b_k,y_k+b_k]$ is centered at the node, as Lemmas~\ref{B:lem:lambdaf} and~\ref{B:lem:midwin}(a) require. For $21\le k\le c-20$, $c\,b_k=\bar XL^{5/4}\omega_k\le\bar XL^{5/4}$ and $L^{5/4}/c\le(\sqrt c/2+1)^{5/4}/c\le\bar L^{5/4}/1998\le0.025690$ (Lemma~\ref{D:lem:cdep}), so $b_k\le4.37879\cdot0.025690\le0.1125$. The other radii: $\bar s_k/c\le219.04/1998\le0.1097$, $\bar t_m/c\le177.301/1998\le0.0888$ (these are the right-layer columns $k=c+1-m\ge21$), $\bar w_k/c\le0.0014$. A window of radius $\le0.1125<\frac12$ meets $I_k$ and at most one neighbor. By Lemma~\ref{A:lem:nodepos}, $y_k\ge440.8$ and $n-y_k\ge440.8$, so the cells met lie in $[439,n-439]\subset[4,n-1]$.

(f) Columns $k\le20$ and $k=c+1-m$, $3\le m\le20$, have their windows in their own cells, which are pairwise distinct (Lemma~\ref{A:lem:cell}). The windows of columns $c$ and $c-1$ lie in $v\in(0.99,1.41)$ and $v\in(3.99,4.41)$, which meet no other window: the nearest other node is $v_3>9$. Middle windows lie within $0.1125$ of their nodes; consecutive middle nodes are more than $41-2\cdot0.0043$ apart (Lemma~\ref{A:lem:nodepos}), and the middle windows lie in $[439,n-439]$, while the layer windows lie in $[3,401]$ and $[n-401,n]$. So all windows are pairwise disjoint and ordered as their nodes.
\end{proof}

\subsection{Dependence on \texorpdfstring{$c$}{c}}

\begin{lemma}[one computation for every $c\ge1998$]\label{D:lem:cdep}
Every input of Definition~\ref{D:def:map} is a bound valid simultaneously for every $c\ge1998$ (every $u\in(0,1/2000]$, $\tau\in[0,1]$), and every step of Lemmas~\ref{D:lem:rowwise} and~\ref{D:lem:hyp} that involves $c$ explicitly uses only the following facts.
\begin{enumerate}[(a)]
\item $L=\lceil\sqrt c/2\rceil$ is nondecreasing, $L\ge23$, and $L=23$ exactly for $1998\le c\le2116$.
\item $L^{5/4}/c\le(\sqrt c/2+1)^{5/4}/c$, and $g(c)=(\sqrt c/2+1)^{5/4}/c$ is decreasing for $c>0$, so $L^{5/4}/c\le g(1998)=\bar L^{5/4}/1998\le0.025690$ for every $c\ge1998$. This is used in the right rows (the groups RA, P1, P2), in the bound $b_{\max}\le0.1125$, and in the tail factor $2.2$ of the group RB (where $2(\sqrt c/2+1)^{5/4}/(\varpi c)=2g(c)/\varpi\le2.0298$).
\item The end-region sums $F'_{3,j}$ carry the weight $\min(p,23)^{5/4}$ and the divisor $1998$. The weight actually needed is $\min(p,L)^{5/4}\le(L/23)^{5/4}\min(p,23)^{5/4}$, on the entry bound $\phi_pE_j/\ell_p\le\phi_pe_j/(c\,\ell_p)$; so the value used is an upper bound for every $c$ with $\frac{1998}{c}(L/23)^{5/4}\le1$, i.e.\ $(L/23)^{5/4}/c\le1/1998$. For $1998\le c\le2116$, $L=23$ and $1/c\le1/1998$; for $c\ge2117$, $(L/23)^{5/4}/c\le g(c)/23^{5/4}\le g(2117)/23^{5/4}$ with $g(2117)\le0.02510<0.025209<23^{5/4}/1998$.
\item $q_{\mathrm{mid}}$ bounds $q_j$ for every $N\ge1999$ (Computation~\ref{C:comp:qmid} and Proposition~\ref{C:prop:qmidlarge}); $\Lambda U$, the Schur sum and the neighbor extra are bounds for every $c\ge1998$ (Lemmas~\ref{B:lem:lambdau}, \ref{B:lem:schur}, \ref{B:lem:nbrextra}; the last uses $L\ge23$).
\item The section entries hold for every $u\le5\cdot10^{-4}$, the neighbor-cell entries and $|N(c)^{-1}|$ for every $u\le1/2000$, the residual bounds and the rooms for every $c\ge1998$ (they are bounds on $c\,r_j$, $c\,\theta_k$, $c|\delta_k|$, $c(v_m-m^2)$ over the whole parameter box), and $c/N<1$, $c\ge1998$ are used only in that direction.
\end{enumerate}
Hence the single vector $\bar x$ of Computation~\ref{D:comp:lfp} serves every $c\ge1998$.
\end{lemma}

\begin{proof}
(a) $\sqrt{1998}/2=22.35$, $\sqrt{2116}/2=23$, $\sqrt{2117}/2>23$. (b) $\frac{d}{dc}\log g=\frac{5}{16}\cdot\frac{1}{c/2+\sqrt c}-\frac1c<0$, since $\frac5{16}c<\frac c2+\sqrt c$. Numerically $\bar L=23.3495$, $\bar L^{5/4}=51.3272$, $\bar L^{5/4}/1998=0.025689$. (c) $c\,E_j\le e_j$ is $c$-free: $E_j\le1.0021\pi^3K_jr^2(1+1.1\cdot10^{-5})\cdot1.0002\cdot2/(un^{3/2})$ and $c/(un^{3/2})\le u/\nu_2^{3/2}\le u_0/\nu_2^{3/2}$ (proof of Theorem~\ref{C:thm:renvl}); and $g(2117)\le0.025100$. (d), (e) are the statements cited.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:uniform}}

\begin{proof}[Proof of Proposition~\ref{prop:uniform}]
Let $c\ge1998$, $n=n_{c+1}$, $u=1/(c+2)\in(0,1/2000]$ and $\tau=n-1/\sin^2(\pi u/2)\in[0,1)$. By Lemma~\ref{A:lem:box} the pinned member of Definition~\ref{def:member} exists with parameters in the box of that lemma; its nodes $y_1<\dots<y_c$ lie in distinct cells (Lemmas~\ref{A:lem:cell} and~\ref{A:lem:nodepos}). Let $\xh=y+\delta$ be the center of Theorem~\ref{C:thm:cent}, $\bar x$ the vector of Computation~\ref{D:comp:lfp}, $\bar w=\mathcal W(\bar x)$, and $b$ the radii of Definition~\ref{D:def:design}. By Lemma~\ref{D:lem:cdep} the inputs of $\mathcal F$ hold at this $c$, so $\mathcal F(\bar x)\le\bar x$. By Lemma~\ref{D:lem:hyp}, the windows satisfy (G1)--(G3), are pairwise disjoint and ordered, $\xh_1-b_1\ge3$, $\xh_c+b_c\le n$, the windows of columns $1$--$4$ lie in the cells $f_k=a_k$, and $I+E=N(c)$ is invertible. By Lemma~\ref{D:lem:rowwise}, every row inequality of Theorem~\ref{thm:box} with $K=4$ holds. Theorem~\ref{thm:box} gives $\cz(n_{c+1})\ge c$.
\end{proof}

\section{The computations}\label{E:sec}

Every computation of this note is named by an identifier set in typewriter type. The programs \repo{certify-box} and \repo{exact-table} are at the top level of the repository, with their outputs in the folders \texttt{data/certificates} and \texttt{data/exact-table}. Every other program is in the folder of the same name under \texttt{uniform}, together with its input files and its recorded output; the file \texttt{uniform/INDEX.md} gives the command line of each, and \texttt{uniform/TESTS.md} records which were re-run from the repository and with what result. The programs use Python~3.12 with python-flint~0.9 (ball arithmetic with outward rounding), numpy and, for the exact table, a linear programming solver whose answers are re-checked in exact rational arithmetic. Unless stated otherwise, an enclosure is valid simultaneously for every $u\in(0,1/2000]$ and every $\tau\in[0,1]$.

\medskip
\noindent\emph{The finite range (Section~\ref{sec:finite}).}
\begin{description}
\item[\repo{exact-table}] For $2\le n\le200$: the value of $\cz(n)$, with a rational feasible point or a rational polynomial certifying each verdict, all checked exactly.
\item[\repo{certify-box}] For $19\le c\le1997$: the hypotheses of Theorem~\ref{thm:box} at $n=n_{c+1}$, in ball arithmetic at $128$ bits with the final inequalities in exact integer arithmetic. Its arguments are the range $C_0\le c\le C_1$, an output file and the block size ($K=4$ or $K=0$). Re-running it on all $c\le1997$ takes about $28$ hours of single-core time, at most about $7$ minutes for one $c$.
\end{description}

\medskip
\noindent\emph{Appendix~\ref{A:sec} (the member and its nodes).}
\begin{description}
\item[\repo{member-tail-box}] The Krawczyk test for the $22$ scaled unknowns of the member (pins, sliver node, nodes $y_2,\dots,y_{20}$) and for their mirror versions: Computations~\ref{A:comp:tailbox} and~\ref{A:comp:mirrorbox}, and the enclosure of $(y_1-3)/u$.
\item[\repo{member-pin-pm}] The pin box by the Poincar\'e--Miranda theorem, the Jacobian determinant on it, and the hulls of $X$, $Y$, $e$, $b$, $\nu$ (Computation~\ref{A:comp:pm}). Written independently of \repo{member-tail-box}.
\item[\repo{member-pin-unique}] The Jacobian of the pin equations over the union box $B_{\mathrm u}$ (Computation~\ref{A:comp:pinuniq}).
\item[\repo{member-cells}] The signs of the node equations at the cell ends (Computation~\ref{A:comp:cells}). Written independently of the two programs above.
\item[\repo{layer-left-rows}, \repo{layer-right-rows}] The prefactor balls, second-order suprema and diagonal second-order bounds of the left and right layer rows (Computation~\ref{A:comp:kballs}, Table~\ref{A:tab:diag}).
\end{description}

\medskip
\noindent\emph{Appendix~\ref{B:sec} (entries, sections and the matrix bounds).}
\begin{description}
\item[\repo{far-rows}] The far row sums $B_j$ and $B^R_m$ (Computation~\ref{B:comp:far}).
\item[\repo{sliver-integral}] The bound on the sliver integral $J(u)$ (Computation~\ref{B:comp:zi}).
\item[\repo{diagonal-constants}] The constants of the diagonal and window lemmas (Computation~\ref{B:comp:diag}).
\item[\repo{middle-weighted-sums}] The constants of the zone-weighted row sums of the middle rows (Computation~\ref{B:comp:lambdau}).
\item[\repo{neighbour-cells}] The neighbor-cell entries $\mathrm{NB}_{mp}$ of the right rows (Computation~\ref{B:comp:nb}).
\item[\repo{neighbour-envelope}] The constants $A_q$ of the neighbor envelope (Lemma~\ref{B:lem:nbrenv}).
\item[\repo{left-cell-factor}] The $19$ bounds of $\sup_Wg\cdot E_1$ for the left cells $k=2,\dots,20$ in the proof of Lemma~\ref{B:lem:term}.
\item[\repo{left-section}, \repo{right-section}] The section entries $U$ and $\mathrm{UR}$ and the signed entries of rows $1$ to $4$ (Computation~\ref{B:comp:sections}).
\item[\repo{block-inverse}] The entrywise bound on $|N(c)^{-1}|$, with the invertibility of $N(c)$ (Computation~\ref{B:comp:ninv}).
\item[\repo{far-window-ratio}, \repo{right-window-ratio}] The envelope ratios of the window factor and the right-row ratios of Lemma~\ref{B:lem:lambdaf}(c) (Computation~\ref{B:comp:lambdaf}).
\end{description}

\medskip
\noindent\emph{Appendix~\ref{C:sec} (residuals and centering).}
\begin{description}
\item[\repo{qmid-enclosure}] The bound on $q_{\mathrm{mid}}(N)$ for $1999\le N\le30000$ (Computation~\ref{C:comp:qmid}).
\item[\repo{qmid-large-balls}] The branch bounds of Proposition~\ref{C:prop:qmidlarge} for $N\ge30000$.
\item[\repo{left-residuals}] The left residual table (Computation~\ref{C:comp:lefttab}).
\item[\repo{centring}] The signed centering sums, products and rooms (Computation~\ref{C:comp:cent}).
\item[\repo{right-residuals}] The right residual table (Computation~\ref{C:comp:righttab}).
\item[\repo{right-sliver}] The sliver part $F^{\mathrm{sl}}_m$ of the right residuals, from the scaled bound of Theorem~\ref{B:thm:farr} (Computation~\ref{C:comp:righttab}).
\end{description}

\medskip
\noindent\emph{Appendix~\ref{D:sec} (the closure).}
\begin{description}
\item[\repo{weighted-far-sums}] The weighted far sums of the left rows (Computation~\ref{D:comp:far}).
\item[\repo{least-fixed-point}] The floating-point iteration towards the least fixed point of the map of Definition~\ref{D:def:map} and the check $\mathcal F(\bar x)\le\bar x$ in exact rational arithmetic (Computation~\ref{D:comp:lfp}).
\end{description}

\end{document}